\documentclass[11pt,a4paper,reqno,twoside]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsfonts,amssymb,amsmath,amsthm,mathtools}
\usepackage[a4paper,textwidth=160mm,textheight=250mm,centering,
  headheight=12pt,headsep=16pt,footskip=27pt,
  marginparwidth=0pt,marginparsep=0pt]{geometry}
\usepackage{indentfirst}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hypcap=false]{caption}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\hypersetup{
  pdftitle={Localization at the Lyapunov rate for a fixed Diophantine frequency},
  pdfauthor={}
}

\allowdisplaybreaks[4]
\newenvironment{localfigure}
  {\par\addvspace{.75\baselineskip}\noindent
   \begin{minipage}{\linewidth}\centering}
  {\end{minipage}\par\addvspace{.6\baselineskip}}

\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  {\z@}{.5\baselineskip plus .05\baselineskip minus .1\baselineskip}%
  {-.5em}{\normalfont\itshape}}
\makeatother
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{\bfseries Remark}
\numberwithin{equation}{section}

\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Cplx}{\mathbb{C}}
\newcommand{\C}{\mathrm{C}}
\newcommand{\cst}{\mathrm{c}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Pos}{{P_{\mathrm{pos}}}}
\newcommand{\Rloc}{{R_{\mathrm{loc}}}}
\newcommand{\rmk}{{r_{\mathrm{mk}}}}
\newcommand{\mcut}{{m_{\mathrm{cut}}}}
\newcommand{\Tlog}{{T_{\mathrm{log}}}}
\newcommand{\Ltest}{{L_{\mathrm{test}}}}
\newcommand{\Ldeg}{{L_{\mathrm{deg}}}}
\newcommand{\Dgap}{{D_{\mathrm{gap}}}}
\newcommand{\Tgap}{{T_{\mathrm{gap}}}}
\newcommand{\Hpeak}{{H_{\mathrm{pk}}}}
\newcommand{\Hwin}{{H_{\mathrm{win}}}}
\newcommand{\rwin}{\rho_{\mathrm{win}}}
\newcommand{\Rord}{{R_{\mathrm{ord}}}}
\newcommand{\Dord}{{D_{\mathrm{ord}}}}
\newcommand{\Mdeg}{{M_{\mathrm{deg}}}}
\newcommand{\rhol}{{r_{\mathrm{hol}}}}
\newcommand{\rval}{{r_{\mathrm{val}}}}
\newcommand{\rshft}{{r_{\mathrm{sh}}}}
\newcommand{\bvel}{{b_{\mathrm{vel}}}}
\newcommand{\Lgap}{{L_{\mathrm{gap}}}}

\begin{document}

\title[Nonperturbative Localization]
	{Nonperturbative Localization for analytic quasiperiodic Schr\"odinger operators}
	\author[Cao]{Hongyi Cao}
	\address[H. Cao] {School of Mathematical Sciences,
		Peking University,
		Beijing 100871,
		China}
	\email{chyyy@math.pku.edu.cn}
	\author[Shi]{Yunfeng Shi}
	\address[Y. Shi] {School of Mathematics,
		Sichuan University,
		Chengdu 610064,
		China}
	\email{yunfengshi@scu.edu.cn}
	
	\author[Zhang]{Zhifei Zhang}
	\address[Z. Zhang] {School of Mathematical Sciences,
		Peking University,
		Beijing 100871,
		China}
	\email{zfzhang@math.pku.edu.cn}

\begin{abstract}
We study the discrete one-dimensional quasiperiodic Schr\"odinger operator  with
a nonconstant real analytic potential and a fixed Diophantine
frequency.
In the positive Lyapunov exponent regime, we establish the Anderson localization for almost every phase.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}
Let $\T=\R/\Z$ be equipped with normalized Lebesgue measure
$\dd x$ and write $\|x\|_{\T}=\operatorname{dist}(x,\Z)$.
Given a nonconstant real analytic function $v:\T\to\R$, a frequency
$\alpha\in(0,1)$ and a phase $x\in\T$, we consider the self-adjoint
operator
\begin{equation}\label{s1:operator}
 (H_xu)_j=u_{j+1}+u_{j-1}+v(x+j\alpha)u_j,
       \qquad j\in\Z,\quad u\in\ell^2(\Z).
\end{equation}
We assume that there exist
$\gamma>0$ and $\tau\ge1$ such that
\begin{equation}\label{eq:dc}
 \|j\alpha\|_{\T}\ge\gamma |j|^{-\tau}
                    \qquad(j\in\Z\setminus\{0\}).
\end{equation}
It's well known that the spectrum $\Sigma$ is independent of $x$. Moreover, for the
unitary shift $(T_j u)_l=u_{l+j}$, we have
\begin{equation}\label{s1:covariance}
 \begin{aligned} T_j H_x T_j^{-1}=H_{x+j\alpha},\quad
 \|H_{x+j\alpha}-H_y\|
\le \|v'\|_\infty\|x+j\alpha-y\|_{\T}.
 \end{aligned}
\end{equation}
% The frequency is irrational since $\alpha=p/q$ would give
% $\|q\alpha\|_\T=0$ in \eqref{eq:dc}. By density choose $j_k$ with
% $x+j_k\alpha\to y$. For bounded self-adjoint $B,C$ and $w$ with
% $\operatorname{dist}(w,\sigma(B))>\|B-C\|$,
% \[
%  \|(C-B)(B-w)^{-1}\|\le\frac{\|B-C\|}{\operatorname{dist}(w,\sigma(B))}<1,
% \]
% so $C-w=(1+(C-B)(B-w)^{-1})(B-w)$ is invertible by the Neumann series.
% Interchanging $B$ and $C$ gives the Hausdorff distance estimate
% \[
%  d_{\mathrm H}(\sigma(H_x),\sigma(H_y))
%  =d_{\mathrm H}(\sigma(H_{x+j_k\alpha}),\sigma(H_y))
%  \le \|H_{x+j_k\alpha}-H_y\|\longrightarrow0.
% \]

For $E\in\R$ the equation $H_xu=Eu$ for the operator in \eqref{s1:operator} has one-step transfer matrix
$A(x,E)$ and $n$-step transfer matrix $M_n(x,E)$ given by
\begin{equation}\label{s1:transfer}
 A(x,E)=\begin{pmatrix} E-v(x)&-1\\1&0\end{pmatrix},
 \qquad M_n(x,E)=A(x+(n-1)\alpha,E)\cdots A(x,E).
\end{equation}
Indeed $u_{j+1}=(E-v(x+j\alpha))u_j-u_{j-1}$, so iteration gives
\[
 \binom{u_{j+n}}{u_{j+n-1}}=M_n(x+j\alpha,E)\binom{u_j}{u_{j-1}},
 \qquad \det M_n=\prod_{k=0}^{n-1}\det A(x+k\alpha,E)=1 .
\]
With the Hilbert--Schmidt norm we define
\begin{align}
 L_n(E)&=\frac1n\int_{\T}\log\|M_n(x,E)\|_{\mathrm{HS}}\,\dd x, \notag\\*
 L(E)&=\lim_{n\to\infty}L_n(E),\qquad
 \Pos=\{E\in\R:L(E)>0\}. \label{s1:lyapunov}
\end{align}
By \eqref{s1:transfer}, the submultiplicity of HS norm, and translation invariance,
\begin{align}
 (n+m)L_{n+m}(E)
 &\le mL_m(E)+nL_n(E). \label{s1:subadditive}
\end{align}
Therefore, the Fekete's lemma gives $L(E)=\inf_n L_n(E)$, and thus $\Pos=\bigcup_{k\ge1}\bigcap_{n\ge1}\{E:L_n(E)\ge1/k\}$ is Borel since $L_n(E)$ is continuous.
For $\C^{-1}\|\cdot\|_{\mathrm{HS}}\le\|\cdot\|_*\le\C\|\cdot\|_{\mathrm{HS}}$,
\[
 \left|\frac1n\int_\T\log\|M_n\|_*\,\dd x-L_n(E)\right|
 \le\frac1n\int_\T\left|\log\frac{\|M_n\|_*}{\|M_n\|_{\mathrm{HS}}}\right|\dd x
 \le\frac{\log\C}{n}\longrightarrow0 .
\]
So one can also replace the HS norm in \eqref{s1:lyapunov} by $\| \cdot\|$, or other matrix norms.
\subsection{Main results}\label{sec:main-results}
For a Borel set $B\subset\R$, let $\mathbf 1_B(H_x)$ denote the
spectral projection of $H_x$. We call the spectrum on $B$ exhibits Anderson localization
if the range of $\mathbf1_B(H_x)$ admits a complete orthonormal family
of exponentially decaying eigenfunctions. For solutions of $H_xu=Eu$ let
\[
 \mathbf U_j(u)=(u_{j+1},u_j)^{\mathsf T},\qquad
 \delta_{\mathrm{rate}}=\frac{1}{16(1+\tau)} .
\]
We equip these columns with the Euclidean norm. Since
$\mathbf U_j(u)=A(x+j\alpha,E)\mathbf U_{j-1}(u)$ and $\det A=1$,
a zero column propagates in both directions, so $\|\mathbf U_j(u)\|>0$
at every site $j\in\Z$ for any nonzero solution $u$.
Our main result is as follows.

\begin{theorem}\label{thm:main}
For every nonconstant real analytic $v:\T\to\R$ and every fixed
$\alpha$ satisfying \eqref{eq:dc}, there exists a set
$X_{v,\alpha}\subset\T$ of full Lebesgue measure such that for every
$x\in X_{v,\alpha}$ the space $\operatorname{Ran}\mathbf 1_{\Pos}(H_x)$
has an orthonormal basis of eigenfunctions. For every eigenvalue
$E\in\Pos$ of $H_x$ and every corresponding nonzero eigenfunction $u$
there exists $\C_u<\infty$ such that for each $\varepsilon>0$ there
is a $\C_{u,\varepsilon}<\infty$ with
\begin{align}
  \Big|\log\|\mathbf U_j(u)\|+L(E)|j|\Big|
      &\le \C_u(1+|j|)^{1-\delta_{\mathrm{rate}}}, \notag\\*
  |u_j|&\le \C_{u,\varepsilon}\exp\!\big(-(L(E)-\varepsilon)|j|\big)
  \qquad(j\in\Z). \label{s1:decay}
\end{align}
The constants may depend on $v,\alpha,\gamma,\tau,x,E$ and the
normalization of $u$. The set $X_{v,\alpha}$ is independent of
$E,u,\varepsilon$. If $L(E)>0$ for every $E\in\Sigma$, then $H_x$
exhibits Anderson localization on its entire spectrum for every
$x\in X_{v,\alpha}$.
\end{theorem}

\begin{remark}
By the first estimate of \eqref{s1:decay}, for $j\ne0$,
\[
 \left|\frac{\log\|\mathbf U_j(u)\|}{|j|}+L(E)\right|
 \le \C_u\frac{(1+|j|)^{1-\delta_{\mathrm{rate}}}}{|j|}
 \le 2\C_u |j|^{-\delta_{\mathrm{rate}}}\longrightarrow0 .
\]
Hence 
\[-(L(E)+\varepsilon)|j| \leq \log \|\mathbf U_j(u)\| \leq -(L(E)-\varepsilon)|j|\]
when $|j|$ is large. This not only gives second estimate of \eqref{s1:decay}, but also
\[
 \limsup_{j\to+\infty}|u_j|^{1/|j|}
 =\limsup_{j\to-\infty}|u_j|^{1/|j|}=e^{-L(E)} .
\]
\end{remark}

Let $\delta_j$ denote the unit vector at site $j$. The energy measure
used in the proof is the density of states
\begin{equation}\label{s1:dos}
         \nu(B)=\int_\T
            \langle\delta_0,\mathbf 1_B(H_x)\delta_0\rangle\,\dd x.
\end{equation}
We prove that $\nu$ restricted to $\Pos$ is absolutely continuous
with respect to Lebesgue measure. More precisely, we obtain a Borel set
$G_{\mathrm{spec}}\subset\Pos$ with $\nu(\Pos\setminus G_{\mathrm{spec}})=0$
such that for each $E\in G_{\mathrm{spec}}$ and \emph{every} $x\in\T$,
every nonzero polynomially bounded solution of $H_xu=Eu$ satisfies
both bounds in \eqref{s1:decay}. Here polynomial boundedness means
$|u_j|\le\C_u(1+|j|)^{d_u}$ for some finite $\C_u,d_u\ge0$.
The order of the quantifiers permits
the energy in the spectral representation to depend on the phase.

\subsection{Backgrounds}
	Initially,  Anderson localization was established in the perturbative (large coupling)  regime.  For cosine-type potentials, Sinai~\cite{Sin87} and
Fr\"ohlich, Spencer and Wittwer~\cite{FSW90}  proved
Anderson localization at large coupling for each fixed Diophantine
frequency and almost every phase.   Eliasson~\cite{Eli97} established 
the pure point conclusion to all nonconstant  analytic potentials (actually, more general transversal Gevrey potentials); however, his proof did not provide the exponential decay of eigenfunctions.  Recently, this exponential decay was proved by Cao, Shi and Zhang~\cite{CSZ}
and by Li, Wang, You and Zhou~\cite{LWYZ26}. 
These perturbative localization results, however, do  not
yield an explicit coupling threshold valid for all Diophantine frequencies, and more importantly,  the coupling threshold depends on  the frequency at least through its  Diophantine constants.

	In~\cite{Jit94}, Jitomirskaya introduced the first nonperturbative
approach to Anderson localization for the almost Mathieu operator,
obtaining a coupling threshold independent of the frequency.
She subsequently proved Anderson localization in  the positive Lyapunov exponent regime
 for every Diophantine frequency and almost every phase,
with eigenfunctions decaying at the Lyapunov rate~\cite{Jit99}.
This localization result was later extended to the sharp arithmetic
regime in frequency by Avila, You and Zhou~\cite{AYZ17} and by
Jitomirskaya and Liu~\cite{JL18}.

For general analytic potentials,
Bourgain and Goldstein~\cite{BG} proved nonperturbative Anderson localization
for almost every frequency in the positive Lyapunov exponent regime, which was largely developed   to higher-dimensional lattices in the perturbative regime
by Bourgain, Goldstein and Schlag~\cite{BGS02}, Bourgain~\cite{Bou07}; see also Jitomirskaya, Liu and Shi~\cite{JLS20} for recent progress.   
However, these results hold on sets of frequencies of full or large measure
and may exclude a prescribed Diophantine frequency. 
Thus,    establishing nonperturbative  Anderson localization for general analytic potentials and every  Diophantine frequency  has been one of the central questions in the study of quasiperiodic Schr\"odinger operators. 

Recently, some  progress has been made   for the first
supercritical stratum of Avila's global theory~\cite{Avi15}, where
the acceleration is one.
Han and Schlag~\cite{HS26} answered this question for  even   potentials and Type~I energies.
Ge and Jitomirskaya~\cite{GJ24} established the sharp arithmetic
localization for Type~I energies without the  evenness condition. 

Our discussion of the literature on localization is far from exhaustive. We focus on selected contributions that bear directly on our results.

 In this paper, we prove Anderson localization on the entire set
$\Pos$ for every fixed Diophantine frequency and almost every phase,
without any restriction on the acceleration. We also give a
quantitative estimate for the decay of eigenfunctions at the
Lyapunov rate.

\subsection{Main ideas of the proof (Summarized by AI)}\label{sec:main-ideas}
The proof establishes both Anderson localization on $\Pos$ and the exact
Lyapunov decay rate \eqref{s1:decay} through a single mechanism: excluding
distant local maxima of polynomially bounded generalized eigenfunctions at
every energy in a full $\nu\vert_{\Pos}$-measure set $G_{\mathrm{spec}}\subset\Pos$
before propagating the exact transfer growth along both tails.

\paragraph{Velocity of a spectral subspace.}
A small gap between two finite-volume eigenvalues can force the curvature of
either individual branch to be large. Using the Ky Fan variational principle
for the sum of the largest eigenvalues, we obtain a one-sided curvature bound
and compare the extreme values of the quadratic form $\langle u,V'_x u\rangle$
on a narrow spectral subspace. A large spread forces a large second
difference; restricting approximate eigenvectors to shorter intervals and
iterating yields a uniform positive lower bound on the absolute value of the phase velocity at
typical energies. Counting crossings and integrating a local trace inequality
then establish the absolute continuity of $\nu\vert_{\Pos}$ and the
convergent-denominator trace bounds in Theorem~\ref{thm:vp}.

\paragraph{Inverse phases at two precisions.}
Near a typical energy, finite Fourier truncations produce algebraic equations
for $e^{2\pi\mathrm{i}x}$ whose root ratios and inverse velocity differences
satisfy uniform degree bounds even for nearly coincident curves
(Lemma~\ref{lem:germs}). A multi-level Schur complement
(Section~\ref{sec:multischur}) retains all nearby eigenvalues localized in
the same spatial region. Short intervals separate these local levels, while
longer physical intervals resolve the smaller errors required to compare
distant peaks by translation (Section~\ref{sec:assign} and
Lemma~\ref{lem:anchors}).

\paragraph{Continuation and order at a collision.}
When continuing finite-volume eigenvalues analytically in the complex phase
plane, the spatial distances between the active intervals control the loss of
precision. Away from small excluded disks, analytic continuation identifies
the ordered real ranks of the local levels on one side of a collision
(Section~\ref{sec:continuation} and Lemmas~\ref{lem:puncture}--\ref{lem:central-levels}).
A symmetric polynomial then tracks close pairs of roots across the collision
(Lemmas~\ref{lem:ordered-scalar} and \ref{lem:ordered}): whenever the set of
matching ranks changes between adjacent real intervals, the number of matches
increases at a controlled precision cost; the polynomial degree bounds
the total number of such increases independently of the number of intervals.

\paragraph{Two arithmetic directions and Lyapunov tail recovery.}
A sequence of distant local maxima of a generalized eigenfunction would
induce a finite directed graph of translations between inverse phase curves
(Section~\ref{sec:graph}). If the edges lie in a single velocity class,
preservation of marked initial and terminal ranks (Lemma~\ref{lem:colours})
forces equally many crossing levels above and below that class in velocity
order. Two consecutive continued fraction convergents supply a unimodular
pair of integer directions; interpolation in both directions forces affine
relations around an alternating cycle whose velocity ordering prevents
cancellation in the coefficient of the long displacement
(Lemma~\ref{lem:cycle}), yielding a contradiction. Once distant maxima are
ruled out, a short step strictly increases $|u_j|$ even at an
exceptional site, precluding a second visit, while non-exceptional steps
deliver the exact cofactor gain. Separating the endpoints of a transfer
product by a rank-one approximation and summing second differences of
$mL_m(E)$ yields \eqref{s1:decay} and completes the proof of
Theorem~\ref{thm:main}.

\subsection{Outline of this paper}\label{sec:outline}
Section~\ref{sec:vp} establishes the phase velocity, trace and absolute
continuity estimates of Theorem~\ref{thm:vp}.
Section~\ref{sec:charts} develops phase packing and pointwise propagation
across cuts.
Sections~\ref{sec:multischur}--\ref{sec:assign} carry out the multi-level
Schur reduction, construct Fourier-truncated inverse phase curves and assign
individual local levels uniformly.
Section~\ref{sec:graph} turns distant local maxima into a finite translation
graph while Section~\ref{sec:lattice} proves the arithmetic obstruction for
this graph.
Sections~\ref{sec:ranks} and \ref{sec:continuation} order the real ranks at
each test and continue the spectral cluster across collisions.
Section~\ref{sec:ordered} propagates matching ranks, excludes distant maxima
and completes the proof of Theorem~\ref{thm:main}.

\subsection{Some notation in the paper}\label{sec:notation}
For an integer interval $J$ and $t=(t_-,t_+)\in\{-1,0,1\}^2$,
$H_{x,J}^t$ is the Dirichlet restriction with $t_-$ and $t_+$
added to the left and right endpoint diagonals respectively.
If $|J|=1$ both terms are added at its single site. The symbol
$\chi_J$ denotes the coordinate projection or restriction to $J$.
We use $\|\cdot\|_J$ for the restricted $\ell^2$ norm and
$\|\cdot\|$ for the Hilbert space norm or its induced operator norm.
The phase derivative is
$V'_x=\operatorname{diag}_{j\in\Z}v'(x+j\alpha)$, also restricted
to finite intervals when appropriate. The notation
$B_r(E)=[E-r,E+r]$ refers to a real energy window.
For a real quantity $s$, $s_+=\max(s,0)$. Spatial lengths are rounded
to integers, with enclosing intervals rounded outwards.

A phase equation is taken modulo one unless a lift is specified.
For complex phases we use holomorphic lifts and the distance
$\inf_{m\in\Z}|z-m|$ to compare them modulo one.
The letters $\C$ and $\cst$ denote positive constants whose values
may change at each occurrence. The fixed data are $v,\alpha,\gamma,\tau$,
a strip of analyticity of $v$ and an upper bound for $|v|$ there.
A subscript $E$ allows additional dependence on the retained energy.
Once the exponents in an estimate are fixed the constants may
depend on them as well. Unless otherwise indicated the estimates
are uniform in the phase, the positions of the intervals and the
varying scale. For nonnegative quantities $X\ll Y$ means $X=O(Y)$
with these dependencies. We write $X\asymp Y$ if $X\ll Y$ and
$Y\ll X$. For measures $\ll$ denotes absolute continuity.
An upper bound $N^{o(1)}$ means an eventual bound by $N^\epsilon$
for every fixed $\epsilon>0$. A lower bound $N^{-o(1)}$ has the
reciprocal meaning.

\subsection{Acknowledgment of AI assistance}

The results of this paper emerged primarily from sustained and intensive interactions between the authors and a large language model (LLM). Throughout this process, the authors continually refined their understanding of the problem, adjusted the direction of the research and guided the LLM in exploring possible approaches to the proof. We describe this process in greater detail below.

(1) In the work of Cao, Shi and Zhang \cite{CSZ}, the authors developed a method based on the analysis of Rellich functions and established Anderson localization in the perturbative regime for fixed Diophantine frequencies and arbitrary nonconstant real-analytic potentials. This work was carried out without the assistance of an LLM. Since then, we have been pursuing the problem of establishing quantitative transversality estimates for Rellich functions in the nonperturbative regime with a view to eliminating resonances. One important observation was that, under certain circumstances, transversality estimates can also yield information about the complexity of the relevant sets.

(2) Motivated by this observation and by the nonperturbative methods developed by Bourgain and Goldstein \cite{BG}, which rely on semialgebraic geometry and large deviation estimates for Green's functions, we asked the LLM to study the relevant works \cite{BG,BGS02, Bou07, CSZ}.

(3) The authors recognized that semialgebraic descriptions in \cite{BG} alone may have difficulty capturing the arithmetic properties of a prescribed frequency in the nonperturbative regime. On the basis of this assessment, the authors took the initiative in directing the LLM to explore and develop approaches to Anderson localization for quasiperiodic Schrödinger operators that do not rely on the conventional framework of semialgebraic geometry arguments. % and estimates for subharmonic functions.

(4) Recognizing the potential of Rellich function in \cite{CSZ} analysis in the study of localization, we also guided the LLM in incorporating this method into the investigation. This led to a new proof of nonperturbative Anderson localization for quasiperiodic Schrödinger operators with asymmetric cosine-like real-analytic potentials and fixed Diophantine frequencies. A key observation in this setting was that quantitative lower bounds on the absolute values of the first derivatives of the relevant Rellich functions, combined with bounds on the number of zeros of Dirichlet determinants, can effectively eliminate double resonances. This observation led the authors to believe that Rellich function analysis could be developed further to address the nonperturbative localization problem for general real-analytic potentials.

(5) Building on these observations and intermediate results, we obtained the results of the present paper through numerous rounds of interaction with the LLM, guided by the mathematical considerations described above.

The authors have independently checked and verified some of the proofs in this paper and have developed a substantial understanding of the main ideas underlying the argument, but not all the detail of the proof. The proof has also undergone multiple rounds of review by the LLM. The authors' own verification of the entire proof is still in progress. In view of the importance of the problem, we have decided to make the present version available on the Hexagon website, so as to facilitate exchange with interested colleagues. This version was generated by the LLM and has undergone preliminary revision by the authors. We will later prepare a more accessible exposition of the results on the arXiv website and to develop a deeper understanding of the proof.

\section{Phase velocity and counting at typical spectral energies}\label{sec:vp}

In this section, we establish Theorem~\ref{thm:vp}, which supplies the
uniform phase velocity lower bound, the convergent-denominator trace counts
and the absolute continuity of $\nu\vert_{\Pos}$ on a full $\nu\vert_{\Pos}$-measure
subset of $\Pos$. The proof combines subharmonic Fourier truncation and
Koksma's discrepancy inequality with the Ky Fan variational principle and
the Hellmann--Feynman formula. The concrete exponents in the scale hierarchy
below are conservative choices selected to absorb polynomial losses.

\paragraph{Scale hierarchy guide.}
Write $u\prec v$ if $u/v\to0$ in the indicated limit.
For intervals of length $m$ take $n_{\mathrm{av}}=\lfloor m^{1/2}\rfloor$
phase shifts and $\lfloor m^{A_0}\rfloor$ consecutive bonds $(j,j+1)$,
with $A_0>1$ fixed. In a box of length $N$ use subintervals of length
at most $n_{\mathrm{sub}}=\lceil N^{1/2}\rceil$ and cuts of length
$m_{\mathrm{vel}}=\lfloor n_{\mathrm{sub}}^{3/20}\rfloor$.
For a spectral window of radius $r_{\mathrm{tr}}\downarrow0$ take a box of length
$N_{\mathrm{tr}}=\lceil|\log r_{\mathrm{tr}}|^8\rceil$, cuts of length
$m_{\mathrm{tr}}=\lfloor N_{\mathrm{tr}}^{1/16}\rfloor$ and strings of
$2\ell_{\mathrm{tr}}=2\lfloor N_{\mathrm{tr}}^{1/4}\rfloor$ bonds. Thus
\begin{align}
  1&\prec n_{\mathrm{av}}\prec m\prec m^{A_0}, \notag\\*
  1&\prec n_{\mathrm{sub}}^{1/10}\prec N^{1/16}
       \prec m_{\mathrm{vel}}\prec N^{1/10}\prec n_{\mathrm{sub}}\prec N, \notag\\*
  1&\prec m_{\mathrm{tr}}\prec N_{\mathrm{tr}}^{1/10}
       \prec |\log r_{\mathrm{tr}}|\prec\ell_{\mathrm{tr}}\prec N_{\mathrm{tr}} . \label{s2:orders}
\end{align}
Indeed the intermediate powers of $N$ are $1/20<1/16<3/40<1/10<1/2$.
In powers of $N_{\mathrm{tr}}$ the corresponding exponents are
$1/16<1/10<1/8<1/4$. Rounding preserves these orders since
$1-X^{-1}\le\lfloor X\rfloor/X\le1\le\lceil X\rceil/X\le1+X^{-1}$.
Also $mn_{\mathrm{av}}/m^{A_0}\le m^{3/2-A_0}=o(1)$ for $A_0>3/2$.
For a unit vector $u$ its phase velocity is $\langle u,V'_xu\rangle$.
Along a normalized simple eigenpair $(\lambda,u)$ of $H=H_{x,J}^t$,
differentiation in $x$ gives the Hellmann--Feynman formula
\[
 V'_xu+Hu'=\lambda'u+\lambda u',\qquad
 \lambda'=\langle u,V'_xu\rangle+\langle(H-\lambda)u,u'\rangle
          =\langle u,V'_xu\rangle .
\]
We use the thresholds
\begin{equation}\label{s2:thresholds}
 d_N=e^{-N^{1/16}},\qquad
 \omega_N=d_N^2,\qquad \eta_N=d_N^{16},\qquad
 \Delta_N=e^{-N^{1/10}}.
\end{equation}
The order $\Delta_N\prec\eta_N\prec\omega_N\prec d_N\prec1$
comes with the stronger estimate
\begin{equation}\label{s2:ratio}
 \frac{\Delta_N}{\eta_N\omega_N}
    =\exp(-N^{1/10}+18N^{1/16})
    =\exp\!\big[-N^{1/10}(1-18N^{-3/80})\big]\longrightarrow0 .
\end{equation}
For a self-adjoint $H$, let $P=\mathbf1_{B_{\eta_N}(E)}(H)$ and
$\mu_u$ be the spectral measure of $u$. The spectral theorem gives
\begin{align*}
 \Delta_N^2\ge\|(H-E)u\|^2
 &=\int_\R|\lambda-E|^2\,\dd\mu_u(\lambda)\\*
 &\ge\int_{\R\setminus B_{\eta_N}(E)}|\lambda-E|^2\,\dd\mu_u(\lambda)
 \ge\eta_N^2\|(1-P)u\|^2
\end{align*}
whenever the residual is at most $\Delta_N$.
Thus $\|(1-P)u\|\le\Delta_N/\eta_N=o(\omega_N)$, where $\omega_N$
is the tolerance for variation in velocity at speed threshold $d_N$.
For $d_N\le d\le N^{-1}$ the phase step $d^8$ satisfies
\[
 d^{16}<d^8<d^2,\qquad
 \frac{Nd^{16}}{d^8d^2}=Nd^6\le N^{-5}=o(1).
\]

\begin{theorem}\label{thm:vp}
There is a Borel subset of $\Pos$ of full relative $\nu$-measure
such that every $E$ in the subset has the following properties.
\begin{enumerate}
\item There are $m_E>0$ and $N_0(E)$ such that for every
$N\ge N_0(E)$, every phase $x$ and every unit vector $u$ supported
in an interval of length $N$,
\begin{equation}\label{s2:speed}
 \|(H_x-E)u\|\le\Delta_N
 \quad\Longrightarrow\quad
 |\langle u,V'_xu\rangle|\ge m_E .
\end{equation}
For every interval $J$ of length $N$ and every admissible endpoint
pair $t$, the oscillation of the phase velocity on the unit sphere of
the spectral subspace of $H_{x,J}^t$ for $B_{\eta_N}(E)$ is at most
$\omega_N$.
\item For every $B>0$ there is a constant $\C_{E,B}$ such that for
all continued fraction denominators $q$ of $\alpha$,
\begin{align}
 \sup_{x,\,|I|=q}\operatorname{Tr}
    \big(\chi_I\mathbf1_{B_{B/q}(E)}(H_x)\big)&\le\C_{E,B}, \notag\\*
 \sup_{x,\,|I|=q,\,t}\operatorname{Tr}
    \mathbf1_{B_{B/q}(E)}(H_{x,I}^t)&\le\C_{E,B}. \label{s2:counts}
\end{align}
Here $I$ ranges over intervals in $\Z$.
\item For all sufficiently small $r_{\mathrm{tr}}>0$,
$\nu(B_{r_{\mathrm{tr}}}(E))\le\C_E r_{\mathrm{tr}}$.
In particular, the restriction of $\nu$ to $\Pos$ is absolutely
continuous with respect to Lebesgue measure.
\end{enumerate}
The constants and thresholds may also depend on $v,\alpha,\gamma,\tau$.
The full-measure set is independent of $B$, the phase,
the interval and the boundary conditions.
\end{theorem}

\begin{proof}
We begin with a logarithmic bound on the measure of short energy intervals.

\paragraph{Energy sets with uniform transfer bounds.}
Since
$\|H_xu\|\le\|T_1u\|+\|T_{-1}u\|+\|v\|_\infty\|u\|
=(2+\|v\|_\infty)\|u\|$, the support of $\nu$ lies in
$[-2-\|v\|_\infty,2+\|v\|_\infty]$.
By \eqref{s1:subadditive} and \eqref{s1:lyapunov}, $L_n\ge L$ and $L_n\to L$.
The intersection of this interval with $\Pos$ is thus covered by
countably many Borel sets $K_{\mathrm{vel}}$ on which
\begin{equation}\label{s2:uniform}
 L(E)\ge\ell>0,\qquad L_n(E)\le L(E)+\ell/100
                   \quad(n\ge n_0).
\end{equation}
Indeed, for $0<\ell<L(E)$ rational, convergence gives
$\sup_{n\ge n_0}(L_n(E)-L(E))\le\ell/100$ for some integer $n_0$.
The conditions define a countable intersection of Borel sets for each $(\ell,n_0)$.
We fix one such $K_{\mathrm{vel}}$. Constants with subscript $K_{\mathrm{vel}}$ may depend on
$\ell,n_0$ in addition to the fixed model, uniformly in $E\in K_{\mathrm{vel}}$.

\paragraph{Cuts along a polynomially long orbit.}
For real $x$ the entries $m_{ij}$ of $M_m(x,E)$ satisfy, by \eqref{s1:transfer},
\[
 F_m(x):=\|M_m(x,E)\|_{\mathrm{HS}}^2
 =\sum_{i,j}m_{ij}^2\ge2(|m_{11}m_{22}|+|m_{12}m_{21}|)
 \ge2|\det M_m|=2 .
\]
The sum of the squares extends holomorphically. On a closed substrip
$|\Im z|\le h_{\mathrm{an}}$ we have
\[
 |F_m(z)|\le\sum_{i,j}|m_{ij}(z)|^2
 \le\prod_{l=0}^{m-1}\big(2+|E-v(z+l\alpha)|^2\big)
 \le e^{\C_{K_{\mathrm{vel}}}m}.
\]
For $k\ne0$ move the contour to height $h=-\operatorname{sgn}(k)h_{\mathrm{an}}$.
The vertical integrals cancel by periodicity, giving
\[
 \widehat F_m(k)=\int_0^1 F_m(x+\mathrm{i}h)
             e^{-2\pi\mathrm{i}k(x+\mathrm{i}h)}\,\dd x,\qquad
 |\widehat F_m(k)|\le e^{\C_{K_{\mathrm{vel}}}m-2\pi h_{\mathrm{an}}|k|}.
\]
Truncate at $D=\lfloor\C'_{K_{\mathrm{vel}}}m\rfloor$ with
$2\pi h_{\mathrm{an}}\C'_{K_{\mathrm{vel}}}>\C_{K_{\mathrm{vel}}}+2$.
Since $\widehat F_m(-k)=\overline{\widehat F_m(k)}$, the truncation $P_m$ is real and
\[
 \|F_m-P_m\|_\infty\le2e^{\C_{K_{\mathrm{vel}}}m}\sum_{k>D}e^{-2\pi h_{\mathrm{an}} k}
 =\frac{2e^{\C_{K_{\mathrm{vel}}}m-2\pi h_{\mathrm{an}}(D+1)}}{1-e^{-2\pi h_{\mathrm{an}}}}
 \le\C e^{-2m}\le e^{-m}.
\]
Thus $P_m\ge2-e^{-m}\ge1$ for large $m$. For $\zeta=e^{2\pi\mathrm{i} x}$,
\[
 \zeta^D P_m(x)=\sum_{k=-D}^D\widehat F_m(k)\zeta^{k+D}
 =c\prod_{\iota=1}^{d}(\zeta-z_\iota),\qquad d\le2D,\quad c\ne0.
\]
Taking the logarithm of the modulus expresses $(2m)^{-1}\log P_m$
as a constant plus at most $2\C_{K_{\mathrm{vel}}}'m$ terms of the form
\begin{equation}\label{s2:factor}
       \frac1{2m}\log|e^{2\pi\mathrm{i} x}-z|,\qquad |z|\le 1 .
\end{equation}
Indeed for $|z|>1$ the Blaschke reflection identity
\[
 |\zeta-z|^2=1+|z|^2-2\Re(\zeta\overline z)
 =|z|^2|\zeta-1/\overline z|^2
\]
adds only $(2m)^{-1}\log|z|$ to the constant. In fact $P_m\ge1$
excludes roots on the circle, but the estimates hold also for $|z|=1$.

For the logarithmic truncation take
\[
 \sigma_{\mathrm{av}}=4\delta_{\mathrm{rate}}
   =\frac1{4(1+\tau)}<\frac1{2+2\tau},\qquad
 T_{\mathrm{av}}=m^{\sigma_{\mathrm{av}}}.
\]
Before multiplying by $1/(2m)$ replace
$g_z(x)=\log|e^{2\pi\mathrm{i} x}-z|$ by
$g_z^\sharp=\max(g_z,-T_{\mathrm{av}})$.
Write $z=\rho e^{2\pi\mathrm{i}y}$ with $0\le\rho\le1$, taking $y=0$ if $\rho=0$.
If $|e^{2\pi\mathrm{i}x}-z|<s$, then $1-\rho\le|e^{2\pi\mathrm{i}x}-z|<s$.
For $u=\pi\|x-y\|_\T\in[0,\pi/2]$ concavity gives
$\sin u\ge(1-2u/\pi)\sin0+(2u/\pi)\sin(\pi/2)=2u/\pi$. Thus
\begin{align*}
 4\|x-y\|_{\T}
 &\le 2|\sin\pi(x-y)|=|e^{2\pi\mathrm{i}x}-e^{2\pi\mathrm{i}y}|\\*
 &\le |e^{2\pi\mathrm{i}x}-z|+1-\rho<2s .
\end{align*}
Hence
\[
 \big|\{x:|e^{2\pi\mathrm{i}x}-z|<s\}\big|
 \le\big|\{x:\|x-y\|_\T<s/2\}\big|\le s .
\]
Applying the layer-cake formula to $g_z^\sharp-g_z=(-T_{\mathrm{av}}-g_z)_+$ yields
\begin{align}
 \int_\T(g_z^\sharp-g_z)\,\dd x
 &=\int_{T_{\mathrm{av}}}^\infty |\{x:g_z(x)<-t\}|\,\dd t \notag\\*
 &=\int_{T_{\mathrm{av}}}^\infty
        \big|\{x:|e^{2\pi\mathrm{i}x}-z|<e^{-t}\}\big|\,\dd t \notag\\*
 &\le\int_{T_{\mathrm{av}}}^\infty e^{-t}\,\dd t=e^{-T_{\mathrm{av}}}. \label{s2:tail}
\end{align}
For $\rho>0$ let
\begin{align*}
 F(t)&=|e^{2\pi\mathrm{i}(y+t)}-z|^2=1+\rho^2-2\rho\cos(2\pi t),\\*
 F'(t)&=4\pi\rho\sin(2\pi t)
 \begin{cases}\ge0,&0\le t\le1/2,\\ \le0,&1/2\le t\le1.\end{cases}
\end{align*}
The nondecreasing operations in
$g_z^\sharp(y+t)=\log\max\{e^{-T_{\mathrm{av}}},\sqrt{F(t)}\}$
preserve these two directions of monotonicity.
Since $F(0)=F(1)=(1-\rho)^2$ and $F(1/2)=(1+\rho)^2$,
\begin{align*}
 \operatorname{Var}_\T(g_z^\sharp)
 &=|g_z^\sharp(y+1/2)-g_z^\sharp(y)|
   +|g_z^\sharp(y+1)-g_z^\sharp(y+1/2)|\\*
 &=2\big(g_z^\sharp(y+1/2)-g_z^\sharp(y)\big)\\*
 &=2\log\frac{1+\rho}{\max\{1-\rho,e^{-T_{\mathrm{av}}}\}}
 \le2\log(2e^{T_{\mathrm{av}}})=2(T_{\mathrm{av}}+\log2).
\end{align*}
For $z=0$ we have $g_0^\sharp=\log 1=0$.

Write $n=n_{\mathrm{av}}$, the well-known Denjoy-Koksma estimate gives
\[
 \sup_{I\,\mathrm{arc}}\left|\frac1n\sum_{j=0}^{n-1}\mathbf1_I(x+j\alpha)-|I|\right|
\le\C_{\gamma,\tau}n^{-1/(1+\tau)}.
\]

Let $\mathcal A_n$ denote the average over shifts $j\alpha$ ($0\le j<n$)
and $\mathcal L_m^\sharp$ the expression for $(2m)^{-1}\log P_m$
with each $g_z$ replaced by $g_z^\sharp$.
For $0\le t\le1$ let
$D_{n,x}(t)=n^{-1}\sum_{j<n}\mathbf1_{[0,t)}(x+j\alpha)-t$,
where $0\le j<n$ and phases are represented in $[0,1)$.
For $g=g_z^\sharp$ and $y_j=(x+j\alpha)\bmod1$, integration by parts gives
\begin{align*}
 \int_0^1D_{n,x}(t)\,\dd g(t)
 &=\frac1n\sum_{j=0}^{n-1}\big(g(1)-g(y_j)\big)
    -\left(g(1)-\int_0^1g(t)\,\dd t\right)\\*
 &=\int_\T g\,\dd x-\mathcal A_n g(x).
\end{align*}
Here $g$ is continuous, so endpoint atoms of the empirical
measure cause no ambiguity. Koksma's discrepancy inequality follows,
\[
 \left|\mathcal A_n g(x)-\int_\T g\,\dd x\right|
 \le\|D_{n,x}\|_\infty\operatorname{Var}_\T(g).
\]
Summing over the factors in \eqref{s2:factor} gives
\begin{equation}\label{s2:discrepancy}
 \left\|\mathcal A_{n_{\mathrm{av}}}\mathcal L_m^\sharp
    -\int_\T \mathcal L_m^\sharp\,\dd x\right\|_\infty
  \le\frac{2\C_{K_{\mathrm{vel}}}'m}{2m}
       \,\C(T_{\mathrm{av}}+\log 2)n_{\mathrm{av}}^{-1/(1+\tau)} .
\end{equation}
To return to a single phase, let
$\mathcal L_m(x)=m^{-1}\log\|M_m(x,E)\|_{\mathrm{HS}}$. The cocycle identity
\[
 M_m(x+\alpha,E)=A(x+m\alpha,E)M_m(x,E)A(x,E)^{-1}
\]
and its rearrangement for $M_m(x,E)$ give, with
$B=\sup_{\T\times K_{\mathrm{vel}}}\max(\|A\|,\|A^{-1}\|)$,
\[
 B^{-2}\le\frac{\|M_m(x+\alpha,E)\|_{\mathrm{HS}}}
                       {\|M_m(x,E)\|_{\mathrm{HS}}}\le B^2,
 \qquad |\mathcal L_m(x+\alpha)-\mathcal L_m(x)|\le\frac{2\log B}{m}.
\]
Telescoping over $j$ shifts and averaging yields
\begin{equation}\label{s2:shift}
 \|\mathcal L_m-\mathcal A_{n_{\mathrm{av}}}\mathcal L_m\|_\infty
 \le\frac{\C_{K_{\mathrm{vel}}}}{mn_{\mathrm{av}}}
       \sum_{j=0}^{n_{\mathrm{av}}-1}j
 \le\C_{K_{\mathrm{vel}}}n_{\mathrm{av}}/m .
\end{equation}
For $G_m=(2m)^{-1}\log P_m$, since $F_m,P_m\ge1$,
\[
 |\mathcal L_m-G_m|
 =\frac1{2m}\left|\int_{P_m}^{F_m}\frac{\dd t}{t}\right|
 \le\frac{|F_m-P_m|}{2m}\le\frac{e^{-m}}{2m}.
\]
Since $G_m\le\mathcal L_m^\sharp$, \eqref{s2:tail} yields
\begin{align}
 \left|\int_\T\mathcal L_m^\sharp\,\dd x-L_m(E)\right|
    &\le\int_\T(\mathcal L_m^\sharp-G_m)\,\dd x+e^{-m} \notag\\*
 &\le \frac{2\C'_{K_{\mathrm{vel}}}m}{2m}\,\C e^{-T_{\mathrm{av}}}+e^{-m}
     \le\C_{K_{\mathrm{vel}}}(e^{-T_{\mathrm{av}}}+e^{-m}). \label{s2:mean}
\end{align}
By \eqref{s2:discrepancy}, \eqref{s2:shift} and \eqref{s2:mean},
\begin{align*}
 \mathcal L_m(x)
 &\le \mathcal A_n G_m(x)+e^{-m}+\C_{K_{\mathrm{vel}}}n/m\\*
 &\le \mathcal A_n\mathcal L_m^\sharp(x)+e^{-m}+\C_{K_{\mathrm{vel}}}n/m\\*
 &\le L_m(E)+\C_{K_{\mathrm{vel}}}\big(
  m^{\sigma_{\mathrm{av}}}n^{-1/(1+\tau)}+n/m+e^{-m^{\sigma_{\mathrm{av}}}}+e^{-m}\big).
\end{align*}
For $m\ge4$, $\sqrt m/2\le n=\lfloor\sqrt m\rfloor\le\sqrt m$. Hence
\begin{align*}
 m^{\sigma_{\mathrm{av}}}n^{-1/(1+\tau)}
 &\le 2^{1/(1+\tau)}m^{\sigma_{\mathrm{av}}-1/(2+2\tau)}
   =2^{1/(1+\tau)}m^{-\sigma_{\mathrm{av}}},\\*
 n/m&\le m^{-1/2}\le m^{-\sigma_{\mathrm{av}}},\qquad
 e^{-m}\le e^{-m^{\sigma_{\mathrm{av}}}}\le m^{-\sigma_{\mathrm{av}}}.
\end{align*}
Let $\mathcal B_m(E)$ be the union, over the reflected or interior
roots $z$ in \eqref{s2:factor} and $0\le j<n$, of the arcs
\[
 \{x\in\T:|e^{2\pi\mathrm i(x+j\alpha)}-z|< e^{-T_{\mathrm{av}}}\}.
\]
Off this union no factor is truncated. Hence
$\mathcal A_nG_m(x)=\mathcal A_n\mathcal L_m^\sharp(x)$ and
\begin{align*}
 \mathcal L_m(x)
 &\ge\mathcal A_n\mathcal L_m^\sharp(x)-e^{-m}-\C_{K_{\mathrm{vel}}}n/m\\*
 &\ge\int_\T\mathcal L_m^\sharp\,\dd x-e^{-m}
       -\C_{K_{\mathrm{vel}}}(n/m+T_{\mathrm{av}}n^{-1/(1+\tau)})\\*
 &\ge L_m(E)-\C_{K_{\mathrm{vel}}}
   (e^{-m}+e^{-T_{\mathrm{av}}}+n/m+T_{\mathrm{av}}n^{-1/(1+\tau)}).
\end{align*}
We have proved the \hypertarget{rate:arcs}{two transfer estimates}
\begin{align*}
 \mathcal L_m(x)&\le L_m(E)+\C_{K_{\mathrm{vel}}}m^{-\sigma_{\mathrm{av}}}
                      &&(x\in\T),\\*
 \mathcal L_m(x)&\ge L_m(E)-\C_{K_{\mathrm{vel}}}m^{-\sigma_{\mathrm{av}}}
                      &&(x\notin\mathcal B_m(E)).
\end{align*}
The two monotonicity intervals give at most one arc per root and shift
on the circle. The length estimate used in \eqref{s2:tail} yields
\[
 |\mathcal B_m(E)|\le 2Dn e^{-T_{\mathrm{av}}}
 \le 2\C'_{K_{\mathrm{vel}}}m^{3/2}e^{-m^{\sigma_{\mathrm{av}}}}.
\]
For fixed $A_0>1$ and $0<|j-k|<m^{A_0}$, \eqref{eq:dc} gives
\[
 \|(j-k)\alpha\|_\T\ge\gamma m^{-A_0\tau},\qquad
 \frac{e^{-T_{\mathrm{av}}}}{\gamma m^{-A_0\tau}}
 =\gamma^{-1}\exp\big(A_0\tau\log m-m^{\sigma_{\mathrm{av}}}\big)\longrightarrow0 .
\]
Thus a single arc cannot contain two visits. For any string $I$ of
at most $\lfloor m^{A_0}\rfloor$ consecutive integers we obtain
the \hypertarget{rate:visits}{uniform orbit count}
\[
 \sup_{x\in\T}\#\{j\in I:x+j\alpha\in\mathcal B_m(E)\}
 \le 2Dn\le 2\C'_{K_{\mathrm{vel}}}m^{3/2}.
\]

Center $[a,b]$ at the bond $(j,j+1)$ by taking
$a=j+1-\lfloor m/2\rfloor$, $b=a+m-1$.
The phase $x+a\alpha$ advances by $\alpha$ per bond.
Since $\sum_{i,k}|m_{ik}|^2\le4\max_{i,k}|m_{ik}|^2$, off the exceptional arcs
\[
 \max_{i,k}|(M_m(x+a\alpha,E))_{ik}|
 \ge\tfrac12\|M_m(x+a\alpha,E)\|_{\mathrm{HS}}
 \ge\tfrac12 e^{mL(E)-\C_{K_{\mathrm{vel}}}m^{1-\sigma_{\mathrm{av}}}}
\]
since $L_m(E)\ge L(E)$. For $D_{a,b}=\det(E-H_{x,[a,b]}^{(0,0)})$,
expanding the last row gives
\[
 D_{a,b}=(E-v(x+b\alpha))D_{a,b-1}-D_{a,b-2},\qquad
 D_{a,a-1}=1,\quad D_{a,a-2}=0 .
\]
Thus $(D_{a,b},D_{a,b-1})^{\mathsf T}$ is obtained by applying
$A(x+b\alpha,E)$ to $(D_{a,b-1},D_{a,b-2})^{\mathsf T}$.
The two columns at $b=a$ are $(E-v(x+a\alpha),1)^{\mathsf T}$
and $(-1,0)^{\mathsf T}$. Induction using \eqref{s1:transfer} yields
\begin{equation}\label{s2:dirichlet}
 M_m(x+a\alpha,E)=
 \begin{pmatrix}
  D_{a,b}&-D_{a+1,b}\\
  D_{a,b-1}&-D_{a+1,b-1}
 \end{pmatrix}.
\end{equation}
The large entry is, up to sign, the determinant on $J=[a',b']$
with $0\le a'-a,b-b'\le1$. For $i=j,j+1$,
\[
 i-a'\ge j-a-1=\lfloor m/2\rfloor-2,\qquad
 b'-i\ge b-j-2=\lceil m/2\rceil-2 .
\]
Both are at least $m/3$ for large $m$.
By the upper transfer bound and \eqref{s2:uniform}, for some uniform
$s_0\ge n_0$ and all $s\ge s_0$,
\[
 \tfrac1s\log\|M_s(y,E)\|_{\mathrm{HS}}=\mathcal L_s(y)
 \le L_s(E)+\C_{K_{\mathrm{vel}}}s^{-\sigma_{\mathrm{av}}}
 \le L(E)+\ell/100+3\ell/200=L(E)+\ell/40.
\]
By \eqref{s2:dirichlet}, with $y=x+a\alpha$,
\[
 |D_{a,a+s-1}|=|(M_s(y,E))_{11}|
 \le\|M_s(y,E)\|_{\mathrm{HS}}=e^{s\mathcal L_s(y)}\le e^{s(L(E)+\ell/40)} .
\]
For $1\le s<s_0$ let
$\C_0=\sup_{y\in\T,\,E\in K_{\mathrm{vel}}}\|A(y,E)\|_{\mathrm{HS}}\ge1$.
Then
\[
 |D_{a,a+s-1}|\le\|M_s(y,E)\|_{\mathrm{HS}}
 \le\prod_{k=0}^{s-1}\|A(y+k\alpha,E)\|_{\mathrm{HS}}
 \le\C_0^s\le\C_0^{s_0}.
\]
Including the empty determinant $1$ gives
$|D_{a,a+s-1}|\le\C_{K_{\mathrm{vel}}}e^{s(L(E)+\ell/40)}$ for all $s\ge0$.
For $G=(E-H_{x,J}^{(0,0)})^{-1}$ delete row $a'$ and column $i$
of $G^{-1}$. Expansion along the first $i-a'$ columns leaves
$(-1)^{i-a'}D_{i+1,b'}$. Deleting row $b'$ and column $i$ and
expanding from the right gives $(-1)^{b'-i}D_{a',i-1}$.
The cofactor signs cancel these powers in Cramer's formula, giving
\begin{equation}\label{s2:green}
  |G_{i,a'}|=\frac{|D_{i+1,b'}|}{|D_{a',b'}|},\qquad
  |G_{i,b'}|=\frac{|D_{a',i-1}|}{|D_{a',b'}|}
    \qquad(i=j,j+1).
\end{equation}
The numerators have length at most $2m/3$, so
\[
 |G_{i,a'}|+|G_{i,b'}|
 \le \C_{K_{\mathrm{vel}}}\exp\!\left\{\tfrac{2m}3(L(E)+\ell/40)-mL(E)
     +\C_{K_{\mathrm{vel}}}m^{1-\sigma_{\mathrm{av}}}\right\}.
\]
The gain is uniform since
\begin{equation}\label{s2:gain}
 L(E)-\tfrac23\big(L(E)+\ell/40\big)=L(E)/3-\ell/60\ge 19\ell/60 .
\end{equation}
Each row of $G^{-1}$ has norm at most
$\C=\sqrt{2+(|E|+\|v\|_\infty)^2}$, uniformly bounded on $K_{\mathrm{vel}}$.
Hadamard's inequality on the cofactors gives
\[
 \|G\|\le\|G\|_{\mathrm{HS}}\le |J|\max_{r,s}|G_{r,s}|
 \le\frac{|J|\C^{|J|-1}}{|D_{a',b'}|}
 \le 2m\C^m e^{-mL(E)+\C_{K_{\mathrm{vel}}}m^{1-\sigma_{\mathrm{av}}}}\le e^{\C_{K_{\mathrm{vel}}}m}.
\]
For $f=(H_x-E)u$ the two missing bonds give
$f|_J=-G^{-1}u|_J+u_{a'-1}\delta_{a'}+u_{b'+1}\delta_{b'}$, hence
\begin{equation}\label{s2:green-action}
 u|_J=G\big(u_{a'-1}\delta_{a'}+u_{b'+1}\delta_{b'}-f|_J\big).
\end{equation}
Denote by $J^+$ the enlargement by one site at each end.
By \eqref{s2:green} and \eqref{s2:gain} the boundary part of
\eqref{s2:green-action} has coefficient bounded by
\[
 \sum_{i=j}^{j+1}\big(|G_{i,a'}|+|G_{i,b'}|\big)
 \le\exp\!\big[-19m\ell/60+\C_{K_{\mathrm{vel}}}m^{1-\sigma_{\mathrm{av}}}+\log\C_{K_{\mathrm{vel}}}\big]
 \le e^{-\cst_{\mathrm{cut}}m}
\]
for $0<\cst_{\mathrm{cut}}<19\ell/60$ and $m$ large enough that
$\C_{K_{\mathrm{vel}}}m^{-\sigma_{\mathrm{av}}}+m^{-1}\log\C_{K_{\mathrm{vel}}}
\le 19\ell/60-\cst_{\mathrm{cut}}$. The residual cost satisfies
$\sum_{i=j}^{j+1}|(G(f|_J))_i|\le\sqrt2\|G(f|_J)\|\le\sqrt2\|G\|\|f\|_J$
by Cauchy--Schwarz. Enlarging $\C_{\mathrm{cut}}$ gives
\begin{equation}\label{vp:cut}
 |u_j|+|u_{j+1}|\le
 e^{-\cst_{\mathrm{cut}}m}\|u\|_{J^+}
 +e^{\C_{\mathrm{cut}}m}\|(H_x-E)u\|_J .
\end{equation}
The positive constants depend on $K_{\mathrm{vel}}$ and the model.
By the orbit count the number of exceptional bonds in a string of
$\lfloor m^{A_0}\rfloor$ bonds is at most $2\C'_{K_{\mathrm{vel}}}m^{3/2}$,
with the threshold on $m$ also depending on $A_0$.
We call bonds satisfying \eqref{vp:cut} good at scale $m$.

\paragraph{A preliminary modulus for the density of states.}
Fix $D>0$. If $K_{\mathrm{vel}}\cap B_r(E')$ is nonempty,
choose $E$ in the intersection. Then
$K_{\mathrm{vel}}\cap B_r(E')\subset B_{2r}(E)\subset(E-3r,E+3r)$.
For small $r$, use the scales
\begin{equation}\label{s2:logscales}
 m_{\mathrm{log}}=\left\lfloor\frac{|\log r|}{2\C_{\mathrm{cut}}+2}\right\rfloor,
 \qquad N_{\mathrm{log}}=\lfloor m_{\mathrm{log}}^{D+4}\rfloor .
\end{equation}
Then $re^{\C_{\mathrm{cut}}m_{\mathrm{log}}}
\le r^{1-\C_{\mathrm{cut}}/(2\C_{\mathrm{cut}}+2)}\le r^{1/2}$ and
$m_{\mathrm{log}}^{3/2}/N_{\mathrm{log}}\asymp|\log r|^{-D-5/2}$.
Let $H$ be the Dirichlet matrix on a box of length $N_{\mathrm{log}}$.
For a unit vector $u$ in its spectral subspace for $B_{3r}(E)$,
\[
 \|(H-E)u\|^2=\int_{B_{3r}(E)}|\lambda-E|^2\,\dd\mu_u(\lambda)
 \le9r^2 .
\]
If $u$ vanished at all sites incident to exceptional bonds and on both
boundary strips of width $2m_{\mathrm{log}}$, every nonzero coordinate
would be controlled by \eqref{vp:cut} with $A_0=D+4$. Summing squares gives
\[
 1\le N_{\mathrm{log}}
 \big(e^{-\cst_{\mathrm{cut}}m_{\mathrm{log}}}
         +3r e^{\C_{\mathrm{cut}}m_{\mathrm{log}}}\big)^2
 \le 2m_{\mathrm{log}}^{D+4}
 (e^{-2\cst_{\mathrm{cut}}m_{\mathrm{log}}}+9r)=o(1).
\]
Indeed the logarithms of the two terms are bounded above by
\[
 (D+4)\log m_{\mathrm{log}}-\min(2\cst_{\mathrm{cut}}m_{\mathrm{log}},|\log r|)+O(1)
 \longrightarrow-\infty .
\]
The strips keep $J^+$ inside the box, so the residual on $J$ is
the restriction of the box residual. Restriction to the strips and
the sites incident to exceptional bonds is therefore injective. Hence
\[
 \operatorname{Tr}\mathbf1_{B_{3r}(E)}(H)
 \le2(2m_{\mathrm{log}})+2\C_{K_{\mathrm{vel}}}m_{\mathrm{log}}^{3/2}
 \le\C'_{K_{\mathrm{vel}}}m_{\mathrm{log}}^{3/2}.
\]

Partition a box of length $kN_{\mathrm{log}}$ into $k$ such intervals.
Each cut removes the two entries of one bond, a perturbation $R$ of
rank two. For $V=\operatorname{Ran}\mathbf1_{(-\infty,b]}(H)$,
\[
 \dim(V\cap\ker R)\ge\dim V-2,\qquad
 \langle u,(H+R)u\rangle\le b\|u\|^2\quad(u\in V\cap\ker R).
\]
By the min--max principle in both directions the count $n_{\le}(b)$
changes by at most two. The same bound for $n_{<}(a)$ follows by
letting $b\uparrow a$ from below. Thus
\[
 |\Delta\#\{\lambda\in[a,b]\}|
 =|\Delta n_{\le}(b)-\Delta n_{<}(a)|\le2+2=4 .
\]
Adding the counts and averaging, we bound the normalized count in
$B_{3r}(E)$ using \eqref{s2:logscales} by
\begin{equation}\label{s2:boxcount}
 \frac{k\C_{K_{\mathrm{vel}}} m_{\mathrm{log}}^{3/2}+4(k-1)}
      {k N_{\mathrm{log}}}
 \le \C_{K_{\mathrm{vel}},D}m_{\mathrm{log}}^{-D-5/2}.
\end{equation}
For fixed $r$, let $\nu_k$ be the averaged normalized counting measure
on the large box. For a polynomial $P$ of degree $s$, a path of at
most $s$ nearest-neighbor steps starting outside the two end strips
of width $s$ stays inside the box. By \eqref{s1:covariance} and \eqref{s1:dos},
\begin{align*}
 \int_\T\langle\delta_j,P(H_x)\delta_j\rangle\,\dd x
 &=\int_\T\langle\delta_0,P(H_{x+j\alpha})\delta_0\rangle\,\dd x
 =\int P\,\dd\nu,\\*
 \left|\int P\,\dd\nu_k-\int P\,\dd\nu\right|
 &\le\frac{2s\cdot2\|P\|_\infty}{kN_{\mathrm{log}}}\longrightarrow0 .
\end{align*}
For $f$ continuous on the common compact spectral interval,
$\limsup_k|\int f\,\dd(\nu_k-\nu)|\le2\|f-P\|_\infty$.
Weierstrass approximation gives $\nu_k\Rightarrow\nu$. By Portmanteau,
\[
 \nu(K_{\mathrm{vel}}\cap B_r(E'))\le\nu((E-3r,E+3r))
 \le\liminf_k\nu_k((E-3r,E+3r))\le\liminf_k\nu_k(B_{3r}(E)).
\]
Using \eqref{s2:boxcount} and enlarging the constant for the remaining radii gives
\begin{equation}\label{vp:weak}
 \nu\big(K_{\mathrm{vel}}\cap B_r(E')\big)\le \C_{K_{\mathrm{vel}},D}|\log r|^{-D}
       \qquad(0<r<1/2,\ E'\in\R).
\end{equation}

\paragraph{Two finite-matrix exclusions.}
For each sufficiently large $N$ and any prescribed
$d\in[d_N,N^{-1}]$, let
\begin{equation}\label{s2:steps}
        \omega_{\mathrm{vel}}=d^2,\qquad h_{\mathrm{vel}}=d^8,\qquad \eta_{\mathrm{vel}}=d^{16}.
\end{equation}
Thus $\eta_{\mathrm{vel}}\prec h_{\mathrm{vel}}\prec\omega_{\mathrm{vel}}\prec d$
uniformly in $d$. We exclude at most $\C N^5$ energy intervals
of length at most $\C d$.

Translation covariance \eqref{s1:covariance} reduces all intervals of length $N$ to
$[1,N]$ once all phases are considered. For a fixed endpoint pair
$t$, replace $v$ by its degree-$N$ Fourier truncation. Denote the
resulting real symmetric matrix by $\widetilde H(x)$. The contour shift
to the edge of the substrip gives
$|\widehat v(k)|\le\C e^{-2\pi h_{\mathrm{an}}|k|}$. Uniformly in $t$,
\begin{align*}
 \max_{0\le j\le2}\|\partial_x^j(H^t_{x,[1,N]}-\widetilde H(x))\|
 &\le\C\sum_{k>N}k^2 e^{-2\pi h_{\mathrm{an}}k}\\*
 &\le\C\sup_{u\ge0}(u^2e^{-\pi h_{\mathrm{an}}u})
 \frac{e^{-\pi h_{\mathrm{an}}(N+1)}}{1-e^{-\pi h_{\mathrm{an}}}}\le\C e^{-\cst N}.
\end{align*}
For the truncated potential $\widetilde v$, the left condition
$u_0=t_-u_1$ and the recurrence
$u_{j+1}=(\lambda-\widetilde v(x+j\alpha))u_j-u_{j-1}$ determine
the solution from $u_1$. Thus the eigenspaces have dimension one.
Self-adjointness gives simplicity, so real analytic perturbation
theory gives periodic ordered branches $\lambda_1(x)>\cdots>\lambda_N(x)$.
For normalized eigenvectors $\widetilde\psi_i(x)$ the Hellmann--Feynman formula gives
$|\lambda_i'|=|\langle\widetilde\psi_i,\widetilde H'\widetilde\psi_i\rangle|
 \le\|v'\|_\infty+\C e^{-\cst N}$.
Let $S_k(x)=\sum_{i=1}^k\lambda_i(x)$ and $S_0=0$.
For a rank-$k$ orthogonal projection $P$ let
$b_i=\|P\widetilde\psi_i(y)\|^2$, so $0\le b_i\le1$ and $\sum_i b_i=k$.
Ky Fan's maximum principle here follows from
\[
 S_k(y)-\operatorname{Tr}(P\widetilde H(y))
 =\sum_{i\le k}(1-b_i)(\lambda_i(y)-\lambda_k(y))
 +\sum_{i>k}b_i(\lambda_k(y)-\lambda_i(y))\ge0 .
\]
For $P$ projecting onto the first $k$ eigenvectors at $x$ this gives
\begin{equation}\label{s2:ky-fan}
 S_k(y)\ge\operatorname{Tr}(P\widetilde H(y)),
 \qquad S_k(x)=\operatorname{Tr}(P\widetilde H(x)).
\end{equation}
At $y=x$ the nonnegative difference attains its minimum. With $P$ fixed,
\[
 0\le S_k''(x)-\operatorname{Tr}(P\widetilde H''(x)),\qquad
 S_k''(x)\ge-k\|\widetilde H''(x)\|\ge-\C N.
\]
Since $\int_\T S_k''\,\dd x=S_k'(1)-S_k'(0)=0$ and $\lambda_k=S_k-S_{k-1}$,
\begin{align}
 \int_\T |S_k''|\,\dd x&=2\int_\T(-S_k'')_+\,\dd x\le2\C N, \notag\\*
 \int_\T|\lambda_k''|\,\dd x
 &\le\int_\T(|S_k''|+|S_{k-1}''|)\,\dd x\le4\C N . \label{s2:curvature}
\end{align}

To count phase intervals, let
$F(x,z)=\det(z-\widetilde H(x))$.
A determinant term has at most $N$ factors of trigonometric degree
$N$, hence $\deg_x F\le N^2$. At $z=\lambda_i(x)$ we have
$F_z=\prod_{l\ne i}(\lambda_i-\lambda_l)\ne0$. Differentiating twice gives
\[
 0=F_x+F_z\lambda_i',\qquad
 0=F_{xx}+2F_{xz}\lambda_i'+F_{zz}(\lambda_i')^2+F_z\lambda_i'',
\]
whence
\begin{equation}\label{s2:implicit}
 \lambda_i'=-\frac{F_x}{F_z},\qquad
 \lambda_i''=-\frac{F_{xx}F_z^2-2F_{xz}F_x F_z+F_{zz}F_x^2}{F_z^3}.
\end{equation}
For either formula, equate the quotient to $s$ or $-s$ and let
$G_{\mathrm{der}}(x,z)$ be the polynomial obtained by clearing denominators.
Since differentiation does not increase either degree,
$\deg_z G_{\mathrm{der}}\le3N$ and $\deg_x G_{\mathrm{der}}\le3N^2$.
The Sylvester matrix has size at most $4N$, so
\[
 \deg_x\operatorname{Res}_z(F,G_{\mathrm{der}})\le(4N)(3N^2)=12N^3 .
\]
As $F$ is monic in $z$,
\[
 \operatorname{Res}_z(F,G_{\mathrm{der}})(0)=\prod_{i=1}^N G_{\mathrm{der}}(0,\lambda_i(0))
\]
even if $G_{\mathrm{der}}$ drops in degree at $x=0$. By \eqref{s2:implicit} this product is nonzero
unless the signed level equals the relevant derivative of one of
the $N$ simple roots there. For $s>0$ outside the finite list of
exceptional thresholds, the subsets
$\{|\lambda_i'|\le s\}$ and $\{|\lambda_i''|\ge s\}$ each have
at most $\C N^3$ components. Indeed multiplying each nonzero
resultant by $e^{2\pi\mathrm{i}(12N^3)x}$ gives a polynomial
of degree at most $24N^3$ in $e^{2\pi\mathrm{i}x}$. The two signs
account for all boundary points. Including the entire circle gives
a bound $1+2\cdot24N^3$ on the number of components.

Choose a regular threshold in $(3d,4d)$ avoiding the finite list
for the first derivative. A nonconstant analytic $\lambda_i'$ has only
finitely many critical points on $\T$ and a constant branch contributes
one critical value. For each component $I$ of the small-speed set remove
the closed $2\eta_{\mathrm{vel}}$-neighborhood of $\lambda_i(I)$. Its length is at most
\[
 \operatorname{osc}_I\lambda_i+4\eta_{\mathrm{vel}}
 \le\int_I|\lambda_i'|\,\dd x+4\eta_{\mathrm{vel}}
 \le4d|I|+4\eta_{\mathrm{vel}}\le4d+4\eta_{\mathrm{vel}}.
\]
The number of intervals is at most $N\cdot\C N^3=\C N^4$.

For the second exclusion suppose the quadratic form of
$\widetilde H'(x)$ has oscillation at least $\omega_{\mathrm{vel}}/2$ on the unit
sphere in the spectral subspace of $\widetilde H(x)$ for $B_{2\eta_{\mathrm{vel}}}(E)$.
Let $k-1$ be the number of eigenvalues above the window. In the
variational lower bounds for $S_k(x\pm h_{\mathrm{vel}})$ use
the same $k-1$ upper eigenvectors at $x$ together with a unit vector
$u_+$ of maximal velocity for the plus sign and a unit vector
$u_-$ of minimal velocity for the minus sign, both in the window.
Let $P$ project onto the upper $k-1$ eigenvectors. Since $Pu_\pm=0$,
$P_\pm=P+u_\pm u_\pm^*$ are rank-$k$ orthogonal projections.
Both $\lambda_k(x)$ and the Rayleigh quotients of $u_\pm$ lie in the window, so
\[
 \lambda_k(x)-\langle u_\pm,\widetilde H(x)u_\pm\rangle
 \le(E+2\eta_{\mathrm{vel}})-(E-2\eta_{\mathrm{vel}})=4\eta_{\mathrm{vel}}.
\]
Consequently
\begin{align}
 \operatorname{Tr}(P_\pm\widetilde H(x))
   &=S_{k-1}(x)+\langle u_\pm,\widetilde H(x)u_\pm\rangle
        \ge S_k(x)-4\eta_{\mathrm{vel}}, \notag\\*
 \operatorname{Tr}((P_+-P_-)\widetilde H'(x))
   &\ge\omega_{\mathrm{vel}}/2 . \label{s2:trial}
\end{align}
For fixed $P_\pm$ the integral Taylor remainder satisfies
\[
 \left|\int_0^{h_{\mathrm{vel}}}(h_{\mathrm{vel}}-t)
     \operatorname{Tr}(P_\pm\widetilde H''(x\pm t))\,\dd t\right|
 \le\tfrac12 k\|\widetilde H''\|_\infty h_{\mathrm{vel}}^2
 \le\C N h_{\mathrm{vel}}^2 .
\]
Hence \eqref{s2:ky-fan} gives
\[
 S_k(x\pm h_{\mathrm{vel}})
 \ge \operatorname{Tr}\big(P_\pm(\widetilde H(x)\pm h_{\mathrm{vel}}\widetilde H'(x))\big)
 -\C N h_{\mathrm{vel}}^2.
\]
Adding and using \eqref{s2:trial},
\begin{align}
 &S_k(x+h_{\mathrm{vel}})+S_k(x-h_{\mathrm{vel}})-2S_k(x) \notag\\*
 &\hspace{12mm}\ge h_{\mathrm{vel}}\omega_{\mathrm{vel}}/2-8\eta_{\mathrm{vel}}
                -\C N h_{\mathrm{vel}}^2
     \ge h_{\mathrm{vel}}\omega_{\mathrm{vel}}/4 . \label{s2:difference}
\end{align}
Indeed, by \eqref{s2:steps},
\[
 \frac{8\eta_{\mathrm{vel}}+\C Nh_{\mathrm{vel}}^2}{h_{\mathrm{vel}}\omega_{\mathrm{vel}}}
 =\frac{(8+\C N)d^{16}}{d^{10}}\le(8+\C N)N^{-6}<1/4 .
\]
Integrating $S_k'(x+t)-S_k'(x-t)$ for $0\le t\le h_{\mathrm{vel}}$
expresses the centered difference as
\begin{align}
 \int_0^{h_{\mathrm{vel}}}\int_{-t}^t S_k''(x+\theta)\,\dd\theta\,\dd t
 &=\int_{-h_{\mathrm{vel}}}^{h_{\mathrm{vel}}}
 (h_{\mathrm{vel}}-|\theta|) S_k''(x+\theta)\,\dd\theta \notag\\*
 &\le h_{\mathrm{vel}}^2
       \sup_{|\theta|\le h_{\mathrm{vel}}}|S_k''(x+\theta)|. \label{s2:second-integral}
\end{align}
By \eqref{s2:second-integral} and \eqref{s2:difference},
\[
 \frac{\omega_{\mathrm{vel}}}{4h_{\mathrm{vel}}}
 \le\sup_{|\theta|\le h_{\mathrm{vel}}}|S_k''(x+\theta)|
 \le N\max_{i\le k,\,|\theta|\le h_{\mathrm{vel}}}|\lambda_i''(x+\theta)|.
\]

Choose a threshold $s_{\mathrm{curv}}$ between
$\omega_{\mathrm{vel}}/(8N h_{\mathrm{vel}})$ and
$\omega_{\mathrm{vel}}/(5N h_{\mathrm{vel}})$ avoiding the finite list
for the second derivative. By Chebyshev's inequality and \eqref{s2:curvature},
\begin{equation}\label{s2:measure}
\sum_{i=1}^N |\{|\lambda_i''|\ge s_{\mathrm{curv}}\}|
 \le \frac{8N h_{\mathrm{vel}}}{\omega_{\mathrm{vel}}}
        \sum_{i=1}^N\int_\T|\lambda_i''(x)|\,\dd x
 \le\C N^3 h_{\mathrm{vel}}/\omega_{\mathrm{vel}} .
\end{equation}
For a component $I$ of any of these sets let
$I^+=\{y:\operatorname{dist}_\T(y,I)\le h_{\mathrm{vel}}\}$.
The large curvature may occur at $x+\theta\in I$ on a branch other than $k$.
Since $x\in I^+$ and $|\lambda_k(x)-E|\le2\eta_{\mathrm{vel}}$,
\[
 E\in\bigcup_{I}\bigcup_{j=1}^N
 \big(\lambda_j(I^+)+[-2\eta_{\mathrm{vel}},2\eta_{\mathrm{vel}}]\big),
 \qquad \#\{\text{intervals}\}\le(\C N^3)N\cdot N .
\]
Each length is at most $\|\lambda_j'\|_\infty(|I|+2h_{\mathrm{vel}})+4\eta_{\mathrm{vel}}$,
which by \eqref{s2:measure} is bounded by
\begin{equation}\label{s2:length}
 \C\big(N^3 h_{\mathrm{vel}}/\omega_{\mathrm{vel}}+h_{\mathrm{vel}}+\eta_{\mathrm{vel}}\big)
 =\C d(N^3 d^5+d^7+d^{15})\le\C' d ,
\end{equation}
since $N^3 d^5\le N^{-2}$. The nine endpoint pairs change only the constants.

Outside both exclusions any normalized eigenvector $\widetilde\psi_i$
in the enlarged window has $|\lambda_i'|>3d$. Comparing any unit vector
$w$ in this space with such an eigenvector gives
\[
 |\langle w,\widetilde H'w\rangle|\ge
 |\lambda_i'|-|\langle w,\widetilde H'w\rangle-\lambda_i'|
 >3d-\omega_{\mathrm{vel}}/2 .
\]
Let $\widetilde P$ be the spectral projection of $\widetilde H(x)$
onto $B_{2\eta_{\mathrm{vel}}}(E)$.
For each normalized eigenvector $\psi_i$ of the original matrix with
eigenvalue $\mu_i\in B_{\eta_{\mathrm{vel}}}(E)$,
$|\lambda-\mu_i|\ge|\lambda-E|-|\mu_i-E|>\eta_{\mathrm{vel}}$
off the enlarged window. Thus the spectral theorem gives
\[
 \eta_{\mathrm{vel}}\|(1-\widetilde P)\psi_i\|
 \le\|(\widetilde H(x)-\mu_i)\psi_i\|
 =\|(\widetilde H(x)-H^t_{x,[1,N]})\psi_i\|\le\C e^{-\cst N}.
\]
For $u=\sum_i c_i\psi_i$ with $\sum_i|c_i|^2=1$, Cauchy--Schwarz gives
\[
 \frac{\|(1-\widetilde P)u\|}{\omega_{\mathrm{vel}}}
 \le \frac{\big(\sum_i\|(1-\widetilde P)\psi_i\|^2\big)^{1/2}}{\omega_{\mathrm{vel}}}
 \le \C\sqrt N e^{-\cst N}d^{-18}
 \le \C\sqrt N e^{-\cst N+18N^{1/16}}=o(1).
\]
Thus $\|\widetilde Pu\|^2=1-\|(1-\widetilde P)u\|^2>0$ for large $N$.
With $\widehat u=\widetilde Pu/\|\widetilde Pu\|$,
\begin{align*}
 \|u-\widehat u\|&\le\|(1-\widetilde P)u\|+|1-\|\widetilde Pu\||
 \le2\|(1-\widetilde P)u\|,\\*
 \big|\langle u,V'_xu\rangle-\langle\widehat u,\widetilde H'(x)\widehat u\rangle\big|
 &\le |\langle u-\widehat u,V'_xu\rangle|
       +|\langle\widehat u,V'_x(u-\widehat u)\rangle|
       +\|V'_x-\widetilde H'(x)\|\\*
 &\le2\|v'\|_\infty\|u-\widehat u\|+\C e^{-\cst N}
 =o(\omega_{\mathrm{vel}}).
\end{align*}
On the original unit sphere $U_{x,J,t}(\eta_{\mathrm{vel}})$ the speed
is therefore at least $3d-d^2/2-o(d^2)\ge d$ and the oscillation
is at most $d^2/2+2o(d^2)\le d^2$. Thus
\begin{equation}\label{vp:diameter}
 |\langle u,V'_xu\rangle|\ge d,\qquad
 |\langle u,V'_xu\rangle-\langle w,V'_xw\rangle|\le\omega_{\mathrm{vel}}
\end{equation}
for every $u,w\in U_{x,J,t}(\eta_{\mathrm{vel}})$, vacuously if the subspace
is zero.
For $d=d_N$ in \eqref{s2:thresholds}, let $U_N$ be the union of the
removed closed intervals. Their radii are at most $\C d_N$ and
$|\log(\C d_N)|\ge N^{1/16}-|\log\C|\ge N^{1/16}/2$ for large $N$.
Applying \eqref{vp:weak} with $D=128$ bounds $\nu(K_{\mathrm{vel}}\cap U_N)$ by
\[
 \C_{K_{\mathrm{vel}}} N^5 |\log(\C d_N)|^{-128}
 \le \C'_{K_{\mathrm{vel}}}N^{5-128/16}
 =\C'_{K_{\mathrm{vel}}}N^{-3}.
\]
By the first
Borel--Cantelli lemma,
\[
 \nu(K_{\mathrm{vel}}\cap\limsup_N U_N)
 \le\lim_{m\to\infty}\sum_{N\ge m}\nu(K_{\mathrm{vel}}\cap U_N)
 \le\lim_{m\to\infty}\C_{K_{\mathrm{vel}}}\sum_{N\ge m} N^{-3}=0 .
\]
For each $E$ in the remaining Borel set, \eqref{vp:diameter} holds for
$\eta_{\mathrm{vel}}=\eta_N$ at all sufficiently large $N$
simultaneously for every $x,J,t$. We fix such an $E$.

\paragraph{Propagation to a fixed speed.}
Let $b_N$ be the infimum of the absolute velocity over phases
and full-line unit vectors supported on intervals of length $N$
with residual at $E$ at most $\Delta_N$. An empty family is assigned
$b_N=1+\|v'\|_\infty$. The Dirichlet residual is the restriction
of the full-line residual. For its box projection $P$ on $B_{\eta_N}(E)$,
\eqref{s2:ratio} and \eqref{vp:diameter} give, with $u_P=Pu/\|Pu\|$,
\begin{align*}
 \|(1-P)u\|&\le\Delta_N/\eta_N=o(\omega_N),\\*
 |\langle u,V'_xu\rangle|
 &\ge|\langle u_P,V'_xu_P\rangle|-2\|v'\|_\infty\|u-u_P\|\\*
 &\ge d_N-4\|v'\|_\infty\Delta_N/\eta_N\ge d_N/2 .
\end{align*}
Here $\omega_N/d_N=d_N\to0$, so $b_N\ge d_N/2$ also in the empty case.

Given a vector $u$ in the defining family, partition its box
into $k_{\mathrm{sub}}=\lceil 2N/n_{\mathrm{sub}}\rceil$ nearly
equal subintervals. Since
\[
 \frac{n_{\mathrm{sub}}}{2+n_{\mathrm{sub}}/N}
    \le\frac{N}{k_{\mathrm{sub}}}\le\frac{n_{\mathrm{sub}}}{2},
\]
their lengths lie between $n_{\mathrm{sub}}/3$ and
$2n_{\mathrm{sub}}/3$ for large $N$, allowing one site for rounding.
Each interior cut can move by $\lfloor n_{\mathrm{sub}}/8\rfloor$ sites
in either direction. Since $m_{\mathrm{vel}}^{15}\asymp N^{9/8}\gg N$,
\eqref{vp:cut} with $A_0=15$ gives in the entire box
\[
 \frac{\#\{\text{bad bonds}\}}{2\lfloor n_{\mathrm{sub}}/8\rfloor+1}
 \le\frac{\C_E m_{\mathrm{vel}}^{3/2}}{2\lfloor n_{\mathrm{sub}}/8\rfloor+1}
 =O_E(n_{\mathrm{sub}}^{9/40-1})=o(1).
\]
Choosing a good bond in each range leaves lengths in units of
$n_{\mathrm{sub}}$ in $[1/3-2/8,2/3+2/8]=[1/12,11/12]$.
The inhomogeneous term at a cut satisfies
\[
 \frac{e^{\C_{\mathrm{cut}}m_{\mathrm{vel}}}\Delta_N}
      {e^{-\cst_{\mathrm{cut}}m_{\mathrm{vel}}}}
 =\exp\{-N^{1/10}+O_E(N^{3/40})\}
 =\exp\{-N^{1/10}(1+O_E(N^{-1/40}))\}=o(1).
\]
Thus both coordinates at a cut are bounded in modulus by
\begin{equation}\label{s2:bond}
 e^{-\cst_{\mathrm{cut}}m_{\mathrm{vel}}}
    +e^{\C_{\mathrm{cut}}m_{\mathrm{vel}}}\Delta_N
 \le 2e^{-\cst_E m_{\mathrm{vel}}}.
\end{equation}
Choose a piece $I=[a,b]$ maximizing $\|u\|_I$.
Since $1=\sum_{I'}\|u\|_{I'}^2\le k_{\mathrm{sub}}\|u\|_I^2
\le N\|u\|_I^2$, the normalized restriction
$w=\chi_Iu/\|u\|_I$ on the line costs a factor at most $\sqrt N$.
The boundary terms are
\begin{align}
 (H_x-E)\chi_Iu&=\chi_I(H_x-E)u+[H_x,\chi_I]u, \notag\\*
 [H_x,\chi_I]u&=u_a\delta_{a-1}-u_{a-1}\delta_a
                    -u_{b+1}\delta_b+u_b\delta_{b+1}. \label{s2:commutator}
\end{align}
If $a$ is the original left endpoint then $u_{a-1}=0$ and
$|u_a|=|((H_x-E)u)_{a-1}|\le\Delta_N$. At an original right
endpoint $b$ we have $u_{b+1}=0$ and
$|u_b|=|((H_x-E)u)_{b+1}|\le\Delta_N$. Consequently \eqref{s2:bond} and \eqref{s2:commutator} give
\begin{align}
 \|(H_x-E)w\|&\le\frac{\|\chi_I(H_x-E)u\|+\|[H_x,\chi_I]u\|}{\|u\|_I} \notag\\*
 &\le\C\sqrt N\,(\Delta_N+e^{-\cst_E m_{\mathrm{vel}}})
 =o\big(\min\{\Delta_{n_{\mathrm{sub}}},\omega_N\eta_N\}\big). \label{s2:residual}
\end{align}
Indeed, by \eqref{s2:orders} with $m_{\mathrm{vel}}\asymp N^{3/40}$,
\begin{align*}
 \log\frac{\sqrt N e^{-\cst_E m_{\mathrm{vel}}}}{\Delta_{n_{\mathrm{sub}}}}
    &=\tfrac12\log N-\cst_E m_{\mathrm{vel}}+n_{\mathrm{sub}}^{1/10}
      \longrightarrow-\infty,\\
 \log\frac{\sqrt N e^{-\cst_E m_{\mathrm{vel}}}}{\omega_N\eta_N}
    &=\tfrac12\log N-\cst_E m_{\mathrm{vel}}+18N^{1/16}
      \longrightarrow-\infty .
\end{align*}
By \eqref{s2:residual} and \eqref{s2:ratio} the large Dirichlet projection
satisfies $\|(1-P)w\|+\|(1-P)u\|=o(\omega_N)$.
Apply \eqref{vp:diameter} to the two normalized projections to get
\[
 \big|\langle w,V'_xw\rangle-\langle u,V'_xu\rangle\big|
 \le\omega_N+4\|v'\|_\infty\big(\|(1-P)w\|+\|(1-P)u\|\big)
 \le2\omega_N .
\]
Since $|I|\le n_{\mathrm{sub}}$ and $\|(H_x-E)w\|\le\Delta_{n_{\mathrm{sub}}}$,
$|\langle w,V'_xw\rangle|\ge b_{n_{\mathrm{sub}}}$. Taking the infimum gives
\begin{equation}\label{vp:prop}
        b_N\ge b_{n_{\mathrm{sub}}}-2\omega_N .
\end{equation}
The empty-family convention also gives \eqref{vp:prop} if no
such $u$ exists.

Choose an integer $N_0(E)\ge4$ so that the lower bound $b_N\ge d_N/2$
and \eqref{vp:prop} hold for $N\ge N_0(E)$ and so that
$2\sum_{k>s}\omega_k\le d_s/4$ for every integer $s\ge N_0(E)$.
For $a=s^{1/16}\ge1$, integral comparison and $y=t^{1/16}$ give
\begin{align}
 \sum_{k>s}\omega_k&\le\int_s^\infty e^{-2t^{1/16}}\,\dd t
 =16\int_a^\infty y^{15}e^{-2y}\,\dd y \notag\\*
 &\le16a^{15}e^{-2a}\int_0^\infty(1+u)^{15}e^{-2u}\,\dd u
 \le\C s^{15/16}e^{-2s^{1/16}}=o(d_s), \label{s2:series}
\end{align}
since $(a+u)^{15}\le a^{15}(1+u)^{15}$ and $a^{15}e^{-a}\to0$.
Start at $N\ge N_0(E)$ and iterate \eqref{vp:prop} while $N>N_0(E)^2$.
Each such step has $N_0(E)<\lceil\sqrt N\rceil<N$.
The final scale $s$ therefore belongs to $[N_0(E),N_0(E)^2]$,
including the case of no descent.
Summing over the distinct larger scales and using \eqref{s2:series},
\[
 b_N\ge b_s-2\sum_{k>s}\omega_k\ge d_s/2-d_s/4
 \ge d_{N_0(E)^2}/4=:m_E>0 .
\]

\paragraph{Phase roots and crossings.}
For each $n_{\mathrm{box}}\ge2$ there are endpoint signs
$t\in\{\pm1\}^2$ for which
\begin{equation}\label{s2:signs}
 F_t(z)=\det(E-H_{z,[1,n_{\mathrm{box}}]}^t)
       \quad\text{satisfies}\quad |F_t(0)|\ge\tfrac12 .
\end{equation}
Indeed, evaluating the Dirichlet determinants $D_{a,b}$ at $x=0$,
we have
\begin{equation}\label{s2:corners}
 F_t(0)=D_{1,n_{\mathrm{box}}}-t_-D_{2,n_{\mathrm{box}}}
 -t_+D_{1,n_{\mathrm{box}}-1}
 +t_-t_+D_{2,n_{\mathrm{box}}-1}
\end{equation}
with empty determinant one. By \eqref{s2:dirichlet} these coefficients
are the signed entries of $M_{n_{\mathrm{box}}}(\alpha,E)$.
By \eqref{s1:transfer} and orthogonality on the four corners in \eqref{s2:corners},
\[
 \tfrac12\le\max_{i,j}|(M_{n_{\mathrm{box}}}(\alpha,E))_{ij}|
 =\max_{\chi\in\{1,t_-,t_+,t_-t_+\}}
 \left|\tfrac14\sum_t\chi(t)F_t(0)\right|\le\max_t|F_t(0)|.
\]
On $|\Im z|<h_{\mathrm{an}}$ each row norm is bounded by
$\big(2+(|E|+1+\sup|v|)^2\big)^{1/2}$, with the supremum on the strip.
Hadamard's inequality gives $|F_t(z)|\le e^{\C_{K_{\mathrm{vel}}}n_{\mathrm{box}}}$.
The map
\[
 \zeta=\tanh(\pi z/(4h_{\mathrm{an}}))=\frac{u-1}{u+1},
 \qquad u=e^{\pi z/(2h_{\mathrm{an}})},\qquad |\arg u|<\pi/2,
\]
takes the strip conformally to the disk. The interval $[-1/2,1/2]$
maps into $|\zeta|\le r_{\mathrm{an}}=\tanh(\pi/(8h_{\mathrm{an}}))<1$.
By \eqref{s2:signs} the determinant does not vanish identically.
For the finitely many zeros in $[-1/2,1/2)$ let $\zeta_i$ denote their
images, repeated with multiplicity. The Blaschke product
\[
 B(\zeta)=\prod_{i=1}^k\frac{\zeta-\zeta_i}{1-\overline{\zeta_i}\zeta},
 \qquad |B(0)|=\prod_{i=1}^k|\zeta_i|,\quad |B(\zeta)|=1\quad(|\zeta|=1)
\]
divides $F_t(z(\zeta))$ holomorphically. By the maximum modulus
principle on $|\zeta|\le r$ with $r_{\mathrm{an}}<r<1$,
\[
 \frac{|F_t(0)|}{|B(0)|}\le
 \frac{e^{\C_{K_{\mathrm{vel}}}n_{\mathrm{box}}}}{\min_{|\zeta|=r}|B(\zeta)|}
 \longrightarrow e^{\C_{K_{\mathrm{vel}}}n_{\mathrm{box}}}\quad(r\uparrow1).
\]
Thus $1/2\le e^{\C_{K_{\mathrm{vel}}}n_{\mathrm{box}}}r_{\mathrm{an}}^k$ and
\begin{equation}\label{s2:root-count}
 k\le\frac{\C_{K_{\mathrm{vel}}}n_{\mathrm{box}}+\log2}{|\log r_{\mathrm{an}}|}
 \le\C_{K_{\mathrm{vel}}}' n_{\mathrm{box}}.
\end{equation}

The following crossing argument works for \emph{every} endpoint
pair $t$. For $0<s=o(\eta_{n_{\mathrm{box}}})$ as
$n_{\mathrm{box}}\to\infty$ consider
\begin{equation}\label{s2:projection}
 P_x(s)=\mathbf1_{B_s(E)}(H_{x,[1,n_{\mathrm{box}}]}^t).
\end{equation}
Let $G_{\mathrm{vel}}(s)$ consist of the phases at which some
$\sigma_x\in\{-1,1\}$ satisfies
$\sigma_x\langle u,V'_xu\rangle\ge m_E/2$ for all unit vectors
in $\operatorname{Ran}P_x(s)$. The condition is vacuous at rank zero.
If $x\in G_{\mathrm{vel}}(s)$ and $\operatorname{rank}P_x(s)>0$,
comparison with a unit vector in $\operatorname{Ran}P_x(s)$ by
\eqref{vp:diameter} gives the signed lower bound
$m_E/2-\omega_{n_{\mathrm{box}}}$ on the larger
$\eta_{n_{\mathrm{box}}}$ window at $x$. Consider an ordered
eigenvalue $\lambda_i^t$ of the original box matrix starting in
$B_s(E)$. For $|y-x|\le4s/m_E$ and a corresponding unit
eigenvector $\psi_i(y)$, Weyl's perturbation inequality gives
\begin{align}
 |\lambda_i^t(y)-E|&\le s+\|H_{y,[1,n_{\mathrm{box}}]}^t-H_{x,[1,n_{\mathrm{box}}]}^t\|
 \le s+\|v'\|_\infty|y-x|, \notag\\*
 \|(H_{x,[1,n_{\mathrm{box}}]}^t-E)\psi_i(y)\|
 &\le |\lambda_i^t(y)-E|+\|v'\|_\infty|y-x| \notag\\*
 &\le s+2\|v'\|_\infty|y-x|. \label{s2:transport}
\end{align}
Thus $\|(1-P_x(\eta_{n_{\mathrm{box}}}))\psi_i(y)\|
\le (s+2\|v'\|_\infty|y-x|)/\eta_{n_{\mathrm{box}}}=o(1)$.
Normalizing the projection and applying Hellmann--Feynman with
$\|V'_y-V'_x\|\le\|v''\|_\infty|y-x|$ gives
\begin{equation}\label{s2:slope}
\sigma_x(\lambda_i^t)'(y)
  \ge m_E/2-\omega_{n_{\mathrm{box}}}
       -\C_E s/\eta_{n_{\mathrm{box}}}-\|v''\|_\infty|y-x|
  \ge m_E/3 .
\end{equation}
Taking $h=4s/m_E$ in a phase lift gives
\begin{align*}
 \lambda_i^t(x+\sigma_x h)-E
 &=\lambda_i^t(x)-E+\int_0^h\sigma_x(\lambda_i^t)'(x+\sigma_x u)\,\dd u
 \ge-s+hm_E/3=s/3,\\*
 \lambda_i^t(x-\sigma_x h)-E
 &=\lambda_i^t(x)-E-\int_0^h\sigma_x(\lambda_i^t)'(x-\sigma_x u)\,\dd u
 \le s-hm_E/3=-s/3 .
\end{align*}
Strict monotonicity gives exactly one crossing in the interval,
including the case $\lambda_i^t(x)=E$. Distinct indices have distinct
crossings by simplicity. In particular, for the signs
with the linear root count \eqref{s2:root-count} we obtain
\begin{equation}\label{vp:root}
 \mathbf1_{G_{\mathrm{vel}}(s)}(x)\operatorname{rank}P_x(s)
 \le \sum_{\substack{z\in\T\\ F_t(z)=0}}
       \mathbf1_{\{\|x-z\|_{\T}\le4s/m_E\}} .
\end{equation}
A sufficient criterion for the velocity condition at positive rank
is a unit vector of absolute velocity at least $m_E$ in the box with
residual $o(\eta_{n_{\mathrm{box}}})$ at $E$. Indeed let $u$ be this
vector and $\sigma_x$ the sign of its velocity. Projection onto the
larger window and \eqref{vp:diameter} give for each unit $w\in\operatorname{Ran}P_x(s)$
\[
 \sigma_x\langle w,V'_xw\rangle\ge m_E
 -4\|v'\|_\infty\|(1-P_x(\eta_{n_{\mathrm{box}}}))u\|-\omega_{n_{\mathrm{box}}}
 =m_E-o(1)\ge m_E/2.
\]

\paragraph{A trace comparison at each phase.}
Take $n_{\mathrm{box}}=N_{\mathrm{tr}}$ and $s=100r_{\mathrm{tr}}$,
using the endpoint signs chosen in \eqref{s2:signs} for \eqref{vp:root}. Denote the box
by $J_{\mathrm{tr}}=[1,N_{\mathrm{tr}}]$ and its central interval
by $\Lambda=[\lceil N_{\mathrm{tr}}/4\rceil,
\lfloor 3N_{\mathrm{tr}}/4\rfloor]$.
Since $|\log r_{\mathrm{tr}}|\asymp N_{\mathrm{tr}}^{1/8}$,
we have by \eqref{s2:orders} and \eqref{s2:thresholds}, for every fixed $\cst_E>0$,
\begin{equation}\label{s2:tracescales}
 e^{-\cst_E\ell_{\mathrm{tr}}}\prec r_{\mathrm{tr}}
  \prec \Delta_{N_{\mathrm{tr}}}\prec\eta_{N_{\mathrm{tr}}}.
\end{equation}
Indeed the first two log ratios are
$-\cst_E\ell_{\mathrm{tr}}+|\log r_{\mathrm{tr}}|$ and
$-|\log r_{\mathrm{tr}}|+N_{\mathrm{tr}}^{1/10}$.
Both tend to $-\infty$ since $1/4>1/8>1/10$.
Thus $s/\eta_{N_{\mathrm{tr}}}\to0$ as required for the crossing argument.
For fixed $x$ compare all exact solutions $H_xu=E'u$ with
$E'\in B_{r_{\mathrm{tr}}}(E)$ using cuts chosen at $E$.

On $J_{\mathrm{tr}}$ the choice $A_0=20$ in \eqref{vp:cut}
covers the full length for large $N_{\mathrm{tr}}$, since
$m_{\mathrm{tr}}^{20}\ge N_{\mathrm{tr}}$.
Each of the strips
$[N_{\mathrm{tr}}/10,N_{\mathrm{tr}}/5]$ and
$[4N_{\mathrm{tr}}/5,9N_{\mathrm{tr}}/10]$ contains a string
of $2\ell_{\mathrm{tr}}$ consecutive good bonds. Otherwise, if the
strip had $k_{\mathrm{bad}}$ exceptional bonds, its total number
of bonds would be at most
\[
k_{\mathrm{bad}}+(k_{\mathrm{bad}}+1)(2\ell_{\mathrm{tr}}-1)
 \le \C_E m_{\mathrm{tr}}^{3/2}\ell_{\mathrm{tr}}
 =O_E(N_{\mathrm{tr}}^{11/32})=o(N_{\mathrm{tr}}).
\]
At a good bond the ratio of the two coefficients in \eqref{vp:cut} satisfies
\[
 r_{\mathrm{tr}}e^{(\C_{\mathrm{cut}}+\cst_{\mathrm{cut}})m_{\mathrm{tr}}}
 =\exp\{-|\log r_{\mathrm{tr}}|+O_E(|\log r_{\mathrm{tr}}|^{1/2})\}=o(1).
\]
Since $(H_x-E)u=(E'-E)u$ on $J$, at either site of a good bond in the strips,
\begin{align*}
 |u_i|&\le2e^{-\cst_{\mathrm{cut}}m_{\mathrm{tr}}}\|u\|_{J^+}\\*
 &\le 2\sqrt{m_{\mathrm{tr}}+2}\,e^{-\cst_{\mathrm{cut}}m_{\mathrm{tr}}}
 \max_{|j-i|\le2m_{\mathrm{tr}}}|u_j|
 \le e^{-\cst_E m_{\mathrm{tr}}}\max_{|j-i|\le2m_{\mathrm{tr}}}|u_j|,
\end{align*}
where $\log(2\sqrt{m_{\mathrm{tr}}+2})=o(m_{\mathrm{tr}})$.
For $k_{\mathrm{it}}=\lfloor\ell_{\mathrm{tr}}/(4m_{\mathrm{tr}})\rfloor$,
\[
 \ell_{\mathrm{tr}}/8\le\ell_{\mathrm{tr}}/4-m_{\mathrm{tr}}
 \le k_{\mathrm{it}}m_{\mathrm{tr}}\le\ell_{\mathrm{tr}}/4
\]
since $m_{\mathrm{tr}}/\ell_{\mathrm{tr}}=O(N_{\mathrm{tr}}^{-3/16})$.
From either site of the middle bond the total displacement is at most
$2k_{\mathrm{it}}m_{\mathrm{tr}}\le\ell_{\mathrm{tr}}/2$.
Every step thus stays in the string, giving
\[
 |u_i|\le e^{-\cst_E k_{\mathrm{it}}m_{\mathrm{tr}}}\|u\|_{J_{\mathrm{tr}}}
 \le e^{-\cst'_E\ell_{\mathrm{tr}}}\|u\|_{J_{\mathrm{tr}}}.
\]

Cut $u$ at the two middle bonds and extend the enclosed part by
zero to a vector $w$ on $\Z$. Then $w$ agrees with $u$ on $\Lambda$
and vanishes at the outer endpoints of $J_{\mathrm{tr}}$.
If $[a,b]$ is the retained interval, \eqref{s2:commutator} gives
\begin{equation}\label{s2:cutoff}
 \|(H_x-E')w\|
 =\left(\sum_{j\in\{a-1,a,b,b+1\}}|u_j|^2\right)^{1/2}
 \le\C_E e^{-\cst_E'\ell_{\mathrm{tr}}}\|u\|_{J_{\mathrm{tr}}}.
\end{equation}
Since $w$ vanishes at the outer endpoints, the box residual
for $H_{x,J_{\mathrm{tr}}}^t$ is bounded by the full-line residual.
The spectrum outside $B_s(E)$ has distance at least
$s-r_{\mathrm{tr}}=99r_{\mathrm{tr}}$ from $E'$. The spectral theorem with \eqref{s2:projection} gives
\begin{equation}\label{s2:leakage}
 \|(1-P_x(s))w\|_{J_{\mathrm{tr}}}
   \le \frac{\C_E e^{-\cst_E'\ell_{\mathrm{tr}}}}{99r_{\mathrm{tr}}}
          \|u\|_{J_{\mathrm{tr}}}=o(1)\|u\|_{J_{\mathrm{tr}}}.
\end{equation}
If $\|w\|\ge\|u\|_\Lambda\ge\|u\|_{J_{\mathrm{tr}}}/10>0$, then by \eqref{s2:cutoff},
\[
 \frac{\|(H_x-E)w\|}{\|w\|}
 \le |E'-E|+\frac{\|(H_x-E')w\|}{\|u\|_{J_{\mathrm{tr}}}/10}
 \le r_{\mathrm{tr}}+10\C_E e^{-\cst_E'\ell_{\mathrm{tr}}}
 \le\Delta_{N_{\mathrm{tr}}}
\]
by \eqref{s2:tracescales}. The speed lower bound \eqref{s2:speed} already proved
for full-line vectors and the criterion following \eqref{vp:root}
give $x\in G_{\mathrm{vel}}(s)$.

Let $Q_x$ be the orthogonal projection in $\ell^2(\Lambda)$
onto $\chi_\Lambda\operatorname{Ran}P_x(s)$ when
$x\in G_{\mathrm{vel}}(s)$ and the zero projection otherwise.
When $\|u\|_\Lambda\ge\|u\|_{J_{\mathrm{tr}}}/10>0$,
$(1-Q_x)\chi_\Lambda u=(1-Q_x)\chi_\Lambda(1-P_x(s))w$
since $w=u$ on $\Lambda$ and $Q_x$ fixes $\chi_\Lambda P_x(s)w$.
Otherwise $\|(1-Q_x)\chi_\Lambda u\|\le\|u\|_\Lambda
\le\|u\|_{J_{\mathrm{tr}}}/10$. Hence by \eqref{s2:leakage} for every exact solution in
the window
\begin{equation}\label{s2:solution}
          \|(1-Q_x)\chi_\Lambda u\|\le\|u\|_{J_{\mathrm{tr}}}/10 .
\end{equation}

For the pair $\delta_0,\delta_1$ define the matrix spectral measure
$M_x(B)_{ij}=\langle\delta_i,\mathbf1_B(H_x)\delta_j\rangle$,
$i,j\in\{0,1\}$. Let $\mu_x=\operatorname{Tr}M_x$. By Cauchy--Schwarz,
\[
 |M_x(B)_{ij}|^2\le\|\mathbf1_B(H_x)\delta_i\|^2\|\mathbf1_B(H_x)\delta_j\|^2
 = M_x(B)_{ii}M_x(B)_{jj}\le\mu_x(B)^2.
\]
Thus the entries have densities. Testing on a countable dense set
of vectors in $\Cplx^2$ gives positivity of the density almost everywhere,
since $c^*M_x(B)c=\|\mathbf1_B(H_x)\sum_i c_i\delta_i\|^2\ge0$.
For its positive square root $W_x$,
\[
 \frac{\dd M_x}{\dd\mu_x}=W_xW_x^*,\qquad
 \operatorname{Tr}(W_xW_x^*)=\frac{\dd\operatorname{Tr}M_x}{\dd\mu_x}=1
 \quad\text{for }\mu_x\text{-almost every energy}.
\]
The Jacobi recurrence from \eqref{s1:operator} gives real
polynomial rows $p_j$ with $p_0=(1,0)$, $p_1=(0,1)$ and
\begin{equation}\label{s2:recurrence}
  p_{j+1}(w)=(w-v(x+j\alpha))p_j(w)-p_{j-1}(w),
          \qquad j\in\Z .
\end{equation}
Since $\delta_{j+1}=(H_x-v(x+j\alpha))\delta_j-\delta_{j-1}$,
recursion starting at $j=1$ forwards and $j=0$ backwards gives
$\delta_j=p_{j,1}(H_x)\delta_0+p_{j,2}(H_x)\delta_1$, proving cyclicity.
For each column $\mathbf b_{x,r}(E')$ of $W_x(E')$ the sequence
$u_j^{(r)}(E')=p_j(E')\mathbf b_{x,r}(E')$ solves the recurrence at $E'$.
Since the rows $p_j$ are real on the real axis, the spectral
theorem gives for every Borel set $B$
\begin{align}
 \langle\delta_j,\mathbf1_B(H_x)\delta_k\rangle
  &=\int_B p_j(E')W_x(E')W_x(E')^*p_k(E')^*\,\dd\mu_x(E') \notag\\*
  &=\int_B\sum_{r=1}^2u_j^{(r)}(E')\overline{u_k^{(r)}(E')}\,\dd\mu_x(E'). \label{s2:spectral}
\end{align}
For a finite interval $I$ and an orthogonal projection $\mathcal P$
on $\ell^2(I)$ write $\chi_I$ for restriction.
Since $\operatorname{Tr}(\mathcal P aa^*\mathcal P)=\|\mathcal P a\|^2$,
taking the trace gives
\begin{align}
 \operatorname{Tr}\big(\mathcal P\chi_I\mathbf1_B(H_x)\chi_I^*\mathcal P\big)
 &=\int_B\sum_{r=1}^2\sum_{i\in I}
   \left|\sum_{j\in I}\mathcal P_{ij}u_j^{(r)}(E')\right|^2\,\dd\mu_x(E') \notag\\*
 &=\int_B\sum_{r=1}^2\|\mathcal P\chi_Iu^{(r)}(E')\|^2\,\dd\mu_x(E'). \label{s2:trace-identity}
\end{align}
Let $\Pi_x=\mathbf1_{B_{r_{\mathrm{tr}}}(E)}(H_x)$ and
$A_\Lambda=\chi_\Lambda\Pi_x\chi_\Lambda^*$. Applying \eqref{s2:trace-identity}
on $\Lambda$ and $J_{\mathrm{tr}}$ with \eqref{s2:solution} gives
\begin{align*}
 \operatorname{Tr}((1-Q_x)A_\Lambda(1-Q_x))
 &\le\tfrac1{100}\operatorname{Tr}(\chi_{J_{\mathrm{tr}}}\Pi_x\chi_{J_{\mathrm{tr}}}^*),\\
 \operatorname{Tr}(Q_x A_\Lambda Q_x)
 &\le\operatorname{rank}Q_x\le\mathbf1_{G_{\mathrm{vel}}(s)}(x)\operatorname{rank}P_x(s),
\end{align*}
where $0\le Q_x A_\Lambda Q_x\le Q_x$ since $0\le A_\Lambda\le1$.
Cyclicity of the trace and $Q_x(1-Q_x)=0$ give
$\operatorname{Tr} A_\Lambda=\operatorname{Tr}(Q_x A_\Lambda Q_x)
+\operatorname{Tr}((1-Q_x)A_\Lambda(1-Q_x))$.
Using $\chi_I$ as a coordinate projection, we obtain
\begin{equation}\label{vp:trace}
 \operatorname{Tr}(\chi_\Lambda\Pi_x)
 \le \mathbf1_{G_{\mathrm{vel}}(s)}(x)\operatorname{rank}P_x(s)
       +\tfrac1{100}\operatorname{Tr}(\chi_{J_{\mathrm{tr}}}\Pi_x).
\end{equation}

\paragraph{Absolute continuity and counts at convergent denominators.}
In \eqref{vp:trace} bound the first term on the right by
\eqref{vp:root} and integrate in $x$. The diagonal entries of $\Pi_x$
are measurable. Indeed the continuous functions
$f_m(t)=(1-m\operatorname{dist}(t,B_{r_{\mathrm{tr}}}(E)))_+$
decrease to the window indicator, so
\[
 \langle\delta_j,\Pi_x\delta_j\rangle
 =\lim_m\langle\delta_j,f_m(H_x)\delta_j\rangle ,
\]
a pointwise limit of continuous functions. Indeed for a continuous $f$
on the common compact spectral interval and a polynomial $p$,
\[
 \|f(H_x)-f(H_y)\|\le2\|f-p\|_\infty+\|p(H_x)-p(H_y)\|.
\]
The last term tends to zero as $y\to x$ by norm continuity of $H_x$.
Taking the infimum over $p$ in the resulting limit superior gives
zero by Weierstrass approximation.
By \eqref{s1:covariance} and \eqref{s1:dos}, for each finite interval $I$,
\begin{equation}\label{s2:average}
 \int_\T\operatorname{Tr}(\chi_I\Pi_x)\,\dd x
 =\sum_{j\in I}\int_\T\langle\delta_0,\Pi_{x+j\alpha}\delta_0\rangle\,\dd x
 =|I|\nu(B_{r_{\mathrm{tr}}}(E)).
\end{equation}
For each of the at most $\C_{K_{\mathrm{vel}}}' N_{\mathrm{tr}}$ roots in \eqref{s2:root-count},
\[
 \int_\T\mathbf1_{\{\|x-z\|_\T\le4s/m_E\}}\,\dd x
 =\min(1,8s/m_E)\le800r_{\mathrm{tr}}/m_E .
\]
Hence by \eqref{s2:average}
\begin{equation}\label{s2:linear}
 (|\Lambda|-N_{\mathrm{tr}}/100)\nu(B_{r_{\mathrm{tr}}}(E))
                \le\C_E N_{\mathrm{tr}} r_{\mathrm{tr}} .
\end{equation}
Since $|\Lambda|\ge N_{\mathrm{tr}}/2-1$, \eqref{s2:linear} gives
$\nu(B_{r_{\mathrm{tr}}}(E))
\le \C_E r_{\mathrm{tr}}/(0.49-1/N_{\mathrm{tr}})$.
Group the retained energies by positive integral upper bounds $a,b$ on
the constant and the reciprocal of the permitted radius. Each group $G$
is Borel since $E\mapsto\int\mathbf1_{\{|\lambda-E|\le r\}}\,\dd\nu(\lambda)$
is Borel and rational radii suffice. Indeed for rational $r_j\downarrow r$
with $r_j<1/b$,
\[
 \nu(B_r(E))=\lim_j\nu(B_{r_j}(E))\le\lim_j ar_j=ar .
\]
Cover a Lebesgue null set $Z$ by open intervals $I_i$ with
$\sum_i|I_i|<\epsilon<1/b$. Discard those missing $G$ and take $E_i\in G\cap I_i$.
Then
\[
 G\cap Z\subset\bigcup_i B_{|I_i|}(E_i),\qquad
 \nu(G\cap Z)\le\sum_i\nu(B_{|I_i|}(E_i))\le a\sum_i|I_i|<a\epsilon .
\]
Letting $\epsilon\downarrow0$ and taking the countable union over
$a,b$ and $K_{\mathrm{vel}}$ proves absolute continuity on $\Pos$.

Finally fix $B>0$ and take $r_{\mathrm{tr}}=2B/q$ for a convergent
denominator $q$ sufficiently large that $2N_{\mathrm{tr}}<q$
and the trace and root bounds apply. Denote by $S_{q,B}$ the supremum
of $\operatorname{Tr}(\chi_I\Pi_x)$ over $x$ and intervals of length
$q$. For a fixed such $I$ and phase $x$ sum \eqref{vp:trace} over
the translates of $J_{\mathrm{tr}}$ whose central intervals meet $I$,
using the same endpoint signs. By \eqref{s1:covariance} a translation by $j$
uses the phase $x+j\alpha$. Let $\mathcal J$ denote this
interval of shifts. For $I=[a,b]$ and $\Lambda=[l,r]$,
$\mathcal J=[a-r,b-l]$. For every $i\in I$ the shifts covering
$i$ are exactly $i-\Lambda\subset\mathcal J$. Thus
\begin{equation}\label{s2:central}
 \sum_{j\in\mathcal J}\operatorname{Tr}(\chi_{\Lambda+j}\Pi_x)
   \ge |\Lambda|\operatorname{Tr}(\chi_I\Pi_x),\qquad
 |\mathcal J|=q+|\Lambda|-1\le2q .
\end{equation}
For two shifts $j,k$ in a string of length $q$, the best-approximation
property of the previous convergent denominator $q'$ gives
\[
 0<|j-k|<q\ \Longrightarrow\
 \|(j-k)\alpha\|_\T\ge\|q'\alpha\|_\T>\frac1{q+q'}\ge\frac1{2q}.
\]
Split $\mathcal J$ into at most two such strings.
For a root in \eqref{vp:root}, lift the hits of one string to
$y_1<\cdots<y_h$ in the arc centered at the root. If $h\ge1$,
\[
 \frac{h-1}{2q}\le\sum_{i=1}^{h-1}(y_{i+1}-y_i)
 =y_h-y_1\le8s/m_E,\qquad
 h\le1+16qs/m_E=1+3200B/m_E .
\]
The union of translated boxes has length
$q+|\Lambda|+N_{\mathrm{tr}}-2\le2q$. For each site $i$ its
multiplicity is $\#(\mathcal J\cap(i-J_{\mathrm{tr}}))\le N_{\mathrm{tr}}$.
Covering the union by two intervals of length $q$ gives
\begin{align}
 \sum_{j\in\mathcal J}\operatorname{Tr}(\chi_{J_{\mathrm{tr}}+j}\Pi_x)
 &=\sum_i\#(\mathcal J\cap(i-J_{\mathrm{tr}}))\langle\delta_i,\Pi_x\delta_i\rangle \notag\\*
 &\le 2N_{\mathrm{tr}}S_{q,B}. \label{s2:overlap}
\end{align}
Taking suprema using \eqref{s2:central} and \eqref{s2:overlap} gives
\begin{equation}\label{s2:absorb}
  |\Lambda| S_{q,B}
       \le \C_{E,B} N_{\mathrm{tr}}+2N_{\mathrm{tr}} S_{q,B}/100 .
\end{equation}
Since $S_{q,B}\le q$ and $|\Lambda|\ge N_{\mathrm{tr}}/2-1$, \eqref{s2:absorb} gives
\[
 (0.48N_{\mathrm{tr}}-1)S_{q,B}
 \le (|\Lambda|-2N_{\mathrm{tr}}/100)S_{q,B}\le\C_{E,B}N_{\mathrm{tr}},
 \qquad S_{q,B}\le\frac{\C_{E,B}}{0.48-1/N_{\mathrm{tr}}}=O_{E,B}(1).
\]

On the finite-interval spectral subspace for $B_{B/q}(E)$,
the map $u\mapsto(u_{\min I},u_{\max I})$ has rank at most two.
For an orthonormal basis $\psi_1,\ldots,\psi_k$ of its kernel
extend by zero. Both endpoint perturbations and both exterior
residual entries vanish, so
\[
 \|(H_x-E)\psi_i\|^2
 =\|(H_{x,I}^t-E)\psi_i\|_I^2\le(B/q)^2,\qquad
 \sum_{i=1}^k\psi_i\psi_i^*\le\chi_I.
\]
The spectral theorem and positivity give
\[
 \|(1-\Pi_x)\psi_i\|^2\le\frac{(B/q)^2}{(2B/q)^2}=\frac14,\qquad
 \frac34k\le\sum_{i=1}^k\|\Pi_x\psi_i\|^2
      \le\operatorname{Tr}(\chi_I\Pi_x)\le S_{q,B}.
\]
The original dimension is therefore at most $2+4S_{q,B}/3$.
Enlarging $\C_{E,B}$ covers the finitely many smaller denominators
by the elementary dimension bound $q$. No additional energy exclusion
depends on $B$ or on the choice of $q$.
\end{proof}

\section{Packing and pointwise propagation}\label{sec:charts}

In this section, we use the cut bounds and velocity estimates from
Section~\ref{sec:vp} to pack phases whose local intervals support
approximate eigenfunctions and to propagate pointwise bounds across
non-exceptional cuts (Lemmas~\ref{lem:one-step} and \ref{lem:iteration}).
These propagation estimates provide the geometric input for the multi-level
Schur reduction in Section~\ref{sec:multischur}. As throughout the paper,
the explicit exponents below are conservative choices made to absorb
polynomial losses.

\paragraph{Scale hierarchy guide.}
Fix an energy $E$ for which Theorem~\ref{thm:vp} holds and
\eqref{vp:cut} is available. For an arbitrarily large integer $\rmk$
let $\mcut=\lfloor\rmk^{1/4}\rfloor$ and choose
$\epsilon_{\mathrm{pk}}=\exp(-\rmk^{1/8})$ and
$\rho=\sqrt{\epsilon_{\mathrm{pk}}}$. Across each $\ll$ below the
ratio tends to zero as $\rmk\to\infty$.
\begin{align}
  1&\ll \mcut\ll \mcut^{3/2}\ll\rmk
       \ll \rmk^{40}\ll \mcut^{240}, \notag\\*
  e^{-\sqrt{\rmk}}&\ll e^{-\cst_E\mcut}\ll
       \epsilon_{\mathrm{pk}}\ll\rho\ll\rmk^{-40\tau}, \notag\\*
  \epsilon_{\mathrm{pk}}&\ll\Delta_{2\rmk+1}\ll\eta_{8\rmk}\ll1. \label{s3:scales}
\end{align}
Indeed $\rmk^{40}\asymp\mcut^{160}$, so \eqref{vp:cut} with $A_0=240$
allows $O_E(\mcut^{3/2})=O_E(\rmk^{3/8})$ exceptions in $\rmk^{40}$ bonds.
For phase and energy tolerance $e^{-\sqrt{\rmk}}$, residual tolerance
$\epsilon_{\mathrm{pk}}$ and phase separation $\rho$, we have
\[
 \frac{e^{-\cst_E\mcut}}{\epsilon_{\mathrm{pk}}}
 =e^{-\cst_E\mcut+\rmk^{1/8}}=o(1),\qquad
 \rmk^{40\tau}\rho=\exp(40\tau\log\rmk-\rmk^{1/8}/2)=o(1).
\]
The two residual comparisons are
\begin{align*}
 \log\frac{\epsilon_{\mathrm{pk}}}{\Delta_{2\rmk+1}}
 &=-\rmk^{1/8}+(2\rmk+1)^{1/10}\to-\infty,\\*
 \log\frac{\Delta_{2\rmk+1}}{\eta_{8\rmk}}
 &=-(2\rmk+1)^{1/10}+16(8\rmk)^{1/16}\to-\infty .
\end{align*}
All estimates are uniform in phase and interval position.

\paragraph{Packing of phases.}
Call $y\in\T$ admissible for the packing if there exists a unit
vector $u$ supported on $[-\rmk,\rmk]$ with
$\|(H_y-E)u\|\le\epsilon_{\mathrm{pk}}$ on the full line.
Choose a maximal collection $a_1,\ldots,a_{\ell_{\mathrm{pk}}}$ of such phases
subject to
\begin{equation}\label{s3:packing}
 \|a_i-a_j-h\alpha\|_{\T}>\rho
 \quad(i\ne j,\ h\in\Z,\ |h|\le10\rmk).
\end{equation}
At $h=0$ the arcs of radius $\rho/2$ about the $a_i$ are disjoint.
Thus $\ell_{\mathrm{pk}}\rho\le|\T|=1$, so a greedy choice terminates.
We seek a bound independent of $\rmk$.

On $[1,8\rmk]$ take the two endpoint signs from the phase root count \eqref{s2:root-count}
used in \eqref{vp:root}. For each $i$ translate a witnessing vector
to each center $k\in[2\rmk,6\rmk]\cap\Z$, at phase $x=a_i-k\alpha$.
For the translate $T_{-k}u$ the support lies in $[\rmk,7\rmk]$ and
\[
 \|(H_{x,[1,8\rmk]}^t-E)T_{-k}u\|
 \le \|(H_x-E)T_{-k}u\|=\|(H_{a_i}-E)u\|\le\epsilon_{\mathrm{pk}}.
\]
Since $\epsilon_{\mathrm{pk}}=o(\min\{\Delta_{2\rmk+1},\eta_{8\rmk}\})$ by \eqref{s3:scales},
the full-line velocity has modulus at least $m_E$ by Theorem~\ref{thm:vp} (see \eqref{s2:speed}).
Let $\Pi_{\mathrm{pk}}$ denote the spectral projection
of $H_{\mathrm{box}}(x)=H^t_{x,[1,8\rmk]}$ onto $B_{\eta_{8\rmk}}(E)$,
with $t$ the chosen pair of signs. For $v_k=T_{-k}u$, the spectral theorem gives
\begin{align*}
 \eta_{8\rmk}\|(1-\Pi_{\mathrm{pk}})v_k\|
 &\le\|(H_{\mathrm{box}}(x)-E)v_k\|\le\epsilon_{\mathrm{pk}},\\*
 \min_r|\lambda_r(x)-E|^2
 &\le\sum_r|\lambda_r(x)-E|^2|\langle\psi_r(x),v_k\rangle|^2
 \le\epsilon_{\mathrm{pk}}^2 ,
\end{align*}
where $\psi_r$ are normalized eigenvectors for the ordered levels $\lambda_r$.
Choose a minimizing level $\lambda$. For
$|h|\le4\epsilon_{\mathrm{pk}}/m_E$ let $u_h$ be a unit eigenvector
at $\lambda(x+h)$. By the min--max principle, as in \eqref{s2:transport},
\begin{align}
  \|(H_{\mathrm{box}}(x)-E)u_h\|
   &\le |\lambda(x+h)-E|+\|H_{\mathrm{box}}(x+h)-H_{\mathrm{box}}(x)\| \notag\\*
   &\le\epsilon_{\mathrm{pk}}+2\|v'\|_\infty |h|, \notag\\*
  \|(\mathrm{Id}-\Pi_{\mathrm{pk}})u_h\|
   &\le \C_E\epsilon_{\mathrm{pk}}/\eta_{8\rmk}=o(1). \label{s3:projection}
\end{align}
Let $\sigma$ be the sign of the velocity of the translated vector.
By Theorem~\ref{thm:vp} (see \eqref{vp:diameter}) the velocities of the two normalized projections
at $x$ differ by at most $\omega_{8\rmk}$. The ordered levels are
simple, so the Hellmann--Feynman formula and
$\|V'_{x+h}-V'_x\|\le\|v''\|_\infty |h|$ give, as in \eqref{s2:slope},
\begin{align}
 \sigma\lambda'(x+h)
 &\ge m_E-\omega_{8\rmk}-\|v''\|_\infty|h| \notag\\*
 &\quad-4\|v'\|_\infty
  \big(\|(1-\Pi_{\mathrm{pk}})v_k\|+\|(1-\Pi_{\mathrm{pk}})u_h\|\big) \notag\\*
 &\ge m_E-\omega_{8\rmk}
  -\C_E\big(\epsilon_{\mathrm{pk}}/\eta_{8\rmk}+|h|\big)\ge m_E/3. \label{s3:speed}
\end{align}
With $h_0=4\epsilon_{\mathrm{pk}}/m_E$, integration gives
\[
 \pm\big(\lambda(x\pm\sigma h_0)-E\big)
 \ge-\epsilon_{\mathrm{pk}}+h_0m_E/3=\epsilon_{\mathrm{pk}}/3 .
\]
Thus each $(i,k)$ gives a unique crossing of this level at some
$z_{i,k}$ with $\|z_{i,k}-a_i+k\alpha\|_\T\le h_0$.
For distinct pairs, $|k-k'|\le4\rmk$, so \eqref{s3:packing} and \eqref{eq:dc} give
\begin{align*}
 \|a_i-a_{i'}-(k-k')\alpha\|_\T
 &\ge\begin{cases}\rho,&i\ne i',\\ \gamma(4\rmk)^{-\tau},&i=i',\end{cases}\\*
 \|z_{i,k}-z_{i',k'}\|_{\T}
 &\ge\min\{\rho,\gamma(4\rmk)^{-\tau}\}-8\epsilon_{\mathrm{pk}}/m_E>0 ,
\end{align*}
since $\epsilon_{\mathrm{pk}}/\rho=\rho\to0$ and $\rmk^\tau\rho\to0$.
Hence $(4\rmk+1)\ell_{\mathrm{pk}}\le\C_E\rmk$ by \eqref{s2:root-count},
so $\ell_{\mathrm{pk}}\le\C_E$.

For a real reference phase $x_*$ mark a site $j\in\Z$ when
$\|x_*+j\alpha-a_i\|_{\T}\le4\rho$ for at least one label $i$.
Even at tolerance $8\rho$, two occurrences $j\ne k$ of one label
on an interval of length $\rmk^{40}$ would give by \eqref{eq:dc}
\[
 \gamma\rmk^{-40\tau}\le\|(j-k)\alpha\|_\T
 \le\|x_*+j\alpha-a_i\|_\T+\|x_*+k\alpha-a_i\|_\T\le16\rho ,
\]
a contradiction. The distances between marks on such intervals,
over all reference phases, belong to one list of at most
$\ell_{\mathrm{pk}}^2$ integers. Indeed, for a pair of labels $i,j$
the relation
\begin{equation}\label{s3:differences}
   \|a_i-a_j-d\alpha\|_{\T}\le 16\rho,\qquad
   d\in\Z,\quad |d|\le\rmk^{40}
\end{equation}
has at most one solution. Otherwise by \eqref{eq:dc} two solutions $d\ne d'$
would satisfy $\gamma(2\rmk^{40})^{-\tau}\le\|(d-d')\alpha\|_\T\le32\rho$.

\begin{lemma}[One-step estimate with a local residual]\label{lem:one-step}
Let $D$ be an integer interval with $|D|\le\rmk^{40}$ and let
$D^\circ$ omit the two endpoints. For real $x,w$ with
$\|x-x_*\|_{\T},|w-E|\le e^{-\sqrt{\rmk}}$, consider a sequence
$u$ on $D$ with residual $f=(H_x-w)u$ on $D^\circ$.
At sites $j$ at distance at least $2\rmk$ from both endpoints
and greater than $10\rmk$ from every marked site, we have
\begin{equation}\label{charts:one}
 |u_j|\le e^{-\cst_E\mcut}\max_{|k-j|\le \ell_j}|u_k|
       +e^{\C_E\mcut}\max_{|k-j|\le \ell_j}|f_k|.
\end{equation}
One may take $\ell_j=2\mcut$ except at $O_E(\mcut^{3/2})$ sites
where $\ell_j=\rmk$. Both maxima use only the indicated neighborhood.
\end{lemma}

\begin{proof}
For a good bond $(j,j+1)$ at $(x,E)$ and length $\mcut$, the interval
$J$ in \eqref{vp:cut} satisfies
$J^+\subset[j-2\mcut,j+2\mcut]$. Apply the cut estimate with
\[
 \|(H_x-E)u\|_J
 \le\sqrt{\mcut}\big(\max_{k\in J}|f_k|+
                    e^{-\sqrt{\rmk}}\max_{k\in J}|u_k|\big).
\]
Since $|J^+|\le\mcut+2$ and $\mcut=o(\sqrt{\rmk})$,
\[
 \frac{\sqrt{\mcut}\,e^{\C_{\mathrm{cut}}\mcut-\sqrt{\rmk}}}
      {\sqrt{\mcut+2}\,e^{-\cst_{\mathrm{cut}}\mcut}}
 \le e^{(\C_{\mathrm{cut}}+\cst_{\mathrm{cut}})\mcut-\sqrt{\rmk}}=o(1).
\]
Thus the coefficient of the local maximum of $|u|$ in \eqref{vp:cut}
satisfies, since $\log(2\sqrt{\mcut+2})=o(\mcut)$,
\begin{equation}\label{s3:bond}
 \sqrt{\mcut+2}\,e^{-\cst_{\mathrm{cut}}\mcut}
  +\sqrt{\mcut}\,e^{\C_{\mathrm{cut}}\mcut-\sqrt{\rmk}}
 \le e^{-\cst_E\mcut}.
\end{equation}
As $\sqrt{\mcut}\,e^{\C_{\mathrm{cut}}\mcut}
=e^{(\C_{\mathrm{cut}}+o(1))\mcut}$, this proves the short-step
bound for $|u_j|+|u_{j+1}|$. By \eqref{s3:scales} only
$O_E(\mcut^{3/2})$ bonds remain.

At an exceptional site $j$, choose good bonds $(i_-,i_-+1)$
and $(i_+,i_++1)$ to its left and right with
$\rmk/2\le |i_\pm-j|\le3\rmk/4$.
Each range contains at least $\rmk/4-1>\C_E\mcut^{3/2}$ choices
before removing exceptional bonds. Since $3\rmk/4+2\mcut\le\rmk$,
both cut neighborhoods lie in $[j-\rmk,j+\rmk]$.
Extend $u$ by zero off $D$ and put
$I=[i_-+1,i_+]$, $\widetilde u=\chi_Iu$. Then \eqref{s2:commutator} gives
\begin{align}
 (H_x-E)\widetilde u&=\chi_I(f+(w-E)u)+[H_x,\chi_I]u, \notag\\*
 \|[H_x,\chi_I]u\|&\le
  \sum_{i\in\{i_-,i_+\}}(|u_i|+|u_{i+1}|). \label{s3:cut}
\end{align}
Let $U_j,F_j$ be the maxima of $|u|,|f|$ on $[j-\rmk,j+\rmk]$.
Inserting \eqref{s3:bond} at the two cuts gives
\begin{align*}
 \|(H_x-E)\widetilde u\|
 &\le\sqrt{2\rmk+1}(F_j+e^{-\sqrt{\rmk}}U_j)
        +2e^{-\cst_E\mcut}U_j+2e^{\C_E\mcut}F_j .
\end{align*}
Since $\log(2\rmk+1)=o(\mcut)$ and
$-\sqrt{\rmk}+\cst_E\mcut+\tfrac12\log(2\rmk+1)\to-\infty$,
changing the two rates gives
\begin{equation}\label{s3:residual}
 \|(H_x-E)\widetilde u\|
   \le e^{-\cst_E\mcut}\max_{|k-j|\le\rmk}|u_k|
         +e^{\C_E\mcut}\max_{|k-j|\le\rmk}|f_k|.
\end{equation}
If $\widetilde u\ne0$ and the residual were at most
$\epsilon_{\mathrm{pk}}\|\widetilde u\|$, translation of $j$ to zero
and normalization would make $x+j\alpha$ admissible.
Maximality under \eqref{s3:packing} would then give $i$ and $|h|\le10\rmk$ with
$\|x+j\alpha-a_i-h\alpha\|_{\T}\le\rho$.
Then $\|x_*+(j-h)\alpha-a_i\|_{\T}\le\rho+e^{-\sqrt{\rmk}}<4\rho$,
contradicting the absence of a mark at $j-h$. Thus, also when $\widetilde u=0$,
\[
 |u_j|\le\|\widetilde u\|\le e^{\rmk^{1/8}}\|(H_x-E)\widetilde u\|.
\]
Since $\rmk^{1/8}/\mcut=O(\rmk^{-1/8})$, the two coefficients satisfy
\[
 e^{\rmk^{1/8}-\cst_E\mcut}\le e^{-\cst_E\mcut/2},\qquad
 e^{\rmk^{1/8}+\C_E\mcut}\le e^{(\C_E+1)\mcut}.
\]
Applying \eqref{s3:residual} gives \eqref{charts:one} with $\ell_j=\rmk$.
\end{proof}

\begin{lemma}[Iteration up to a mark or boundary]\label{lem:iteration}
Under the hypotheses of Lemma~\ref{lem:one-step}, let $d_j$ be the distance to the union of the marks and the
endpoints of $D$. The iterated estimate is
\begin{equation}\label{charts:walk}
 |u_j|\le 2e^{\C_E\mcut}\|f\|_{\ell^\infty(D^\circ)}
    +\|u\|_{\ell^\infty(D)}
      \exp\!\big[-\cst_E(d_j-\C_E\rmk(1+\mcut^{3/2}))_+\big].
\end{equation}
\end{lemma}

\begin{proof}
To verify \eqref{charts:walk}, begin at a site $j$ whose amplitude
exceeds the first term, with the constant in the residual term of
\eqref{charts:one}. If $j$ is already in one of the excluded
neighborhoods, the exponential on the right equals one.
Otherwise, for a maximizing site $k$ in Lemma~\ref{lem:one-step}, \eqref{charts:one} gives
\[
 e^{-\cst_E\mcut}|u_k|\ge |u_j|-e^{\C_E\mcut}\|f\|_{\ell^\infty(D^\circ)}
 >\tfrac12|u_j|\ge e^{-\cst_E\mcut/2}|u_j|.
\]
Thus successive sites stay above threshold and cannot repeat.
Since $D$ is finite the iteration terminates in an excluded
neighborhood. With $n_{\mathrm{sh}}$ short steps and
$n_{\mathrm{lg}}$ long steps, we have
$n_{\mathrm{lg}}\le\C_E\mcut^{3/2}$. The distance traveled and
the growth at the short steps give
\begin{align}
 d_j&\le 2\mcut n_{\mathrm{sh}}+\rmk n_{\mathrm{lg}}+10\rmk, \notag\\*
 n_{\mathrm{sh}}&\ge (d_j-\C_E\rmk(1+\mcut^{3/2}))_+/(2\mcut), \notag\\*
 |u_j|&\le e^{-\cst_E\mcut n_{\mathrm{sh}}/2}\|u\|_{\ell^\infty(D)}. \label{s3:steps}
\end{align}
Indeed $\cst_E\mcut n_{\mathrm{sh}}/2
\ge(\cst_E/4)(d_j-\C_E\rmk(1+\mcut^{3/2}))_+$,
so a reduction of the rate gives the asserted exponent.
\end{proof}

\section{Schur reduction with multiple local levels}\label{sec:multischur}

In this section, we perform a multi-level Schur complement
(Feshbach--Grushin) reduction on finite intervals at a fixed typical energy
$E$ from Section~\ref{sec:charts}. We construct holomorphic bases for the
retained spectral subspaces, establish exponential off-diagonal decay of the
complementary resolvent (Lemma~\ref{lem:resolvent}) and compare retained
levels across nested physical intervals for use in Sections~\ref{sec:fourier}
and \ref{sec:assign}.

\paragraph{Scale hierarchy guide.}
Keep $E$ as in Section~\ref{sec:charts}. For a large integer $N$
and fixed $0<b<1/20$, $A_{\mathrm{err}}>10$ and $1<J_{\mathrm{loc}}<9$,
specialize the packing radius to $\rmk=\lfloor\sqrt{\log N}\rfloor$.
The radius $\Rloc$ of each local interval is chosen in the range
$\C_{\mathrm{loc}}\log N\le\Rloc\le(\log N)^{J_{\mathrm{loc}}}$.
We may take $\C_{\mathrm{loc}}$ as large as needed for the fixed
model, $E$ and the displayed exponents. The scales satisfy
\begin{align}
  1&\ll\mcut\ll\rmk\ll\rmk(1+\mcut^{3/2})
      \ll\log N\le\Rloc\ll\Rloc^3\ll\mcut^{240}, \notag\\*
  N^{-100A_{\mathrm{err}}}&\ll N^{-11b}\ll N^{-7b}\ll N^{-6b}
       \ll N^{-3b}\ll N^{-2b}\ll N^{-b}, \notag\\*
  N^{-b}&\ll\Delta_{10\Rloc}\ll\eta_{10\Rloc}, \notag\\*
  N^{-b}&\ll N^{-b/2}\ll e^{-(\log N)^{3/4}}\ll e^{-\C_E\rmk}. \label{s4:scales}
\end{align}
Since $\mcut\asymp(\log N)^{1/8}$, the loss in the distance exponent satisfies
\begin{align*}
 \rmk(1+\mcut^{3/2})&=O((\log N)^{1/2+3/16})=o(\log N),\\*
 \Rloc^3/\mcut^{240}&=O((\log N)^{3J_{\mathrm{loc}}-30})=o(1).
\end{align*}
The energy window has scale $N^{-b}$. For the nested radii,
\[
 \frac{N^{-7b}+N^{-11b}+N^{-1/2}}{N^{-6b}}
 =N^{-b}+N^{-5b}+N^{6b-1/2}=o(1),\qquad
 e^{\C_E\rmk-(\log N)^{3/4}}=o(1).
\]
For the thresholds in \eqref{s2:thresholds},
\[
 \frac{N^{-b}}{\Delta_{10\Rloc}}
 =\exp\{-b\log N+O((\log N)^{J_{\mathrm{loc}}/10})\}\to0,\qquad
 (10\Rloc)^{1/16}=o((10\Rloc)^{1/10}).
\]
For a fixed $0<\delta_{\mathrm{act}}<b/(2\tau)$ we also have
\begin{equation}\label{s4:separation}
 10\Rloc^3\ll N^{\delta_{\mathrm{act}}/2}
 \ll N^{\delta_{\mathrm{act}}}\ll N^{b/(2\tau)}.
\end{equation}
In particular $\gamma(11N^{\delta_{\mathrm{act}}})^{-\tau}/N^{-b/2}
=\gamma 11^{-\tau}N^{b/2-\tau\delta_{\mathrm{act}}}\to\infty$.
Constants may depend on the fixed model, $E$, $b$,
$A_{\mathrm{err}}$, $J_{\mathrm{loc}}$ and, where used,
$\delta_{\mathrm{act}}$.
All bounds are uniform in $N$, the reference phase,
the locations of the cuts and the total length of the interval.

\paragraph{Choice of a common local radius.}
Use the packing \eqref{s3:packing} of Section~\ref{sec:charts} and mark sites with tolerance $4\rho$
at a real reference phase $x_*$. We make the choice of radius
valid also for tolerance $8\rho$. Since
$\log\log N=o(\rmk^{1/8})$ and $-\log\rho=\rmk^{1/8}/2$,
\begin{equation}\label{s4:marks}
       32\rho<\gamma\big(20(\log N)^{3J_{\mathrm{loc}}}\big)^{-\tau}
\end{equation}
for large $N$. Each packing phase occurs at most once in
$10(\log N)^{3J_{\mathrm{loc}}}$ consecutive sites. As in \eqref{s3:differences},
two distinct compatible differences $d,d'$ of modulus at most this length
would give $\gamma|d-d'|^{-\tau}\le\|(d-d')\alpha\|_\T\le32\rho$,
contradicting \eqref{s4:marks}.
The list of possible distances, over all reference phases,
therefore has at most $\C_E$ members.

Choose an integer $\Rloc$ in the prescribed range so that
$[\Rloc/100,20\Rloc]$ misses the list. Indeed, take
$M_{\mathrm{list}}=\lceil\C_E\rceil$ with $\C_E$ the bound on
the size of the list. The candidate radii
\begin{equation}\label{s4:radii}
 R_{\mathrm{trial},j}=3000^j\lceil\C_{\mathrm{loc}}\log N\rceil,
 \qquad 0\le j\le M_{\mathrm{list}},
\end{equation}
are admissible for large $N$ since
$R_{\mathrm{trial},M_{\mathrm{list}}}/(\log N)^{J_{\mathrm{loc}}}
 =O_E((\log N)^{1-J_{\mathrm{loc}}})=o(1)$. Since
$R_{\mathrm{trial},j+1}/100=30R_{\mathrm{trial},j}>20R_{\mathrm{trial},j}$,
the exclusion intervals are disjoint. At most $M_{\mathrm{list}}$
of them meet the list.
If $4<J_{\mathrm{loc}}<9$, one may instead start at
$\lceil(\log N)^4\rceil$, obtaining $\Rloc\asymp_E(\log N)^4$
independently of $b$. Connect successive marks at gaps $<\Rloc/100$.
If $s_0<s_1<\cdots$ are consecutive marks in a component and $i$ is the
first index with $s_i-s_0\ge\Rloc/100$, then
\[
 \Rloc/100\le s_i-s_0=(s_i-s_{i-1})+(s_{i-1}-s_0)<2\Rloc/100 ,
\]
contrary to the choice of radius. Thus the components have diameter
$<\Rloc/100$ and are separated by
more than $20\Rloc$. For each component choose one of its marks $s$
as representative. The interval $I_s=[s-\Rloc,s+\Rloc]$
contains all marks of its own component and no others.

The estimates \eqref{charts:one} and \eqref{charts:walk} of Lemmas~\ref{lem:one-step} and~\ref{lem:iteration} apply on
intervals of length $O(\Rloc)$. Indeed, even at the largest radius,
\[
 \frac{\Rloc}{\rmk^{40}}=O((\log N)^{J_{\mathrm{loc}}-20})=o(1),\qquad
 N^{-b}e^{\sqrt{\rmk}}\le e^{-b\log N+(\log N)^{1/4}}=o(1).
\]
Thus real changes of order $N^{-b}$ in phase and energy are admissible.
At distance $\ge\Rloc/50$ from
marks and endpoints the effective distance in \eqref{charts:walk}
is at least $\Rloc/50-\C_E\rmk(1+\mcut^{3/2})\ge\Rloc/100$
by \eqref{s4:scales}. After fixed reductions of the decay rate,
choose $\C_{\mathrm{loc}}$ large enough to absorb the polynomial losses,
\[
 e^{-\cst_E\Rloc}\le N^{-\cst_E\C_{\mathrm{loc}}}
 \le N^{-100A_{\mathrm{err}}}\qquad
 (\cst_E\C_{\mathrm{loc}}\ge100A_{\mathrm{err}}).
\]

\subsection{Boundary signs and retained subspaces}

\paragraph{One-sided test.}
For any endpoint potentials, let $u$ be a unit eigenvector of $H_{x,I_s}^t$
with $|x-x_*|,|w-E|=O_E(N^{-b})$. For
$\Rloc/10\le |j-s|\le9\Rloc/10$ the distance to the endpoints is at least
$\Rloc/10$ and that to the marks is at least
$\min(\Rloc/10-\Rloc/100,20\Rloc-9\Rloc/10)=9\Rloc/100$.
The interior residual vanishes. Lemma~\ref{lem:iteration} (see \eqref{charts:walk})
therefore gives
\[
 |u_j|\le\exp[-\cst_E(9\Rloc/100-\C_E\rmk(1+\mcut^{3/2}))]\le e^{-\cst_E'\Rloc}.
\]
An additional argument is needed near the two endpoints.
It suffices to work in coordinates $0,\ldots,L_{\mathrm{end}}$
directed from the outer endpoint towards the interior, with
$\Rloc/2-1\le L_{\mathrm{end}}\le\Rloc$.
Assume every site of the segment is at distance $>10\rmk$ from
all marks, as on either outer half of $I_s$.

For a tolerance
\begin{equation}\label{s4:tolerance}
    N^{-b/2}\le\sigma_{\mathrm{end}}\le
            \exp\big(-(\log N)^{3/4}\big),
\end{equation}
consider separately for the two outer signs unit vectors $u^\pm$
on the segment with $u^\pm_{-1}=\pm u^\pm_0$ and
\begin{equation}\label{s4:test}
 f^\pm_p=u^\pm_{p+1}+u^\pm_{p-1}+(v_{\mathrm{end}}(p)-E)u^\pm_p,\qquad
 \sum_{p=0}^{L_{\mathrm{end}}-1}|f^\pm_p|^2
          \le\sigma_{\mathrm{end}}^2.
\end{equation}
Here $v_{\mathrm{end}}(p)$ is the potential at the corresponding physical site at
phase $x_*$. No equation is imposed at $L_{\mathrm{end}}$.
For $k=\lfloor L_{\mathrm{end}}/2\rfloor$, all marks lie outside the segment, so
\[
 \min(d_k,d_{k+1})\ge\min(k,L_{\mathrm{end}}-k-1)\ge\Rloc/4-2 .
\]
Since $\rmk(1+\mcut^{3/2})=o(\Rloc)$, \eqref{charts:walk}
of Lemma~\ref{lem:iteration} gives
\[
 \max_{p=k,k+1}|u_p^\pm|\le
 \C_E(e^{\C_E\mcut}\sigma_{\mathrm{end}}+e^{-\cst_E\Rloc}).
\]
For
$W_p=u^+_pu^-_{p+1}-u^+_{p+1}u^-_p$ we have $W_{-1}=2u^+_0u^-_0$.
In the discrete Lagrange identity the diagonal terms cancel, since
\begin{align*}
 W_p-W_{p-1}
 &=u_p^+(u_{p+1}^-+u_{p-1}^-)-(u_{p+1}^++u_{p-1}^+)u_p^-\\*
 &=u_p^+f_p^--f_p^+u_p^- .
\end{align*}
Summation gives
\begin{equation}\label{s4:wronskian}
   W_k-2u^+_0u^-_0
       =\sum_{p=0}^k (u^+_p f^-_p-f^+_p u^-_p).
\end{equation}
By Cauchy--Schwarz the modulus of the sum is at most
$\|u^+\|\|f^-\|+\|f^+\|\|u^-\|\le2\sigma_{\mathrm{end}}$.
For $W_k$ use the two bounds in \eqref{s4:tolerance},
\begin{align}
 e^{2\C_E\mcut}\sigma_{\mathrm{end}}
   &\le \exp\big(2\C_E\mcut-(\log N)^{3/4}\big)=o(1), \notag\\*
 e^{-2\cst_E\Rloc}/\sigma_{\mathrm{end}}
   &\le N^{-2\cst_E\C_{\mathrm{loc}}+b/2}=o(1). \label{s4:errors}
\end{align}
Thus
\[
 |W_k|\le2\max_{\pm,\,p=k,k+1}|u_p^\pm|^2
 \le\C_E(e^{2\C_E\mcut}\sigma_{\mathrm{end}}^2+e^{-2\cst_E\Rloc})
 =o(\sigma_{\mathrm{end}}).
\]
By \eqref{s4:wronskian}, $2|u^+_0u^-_0|\le2\sigma_{\mathrm{end}}+|W_k|$.
Taking the two suprema $M_\pm=\sup|u^\pm_0|$ independently (zero
for an empty family) gives
$\min(M_+,M_-)\le\sqrt{M_+M_-}\le\C_E\sqrt{\sigma_{\mathrm{end}}}$.
For the corresponding sign let $U_p=|u_p|+|u_{p-1}|$.
The recurrence yields $U_{p+1}\le(2+|E|+\|v\|_\infty)U_p+|f_p|$, hence
\[
 U_p\le\C_E^p\,2|u_0|+\sum_{l=0}^{p-1}\C_E^{p-1-l}|f_l|
 \le 2\C_E^p(|u_0|+\|f\|)\quad(\C_E\ge2).
\]
After increasing $\C_E$,
\[
 \|u\|_{[0,2\rmk-1]}\le\C_E^{2\rmk}(|u_0|+\|f\|)
 \le\exp\big((2\rmk+1)\log\C_E-(\log N)^{3/4}/2\big)=o(1).
\]
By \eqref{charts:one} of Lemma~\ref{lem:one-step}, the norm at distance
at least $2\rmk$ from both endpoints is at most
\begin{equation}\label{s4:interior}
  \C_E\sqrt{\Rloc}
     \big(e^{-\cst_E\mcut}+e^{\C_E\mcut}\sigma_{\mathrm{end}}\big)
      =o(1).
\end{equation}
Indeed $\log\Rloc=O(\log\log N)=o(\mcut)$ and
$\C_E\mcut-(\log N)^{3/4}+\tfrac12\log\Rloc\to-\infty$.
Subtracting the two squared norms from $1$ in view of \eqref{s4:interior}
leaves $1-o(1)\ge1/4$ on the last $2\rmk$ sites, so
\begin{equation}\label{s4:inner-end}
   \left(\sum_{p=L_{\mathrm{end}}-2\rmk+1}^{L_{\mathrm{end}}}
                        |u_p|^2\right)^{1/2}\ge\tfrac12 .
\end{equation}
These sites are adjacent to the inner endpoint. Reversing the orientation of
the lattice merely reverses the order of the $v_{\mathrm{end}}(p)$, so the test
selects a sign independently at either end.

\paragraph{Exponential tails.}
Apply the test separately to the two segments
$j(p)=s\pm(\Rloc-p)$, $0\le p\le L_{\mathrm{end}}=\lfloor\Rloc/2\rfloor$.
Their distance to the marks is at least $\Rloc/2-\Rloc/100>10\rmk$.
Denote the resulting pair of signs by $t_s$.
Let $u$ be a unit eigenvector of $H_{x,I_s}^{t_s}$ at a real
phase $x$ and energy $w$ with $|x-x_*|,|w-E|=O_E(N^{-b})$.
On either outer half with nonzero restriction, denote the normalized
restriction by $\widehat u$.
Off the inner endpoint the residual at $(x_*,E)$ is
\begin{equation}\label{s4:transport}
 f_p=\big(w-E+v(x_*+j(p)\alpha)-v(x+j(p)\alpha)\big)\widehat u_p .
\end{equation}
Hence $\|f\|\le |w-E|+\|v'\|_\infty |x-x_*|
=O_E(N^{-b})=o(\sigma_{\mathrm{end}})$ by \eqref{s4:tolerance}, independently of the norm
of the restriction. For the last $2\rmk$ sites on either outer half
$I$, $|j(p)-s|=\Rloc/2+O(\rmk+1)$ belongs to the decay region.
Applying \eqref{s4:inner-end} to $\widehat u$ gives
\[
 \|u\|_I\le2\Big(\sum_{p>L_{\mathrm{end}}-2\rmk}|u_{j(p)}|^2\Big)^{1/2}
 \le\C_E\sqrt{\rmk}\,e^{-\cst_E\Rloc}.
\]
On the intervening sites with $|j-s|\ge\Rloc/3-2$, use
\eqref{charts:walk} of Lemma~\ref{lem:iteration} as above. Summing the two
outer norms and the interior contribution gives, since $\log\Rloc=o(\Rloc)$,
\begin{equation}\label{schur:tail}
   \|\chi_{\{|j-s|\ge\Rloc/3-2\}}u\|
     \le \C_E(2\sqrt{\rmk}+\sqrt{2\Rloc+1})e^{-\cst_E\Rloc}
     \le \C'_E e^{-\cst'_E\Rloc}.
\end{equation}
For the cut $I=\{j:|j-s|\le\Rloc/3\}$ with zero extension,
only the two bonds at its ends contribute, as in \eqref{s2:commutator}.
Thus
\[
 \|\chi_Iu\|^2=1-O_E(e^{-2\cst_E\Rloc}),\qquad
 \frac{\|(H_x-w)\chi_Iu\|}{\|\chi_Iu\|}
 \le\frac{2\|\chi_{\{|j-s|\ge\Rloc/3-2\}}u\|}{\|\chi_Iu\|}
 \le\C_E e^{-\cst_E\Rloc}.
\]

\paragraph{Number of retained levels.}
Enlarge $I_s$ to the first continued fraction denominator length
$q_{\mathrm{ext}}\ge 2\Rloc+1$.
For the preceding denominator $q'$ we have by \eqref{eq:dc} and the convergent bound
$\gamma(q')^{-\tau}\le\|q'\alpha\|_\T<1/q_{\mathrm{ext}}$.
Thus $4N^{-b}q_{\mathrm{ext}}\le4\gamma^{-1}N^{-b}(2\Rloc+1)^\tau=o(1)$.
Decoupling $I_s$ from its extension and changing its signs affect
at most four rows, the endpoints and their exterior neighbors.
Let $H_{\mathrm{ext}}$ be the Dirichlet matrix on the extension.
Interlacing at both spectral endpoints and \eqref{s2:counts} in
Theorem~\ref{thm:vp} with window constant one give
\[
 \operatorname{Tr}\mathbf1_{B_{4N^{-b}}(E)}(H_{x_*,I_s}^{t_s})
 \le 2\cdot4+\operatorname{Tr}\mathbf1_{B_{1/q_{\mathrm{ext}}}(E)}(H_{\mathrm{ext}})
 \le\C_E .
\]
Choose $2\C_E\cst_E<1$. Excluding the $\cst_E N^{-b}$-neighborhoods
of the distances $|\lambda-E|$ of these levels costs at most
$2\C_E\cst_E N^{-b}<|[N^{-b},2N^{-b}]|$.
A remaining $a_{\mathrm{win},s}$ satisfies
\[
 \min_\pm|\lambda-(E\pm a_{\mathrm{win},s})|
 =\big||\lambda-E|-a_{\mathrm{win},s}\big|\ge\cst_E N^{-b}
\]
also for the other levels since $4N^{-b}-a_{\mathrm{win},s}\ge2N^{-b}$.
Retain the spectral space for $B_{a_{\mathrm{win},s}}(E)$ of dimension $k_s$
and call $s$ active if $k_s>0$.

For each fixed $0<\delta_{\mathrm{act}}<b/(2\tau)$, every interval
of length $10N^{\delta_{\mathrm{act}}}$ contains only $O_E(1)$
active representatives. Indeed, choose one retained eigenvector
at each active site, cut as in \eqref{schur:tail} and normalize.
Each resulting full-line vector has residual at most $3N^{-b}$
at $E$. Translate it to $\Rloc$ different centers
$k=2\Rloc,\ldots,3\Rloc-1$ in a common interval $[1,6\Rloc]$
with the endpoint signs in \eqref{s2:signs} for the phase root count
of \eqref{vp:root}. The corresponding phase is
$x_*+(s-k)\alpha$. Distinct pairs $(s,k)$ have distinct
integers $s-k$ because the representatives are separated by
more than $20\Rloc$. Hence by \eqref{eq:dc} their phases have separation at least
$\gamma(10N^{\delta_{\mathrm{act}}}+\Rloc)^{-\tau}>N^{-b/2}$ by \eqref{s4:separation}.
The residual $3N^{-b}$ is $o(\Delta_{2\Rloc+1})$ and
$o(\eta_{6\Rloc})$. By \eqref{s2:speed} of Theorem~\ref{thm:vp}, projection and integration of the velocity
as in \eqref{s3:projection}--\eqref{s3:speed} of Section~\ref{sec:charts} move each phase
by at most $12N^{-b}/m_E$. The roots have pairwise distances at least
$N^{-b/2}-24N^{-b}/m_E>0$ for large $N$. Thus \eqref{s2:root-count} gives
\[
 \Rloc\,\#\{s\text{ active in the interval}\}\le\C_E(6\Rloc),
 \qquad \#\{s\text{ active in the interval}\}\le6\C_E .
\]

\subsection{Analytic coordinates and the exact Schur matrix}

\paragraph{A holomorphic basis.}
For $H_s(z)=H_{z,I_s}^{t_s}$ write $R_z(\zeta)=(\zeta-H_s(z))^{-1}$
on the circle $\Gamma_s:\ |\zeta-E|=a_{\mathrm{win},s}$.
For $\lambda\in\sigma(H_s(x_*))$,
$|\zeta-\lambda|\ge\big||\lambda-E|-a_{\mathrm{win},s}\big|\ge\cst_E N^{-b}$.
Writing $D_s(z)=H_s(z)-H_s(x_*)$, we obtain on $\Gamma_s$
\[
 \|R_{x_*}(\zeta)\|=\max_\lambda|\zeta-\lambda|^{-1}\le\C_E N^b,\qquad
 \|D_s(z)R_{x_*}(\zeta)\|\le\C_E N^b|z-x_*|\le\tfrac12
\]
for $|z-x_*|\le\cst_E N^{-b}$ with sufficiently small $\cst_E$.
Here the bound on $v'$ holds on a fixed smaller strip. Factoring
$\zeta-H_s(z)=(\mathrm{Id}-D_s(z)R_{x_*})(\zeta-H_s(x_*))$ gives
\[
 R_z=R_{x_*}\sum_{j\ge0}(D_s(z)R_{x_*})^j,\qquad
 \|R_z\|\le\C_E N^b\sum_{j\ge0}2^{-j}=2\C_E N^b.
\]
The Riesz projection $\Pi_s(z)=(2\pi\mathrm i)^{-1}\int_{\Gamma_s}R_z(\zeta)\,\dd\zeta$
is holomorphic and transpose symmetric since $R_z^{\mathsf T}=R_z$.
Its rank $\operatorname{Tr}\Pi_s(z)$ is continuous and integer valued,
hence equal to $k_s$. Integrating $R_z-R_{x_*}=R_zD_s(z)R_{x_*}$ gives
\begin{equation}\label{s4:projection}
 \|\Pi_s(z)-\Pi_s(x_*)\|
 \le \C_E a_{\mathrm{win},s} N^{2b}\|H_s(z)-H_s(x_*)\|
 \le \C_E N^b|z-x_*|.
\end{equation}
For each active $s$, choose a real orthonormal basis matrix $Q_s$
for $\operatorname{Ran}\Pi_s(x_*)$. The matrices
\begin{equation}\label{s4:basis}
  \widehat Q_s(z)=\Pi_s(z)Q_s,\qquad
  U_s(z)=\widehat Q_s(z)(\widehat Q_s(z)^{\mathsf T}\widehat Q_s(z))^{-1/2}
\end{equation}
are holomorphic and uniformly bounded. Indeed reducing $\cst_E$ in
\eqref{s4:projection} gives $\|\Delta Q_s\|\le1/8$ for $\Delta Q_s=\widehat Q_s-Q_s$.
For $\mathcal B_s=\widehat Q_s^{\mathsf T}\widehat Q_s$,
\begin{align*}
 \|\mathcal B_s-\mathrm{Id}\|&=\|(\Delta Q_s)^{\mathsf T}Q_s+Q_s^{\mathsf T}\Delta Q_s+(\Delta Q_s)^{\mathsf T}\Delta Q_s\|
 \le2/8+1/64<1/2,\\*
 \mathcal B_s^{-1/2}&=\sum_{n\ge0}\binom{-1/2}{n}(\mathcal B_s-\mathrm{Id})^n,\qquad
 \|\mathcal B_s^{-1/2}\|\le\sum_{n\ge0}2^{-n}=2 .
\end{align*}
Here $\left|\binom{-1/2}{n}\right|=4^{-n}\binom{2n}{n}\le1$.
The series is transpose symmetric. Thus
$U_s^{\mathsf T}U_s=\mathcal B_s^{-1/2}\mathcal B_s\mathcal B_s^{-1/2}=\mathrm{Id}$,
so the columns span the $k_s$-dimensional range of $\Pi_s$.
Since $H_s$ preserves this range,
\[
 G_s=U_s^{\mathsf T}H_sU_s=G_s^{\mathsf T},\qquad
 H_sU_s=U_sU_s^{\mathsf T}H_sU_s=U_sG_s .
\]
For real $z$ all these matrices are real. Using
$(H_s-E)R_z(\zeta)=(\zeta-E)R_z(\zeta)-\mathrm{Id}$ yields
\[
 \|(H_s-E)\Pi_s\|
 \le\frac{2\pi a_{\mathrm{win},s}}{2\pi}\,a_{\mathrm{win},s}
           \sup_{\Gamma_s}\|R_z\|\le\C_E N^{-b}.
\]
Thus $G_s-E\,\mathrm{Id}=U_s^{\mathsf T}(H_s-E)\Pi_s U_s$.
On the half disk Cauchy's estimate gives
$\|G_s'\|\le\C_E N^{-b}/(\cst_E N^{-b}/2)=O_E(1)$, whence
\begin{align}
   \|G_s(z)-E\,\mathrm{Id}\|&\le\C_E N^{-b}, \notag\\*
   \|G_s(z)-G_s(x_*)\|&\le\C_E |z-x_*|
        \qquad (|z-x_*|\le \cst_E N^{-b}/2). \label{s4:variation}
\end{align}

\paragraph{Compression of the phase derivative.}
Differentiating $\Pi_s^2=\Pi_s$ and multiplying by $\Pi_s$ on both sides
gives $2\Pi_s\Pi_s'\Pi_s=\Pi_s\Pi_s'\Pi_s$, hence $\Pi_s\Pi_s'\Pi_s=0$.
At $x_*$ it follows that
\[
 Q_s^{\mathsf T}\Pi_s'Q_s=0,\qquad
 \mathcal B_s'=2Q_s^{\mathsf T}\Pi_s'Q_s=0,\qquad (\mathcal B_s^{-1/2})'=-\mathcal B_s'/2=0 .
\]
Thus \eqref{s4:basis} gives $U_s'=\Pi_s'Q_s$ and $U_s^{\mathsf T}U_s'=0$
at $x_*$. By $H_sU_s=U_sG_s$,
\[
 G_s'=U_s'{}^{\mathsf T}U_sG_s+U_s^{\mathsf T}H_s'U_s
           +G_s U_s^{\mathsf T}U_s'=U_s^{\mathsf T}H_s'U_s .
\]
On the half disk, \eqref{s4:variation} and Cauchy's estimate give
$\|G_s''\|\le2\C_E N^{-b}/(\cst_E N^{-b}/2)^2\le\C'_E N^b$.
For $|h|\le N^{-3b}$ the segment stays in the half disk since
$N^{-3b}/N^{-b}=N^{-2b}\to0$. Taylor's remainder has norm at most
$|h|^2\int_0^1(1-t)\|G_s''(x_*+th)\|\,\dd t\le\C_E N^b|h|^2$. Hence
\begin{equation}\label{schur:velocity}
 G_s(x_*+h)=G_s(x_*)+hV_s+O_E(N^b |h|^2),\qquad
 V_s=U_s(x_*)^{\mathsf T}H_s'(x_*)U_s(x_*)
\end{equation}
and $\|G_s'(x_*+h)-V_s\|\le|h|\sup_{0\le t\le1}\|G_s''(x_*+th)\|
\le \C_E N^b|h|$.
For a real unit vector $a$ expand $u=U_s(x_*)a=\sum_{i=1}^{k_s}b_i\psi_i$
in orthonormal retained eigenvectors. With $\chi$ the cut to $|j-s|\le\Rloc/3$,
Cauchy--Schwarz and \eqref{schur:tail} give
\[
 \|(1-\chi)u\|\le\Big(\sum_i|b_i|^2\Big)^{1/2}
       \Big(\sum_i\|(1-\chi)\psi_i\|^2\Big)^{1/2}
 \le\C_E\sqrt{k_s}\,e^{-\cst_E\Rloc}.
\]
For $w=\chi u/\|\chi u\|$,
\begin{align*}
 \|(H_{x_*}-E)w\|
 &\le\frac{a_{\mathrm{win},s}+\C_E e^{-\cst_E\Rloc}}{\sqrt{1-O_E(e^{-2\cst_E\Rloc})}}
 \le2N^{-b}+\C'_E e^{-\cst_E\Rloc}=o(\Delta_{2\Rloc+1}),\\*
 |a^{\mathsf T}V_sa-\langle w,V'_{x_*}w\rangle|
 &\le4\|v'\|_\infty\|(1-\chi)u\|=o(1).
\end{align*}
By \eqref{s2:speed} in Theorem~\ref{thm:vp}, $|a^{\mathsf T}V_sa|\ge m_E/2$.
For orthonormal extreme eigenvectors $a_-,a_+$, the unit vectors
$a=a_-\cos t+a_+\sin t$ give
\[
 a^{\mathsf T}V_sa=\lambda_{\min}(V_s)\cos^2t+\lambda_{\max}(V_s)\sin^2t.
\]
Thus the whole interval of Rayleigh quotients lies on one side of zero
at distance at least $m_E/2$, also when $k_s=1$.
Since $2N^{-b}<\eta_{2\Rloc+1}$, \eqref{vp:diameter} gives
$\lambda_{\max}(V_s)-\lambda_{\min}(V_s)\le\omega_{2\Rloc+1}=o(1)$.

At the reference phase the slope of each retained eigenvalue
is the quadratic form of the matrix in \eqref{schur:velocity}
on the corresponding unit eigenvector of $G_s(x_*)$.
To move any ordered level at distance $d\le2N^{-b}$ from $E$,
follow the physical Jacobi matrix for real $|h|\le4d/m_E$.
Even for a level outside the retained space, cutting its eigenvector
using \eqref{schur:tail} gives initial speed at least $m_E/2$ in modulus by \eqref{s2:speed} of Theorem~\ref{thm:vp}.
Write $\mu(h)$ for the level and $u_h$ for a normalized eigenvector at $x_*+h$.
As in \eqref{s3:projection}, min--max gives
\[
 \|(H_s(x_*)-E)u_h\|
 \le|\mu(h)-E|+\|v'\|_\infty|h|
 \le d+2\|v'\|_\infty|h|\le\C_E N^{-b}.
\]
Hence the distance of $u_h$ from the original $\eta_{2\Rloc+1}$ window
is at most $\C_E N^{-b}/\eta_{2\Rloc+1}=o(1)$. For
$\sigma=\operatorname{sgn}\mu'(0)$ the compression bound \eqref{vp:diameter}
in the proof of Theorem~\ref{thm:vp} and Hellmann--Feynman give, as in \eqref{s2:slope},
\[
 \sigma\mu'(h)\ge m_E/2-\omega_{2\Rloc+1}
 -\C_E N^{-b}/\eta_{2\Rloc+1}-\|v''\|_\infty|h|\ge m_E/3.
\]
For $d>0$, $\pm(\mu(\pm\sigma\,4d/m_E)-E)\ge-d+4d/3>0$.
Simplicity and strict monotonicity give one crossing within $4d/m_E$,
including the initial root if $d=0$.
The crossing lies within the real range of \eqref{schur:tail}.

\paragraph{Cutting the complex basis.}
For real $|z-x_*|\le N^{-2b}$ the enclosed levels lie within
$4N^{-b}$ of $E$. Thus by \eqref{schur:tail} the restriction of $U_s$
to $|j-s|\ge\Rloc/3-2$ has norm $\le\C_E\sqrt{k_s}\,e^{-\cst_E\Rloc}$.
Let $h_{\mathrm{int}}=\lceil\C_{E,b}\Rloc/\log N\rceil$.
Cauchy's estimate on $|z-x_*|=\cst_E N^{-b}$ bounds the $j$th
Taylor coefficient of the restricted matrix by $\C_E(\cst_E N^{-b})^{-j}$.
With $r=N^{-2b}$ and $\theta=r/(\cst_E N^{-b})\le N^{-b/2}$,
the error on the disk of radius $r$ is at most
\[
 \C_E\sum_{j>h_{\mathrm{int}}}\theta^j
 =\C_E\frac{\theta^{h_{\mathrm{int}}+1}}{1-\theta}
 \le2\C_E e^{-(b/2)h_{\mathrm{int}}\log N}\le e^{-\cst_E\Rloc}
\]
on choosing $\C_{E,b}$ sufficiently large.
For $t_j=x_*-r+2rj/h_{\mathrm{int}}$, $0\le j\le h_{\mathrm{int}}$,
the Lagrange basis on the disk satisfies
\[
 \prod_{i\ne j}\frac{|z-t_i|}{|t_j-t_i|}
 \le\prod_{i\ne j}\frac{2r}{(2r/h_{\mathrm{int}})|j-i|}
 =\frac{h_{\mathrm{int}}^{\,h_{\mathrm{int}}}}{j!(h_{\mathrm{int}}-j)!}.
\]
Thus interpolating the Taylor polynomial costs at most
\begin{equation}\label{s4:interpolation}
  \sum_{j=0}^{h_{\mathrm{int}}}
  \frac{h_{\mathrm{int}}^{\,h_{\mathrm{int}}}}
       {j!(h_{\mathrm{int}}-j)!}
     =\frac{(2h_{\mathrm{int}})^{h_{\mathrm{int}}}}{h_{\mathrm{int}}!}
     \le(2e)^{h_{\mathrm{int}}}=e^{o(\Rloc)}
\end{equation}
in passing from the diameter to the disk, since
$h_{\mathrm{int}}/\Rloc\le\C_{E,b}/\log N+1/\Rloc\to0$.
Adding back the remainder, the restricted norm is bounded by
$e^{-\cst_E\Rloc}+(2e)^{h_{\mathrm{int}}}\C_E e^{-\cst_E\Rloc}
\le e^{-\cst_E\Rloc/2}$ after fixing the smaller of the two rates.

For $|z-x_*|\le N^{-3b}$ let $\widetilde U_s$ be $U_s$ cut to
$|j-s|\le\Rloc/3$ and extended by zero. Put
\begin{equation}\label{s4:frame}
 \mathcal E_s=\widetilde U_s^{\mathsf T}\widetilde U_s-\mathrm{Id},\qquad
 \mathcal N_s=(\mathrm{Id}+\mathcal E_s)^{-1/2},\qquad \Psi_s=\widetilde U_s\mathcal N_s.
\end{equation}
Write $U_{s,\mathrm{out}}$ for the discarded rows.
Since $U_s^{\mathsf T}U_s=\mathrm{Id}$,
\begin{align*}
 \mathcal E_s&=-U_{s,\mathrm{out}}^{\mathsf T}U_{s,\mathrm{out}},
 &\|\mathcal E_s\|&\le\|U_{s,\mathrm{out}}\|^2\le\C_E e^{-2\cst_E\Rloc},\\*
 \Psi_s^{\mathsf T}\Psi_s&=\mathcal N_s(\mathrm{Id}+\mathcal E_s)\mathcal N_s=\mathrm{Id},
 &\|\mathcal N_s-\mathrm{Id}\|&\le\sum_{n\ge1}\|\mathcal E_s\|^n\le2\|\mathcal E_s\|.
\end{align*}
By $H_sU_s=U_sG_s$, the first term on the right in
\[
 H_z\Psi_s-\Psi_sG_s=(H_z\widetilde U_s-\widetilde U_sG_s)\mathcal N_s+\widetilde U_s[G_s,\mathcal N_s]
\]
involves only the two cut bonds by \eqref{s2:commutator}. More precisely,
\begin{align*}
 \|H_z\widetilde U_s-\widetilde U_sG_s\|
 &\le2\|\chi_{\{|j-s|\ge\Rloc/3-2\}}U_s\|\le\C_E e^{-\cst_E\Rloc},\\*
 \|[G_s,\mathcal N_s]\|
 &=\|[G_s,\mathcal N_s-\mathrm{Id}]\|
 \le2\|G_s\|\|\mathcal N_s-\mathrm{Id}\|\le\C_E e^{-2\cst_E\Rloc}.
\end{align*}
It follows that
\begin{equation}\label{schur:local}
 \|H_z\Psi_s-\Psi_s G_s\|\le\C_E e^{-\cst_E\Rloc},\qquad
 \|\Psi_s(z)-\Psi_s(x_*)\|\le\C_E N^b|z-x_*|.
\end{equation}
To bound the variation of $\Psi_s$, apply Cauchy's estimate to
$U_s$ from \eqref{s4:basis} on the disk of radius $\cst_E N^{-b}$ before cutting.
Since restriction to the fixed set of rows is contractive,
$\|\widetilde U_s\|\le\C_E$ and $\|\widetilde U_s'\|\le\C_E N^b$, whence
$\|\mathcal E_s'\|\le2\|\widetilde U_s\|\|\widetilde U_s'\|$. For $n\ge1$ we have
\begin{equation}\label{s4:power}
 (\mathcal E_s^n)'=\sum_{j=0}^{n-1}\mathcal E_s^j\mathcal E_s'\mathcal E_s^{n-1-j},
 \qquad \|(\mathcal E_s^n)'\|\le n\,2^{1-n}\|\mathcal E_s'\|
\end{equation}
since $\|\mathcal E_s\|\le1/2$. Termwise differentiation of the binomial
series using \eqref{s4:power} gives
\begin{align*}
 \|\mathcal N_s'\|&\le\|\mathcal E_s'\|\sum_{n\ge1}
        \left|\binom{-1/2}{n}\right|n\,2^{1-n}
       \le4\|\mathcal E_s'\|,\\
 \|\Psi_s'\|&\le\|\widetilde U_s'\|\|\mathcal N_s\|+\|\widetilde U_s\|\|\mathcal N_s'\|\le\C_E N^b.
\end{align*}
Integrating $\Psi_s'$ along $[x_*,z]$ gives the second bound in
\eqref{schur:local}.

\paragraph{Gap of the complementary compression.}
Let $D$ be an integer interval of length at least $10\Rloc$
with endpoints farther than $4\Rloc$ from every mark.
At each end choose an outer sign by the one-sided test \eqref{s4:test} on a
segment extending $\Rloc$ sites into $D$, independently of
the opposite endpoint. Denote the resulting physical matrix
by $H_D(z)=H_{z,D}^t$. Combine the columns $\Psi_s$ from \eqref{s4:frame} with
active $s\in D$ into $\Psi$ and let
\begin{equation}\label{s4:blocks}
  G=\bigoplus_{s\in D,\ k_s>0}G_s,\qquad
  P=\Psi\Psi^{\mathsf T},\qquad P^\perp=\mathrm{Id}-P.
\end{equation}
The supports for distinct representatives are disjoint even after a
one-site enlargement. Thus $\Psi^{\mathsf T}\Psi=\mathrm{Id}$ and, for $a=(a_s)$,
\[
 \|(H_D\Psi-\Psi G)a\|^2=\sum_s\|(H_D\Psi_s-\Psi_s G_s)a_s\|^2
 \le\C_E e^{-2\cst_E\Rloc}\sum_s\|a_s\|^2
\]
by \eqref{schur:local}. Likewise
\[
 \|(\Psi(z)-\Psi(x_*))a\|^2=\sum_s\|(\Psi_s(z)-\Psi_s(x_*))a_s\|^2
 \le\C_E N^{2b}|z-x_*|^2\|a\|^2 .
\]
For an empty family take $P=0$ and the empty determinant equal to one.

At $x_*$ the compression of $H_D$ to $\operatorname{Ran}P^\perp$
has spectrum at distance at least $N^{-3b}$ from $E$.
To prove the assertion, evaluate all matrices at $x_*$
and suppose the compression has a unit eigenvector $u$ with
eigenvalue $\lambda$ at distance less than $N^{-3b}$ from $E$.
For $f=(H_D-E)u$, $P^\perp f=(\lambda-E)u$ and $\Psi^{\mathsf T}u=0$ give
\[
 Pf=\Psi\Psi^{\mathsf T}H_Du=\Psi(H_D\Psi-\Psi G)^{\mathsf T}u .
\]
At $x_*$ the columns of $\Psi$ are real orthonormal. By \eqref{schur:local},
\begin{equation}\label{s4:residual}
  \|P^\perp f\|<N^{-3b},\qquad
  \|P f\|\le\|(H_D\Psi-\Psi G)^{\mathsf T}u\|
                 \le\C_E e^{-\cst_E\Rloc},
  \qquad \|f\|\le2N^{-3b}.
\end{equation}
At either end, if the norm of the restriction of $u$ to
the testing segment is at least $N^{-b}$, the normalized
restriction has residual at most $2N^{-2b}\le\sigma_{\mathrm{end}}$
off the inner endpoint. The one-sided test then gives norm $o(1)$
on the first $2\rmk$ sites from the outer end. If the restriction
has smaller norm, the bound $N^{-b}$ suffices.

Let $J_{\mathrm{reg}}$ consist of the sites at distance at least $2\rmk$
from both endpoints and greater than $10\rmk$ from every mark.
At each $j\in J_{\mathrm{reg}}$ apply Lemma~\ref{lem:one-step} in the form \eqref{charts:one} on $[j-2\rmk,j+2\rmk]$,
using the residual only on $[j-\ell_j,j+\ell_j]$.
For $g=u,f$ use $\ell_j\le\rmk$ to sum with multiplicity
\[
 \sum_{j\in J_{\mathrm{reg}}}\|g\|_{[j-\ell_j,j+\ell_j]}^2
 =\sum_{k\in D}|g_k|^2
   \#\{j\in J_{\mathrm{reg}}:|k-j|\le\ell_j\}
 \le(2\rmk+1)\|g\|^2 .
\]
Since $\rmk e^{2\C_E\mcut}N^{-6b}=N^{-6b+o(1)}$ and
$\log\rmk=o(\mcut)$, squaring and summing gives
\begin{equation}\label{s4:regular}
 \|\chi_{J_{\mathrm{reg}}} u\|^2\le
  \C_E\rmk\big(e^{-2\cst_E\mcut}
    +e^{2\C_E\mcut}\|f\|^2\big)=o(1).
\end{equation}
For all representatives $s$ in $D$, including inactive ones, denote
\begin{equation}\label{s4:norms}
  \mu_s=\|u\|_{[s-\Rloc/4,s+\Rloc/4]},\qquad
  \mu_s^+=\|u\|_{[s-2\Rloc,s+2\Rloc]},\qquad
  \varphi_s=\|f\|_{[s-2\Rloc,s+2\Rloc]} .
\end{equation}
The neighborhoods of radius $10\rmk$ of the marks in $D$
lie in the intervals defining $\mu_s$, since
$\Rloc/100+10\rmk<\Rloc/4$. The larger intervals lie in $D$
and are mutually disjoint. Hence by \eqref{s4:residual} and \eqref{s4:regular}
\begin{equation}\label{s4:mass}
 \sum_s\mu_s^2\ge 1-o(1),\qquad
 \sum_s(\mu_s^+)^2\le1,\qquad
 \sum_s\varphi_s^2\le4N^{-6b}.
\end{equation}
It follows that
\begin{align*}
 \sum_{\mu_s^+>3\mu_s}\mu_s^2
 &\le \tfrac19\sum_s(\mu_s^+)^2\le\tfrac19,\\
 \sum_{\varphi_s>6N^{-3b}\mu_s}\mu_s^2
 &\le \tfrac1{36}N^{6b}\sum_s\varphi_s^2\le\tfrac19.
\end{align*}
By \eqref{s4:mass} the remaining representatives carry squared mass at least $7/9-o(1)$.
Choose one with $\mu_s>0$, so that
$\mu_s^+\le3\mu_s$ and $\varphi_s\le6N^{-3b}\mu_s$.

Cut $u$ to $|j-s|\le\Rloc/3$ and normalize the restriction
to obtain a unit vector $u_{\mathrm{cut}}$ in $I_s$.
The cut norm before normalization is at least $\mu_s$ by \eqref{s4:norms}.
Each of the four sites at the cut bonds is at distance at least
$\Rloc/3-1-\Rloc/100>\Rloc/50$ from the marks and the ends of
$[s-2\Rloc,s+2\Rloc]$. Thus \eqref{charts:walk} of Lemma~\ref{lem:iteration}
bounds each amplitude by
$\C_E(e^{\C_E\mcut}\varphi_s+e^{-\cst_E\Rloc}\mu_s^+)$.
The residual of $u_{\mathrm{cut}}$ for $H_s(x_*)-E$ is thus, by \eqref{s3:cut}, at most
\begin{equation}\label{s4:cut}
 \C_E\frac{e^{\C_E\mcut}\varphi_s+
             e^{-\cst_E\Rloc}\mu_s^+}{\mu_s}
       =O_E(e^{\C_E\mcut}N^{-3b}+e^{-\cst_E\Rloc})
       =o(N^{-b}).
\end{equation}
Indeed, after division by $N^{-b}$, the two terms are bounded by
\[
 e^{\C_E\mcut-2b\log N}+N^{b-100A_{\mathrm{err}}}=o(1).
\]
Yet $u_{\mathrm{cut}}$ is orthogonal to the retained space.
Indeed, if $s$ is active and $\chi$ denotes the cut, then by \eqref{s4:frame}
$\Psi_s=\chi U_s \mathcal N_s$ with $\mathcal N_s$ invertible. Thus
\[
 0=\Psi_s^{\mathsf T}u=\mathcal N_s^{\mathsf T}U_s^{\mathsf T}\chi u
 \quad\Longrightarrow\quad U_s^{\mathsf T}u_{\mathrm{cut}}=0.
\]
For inactive $s$ the retained space is zero. In both cases, in an
orthonormal eigenbasis $\psi_i$ of $H_s(x_*)$ the spectral theorem gives
\[
 \|(H_s(x_*)-E)u_{\mathrm{cut}}\|^2
 =\sum_{|\lambda_i-E|>a_{\mathrm{win},s}}
       |\lambda_i-E|^2|\langle\psi_i,u_{\mathrm{cut}}\rangle|^2
 \ge a_{\mathrm{win},s}^2\ge N^{-2b},
\]
contrary to \eqref{s4:cut}.

\paragraph{Exact analytic reduction.}
For complex $|z-x_*|,|w-E|\le N^{-6b}$ define
\begin{equation}\label{s4:complement}
   B_D(z,w)=P^\perp(H_D(z)-w)P^\perp+P,
\end{equation}
where the projections in \eqref{s4:blocks} depend on $z$ and need not be Hermitian.
At $z=x_*$ the splitting into the ranges of $P,P^\perp$ is orthogonal.
For $u\in\Cplx^D$ the complementary gap gives
\[
 \|B_D(x_*,E)u\|^2=\|Pu\|^2+\|P^\perp(H_D(x_*)-E)P^\perp u\|^2
 \ge \|Pu\|^2+N^{-6b}\|P^\perp u\|^2\ge N^{-6b}\|u\|^2 .
\]
Hence $\|B_D(x_*,E)^{-1}\|\le N^{3b}$.
By \eqref{schur:local},
$\|P(z)-P(x_*)\|\le(\|\Psi(z)\|+\|\Psi(x_*)\|)\|\Psi(z)-\Psi(x_*)\|
\le\C_E N^b|z-x_*|$.
Abbreviate $Q=P^\perp(z)$, $A=H_D(z)-w$ and use a subscript $*$ for
evaluation at $(x_*,E)$. Since $P-P_*=-(Q-Q_*)$,
\begin{align*}
 B_D-B_{D,*}
 &=(Q-Q_*)AQ+Q_*(A-A_*)Q+Q_*A_*(Q-Q_*)+P-P_*,\\*
 \|A-A_*\|&\le\C_E|z-x_*|+|w-E| .
\end{align*}
All undifferenced factors are uniformly bounded, giving
\begin{equation}\label{s4:perturbation}
  \|B_D(z,w)-B_D(x_*,E)\|
      \le\C_E(N^b|z-x_*|+|w-E|)=O_E(N^{-5b}).
\end{equation}
By \eqref{s4:perturbation},
$\|B_{D,*}^{-1}(B_D-B_{D,*})\|\le\C_E N^{3b-5b}<1/2$.
The Neumann series for the inverse of
$B_{D,*}(\mathrm{Id}+B_{D,*}^{-1}(B_D-B_{D,*}))$ gives
\begin{equation}\label{s4:inverse}
 \|B_D(z,w)^{-1}\|\le\frac{N^{3b}}{1-\C_E N^{3b-5b}}\le2N^{3b}
\end{equation}
throughout the polydisk. The map $(a,u_\perp)\mapsto\Psi a+u_\perp$
from $\Cplx^{\sum k_s}\oplus\operatorname{Ran}Q$ to $\Cplx^D$ has inverse
$u\mapsto(\Psi^{\mathsf T}u,Qu)$, since $\Psi^{\mathsf T}\Psi=\mathrm{Id}$.
Let $B_\perp=B_D|_{\operatorname{Ran}Q}$ and $Y=QH_D\Psi$.
In these coordinates the equation $(H_D-w)u=0$ reads
\[
 \begin{pmatrix}\Psi^{\mathsf T}(H_D-w)\Psi &Y^{\mathsf T}|_{\operatorname{Ran}Q}\\
 Y&B_\perp\end{pmatrix}\binom{a}{u_\perp}=0,\qquad
 u_\perp=-B_\perp^{-1}Ya=-B_D^{-1}P^\perp H_D\Psi a .
\]
Substitution in the first row yields the Schur complement
\begin{equation}\label{s4:schur}
 S_D(z,w)=\Psi^{\mathsf T}(H_D(z)-w)\Psi-
       \Psi^{\mathsf T} H_D(z)P^\perp B_D(z,w)^{-1}
                       P^\perp H_D(z)\Psi .
\end{equation}
The block determinant identity and \eqref{schur:local} give
\begin{equation}\label{schur:exact}
 \det(H_D(z)-w)=\det B_D(z,w)\det S_D(z,w),\qquad
 S_D(z,w)=G(z)-w\,\mathrm{Id}+O_E(e^{-\cst_E\Rloc}).
\end{equation}
Indeed $B_D$ has blocks $\mathrm{Id},B_\perp$ on the diagonal and
zero off it. In the same coordinates, block elimination gives
\[
 \begin{pmatrix}\mathrm{Id}&-Y^{\mathsf T}B_\perp^{-1}\\0&\mathrm{Id}\end{pmatrix}
 \begin{pmatrix}\Psi^{\mathsf T}(H_D-w)\Psi&Y^{\mathsf T}\\Y&B_\perp\end{pmatrix}
 =\begin{pmatrix}S_D&0\\Y&B_\perp\end{pmatrix}.
\]
Here $Y^{\mathsf T}$ acts on $\operatorname{Ran}Q$ and the left multiplier
has determinant one. Since $Y=P^\perp(H_D\Psi-\Psi G)$, by \eqref{s4:inverse}
\[
 \|S_D-(G-w\,\mathrm{Id})\|
 \le\|\Psi\|\,\|H_D\Psi-\Psi G\|+2N^{3b}\|P^\perp H_D\Psi\|^2
 \le\C_E e^{-\cst_E\Rloc}
\]
since $N^{3b}e^{-\cst_E\Rloc}\le N^{3b-100A_{\mathrm{err}}}$.
At a zero of $\det S_D$ a vector $a$ with $S_D a=0$
lifts to
\begin{equation}\label{s4:lift}
     u=\Psi a-B_D^{-1}P^\perp H_D\Psi a,\qquad
     (H_D-w)u=0,\qquad \Psi^{\mathsf T}u=a .
\end{equation}
Conversely every eigenvector satisfies \eqref{s4:lift}
by solving its complementary equation. The determinant identity \eqref{schur:exact}
preserves algebraic multiplicities in the energy variable because
$\det B_D$ has no zero in the polydisk.

\subsection{Spatial decay and comparison of intervals}

\begin{lemma}[Exponential decay of the complementary resolvent]\label{lem:resolvent}
The complementary resolvent satisfies the entrywise bound
\begin{equation}\label{schur:rate}
  |(B_D(z,w)^{-1})_{ij}|\le e^{-\cst_E |i-j|}
   \qquad \bigl(|i-j|\ge\C_E\Rloc\bigr)
\end{equation}
on the entire polydisk of \eqref{schur:exact}.
\end{lemma}

\begin{proof}
Fix $i<j$ and define
\begin{equation}\label{s4:envelope}
  u=B_D(z,w)^{-1}\delta_j,\qquad
  M_{\mathrm{left}}(l)=\max\{|u_k|:k\in D,\ k\le l\}.
\end{equation}
Consider a subinterval $[a_-,a_+]\subset[i,j-1]$ of length
$L_{\mathrm{free}}\ge\C_E\Rloc$ at distance at least $\Rloc$
from the marks and the endpoints of $D$.
On its interior all supports of $P$ lie more than one site away, so
\eqref{s4:complement} gives $((H_z-w)u)_k=0$. Hence
\[
 |((H_{x_*}-E)u)_k|
 =|w-E+v(x_*+k\alpha)-v(z+k\alpha)|\,|u_k|
 \le\C_E N^{-6b}|u_k| .
\]
At distance $\ge2\rmk$ from both ends, apply \eqref{charts:one} of
Lemma~\ref{lem:one-step} at $(x_*,E)$ on $[k-2\rmk,k+2\rmk]$.
The coefficient of the local maximum in \eqref{charts:one} is
\[
 e^{-\cst_E\mcut}+\C_E e^{\C_E\mcut-6b\log N}
 \le e^{-\cst_E\mcut/2},\qquad \mcut=o(\log N).
\]
Thus a maximizing step from a nonzero amplitude increases it by
at least $e^{\cst_E\mcut/2}$. Take short steps at good bonds for \eqref{vp:cut}
at the fixed real pair.
There are at most $\C_E\mcut^{3/2}$ exceptions per $\Rloc^3$ bonds
since $\Rloc^3\le\mcut^{240}$ by \eqref{s4:scales}.

Starting from either middle site, the strict increase prevents
repeated visits until the path reaches an end neighborhood.
Partitioning the interval into pieces of length at most $\Rloc^3$
bounds the number $n_{\mathrm{lg}}$ of long steps by
$\C_E\mcut^{3/2}\lceil L_{\mathrm{free}}/\Rloc^3\rceil$, so
\[
 \frac{\rmk n_{\mathrm{lg}}}{L_{\mathrm{free}}}
 \le\C_E\rmk\mcut^{3/2}(L_{\mathrm{free}}^{-1}+\Rloc^{-3})
 \le\C'_E(\log N)^{11/16}/\Rloc=o(1).
\]
As in \eqref{s3:steps} in the proof of Lemma~\ref{lem:iteration},
\[
 2\mcut n_{\mathrm{sh}}\ge L_{\mathrm{free}}/2-2-2\rmk-\rmk n_{\mathrm{lg}}
 \ge L_{\mathrm{free}}/3.
\]
The growth factor on each path is at least
$e^{\cst_E\mcut n_{\mathrm{sh}}/2}\ge e^{\cst_E L_{\mathrm{free}}/12}$.
Thus at a middle bond $t,t+1$, reducing the rate to cover both sites,
\begin{equation}\label{s4:middle}
       |u_t|+|u_{t+1}|\le e^{-\cst_E L_{\mathrm{free}}}M_{\mathrm{left}}(a_+),
\end{equation}
also when one or both starting amplitudes vanish.
Let $\chi$ project onto sites $\le t$. Each column of $\Psi$ is
supported entirely on one side of the cut, so $[P,\chi]=0$.
Moreover, $P$ vanishes on the two coordinate vectors at $t,t+1$.
Thus by \eqref{s4:complement}
\begin{equation}\label{s4:commutator}
 [B_D,\chi]=P^\perp[H_D,\chi]P^\perp=[H_D,\chi],\qquad
 \|[B_D,\chi]u\|\le |u_t|+|u_{t+1}|.
\end{equation}
Since $\chi\delta_j=0$ we obtain from \eqref{s4:commutator}, \eqref{s4:middle} and \eqref{s4:inverse}
\begin{align}
    B_D\chi u&=[B_D,\chi]u, \notag\\*
    M_{\mathrm{left}}(a_-)&\le\|\chi u\|\le
    2N^{3b} e^{-\cst_E L_{\mathrm{free}}}M_{\mathrm{left}}(a_+)
        \le e^{-\cst_E L_{\mathrm{free}}/2}M_{\mathrm{left}}(a_+). \label{s4:contraction}
\end{align}
For the last inequality we choose the threshold $\C_E\Rloc$ for
$L_{\mathrm{free}}$ so that $2N^{3b}\le e^{\cst_E L_{\mathrm{free}}/2}$,
possible since $\Rloc\ge\log N$.

In $[i,j-1]$, remove the $\Rloc$-neighborhoods of marks and
endpoints of $D$, discarding also the remaining components shorter
than the threshold $\C_E\Rloc$. Let $p$ count the marks and endpoints
within distance $\Rloc$ of $[i,j-1]$. By \eqref{s4:marks},
\[
 p\le2+\C_E\left\lceil\frac{|i-j|+2\Rloc}{10\Rloc^3}\right\rceil .
\]
Removing $p$ intervals leaves at most $p+1$ components. The loss is at most
\[
 (2\Rloc+1)p+\C_E\Rloc(p+1)
 \le \C_E'\Rloc(1+|i-j|/\Rloc^3).
\]
For $|i-j|\ge4\C_E'\Rloc$ the fraction lost is at most
$\C_E'\Rloc/|i-j|+\C'_E/\Rloc^2\le1/2$ for large $N$.
For surviving intervals of lengths $L_a$, iterating \eqref{s4:contraction}
from left to right costs a factor
$\prod_a e^{-\cst_E L_a/2}\le e^{-\cst_E |i-j|/4}$ by
monotonicity in \eqref{s4:envelope} across gaps. By \eqref{s4:inverse},
\[
 |u_i|\le e^{-\cst_E|i-j|/4}M_{\mathrm{left}}(j-1)
 \le e^{-\cst_E|i-j|/4+3b\log N+\log2}\le e^{-\cst_E|i-j|/8}
\]
after increasing the distance threshold. Transpose symmetry gives
\eqref{schur:rate} in both directions.
\end{proof}

For distinct active centers $s,s'$ at distance $d\ge2\C_E\Rloc$,
use \eqref{s4:schur} and apply \eqref{schur:rate} of Lemma~\ref{lem:resolvent}
between the supports $J_s,J_{s'}$ of $P^\perp H_D\Psi_s,P^\perp H_D\Psi_{s'}$,
of radii at most $\Rloc/3+1$. The direct term vanishes.
The Hilbert--Schmidt estimate gives
\begin{align*}
 \|(S_D)_{ss'}\|
 &\le\C_E\Big(\sum_{i\in J_s,\,j\in J_{s'}}|(B_D^{-1})_{ij}|^2\Big)^{1/2}\\*
 &\le\C_E\sqrt{|J_s||J_{s'}|}\,e^{-\cst_E(d-2\Rloc/3-2)}
 \le\C'_E e^{-\cst'_E d},
\end{align*}
since $d-2\Rloc/3-2\ge d/2$ and $\log\Rloc=o(d)$.
For $20\Rloc<d<2\C_E\Rloc$, \eqref{schur:exact} gives the same conclusion
since $e^{-\cst_E\Rloc}\le e^{-\cst_E d/(2\C_E)}$.

\paragraph{Physical cuts.}
To obtain intervals containing boundedly many active centers,
connect successive active centers whose gap is at most
$N^{\delta_{\mathrm{act}}/2}$.
A string of $\lfloor\C_E\rfloor+1$ consecutive centers in one
component would have span at most
$\C_E N^{\delta_{\mathrm{act}}/2}<10N^{\delta_{\mathrm{act}}}$,
contradicting the active-site count. Thus every component has at most
$\C_E$ centers. To place a cut in the middle third of a separating gap,
take $10\Rloc^3$ consecutive sites there. By \eqref{s4:separation} and
the mark count from \eqref{s4:marks},
\[
 \tfrac13 N^{\delta_{\mathrm{act}}/2}-2>10\Rloc^3,\qquad
 \#\{\text{sites within }5\Rloc\text{ of a mark}\}
 \le 2\C_E(10\Rloc+1)<10\Rloc^3 ,
\]
since the enlarged interval is covered by two intervals of length $10\Rloc^3$.
Use the one-sided test at a new endpoint and keep the original sign at an
inherited endpoint.

More generally let $D_F\subset D$ be an interval of length at
least $10\Rloc$ with endpoints farther than $4\Rloc$ from every
mark. Suppose $D_F$ contains exactly the active centers of a
nonempty family $F$ of bounded total dimension. Use the same local
boxes, local signs and holomorphic frames $\Psi_s(z)$ of \eqref{s4:frame} constructed
at $x_*$ in both intervals for $s\in F$. At a new endpoint use the
one-sided test. Keep the signs at all inherited endpoints.
For $h_F$ the distance of $F$ to the nearest new endpoint, assume
$h_F\ge\C_E\Rloc$ with a sufficiently large constant.
Cuts in the middle thirds of the separating gaps satisfy the
lower bound on $h_F$ because $N^{\delta_{\mathrm{act}}/2}/\Rloc\to\infty$.
We have
\begin{equation}\label{schur:physical}
       \|(S_D)_{FF}-S_{D_F}\|\le\C_E e^{-\cst_E h_F}.
\end{equation}
When there is no new endpoint the two matrices coincide.
To prove \eqref{schur:physical}, let $J_F$ be the inclusion by
zero extension from $D_F$ into $D$. The resolvent identity yields
\begin{equation}\label{s4:resolvent}
 B_D^{-1}J_F-J_FB_{D_F}^{-1}
     =B_D^{-1}(J_F B_{D_F}-B_DJ_F) B_{D_F}^{-1}.
\end{equation}
Denote $P^\perp$ on $D$ by $Q_D$ and the corresponding projection
on $D_F$ by $Q_{D_F}$. The common frames give $Q_DJ_F=J_FQ_{D_F}$, whence by \eqref{s4:complement}
\begin{equation}\label{s4:defect}
 J_FB_{D_F}-B_DJ_F=Q_D(J_FH_{D_F}-H_DJ_F)Q_{D_F} .
\end{equation}
At a new left endpoint $a$ with sign $t_-$, the contribution to
$(J_FH_{D_F}-H_DJ_F)u$ is $u_a(t_-\delta_a-\delta_{a-1})$.
At a new right endpoint $b'$ it is $u_{b'}(t_+\delta_{b'}-\delta_{b'+1})$.
Inherited signs cancel. The frames vanish at the displayed coordinates,
so the defect has bounded norm and is supported on the cuts and their neighbors.
For $s\in F$ the source
$Q_DH_D\Psi_s$ is the zero extension of $Q_{D_F}H_{D_F}\Psi_s$ and
lies at distance at least $h_F-\Rloc$ from the new cuts.
Let $\mathcal Y_F$ be the matrix of these sources on $D_F$. Since the
direct terms in \eqref{s4:schur} agree, the resolvent identity \eqref{s4:resolvent} with \eqref{s4:defect} gives
\begin{equation}\label{s4:block-difference}
 (S_D)_{FF}-S_{D_F}
 =-(J_F\mathcal Y_F)^{\mathsf T} B_D^{-1}
       (J_FB_{D_F}-B_DJ_F) B_{D_F}^{-1}\mathcal Y_F.
\end{equation}
Apply Lemma~\ref{lem:resolvent} in the form \eqref{schur:rate} to the $D_F$ side of \eqref{s4:block-difference}. The source supports
have total size $O_E(\Rloc)$ and there are at most two new cuts, so
\[
 \|(S_D)_{FF}-S_{D_F}\|
 \le \C_E\|B_D^{-1}\|\sqrt{\Rloc}\,
         e^{-\cst_E(h_F-\Rloc)}
 \le \C_E e^{-\cst'_E h_F}.
\]
Indeed $\|B_D^{-1}\|\le2N^{3b}$ by \eqref{s4:inverse} and
$3b\log N+\tfrac12\log\Rloc+\cst_E\Rloc\le\cst_E h_F/2$
for $h_F/\Rloc$ sufficiently large. No lower bound on lengths outside
$D_F$ enters \eqref{schur:physical}.

\paragraph{Isolating the physical levels.}
Let $K_F=\sum_{s\in F}k_s$ and $G_F=\bigoplus_{s\in F}G_s$.
Choose $r_{\mathrm{iso}}\in[N^{-6b}/4,N^{-6b}/2]$ so that
$|w-E|=r_{\mathrm{iso}}$ stays at distance at least
$\cst_{K_F} N^{-6b}$ from every eigenvalue of $G_F(x_*)$.
The excluded radial intervals have total length at most
$2K_F\cst_{K_F}N^{-6b}$, so $\cst_{K_F}<1/(8K_F)$ suffices.
In particular $N^{-6b}/4$ itself
works if all these eigenvalues lie within $O_E(N^{-7b})$ of $E$.
Allow $|z-x_*|=o(N^{-6b})$, which includes
$|z-x_*|\le10N^{-1/2}$ since $6b<1/2$, as well as
$|z-x_*|\le N^{-11b}$.
The variation estimate \eqref{s4:variation} on $G_F$ and \eqref{schur:exact} give
\begin{equation}\label{s4:comparison}
 \|S_{D_F}(z,w)-(G_F(x_*)-w\,\mathrm{Id})\|
 \le\C_E(|z-x_*|+e^{-\cst_E\Rloc})=o(N^{-6b}).
\end{equation}
For $\big|\,|w-E|-r_{\mathrm{iso}}\,\big|\le\cst_{K_F}N^{-6b}/4$ and
$\lambda\in\sigma(G_F(x_*))$,
\[
 |w-\lambda|\ge\big||\lambda-E|-r_{\mathrm{iso}}\big|
      -\big||w-E|-r_{\mathrm{iso}}\big|
 \ge 3\cst_{K_F}N^{-6b}/4.
\]
Hence
\begin{equation}\label{s4:annulus}
 \|S_{D_F}(z,w)^{-1}\|\le\C_{E,K_F} N^{6b}
 \quad\text{for}\quad
  \big|\,|w-E|-r_{\mathrm{iso}}\,\big|
       \le \tfrac14\cst_{K_F}N^{-6b}.
\end{equation}
Indeed \eqref{s4:comparison} gives
$\|(G_F(x_*)-w\,\mathrm{Id})^{-1}S_{D_F}-\mathrm{Id}\|
\le\C_{K_F} N^{6b}o(N^{-6b})=o(1)$, so the Neumann series
applies along the whole linear homotopy.
In fact, for $\mathcal A_t=(1-t)(G_F(x_*)-w\,\mathrm{Id})+t S_{D_F}(z,w)$
the argument principle gives a continuous integer-valued function
\[
 [0,1]\ni t\longmapsto
 \frac{1}{2\pi\mathrm i}\oint_{|w-E|=r_{\mathrm{iso}}}
       \frac{\partial_w\det\mathcal A_t}{\det\mathcal A_t}\,\dd w .
\]
Its values at $0$ and $1$ agree. By \eqref{schur:exact} the number $d$ of
eigenvalues of $H_{D_F}(z)$ inside the circle is therefore the count for
$G_F(x_*)$ there, so $d\le K_F$, with multiplicities.
Let $p_{F,j}(z)$ be the power sums of the enclosed roots and $e_{F,j}(z)$
their elementary symmetric functions. For $1\le j\le d$, with $e_{F,0}=1$,
\begin{align*}
 p_{F,j}(z)&=\frac1{2\pi\mathrm i}\oint_{|\zeta-E|=r_{\mathrm{iso}}}
  \zeta^j\,\frac{\partial_\zeta\det S_{D_F}(z,\zeta)}{\det S_{D_F}(z,\zeta)}\,\dd\zeta,\\*
 j e_{F,j}(z)&=\sum_{l=1}^j(-1)^{l-1}e_{F,j-l}(z)p_{F,l}(z).
\end{align*}
The integrands are holomorphic in $z$. Newton's identities thus
give holomorphic coefficients for
$P_F(z,w)=\sum_{j=0}^d(-1)^je_{F,j}(z)w^{d-j}$, also when $d=0$.
For $|w-E|\le r_{\mathrm{iso}}$,
\begin{equation}\label{schur:unit}
   \det S_{D_F}(z,w)=U_{F,\mathrm{fac}}(z,w)P_F(z,w),\qquad
   |U_{F,\mathrm{fac}}|+|U_{F,\mathrm{fac}}|^{-1}\le N^{\C_{E,K_F}} .
\end{equation}
Indeed the zero multiplicities agree. On the circle, \eqref{s4:annulus} gives
\[
 |\det S_{D_F}|=\prod_j \sigma_j(S_{D_F})\ge(\cst_{E,K_F} N^{-6b})^{K_F},
 \qquad |P_F|\ge(\cst_{K_F} N^{-6b}/4)^{K_F},
\]
where $\sigma_j$ are singular values and every enclosed root is outside
the zero-free annulus. Also $|\det S_{D_F}|\le\|S_{D_F}\|^{K_F}$
and $|P_F|\le(2r_{\mathrm{iso}})^d$ on the circle.
After removal of the common zeros at fixed $z$, Cauchy's formula
for the quotient in \eqref{schur:unit} and its reciprocal gives
\[
 U_{F,\mathrm{fac}}(z,w)^{\pm1}
 =\frac1{2\pi\mathrm i}\oint_{|\zeta-E|=r_{\mathrm{iso}}}
 \left(\frac{\det S_{D_F}(z,\zeta)}{P_F(z,\zeta)}\right)^{\!\pm1}
 \frac{\dd\zeta}{\zeta-w}\qquad (|w-E|<r_{\mathrm{iso}}).
\]
This gives joint holomorphy. By the maximum modulus principle,
\[
 \sup_{|w-E|\le r_{\mathrm{iso}}}|U_{F,\mathrm{fac}}^{\pm1}|
 \le \max_{|\zeta-E|=r_{\mathrm{iso}}}
      \left|\left(\frac{\det S_{D_F}(z,\zeta)}{P_F(z,\zeta)}\right)^{\!\pm1}\right|
 \le \C_{E,K_F} N^{6bK_F}.
\]
Combining \eqref{schur:unit} and \eqref{schur:physical} yields
\begin{equation}\label{s4:factor}
    \det\big((S_D)_{FF}\big)=U_{F,\mathrm{fac}} P_F+O_{E,K_F}(e^{-\cst_E h_F})
\end{equation}
by multilinearity. Indeed, for $K_F\times K_F$ matrices $A,B$ of norm at most $M$,
replacing one column at a time and applying Hadamard's inequality gives
$|\det A-\det B|\le\sum_{j=1}^{K_F}M^{K_F-1}\|(A-B)e_j\|
\le K_FM^{K_F-1}\|A-B\|$.

For real $z$ the roots of $P_F(z,\cdot)$ are simple and their
spacing is at least $e^{-\C_E|D_F|}$. Indeed, put $n=|D_F|$ and
denote the diagonal entries of $H_{D_F}(z)$, including the endpoint
signs, by $d_{\mathrm{diag},1},\ldots,d_{\mathrm{diag},n}$. With initial
values $\phi_0=0$, $\phi_1=1$ the Jacobi recurrence for $1\le j\le n$ is
\begin{equation}\label{s4:recurrence}
 \binom{\phi_{j+1}}{\phi_j}
 =A_j(w)\binom{\phi_j}{\phi_{j-1}},\qquad
 A_j(w)=\begin{pmatrix}w-d_{\mathrm{diag},j}&-1\\1&0\end{pmatrix}.
\end{equation}
At an eigenvalue $\phi_{n+1}=0$. Every eigenvector is determined
by its first entry, so $\Phi=(\phi_1,\ldots,\phi_n)^{\mathsf T}$
spans the eigenspace. Self-adjointness then gives simplicity.
On a fixed bounded interval containing the spectrum,
$\|A_j\|\le \C_{\mathrm{mat}}$ and $\|A_j'\|=1$ for a fixed
$\C_{\mathrm{mat}}\ge2$ independent of $D_F$ and $z$. Since
\[
 \partial_w(A_l\cdots A_1)=\sum_{j=1}^l A_l\cdots A_{j+1}A_j'A_{j-1}\cdots A_1,
 \qquad |(\|\Phi\|)'|\le\|\Phi'\|,
\]
we obtain for $1\le l\le n$
\begin{align*}
 \|\partial_w(A_l\cdots A_1)\|
 &\le\sum_{j=1}^l \C_{\mathrm{mat}}^{l-j}\C_{\mathrm{mat}}^{j-1}
     =l\C_{\mathrm{mat}}^{l-1},\\
 \|\Phi'\|&\le n^{3/2}\C_{\mathrm{mat}}^n,\\
 \left\|\partial_w\frac{\Phi}{\|\Phi\|}\right\|
 &\le 2\|\Phi'\|/\|\Phi\|\le 2n^{3/2}\C_{\mathrm{mat}}^n,
\end{align*}
since $\|\Phi\|\ge|\phi_1|=1$. At distinct roots $w_1,w_2$ the
normalized vectors are orthogonal. Thus
\begin{equation}\label{s4:spacing}
 \sqrt2=\left\|\frac{\Phi(w_1)}{\|\Phi(w_1)\|}
                 -\frac{\Phi(w_2)}{\|\Phi(w_2)\|}\right\|
 \le 2n^{3/2}\C_{\mathrm{mat}}^n |w_1-w_2|,
\end{equation}
so $|w_1-w_2|\ge\exp(-n\log\C_{\mathrm{mat}}-\tfrac32\log n-\tfrac12\log 2)
\ge e^{-\C_E n}$, with $n$ the entire physical length.

\paragraph{Transporting endpoint conditions.}
For a comparison interval whose origin has been translated, one
may choose endpoints at a phase $y$ with
$\|y-x_*\|_{\T}=O_E(N^{-b})$ in the translated coordinates.
An endpoint farther than $5\Rloc$ from all marks at tolerance
$8\rho$ for $y$ is farther than $4\Rloc$ from all marks at
tolerance $4\rho$ for $x_*$. Indeed every such mark $j$ satisfies
\[
 \|y+j\alpha-a_i\|_\T\le4\rho+\|y-x_*\|_\T\le8\rho,\qquad
 N^{-b}/\rho=\exp(-b\log N+\rmk^{1/8}/2)=o(1).
\]
Choose its sign by the one-sided test \eqref{s4:test} at $y$. In the proof of
the complementary gap, a restriction of norm at least $N^{-b}$
has residual after normalization at most $2N^{-2b}$ at $x_*$ off
the inner endpoint as in \eqref{s4:residual}, hence $O_E(N^{-b})=o(N^{-b/2})$ at $y$.
The chosen sign still gives norm $o(1)$ on the first $2\rmk$ sites.
If the sign was chosen with $\sigma_{\mathrm{end}}=e^{-(\log N)^{3/4}}$,
a unit vector satisfying the outer condition with residual at most
$N^{-b/2}$ at $x_*$ off the inner endpoint has by \eqref{s4:transport}
a residual $f_y$ at $y$ satisfying
\[
 \frac{\|f_y\|}{\sigma_{\mathrm{end}}}
 \le(1+\C_E N^{-b/2})\exp\big(-\tfrac b2\log N+(\log N)^{3/4}\big)=o(1).
\]
The bound on its outer amplitude is then
$\C_E\sqrt{\sigma_{\mathrm{end}}}$. In particular the vector's norm on
the first $2\rmk$ sites is $o(1)$ and its norm on the last
$2\rmk$ sites is at least $1/2$ by \eqref{s4:inner-end}, as required.
In \eqref{schur:physical} both pencils use the entire common family
of frames $\Psi_s(z)$ constructed at $x_*$, even when the endpoint
signs were initially chosen at $y$.

\section{Inverse phase curves for Fourier truncations}\label{sec:fourier}

In this section, we approximate the potential $v$ by finite Fourier
truncations and establish uniform regularity and derivative bounds for the
resulting algebraic inverse phase curves (Lemma~\ref{lem:germs}). These
quantitative germ estimates are applied in Section~\ref{sec:assign} to
control nearly coincident local levels uniformly in the box position.

\paragraph{Scale hierarchy guide.}
For two Fourier cutoff indices let $\Mdeg$ be two plus their sum.
For an integer displacement $s$ consider the energy radii
\begin{align*}
 \frac{\rhol}{(1+|s|)^2}
 &\le \rhol\asymp_E \Mdeg^{-42}
      \ll_E \rval\asymp_E \Mdeg^{-30},\\
 \frac{\rhol}{(1+|s|)^2}
 &\ll_E \rshft=\frac{\rval}{(1+|s|)^2}\le\rval .
\end{align*}
Both comparisons have the same relative scale,
\[
 \frac{\rhol}{\rval}=\frac{\rhol/(1+|s|)^2}{\rshft}\asymp_E\Mdeg^{-12},
 \qquad \frac{\rshft}{\rhol}\asymp_E\frac{\Mdeg^{12}}{(1+|s|)^2}.
\]
Thus $\rshft$ need not exceed $\rhol$.

\subsection{Box data and the uniform estimate}
For a positive integer $\Ldeg$ let
\begin{equation}\label{s5:cutoff}
 v^{[\Ldeg]}(x)=\sum_{|k|\le\Ldeg^2}\widehat v(k)e^{2\pi\mathrm{i}kx},
 \qquad \widehat v(k)=\int_\T v(x)e^{-2\pi\mathrm{i}kx}\,\dd x.
\end{equation}
We take $\Ldeg^2$ at least as large as the first positive frequency
with nonzero Fourier coefficient. Since $v$ is real and nonconstant,
such a frequency exists and every truncation is nonconstant. A box datum
$\mathfrak a=(\Ldeg,n,t)$ consists of the index, a length
$1\le n\le\Ldeg$ and a pair of endpoint perturbations
$t\in\{-1,0,1\}^2$. Denote by $H_{\mathfrak a}(x)$ the matrix
$H_{x,[1,n]}^t$ with $v$ replaced by $v^{[\Ldeg]}$. Translating
$[j_0+1,j_0+n]$ to $[1,n]$ replaces $x$ by $x+j_0\alpha$ as in \eqref{s1:covariance}.
For phase solutions $x_1,x_2$ at the same energy on intervals with
origins $j_1,j_2$, translation to the common origin gives
\begin{equation}\label{s5:origins}
 (x_2+j_2\alpha)-(x_1+j_1\alpha)
 =x_2-x_1+(j_2-j_1)\alpha\pmod1 .
\end{equation}

\begin{lemma}\label{lem:germs}
For $\nu$-almost every $E\in\Pos$ there is a constant
$\cst_{\mathrm{hol}}(E)>0$ with the following property. For any
two box data, possibly equal, with cutoff indices
$\Ldeg^{(1)},\Ldeg^{(2)}$, let
\begin{equation}\label{s5:radius}
 \Mdeg=2+\Ldeg^{(1)}+\Ldeg^{(2)},\qquad
 \rhol=\cst_{\mathrm{hol}}(E)\Mdeg^{-42}.
\end{equation}
For either datum all complex phase roots of
$\det(w-H_{\mathfrak a}(x))=0$ at $w=E$ are simple modulo one.
They admit holomorphic lifts $x=f_i(w)$ on $|w-E|<2\rhol$
with $|f_i'|\le\rhol^{-1}$ on $|w-E|\le\rhol$.
A branch real at $E$ is real on the real diameter, where
$|f_i'|\ge\cst_v>0$ with $\cst_v$ independent of the box data.

For two lifts from the indicated data and integers $s,r$ define
\begin{equation}\label{s5:differences}
     u=f_i'-f_j',\qquad g=f_i-f_j-s\alpha-r .
\end{equation}
Uniformly in all these choices,
\begin{align}
 \sup_{|w-E|\le\rhol}|u(w)-u(E)|
     &\le \tfrac1{10}|u(E)|, \label{germs:u}\\
 \sup_{|w-E|\le\rhol/(1+|s|)^2}|g(w)-g(E)|
     &\le \tfrac1{10}|g(E)|, \label{germs:g}\\
 \sup_{|w-E|\le\rhol}|g(w)|
     &\le 2(1+|s|)^2 |g(E)|. \label{germs:large}
\end{align}
The inequalities include the case of a vanishing right-hand side.
\end{lemma}

\begin{proof}
\emph{Algebraic degree.}
With $Z=e^{2\pi\mathrm{i}x}$ let $m$ be the largest positive Fourier
degree present in $v^{[\Ldeg]}$ from \eqref{s5:cutoff}. Clearing the Laurent denominator gives
\begin{equation}\label{s5:degrees}
 F(w,Z)=Z^{mn}\det(w-H_{\mathfrak a}(x)),\qquad
 \deg_w F=n,\qquad \deg_Z F=2mn\le 2\Ldeg^3.
\end{equation}
Each diagonal entry has Laurent exponents in $[-m,m]$.
A determinant term containing an off-diagonal entry has exponent
of modulus at most $(n-1)m<mn$. Among the diagonal products,
reaching $\sigma mn$ requires the exponent $\sigma m$ in every factor.
For $\sigma=\pm1$ this gives
\begin{equation}\label{s5:extremes}
 [Z^{mn(1+\sigma)}]F
 =\prod_{j=1}^n\big(-\widehat v(\sigma m)e^{2\pi\mathrm{i}\sigma mj\alpha}\big)
 =(-\widehat v(\sigma m))^n e^{\pi\mathrm{i}\sigma m\alpha n(n+1)}\ne0 .
\end{equation}
Both coefficients are independent of $w$.
A nonconstant factor depending only on $Z$ would divide
the leading coefficient $Z^{mn}$ in $w$, which is impossible
since $F(w,0)\ne0$. Suppose $P^2\mid F$ with $\deg_w P>0$.
For every $Z$ on the unit circle outside the finite zero set of the
leading $w$-coefficient of $P$, the square $P(\cdot,Z)^2$ is a nonconstant
divisor of the characteristic polynomial of a scalar Jacobi matrix.
The recurrence \eqref{s4:recurrence} with a fixed left endpoint determines
each eigenvector up to a scalar, so self-adjointness rules out
repeated eigenvalues. The nonzero constant leading coefficient
in $Z$ also excludes a factor depending only on $w$.
Thus $F$ is primitive in $\Cplx[w][Z]$ and by Gauss's lemma is
square-free in $\Cplx(w)[Z]$. In characteristic zero this gives
$\gcd_Z(F,\partial_Z F)=1$. The Sylvester resultant is nonzero and
its matrix has $2mn+(2mn-1)$ rows with entries of $w$-degree at most $n$.
Consequently
\[
 \deg_w\operatorname{Res}_Z(F,\partial_ZF)
 \le(4mn-1)n\le4\Ldeg^2n^2\le4\Ldeg^4 .
\]

\smallskip
\noindent\emph{Ratios and derivative differences.}
Denote the two polynomials of the form \eqref{s5:degrees} by $F$ and $\widetilde F$. On a simply
connected disk avoiding their discriminants, the implicit function
theorem gives complete local lists of simple roots, since neither
leading coefficient vanishes by \eqref{s5:extremes}. The monodromy theorem then gives
holomorphic lists $Z_i(w)$ and $W_j(w)$ throughout the disk.
Indeed the number of simple roots in each fiber equals the fixed degree,
so the local graphs exhaust all fibers and allow continuation along every path.
No root vanishes. For instance, fixing a phase at a base point $w_0$,
\[
 f_i(w)=f_i(w_0)+\frac1{2\pi\mathrm i}\int_{w_0}^w\frac{Z_i'(\zeta)}{Z_i(\zeta)}\,\dd\zeta,
 \qquad e^{2\pi\mathrm i f_i(w)}=Z_i(w)
\]
gives a path-independent holomorphic lift. At these roots define
\begin{equation}\label{s5:factors}
 a_i=Z_i\partial_Z F(w,Z_i),\qquad
 \widetilde a_j=W_j\partial_Z\widetilde F(w,W_j).
\end{equation}
For an auxiliary variable $Y$ consider the polynomials
\begin{align}
 F_{\mathrm{rat}}(w,Y)&=\prod_{i,j}(Y W_j-Z_i), \notag\\*
 F_{\mathrm{dif}}(w,Y)&=\prod_{i,j}
 \big(2\pi\mathrm{i}Y a_i\widetilde a_j+
       \partial_w F(w,Z_i)\widetilde a_j-
       \partial_w\widetilde F(w,W_j)a_i\big). \label{s5:products}
\end{align}
Both products are symmetric separately in the two root lists.
If $d=\deg_ZF$, Vi\`ete's formulas give
\[
 \sum_{i_1<\cdots<i_k}Z_{i_1}\cdots Z_{i_k}
 =(-1)^k\frac{[Z^{d-k}]F}{[Z^d]F}\in\Cplx[w]
\]
since the denominator is constant. The same formula holds for $\widetilde F$.
The fundamental theorem of symmetric polynomials therefore gives
polynomial dependence on $w$. The leading coefficients in $Y$ are
$\prod_{i,j}W_j$ and $\prod_{i,j}(2\pi\mathrm i a_i\widetilde a_j)$,
both nonzero off the discriminants. The roots of $F_{\mathrm{rat}}$
are $Z_i/W_j$. Differentiating $F(w,Z_i(w))=0$ gives
$0=\partial_wF(w,Z_i)+2\pi\mathrm i f_i' Z_i\partial_Z F(w,Z_i)$.
Applying this identity to the two polynomials yields
\begin{equation}\label{s5:implicit}
 2\pi\mathrm{i} f_i'=-\frac{\partial_w F(w,Z_i)}{a_i},\qquad
 2\pi\mathrm{i}\widetilde f_j'
       =-\frac{\partial_w\widetilde F(w,W_j)}{\widetilde a_j}.
\end{equation}
Thus by \eqref{s5:implicit} the factor indexed by $(i,j)$ in $F_{\mathrm{dif}}$ is
$2\pi\mathrm{i}a_i\widetilde a_j(Y-f_i'+\widetilde f_j')$,
with root $f_i'-\widetilde f_j'$.

Both products in \eqref{s5:products} have $w$-degree at most $\C\Mdeg^{12}$ independently
of the sizes of the Fourier coefficients. Indeed each list has
$O(\Mdeg^3)$ entries. Divide by the leading coefficient and write the
monic polynomial as $Z^d+\sum_{l<d}c_l(w)Z^l$.
For a root of modulus $R>1$,
\[
 R^d\le\max_l|c_l(w)|\sum_{l<d}R^l
 =\max_l|c_l(w)|\,\frac{R^d-1}{R-1}.
\]
Thus $R\le1+\max_l|c_l(w)|$ also when $R\le1$.
Since $\deg c_l\le n$ the two Cauchy bounds give
$|Z_i|+|W_j|\le\C_{F,\widetilde F}(1+|w|)^{\Mdeg}$.
Using $\deg_Z F=2mn$ from \eqref{s5:degrees} together with \eqref{s5:factors}, we obtain
\begin{align}
 |a_i|+|\partial_w F(w,Z_i)|
 &\le\C_F(1+|w|)^n\max(1,|Z_i|)^{2mn} \notag\\*
 &\le\C_F (1+|w|)^{n+2mn\Mdeg}\le \C_F (1+|w|)^{3\Mdeg^4}. \label{s5:growth}
\end{align}
The exponent $3\Mdeg^4$ applies also to
$|\widetilde a_j|+|\partial_w\widetilde F(w,W_j)|$.
For $Y$ off the zero set of the leading $w$-coefficient, \eqref{s5:growth} gives
\[
 \deg_w F_{\mathrm{rat}},\ \deg_w F_{\mathrm{dif}}
 \le (2\Mdeg^3)^2(2\cdot3\Mdeg^4)=24\Mdeg^{10}\le\C\Mdeg^{12}.
\]
The growth prefactors do not enter the degree bound.

For $F_\diamond\in\{F_{\mathrm{rat}},F_{\mathrm{dif}}\}$ and $Y_0\in\Cplx$ let
$p_{\diamond,Y_0}(w)$ be the nonzero polynomial obtained by dividing
out the largest power of $Y-Y_0$ in $\Cplx[w,Y]$ before substituting
$Y=Y_0$. To identify the removed power, write
$F_\diamond=A_\diamond(w)\prod_b(Y-\mathcal Y_b(w))$ on a disk avoiding both
discriminants, so $A_\diamond(w)\ne0$ there.
If $k$ branches, counted with multiplicity, are identically $Y_0$,
then the coefficients of $(Y-Y_0)^l$ for $l<k$ vanish on the disk,
hence identically as polynomials in $w$. The coefficient of order $k$ is
\begin{equation}\label{s5:specialization}
 A_\diamond(w)\prod_{b:\,\mathcal Y_b\not\equiv Y_0}
           (Y_0-\mathcal Y_b(w))\not\equiv0 .
\end{equation}
Thus $p_{\diamond,Y_0}(w)=(\partial_Y^kF_\diamond)(w,Y_0)/k!$
and the removed power is exactly $k$. In particular
$\deg_w p_{\diamond,Y_0}\le\deg_w F_\diamond$.
At a point $w_0$ of the disk the order of vanishing equals
\[
 \operatorname{ord}_{w_0}p_{\diamond,Y_0}
 =\sum_{b:\,\mathcal Y_b\not\equiv Y_0}\operatorname{ord}_{w_0}
            (\mathcal Y_b-Y_0),
\]
since $A_\diamond(w_0)\ne0$. This counts coincidences of several branches.
Thus each nonconstant branch takes any prescribed value at most
$\C\Mdeg^{12}$ times. We call a function $p$-valent on a disk
if it assumes each prescribed value there at most $p$ times.
A nonconstant difference of phase lifts has the same valency bound. Indeed
$h=f_i-\widetilde f_j$ satisfies
\[
 \{w:h(w)=y\}\subset\{w:Z_i(w)/W_j(w)=e^{2\pi\mathrm i y}\},\qquad
 (Z_i/W_j)'=2\pi\mathrm i h' Z_i/W_j\not\equiv0.
\]
The right-hand fiber is thus counted by the ratio polynomial in \eqref{s5:products}.

\smallskip
\noindent\emph{One energy exclusion for all displacements.}
For each pair of box data and each $s\in\Z$ take the zeros of
both discriminants together with those of $p_{\mathrm{dif},0}$
and $p_{\mathrm{rat},\exp(2\pi\mathrm{i} s\alpha)}$. Around every such
complex center remove a disk of radius
$\Mdeg^{-30}(1+|s|)^{-2}$ and intersect the union with the real
axis. For fixed $\Mdeg$ the number of ordered pairs is bounded by
\[
 9^2\!\!\sum_{\substack{l_1+l_2=\Mdeg-2\\ l_1,l_2\ge1}}\!l_1l_2
 \le9^2\Mdeg\cdot\Mdeg^2 ,
\]
where $l_i$ is the cutoff index, with at most $l_i$ lengths and nine
endpoint pairs. Each disk meets the real axis in length at most its
diameter. With at most $\C\Mdeg^{12}$ centers per pair and shift,
the sum of these lengths is bounded by
\begin{equation}\label{s5:sum}
 \C\sum_{m\ge4} m^{3+12-30}\sum_{s\in\Z}(1+|s|)^{-2}
 =\C\sum_{m\ge4}m^{-15}\left(1+2\sum_{j\ge2}j^{-2}\right)<\infty .
\end{equation}
Here the summation index $m$ runs over the possible values of
$\Mdeg$. No union over the additive integer $r$ is necessary since
the exponential of the phase difference already accounts for every
lift. Discard the countable set of real centers as well. By \eqref{s5:sum} and the
first Borel--Cantelli lemma, Lebesgue-almost every $E$ belongs to
only finitely many of the disks. Absolute continuity in
Theorem~\ref{thm:vp} therefore gives a single relatively full
$\nu$-measure subset of $\Pos$ on which both exclusions hold.
For every retained $E$ there is a
$\cst_{\mathrm{val}}(E)>0$ such that the disk of radius
\begin{equation}\label{s5:exclusion}
      \rshft=\rval/(1+|s|)^2,\qquad
      \rval=\cst_{\mathrm{val}}(E)\Mdeg^{-30}
\end{equation}
about $E$ avoids the indicated centers for every pair and $s$. Indeed one may take
\[
 \cst_{\mathrm{val}}(E)=\tfrac12\min\big(\{1\}\cup
 \{|E-z|/r_{\mathrm{exc}}: |E-z|<r_{\mathrm{exc}}\}\big)>0,
\]
where $(z,r_{\mathrm{exc}})$ ranges over the excluded disks.
The minimum is over a finite set and $E$ is not a center.
Taking $s=0$, we see that neither discriminant nor
$p_{\mathrm{dif},0}$ vanishes on the disk of radius $\rval$.
Thus $u$ in \eqref{s5:differences} is identically zero or zero-free there.
On the disk of radius $\rshft$, $g$ is likewise identically zero or zero-free.
Indeed $g(w_0)=0$ implies
$Z_i(w_0)/W_j(w_0)=e^{2\pi\mathrm i(s\alpha+r)}=e^{2\pi\mathrm i s\alpha}$.
For a constant ratio, differentiating gives $2\pi\mathrm i g' Z_i/W_j=0$,
hence $g$ is constant. Otherwise such a zero is counted by
\eqref{s5:specialization} for the ratio polynomial.

\smallskip
\noindent\emph{Logarithmic derivatives from valency.}
We give the elementary Bloch disk argument used to convert
these algebraic estimates into relative bounds.
If $a$ is holomorphic on a disk of radius $r_{\mathrm{B}}$
and $\exp a$ is $p$-valent there, then on the concentric half disk
\begin{equation}\label{germs:bloch}
           |a'|\le\C(p+1)/r_{\mathrm{B}} .
\end{equation}
Fix $z$ in the half disk with $a'(z)\ne0$. For
$h_{\mathrm B}=r_{\mathrm B}/4$ choose a maximizer $z_1$ of
$(h_{\mathrm B}-|\zeta-z|)|a'(\zeta)|$ on
$|\zeta-z|\le h_{\mathrm B}$ and denote the remaining distance
$h_{\mathrm B}-|z_1-z|$ by $d_{\mathrm B}$. Maximality gives
$d_{\mathrm B}>0$ and, on $|\zeta-z_1|\le d_{\mathrm B}/2$,
\[
 (d_{\mathrm B}/2)|a'(\zeta)|\le(h_{\mathrm B}-|\zeta-z|)|a'(\zeta)|
 \le d_{\mathrm B}|a'(z_1)|.
\]
For $|\xi-z_1|\le d_{\mathrm B}/4$ the circle $|\zeta-\xi|=d_{\mathrm B}/4$
lies in the disk $|\zeta-z_1|\le d_{\mathrm B}/2$. By Cauchy's estimate,
\[
 |a''(\xi)|\le\frac{2|a'(z_1)|}{d_{\mathrm B}/4}
 =\frac{8|a'(z_1)|}{d_{\mathrm B}},\qquad
 \sup_{|\zeta-z_1|\le d_{\mathrm B}/32}|a'(\zeta)-a'(z_1)|
 \le\tfrac{d_{\mathrm B}}{32}\,\frac{8|a'(z_1)|}{d_{\mathrm B}} .
\]
For $|y-a(z_1)|<d_{\mathrm B}|a'(z_1)|/64$ and
$|\zeta-z_1|=d_{\mathrm B}/32$, integration along the radius gives
\begin{align*}
 |a(\zeta)-y-a'(z_1)(\zeta-z_1)|
 &\le|a(z_1)-y|+|\zeta-z_1|\sup_{[z_1,\zeta]}|a'-a'(z_1)|\\*
 &\le\left(\tfrac1{64}+\tfrac1{128}\right)d_{\mathrm B}|a'(z_1)|
 < |a'(z_1)(\zeta-z_1)|.
\end{align*}
By Rouch\'e's theorem the image under $a$ of $|\zeta-z_1|<d_{\mathrm B}/32$
contains the disk of radius $d_{\mathrm B}|a'(z_1)|/64$ about $a(z_1)$.
A radius greater than $2\pi(p+1)$ would contain
$a(z_1)+2\pi\mathrm{i}k$ for $0\le k\le p$. Their preimages would give
$p+1$ distinct points with the same exponential. Thus by maximality
\[
 \tfrac14r_{\mathrm B}|a'(z)|\le d_{\mathrm B}|a'(z_1)|
 \le64\cdot2\pi(p+1),
\]
giving \eqref{germs:bloch}, also when $a'(z)=0$.

For $a=2\pi\mathrm{i} f_i$ the exponential is at most $\Mdeg$-valent since
$F(w,Z_0)$ has degree $n$ in $w$ for every $Z_0\ne0$ by \eqref{s5:degrees}. Thus \eqref{germs:bloch} gives
$|f_i'|\le\C\Mdeg/\rval$ on the half disk of radius $\rval/2$.
If $f_i(E)$ is real, $\overline{f_i(\overline w)}$ solves the same
phase equation and agrees with $f_i$ at $E$. Local uniqueness at
the simple root and the identity theorem give reality along the real diameter.
The Jacobi eigenvalue $\lambda$ with $\lambda(f_i(w))=w$ is simple
there, so the chain rule and the Hellmann--Feynman formula give
\begin{equation}\label{s5:reciprocal}
 1=\lambda'(f_i(w))f_i'(w),\qquad
 |\lambda'|\le\sup_{\Ldeg}\|\big(v^{[\Ldeg]}\big)'\|_\infty<\infty .
\end{equation}
Exponential Fourier decay bounds the supremum by
$2\pi\sum_k |k\widehat v(k)|<\infty$. Thus one may take
$\cst_v=(2\pi\sum_k |k\widehat v(k)|)^{-1}$.

For nonconstant $u$ apply \eqref{germs:bloch} to $\log u$ with
radius $\rval$. For nonconstant $g$ apply it to $\log g$ with
radius $\rshft$. Each logarithm exists on the corresponding
zero-free disk. With $(b,r_{\mathrm B})=(u,\rval)$ or $(g,\rshft)$
in the respective nonconstant cases, the valency bound and
radial integration give
\begin{align*}
 |\log b(w)-\log b(E)|
 &=\left|\int_0^1(w-E)\frac{b'(E+t(w-E))}{b(E+t(w-E))}\,\dd t\right|\\*
 &\le\C\Mdeg^{12}\frac{|w-E|}{r_{\mathrm B}}\le\tfrac1{20}
 \qquad(|w-E|\le\cst r_{\mathrm B}\Mdeg^{-12})
\end{align*}
for a sufficiently small absolute $\cst$. Since
$|b(w)/b(E)-1|\le e^{|\log b(w)-\log b(E)|}-1\le e^{1/20}-1<1/10$,
taking $\cst_{\mathrm{hol}}(E)=\cst\,\cst_{\mathrm{val}}(E)$ proves
\eqref{germs:u} and \eqref{germs:g}. By \eqref{s5:radius}, \eqref{s5:exclusion}
and \eqref{germs:bloch}, on $|w-E|\le\rhol$ we have
$2\rhol/\rval=2\cst\Mdeg^{-12}\le1/2$ and
$\rhol|f_i'|\le\C\Mdeg\rhol/\rval=\C\cst\Mdeg^{-11}\le1$.
Constant functions, including the zero function, satisfy the
relative estimates directly. Cauchy's formula for $g-g(E)$ in
\eqref{germs:g}, on the circle of radius $r_s=\rhol/(1+|s|)^2$, gives
\begin{align}
 |u(E)|=|g'(E)|
 &=\left|\frac1{2\pi\mathrm i}\oint_{|\zeta-E|=r_s}
       \frac{g(\zeta)-g(E)}{(\zeta-E)^2}\,\dd\zeta\right| \notag\\*
 &\le \frac{2\pi r_s}{2\pi r_s^2}\frac{|g(E)|}{10}
 =\frac{(1+|s|)^2}{10\rhol}|g(E)|. \label{s5:center}
\end{align}
On the full disk of radius $\rhol$, integration of $u$ using
\eqref{germs:u} together with \eqref{s5:center} gives
\[
 |g(w)|\le |g(E)|+\tfrac{11}{10}\rhol|u(E)|
 \le [1+0.11(1+|s|)^2]|g(E)|,
\]
which implies \eqref{germs:large}. If both lifts come from the same
datum, use the estimates for the pair consisting of two copies of it.
For $i=1,2$ the corresponding cutoff sum satisfies
$2+2\Ldeg^{(i)}\le2\Mdeg$. Thus
\[
 2^{-42}\cst_{\mathrm{hol}}(E)\Mdeg^{-42}
 \le \cst_{\mathrm{hol}}(E)(2+2\Ldeg^{(i)})^{-42}.
\]
Reducing $\cst_{\mathrm{hol}}(E)$ by $2^{-42}$ therefore covers these pairs as well.
\end{proof}

\paragraph{Consequences for varying boxes.}
For cutoff indices $N^{o(1)}$, $\log\Mdeg=o(\log N)$, so
$\rhol=N^{-o(1)}$ by \eqref{s5:radius} of Lemma~\ref{lem:germs}.
If $1+|s|=N^{o(1)}$, the radius in \eqref{germs:g} satisfies
\[
 \frac{\log((1+|s|)^2/\rhol)}{\log N}
 =\frac{2\log(1+|s|)+42\log\Mdeg-\log\cst_{\mathrm{hol}}(E)}{\log N}=o(1),
\]
hence $\rhol/(1+|s|)^2\ge N^{-\zeta}$ eventually for every fixed $\zeta>0$.
Even for $|s|\le N^{\C}$, \eqref{germs:large} gives
for fixed $\epsilon>0$ and large $N$,
\[
 |g(E)|\le e^{-N^\epsilon}\quad\Longrightarrow\quad
 \sup_{|w-E|\le\rhol}|g(w)|
 \le e^{-N^\epsilon+\log(2(1+|s|)^2)}\le e^{-N^\epsilon/2}.
\]
Separately, summing the Fourier tail gives
\begin{align}
 \|v-v^{[\Ldeg]}\|_{C^1}
 &\le\sum_{|k|>\Ldeg^2}(1+2\pi|k|)|\widehat v(k)| \notag\\*
 &\le\C_v\sum_{k>\Ldeg^2}e^{-\pi h_{\mathrm{an}}k}
 =\C_v\frac{e^{-\pi h_{\mathrm{an}}(\Ldeg^2+1)}}{1-e^{-\pi h_{\mathrm{an}}}}
 \le\C'_v e^{-\cst_{\mathrm{tail}}\Ldeg^2}. \label{s5:tail}
\end{align}
Here $(1+2\pi k)e^{-\pi h_{\mathrm{an}} k}$ is bounded for $k\ge0$,
so one may take $\cst_{\mathrm{tail}}=\pi h_{\mathrm{an}}$.
For $(\log N)^2\le\Ldeg=N^{o(1)}$ and fixed $A,\epsilon>0$,
\[
 N^A e^{-\cst_{\mathrm{tail}}\Ldeg^2}
 \le e^{A\log N-\cst_{\mathrm{tail}}(\log N)^4}\to0,\qquad
 \cst_{\mathrm{tail}}\Ldeg^2/N^\epsilon\to0 .
\]
The tail bound alone thus gives no accuracy of order $e^{-N^\epsilon}$.

\section{Uniform assignment of the local levels}\label{sec:assign}

In this section, we combine the multi-level Schur reduction of
Section~\ref{sec:multischur} with the Fourier-truncated germ bounds of
Section~\ref{sec:fourier} to group nearby phases, separate individual local
levels on a common core (Lemma~\ref{lem:core-gap}) and construct uniform
inverse phase charts on long physical intervals (Lemma~\ref{lem:anchors}).
These charts serve as the input for the translation graph built in
Section~\ref{sec:graph}.

\paragraph{Scale hierarchy guide.}
For a sequence $N\to\infty$ let $\Tlog=\log N$ and
$\Ltest=\lceil \Tlog^5\rceil$. For a reference radius
$S\ge\Tlog\Ltest$ with $S=N^{o(1)}$ along a subsequence, the
spatial scales satisfy
\begin{equation}\label{s6:lengths}
 \mcut\ll\rmk\ll\Tlog\ll\Rloc\asymp_E\Tlog^4
   \ll\Ltest\ll S\ll S^2=N^{o(1)}\ll N^\zeta
      \qquad(\zeta>0\text{ fixed}).
\end{equation}
Successive ratios at $\ll$ tend to zero. The cuts and marks of
Section~\ref{sec:multischur} have scales $\mcut$ and $\rmk$.
The radius $\Ltest$ accommodates the local intervals and cuts of
length $\lfloor\Tlog\rfloor$. For the two reference radii $S,S^2$,
\[
 \frac{\Rloc}{\Ltest}=O_E(\Tlog^{-1}),\qquad
 \frac{\Ltest}{S}\le\Tlog^{-1},\qquad
 e^{-\cst S^2}/e^{-\C S}=e^{-(\cst S-\C)S}\to0
\]
for any fixed $\cst,\C>0$.

For the first energy exclusion in an interval of length $m$ the
scales of the finite-matrix argument are
\[
 \eta_m\ll m^{-112}\ll m^{-56}\ll m^{-14}\ll m^{-7}\ll1
 \qquad (m\to\infty).
\]
Here $m^{112}\eta_m=\exp(112\log m-16m^{1/16})\to0$ by
\eqref{s2:thresholds}. The phase step is $m^{-56}$ at speed threshold
$m^{-7}$ and tolerance $m^{-14}$. At dyadic lengths take a boundary
layer of width $m^{3/4}=o(m)$.

\subsection{Two uniform exclusions in energy}

\paragraph{Compression to a polynomial window.}
Let $J$ be a finite interval of length $m$ and allow all admissible
endpoint conditions. We use the finite-matrix estimate
\eqref{vp:diameter} from the proof of Theorem~\ref{thm:vp} in its full range $d_m\le d\le m^{-1}$, specializing \eqref{s2:steps} to
\begin{equation}\label{s6:window-scales}
 d=m^{-7},\quad \omega_{\mathrm{vel}}=d^2,\quad
 h_{\mathrm{vel}}=d^8,\quad \eta_{\mathrm{vel}}=d^{16}=m^{-112}.
\end{equation}
Indeed $e^{-m^{1/16}}/d=\exp(7\log m-m^{1/16})=o(1)$ and $d\le m^{-1}$.
For \eqref{s6:window-scales} the cover in \eqref{s2:length} is common
to all phases and endpoint choices, hence by translation to all locations
of $J$. The total lengths are summable since
\[
 \sum_{m\ge1}(\C m^5)(\C m^{-7})=\C^2\sum_{m\ge1}m^{-2}<\infty .
\]
By Borel--Cantelli and the absolute continuity in Theorem~\ref{thm:vp},
for $\nu$-almost every $E$ with $L(E)>0$ and all sufficiently large $m$,
uniformly in $x,J,t$, the quadratic form of $V'_x$ has oscillation
at most $m^{-14}$ on the unit sphere of
\begin{equation}\label{s6:window}
 \operatorname{Ran}\mathbf 1_{B_{m^{-112}}(E)}(H_{x,J}^t).
\end{equation}
In particular, any two unit vectors with residual $o(m^{-112})$
at $E$ for the same matrix have velocities differing by $o(1)$.
Indeed, let $P$ denote the spectral projection onto the indicated
window. For a unit vector $u$ of residual
$r_u=\|(H_{x,J}^t-E)u\|=o(m^{-112})$ the spectral theorem gives
$\|(1-P)u\|\le m^{112}r_u=o(1)$. Thus $Pu\ne0$ for large $m$ and
\[
 \left\|u-\frac{Pu}{\|Pu\|}\right\|
 \le \|(1-P)u\|+1-\|Pu\|\le 2m^{112}r_u.
\]
Since $\|V'_x\|\le\|v'\|_\infty$, applying the oscillation bound on \eqref{s6:window} to
the normalized projections of two such vectors $u_1,u_2$ gives
\begin{equation}\label{s6:velocity}
 |\langle u_1,V'_xu_1\rangle-\langle u_2,V'_xu_2\rangle|
 \le m^{-14}+4\|v'\|_\infty m^{112}(r_{u_1}+r_{u_2})=o(1).
\end{equation}

\paragraph{Boundary mass at regular crossings.}
For a dyadic length $m=2^j$, $j\ge1$, consider the Dirichlet matrix
on $[1,m]$. Denote its ordered eigenvalues by $\mu_l(x)$ and the
associated real normalized eigenvectors by $\varphi_l(x)$.
Simplicity of the Jacobi spectrum gives periodic real analytic
eigenvalues. Each nonconstant branch has only finitely many critical
points on $\T$. The critical values of these branches and the values
of all constant branches form a null set even after taking the
countable union over $j$. For a regular value $e$ let
\begin{equation}\label{s6:boundary}
 A_m=\{s\in[1,m]\cap\Z:\min(s-1,m-s)<m^{3/4}\},\qquad
 W_m(e)=\sum_{l,x:\mu_l(x)=e}\|\chi_{A_m}\varphi_l(x)\|^2 .
\end{equation}
Extend $W_m$ by zero at the excluded values. On each open monotonicity
interval $I$ of a nonconstant branch, with inverse $x_l(e)$, substitution gives
\[
 \int_{\mu_l(I)}\|\chi_{A_m}\varphi_l(x_l(e))\|^2\,\dd e
 =\int_I \|\chi_{A_m}\varphi_l(x)\|^2|\mu_l'(x)|\,\dd x .
\]
Each regular preimage occurs once. Constant branches have zero derivative.
Since $|\mu_l'|=|\langle\varphi_l,V'_x\varphi_l\rangle|\le\|v'\|_\infty$
by Hellmann--Feynman and $\sum_l|\varphi_l(x)_s|^2=\|\delta_s\|^2=1$,
\begin{align*}
 \int_{\R}W_m(e)\,\dd e
   &=\int_{\T}\sum_{l=1}^m|\mu_l'(x)|\,
           \|\chi_{A_m}\varphi_l(x)\|^2\,\dd x\\
   &\le \|v'\|_\infty\int_{\T}\sum_{s\in A_m}
                 \sum_{l=1}^m|\varphi_l(x)_s|^2\,\dd x\\
   &= \|v'\|_\infty |A_m|
    \le 2\|v'\|_\infty(1+m^{3/4}).
\end{align*}
By Tonelli's theorem,
\begin{equation}\label{s6:summability}
 \int_{\R}\sum_{j\ge1}2^{-j}W_{2^j}(e)\,\dd e
 \le 2\|v'\|_\infty\sum_{j\ge1}(2^{-j}+2^{-j/4})<\infty .
\end{equation}
For Lebesgue-almost every $E$, $\sum_j2^{-j}W_{2^j}(E)<\infty$,
hence $W_m(E)/m=2^{-j}W_{2^j}(E)\to0$ for $m=2^j$.
The two exceptional null sets, for summability and regularity, have
zero $\nu$-measure in $\Pos$ by Theorem~\ref{thm:vp}.

\paragraph{Choice of energy and phase.}
Fix $E$ in the intersection of the two full-measure sets just
obtained with the sets of Theorem~\ref{thm:vp} and
Lemma~\ref{lem:germs}, all relative to $\Pos$.
For the construction assume that a nonzero polynomially bounded
solution at $E$ exists at some phase. A single such solution suffices
to start the construction. No phase is discarded.
All subsequences below are taken at the fixed $E$.
The constants may depend on $E$ and the fixed model. Once the
exponents and a polynomial bound for the lengths under consideration
have been chosen, constants may also depend on these choices.
They are uniform in the reference phase, the spectral label, the
positions of the intervals and the scale index $N$.

\subsection{Test vectors and both velocity signs}

\paragraph{Scale hierarchy guide.}
For any fixed $c>0$, the scales for the test vectors satisfy
\begin{align}
 \Tlog&\ll \Tlog^{7/2}\ll\Ltest\ll\Tlog^{15/2}\ll\Tlog^{10}, \notag\\*
 e^{-\cst_E\Tlog^{7/2}}&\ll e^{-\Tlog^2}\ll e^{-\Tlog^{3/2}}
      \ll N^{-c}\ll\Delta_{2\Ltest+1}\ll\eta_{30\Ltest}. \label{s6:test-scales}
\end{align}
With cuts of length $\lfloor\Tlog\rfloor$, $\Ltest/\Tlog^{3/2}\asymp\Tlog^{7/2}$.
For a dyadic box of length $m\asymp\Tlog^{10}$ the boundary width is
$m^{3/4}\asymp\Tlog^{15/2}$. The residual and phase tolerances
$e^{-\Tlog^2}, e^{-\Tlog^{3/2}}$ lie inside the windows in \eqref{s2:thresholds}
since $(2\Ltest+1)^{1/10}=O(\Tlog^{1/2})=o(\Tlog)$.

Take the local radius $\Rloc\asymp_E\Tlog^4$ of
Section~\ref{sec:multischur} with the enlarged mark tolerance
$8\rho$. The selection of $\Rloc$ by the variant following \eqref{s4:radii} uses only the list of possible
mark distances. In particular the radius is independent of the
exponent controlling the short spectral window.
The bound $O_E(1)$ from \eqref{s4:marks} on the number of marks in every interval of
length $10\Rloc^3$ allows the ends of any prescribed cut to be
moved by $O_E(\Rloc)$ so as to avoid all marks by at least $6\Rloc$.
Indeed in a range of length $L$ the forbidden count is at most
$\C_E(12\Rloc+1)<L$ if
$L=\lceil(\C_E+1)(12\Rloc+1)\rceil$.
The range enlarged by $6\Rloc$ on each side still has length
$L+12\Rloc<10\Rloc^3$.

Call $y\in\T$ a \emph{test phase} if a unit vector $\psi$ supported
on $[-\Ltest,\Ltest]$ satisfies
\begin{equation}\label{s6:witness}
      \|(H_y-E)\psi\|\le a_0,\qquad
      a_0=e^{-\Tlog^2}.
\end{equation}
We call $\psi$ a witness for $y$. To construct witnesses, use
\eqref{vp:cut} with $m_{\mathrm{test}}=\lfloor\Tlog\rfloor$
in an interval of length $\lfloor\Ltest/10\rfloor$.
The interval has length less than $m_{\mathrm{test}}^6$ for large
$N$, so the number $B_{\mathrm{exc}}$ of exceptional bonds
is $O_E(\Tlog^{3/2})$.
Discarding the two end strips costs at most $4m_{\mathrm{test}}$ bonds.
The remaining exceptional bonds divide the good ones into at most
$B_{\mathrm{exc}}+1$ strings, so the longest has length
\begin{equation}\label{s6:good-string}
 \ell_{\mathrm{good}}\ge
 \frac{\lfloor\Ltest/10\rfloor-1-4m_{\mathrm{test}}-B_{\mathrm{exc}}}
      {B_{\mathrm{exc}}+1}
      \ge\cst_E\Tlog^{7/2}.
\end{equation}
Indeed the numerator is $\Tlog^5/10+O_E(\Tlog^{3/2})$ and the
denominator is $O_E(\Tlog^{3/2})$. For an exact solution the homogeneous
term in \eqref{vp:cut} bounds either amplitude at a good bond by the
maximum on the associated interval $J^+$ times
\begin{equation}\label{s6:cut-gain}
 \sqrt{m_{\mathrm{test}}+2}\,e^{-\cst_{\mathrm{cut}}m_{\mathrm{test}}}
       \le e^{-\cst_{\mathrm{cut}}m_{\mathrm{test}}/2}.
\end{equation}
A maximizing step travels at most $2m_{\mathrm{test}}$ sites.
Starting at either site of the middle bond, $k=\lfloor\ell_{\mathrm{good}}/(10m_{\mathrm{test}})\rfloor$
steps stay in the string since $2km_{\mathrm{test}}\le\ell_{\mathrm{good}}/5$.
Since $m_{\mathrm{test}}/\ell_{\mathrm{good}}=O_E(\Tlog^{-5/2})$,
\[
 km_{\mathrm{test}}\ge\ell_{\mathrm{good}}/10-m_{\mathrm{test}}
 \ge\ell_{\mathrm{good}}/20,\qquad
 e^{-\cst_{\mathrm{cut}}km_{\mathrm{test}}/2}
 \le e^{-\cst_{\mathrm{cut}}\ell_{\mathrm{good}}/40}
 \le e^{-\cst_E\Tlog^{7/2}} .
\]

Translate a nonzero coordinate of the polynomially bounded solution $u$
to zero and place one such interval on either side at distances
between $\Ltest/3$ and $2\Ltest/3$ from zero. Cutting at the two
middle bonds incurs a residual bounded by the sum of the four
amplitudes there by \eqref{s3:cut}. The norm before normalization is at least $|u_0|$.
In the translated coordinates write $|u_j|\le\C_u(1+|j|)^{A_u}$.
The ratio of the normalized residual to $a_0$ is at most
\[
 \frac{4\C_u}{|u_0|}(1+\Ltest)^{A_u}
        e^{-\cst_E\Tlog^{7/2}+\Tlog^2}
 =\exp\big(-\cst_E\Tlog^{7/2}+\Tlog^2+O_u(\log\Tlog)\big)=o(1).
\]
The normalized cut vector is therefore a witness for large $N$.

\paragraph{A finite family of phases.}
Let $\rho_0=e^{-\Tlog^{3/2}}$. Among the test phases choose, as in \eqref{s3:packing}, a
maximal family $Z_1,\ldots,Z_k$ satisfying
\begin{equation}\label{s6:family}
       \|Z_i-Z_j-h\alpha\|_{\T}>\rho_0
       \qquad(i\ne j,\ |h|\le10\Ltest,\ h\in\Z).
\end{equation}
The separation at $h=0$ gives $k\rho_0\le1$ by disjointness of
the arcs of radius $\rho_0/2$. We show $1\le k\le\C_E$ uniformly in $N$.
In the box $[1,8\Ltest]$ choose endpoint signs as in \eqref{s2:signs} giving the
$O_E(\Ltest)$ count \eqref{s2:root-count} of phase roots established in the proof of
\eqref{vp:root}. For each $Z_i$, translate a witness to each of
$\Ltest$ successive centers $s$ beginning at $3\Ltest$, with
phase $Z_i-s\alpha$. The support and its one-site enlargement
lie strictly inside the box. By \eqref{s2:speed} in Theorem~\ref{thm:vp} the absolute
velocity of the witness is at least $m_E$, since
$a_0=o(\Delta_{2\Ltest+1})$. The translated residual from \eqref{s6:witness} is at most
$a_0=o(\eta_{8\Ltest})$. By the spectral theorem there is a level within
$a_0$ of $E$. Its eigenvector belongs to the $\eta_{8\Ltest}$
window. Projecting the translated witness into the same spectral
subspace costs at most $a_0/\eta_{8\Ltest}$ in norm.
The velocity diameter estimate \eqref{vp:diameter} and the crossing argument of
\eqref{vp:root} apply with residual $a_0$. For the corresponding
level $\mu$ at $x=Z_i-s\alpha$ and the witness sign $\sigma$, they give
\[
 \inf_{|h|\le4a_0/m_E}\sigma\mu'(x+h)
 \ge m_E-\omega_{8\Ltest}-\C_E(a_0/\eta_{8\Ltest}+a_0)\ge m_E/3,\qquad
 \frac{4a_0}{m_E}\frac{m_E}{3}>a_0 .
\]
Thus $E$ is crossed with sign $\sigma$ within $4a_0/m_E$ of $x$.
By \eqref{s6:family} and \eqref{eq:dc} the separation after displacement is at least
\[
 \min(\rho_0,\gamma\Ltest^{-\tau})-8a_0/m_E
 =\rho_0(1-o(1))>0
\]
since $\Ltest^\tau\rho_0\to0$ and $a_0/\rho_0=e^{-\Tlog^2+\Tlog^{3/2}}\to0$.
Thus $k\Ltest\le\C_E\Ltest$ for every finite separated family,
so the greedy choice terminates.

Fix a witness for each $Z_i$. Maximality in \eqref{s6:family} gives a representation
$y=Z_i+h\alpha+O(\rho_0)$ modulo one for every test phase $y$,
with $|h|\le10\Ltest$. A witness at $y$ and the chosen witness
at $Z_i$ have velocities of the same sign. Indeed, translate the
witness at $y$ to center $h$ at phase $Z_i$ and embed both vectors
in a common Dirichlet interval of length $30\Ltest$. By \eqref{s6:test-scales}
their residuals are at most $a_0+\|v'\|_\infty\rho_0=o(\eta_{30\Ltest})$.
Projection and \eqref{vp:diameter} bound the original velocity difference by
\[
 \omega_{30\Ltest}+\C\frac{a_0+\|v'\|_\infty\rho_0}{\eta_{30\Ltest}}
 +\|v''\|_\infty\rho_0=o(1),
\]
whereas each modulus is at least $m_E$ by \eqref{s2:speed} of Theorem~\ref{thm:vp}.

\paragraph{Opposite crossings.}
Choose the first dyadic length $m\ge\Tlog^{10}$. Since
$m<2\Tlog^{10}$,
\begin{align*}
 \frac{\Ltest}{m^{3/4}}&=O(\Tlog^{5-15/2})=o(1),\\*
 \frac{a_0}{\eta_m}&=\exp(-\Tlog^2+16m^{1/16})
 =\exp(-\Tlog^2+O(\Tlog^{5/8}))=o(1).
\end{align*}
Translating one witness to the integer centers in $[m/4,3m/4]$
of the Dirichlet interval gives at least $m/3$ crossings of its
sign by Theorem~\ref{thm:vp} and projection into the $\eta_m$ window
as in \eqref{vp:root}.
Indeed there are $\lfloor3m/4\rfloor-\lceil m/4\rceil+1\ge m/3$
centers and the displaced roots have separation at least
$\gamma m^{-\tau}-8a_0/m_E>0$ by \eqref{eq:dc}.
At each regular crossing the jump of $\mathbf1_{\{\mu_l>E\}}$ is
$\operatorname{sgn}\mu_l'$. Periodicity gives
\[
 \#\{(l,x):\mu_l(x)=E,\ \mu_l'(x)>0\}
 -\#\{(l,x):\mu_l(x)=E,\ \mu_l'(x)<0\}
 =\sum_l\sum_{\mu_l(x)=E}\operatorname{sgn}\mu_l'(x)=0 .
\]
There are at least $m/3$ crossings of the opposite sign. The smallest
boundary mass among them is bounded by $W_m(E)/(m/3)$.
For such a crossing,
$m\max_{s\notin A_m}|\varphi_l(x)_s|^2\ge1-\|\chi_{A_m}\varphi_l(x)\|^2$.
Thus by \eqref{s6:boundary} and \eqref{s6:summability},
\begin{equation}\label{s6:interior}
 \|\chi_{A_m}\varphi_l(x)\|^2\le 3W_m(E)/m=o(1),\qquad
 \max_{s\in[1,m]\setminus A_m}|\varphi_l(x)_s|^2\ge\frac1{2m}.
\end{equation}

The two cutting intervals at distances between $\Ltest/3$ and
$2\Ltest/3$ from a maximizing site lie in the interior of the
Dirichlet box. Apply \eqref{vp:cut} to the two strings of good bonds as in \eqref{s6:good-string} at
scale $m_{\mathrm{test}}$ with \eqref{s6:cut-gain} and cut at the middle bonds.
By \eqref{s6:interior} the normalized full-line residual divided by $a_0$ is at most
$\C_E\sqrt{2m}\exp(-\cst_E\Tlog^{7/2}+\Tlog^2)=o(1)$.
The normalized cut vector has absolute velocity at least $m_E$
by the full-line estimate \eqref{s2:speed} of Theorem~\ref{thm:vp}. Before translating the central site
back to zero, project the vector into the $\eta_m$ window of the
original Dirichlet matrix. The projection error is at most
$a_0/\eta_m=o(1)$. For the normalized cut $u$, comparison of its
normalized projection with the crossing eigenvector by \eqref{vp:diameter} gives
\[
 |\langle u,V'_xu\rangle-\mu_l'(x)|
 \le4\|v'\|_\infty a_0/\eta_m+\omega_m=o(1)<m_E .
\]
Thus the two velocities have the same sign, opposite to that of the initial witness.
The comparison in the common interval of length $30\Ltest$
transfers the opposite sign to a chosen representative.
Both velocity signs occur among the $k$ chosen witnesses.

\subsection{Grouping the phases before the choice of spectral window}

Passing to a subsequence, we may fix $k$. For $i,j\le k$
and $c\in\mathbb{Q}_{>0}$ let $m_{ij}(c)$ be the minimum of
$|h|$ over $h\in\Z$ satisfying
$\|Z_i-Z_j-h\alpha\|_{\T}\le N^{-c}$. Irrationality makes the
minimum finite for each $N$. Enumerate the countably many triples
$(i,j,c)$. For the first triple take a subsequence on which
$\log(1+m_{ij}(c))/\log N$ converges in $[0,\infty]$. Repeat on
nested subsequences for successive triples. The $k'$th term of the
$k'$th subsequence then gives convergence for every fixed triple.
Declare $i$ and $j$ equivalent if one limit for this pair is zero.
For $i,j$ and $j,l$ with minimizing shifts $h,h'$ at such exponents
$c_1,c_2$, respectively,
\[
 \|Z_i-Z_l-(h+h')\alpha\|_\T
 \le\|Z_i-Z_j-h\alpha\|_\T+\|Z_j-Z_l-h'\alpha\|_\T
 \le N^{-c_1}+N^{-c_2}.
\]
For large $N$ we have
\[
 1+|h+h'|\le(1+|h|)(1+|h'|)=N^{o(1)},\qquad
 N^{-c_1}+N^{-c_2}\le N^{-c'}\quad(0<c'<\min(c_1,c_2)).
\]
For rational $c'$ in this range,
$0\le\log(1+m_{il}(c'))/\log N\le\log(1+|h+h'|)/\log N=o(1)$,
which proves transitivity.
Reflexivity and symmetry follow by taking zero and opposite shifts.

For each class $I$ let $Y_I$ be a chosen representative phase.
For each $i$ take one exponent witnessing equivalence to its
representative. Choosing $2c_0>0$ below all these exponents
gives integers $h_i$ with
\begin{equation}\label{s6:shifts}
        1+|h_i|=N^{o(1)},\qquad
        \|Z_i-Y_I-h_i\alpha\|_{\T}\le N^{-2c_0}
                \quad(i\in I).
\end{equation}
Choose $h_i=0$ for representatives. By \eqref{eq:dc} two distinct choices
would give
\[
 \gamma\le 2N^{-2c_0}|h_i-h_i'|^\tau\le2N^{-2c_0+o(1)}=o(1).
\]
Fix $S=\lceil\Tlog(\Ltest+\max_i|h_i|)\rceil$. Since $k$ is fixed,
\[
 \log S\le O(\log\Tlog)+\max_i\log(1+|h_i|)=o(\log N),\qquad
 \frac{10\Ltest+\max_i|h_i|}{S}\le\frac{10}{\Tlog}=o(1).
\]

\paragraph{Reference intervals and their signs.}
At each $Y_I$ take two intervals $D_{I,\mathrm{in}}$ and
$D_{I,\mathrm{ref}}$ about zero with nominal radii $S$ and $S^2$,
respectively. Move each endpoint by $O_E(\Rloc)$ to a distance
at least $6\Rloc$ from the $8\rho$ marks. Use the one-sided
endpoint test \eqref{s4:test} of Section~\ref{sec:multischur} and its conclusion \eqref{s4:inner-end} with residual
$\sigma_{\mathrm{end}}=e^{-\Tlog^{3/4}}$ off the inner endpoint.
In the Wronskian bound from \eqref{s4:wronskian} and \eqref{s4:errors} the product of the endpoint amplitudes
for opposite signs is at most
\[
  \C_E\bigl(\sigma_{\mathrm{end}}+
     e^{2\C_E\mcut}\sigma_{\mathrm{end}}^2+
     e^{-\cst_E\Rloc}\bigr)=O_E(\sigma_{\mathrm{end}}).
\]
Thus $\C_E^{2\rmk}\sqrt{\sigma_{\mathrm{end}}}
=\exp(O_E(\Tlog^{1/2})-\Tlog^{3/4}/2)=o(1)$.
By \eqref{s4:transport}, for every fixed $b>0$ a phase change
$O_E(N^{-b})$ gives the residual ratio at $Y_I$
\[
 (N^{-b/2}+O_E(N^{-b}))/\sigma_{\mathrm{end}}
 \le 2\exp(-b\Tlog/2+\Tlog^{3/4})=o(1).
\]
Both intervals and signs are therefore independent of $b$.

\paragraph{Separation.}
Call $b$ admissible if $0<1000b<\min(c_0,1)$. For each admissible
$b$ there is a fixed $\delta_b\in(0,b/(2\tau))$ such that
\begin{equation}\label{assign:sep}
 \|Y_I-Y_J-h\alpha\|_{\T}\ge N^{-b/2}
 \quad\text{if } |h|\le10N^{\delta_b},\quad (I,h)\ne(J,0).
\end{equation}
For distinct classes the limits defining equivalence at a rational
$c\in(b/3,b/2)$ are positive. Choose $\delta_b>0$ and then $\epsilon>0$
so that $\delta_b+\epsilon$ is below $b/(2\tau)$ and all these finitely
many limits. For representatives $i,j$ and large $N$,
\[
 m_{ij}(c)\ge N^{\delta_b+\epsilon}-1>10N^{\delta_b},
 \qquad N^{-c}>N^{-b/2}.
\]
This excludes distinct classes in the stated range. For equal classes
and $0<|h|\le10N^{\delta_b}$, \eqref{eq:dc} gives
\[
 N^{b/2}\|h\alpha\|_\T\ge\gamma10^{-\tau}N^{b/2-\tau\delta_b}\to\infty .
\]
The subsequence is common to all admissible $b$, although the
threshold for $N$ may depend on $b$.

\paragraph{Scale hierarchy guide.}
For any admissible $b$,
\begin{align}
 e^{-\cst_E\Rloc}&\ll a_0\ll\rho_0\ll N^{-2c_0}\ll N^{-c_0}, \notag\\*
 N^{-c_0}&\ll N^{-c_0/2}\ll N^{-6b}\ll N^{-b}
          \ll N^{-b/2}\ll\sigma_{\mathrm{end}}. \label{s6:assignment-scales}
\end{align}
In particular, the two translation errors and the relative radii satisfy
\[
 \frac{\rho_0+N^{-2c_0}}{N^{-c_0}}
 =e^{-\Tlog^{3/2}+c_0\Tlog}+N^{-c_0}=o(1),\qquad
 \frac{N^{-c_0/2}}{N^{-6b}}=N^{6b-c_0/2}=o(1).
\]

\paragraph{Assignment of a short space.}
Fix any admissible $b$ and a real reference phase $x_*$. For
each local box $I_s$ of Section~\ref{sec:multischur} use the
endpoint test at tolerance $\sigma_{\mathrm{end}}$. In particular
the tail bound \eqref{schur:tail} holds for real displacements $O_E(N^{-b})$ with
any fixed implicit constant. Denote by $\mu_{s,j}(x)$ the $j$th
eigenvalue of $H_s(x)=H^{t_s}_{x,I_s}$ in increasing order at real
phase $x$. For each retained $\lambda=\mu_{s,j}(x_*)$ there is a
real displacement $d=d_{s,j}$ such that
\begin{equation}\label{assign:rootshift}
  \mu_{s,j}(x_*+d)=E,\qquad
  |d|\le 4|\lambda-E|/m_E .
\end{equation}
Indeed, let $m_{\mathrm{loc}}=2\Rloc+1$ and
$\delta_\lambda=|\lambda-E|\le2N^{-b}$.
Cutting at $\Rloc/3$ and normalizing changes the velocity by $o(1)$
and gives full-line residual at most
$\delta_\lambda+\C_E e^{-\cst_E\Rloc}\le3N^{-b}$.
Since $\Rloc\asymp_E\Tlog^4$,
\[
 \frac{3N^{-b}}{\min(\Delta_{m_{\mathrm{loc}}},\eta_{m_{\mathrm{loc}}})}
 \le 3\exp(-b\Tlog+O_E(\Tlog^{2/5}))=o(1).
\]
Thus \eqref{s2:speed} of Theorem~\ref{thm:vp} gives
$|\mu_{s,j}'(x_*)|\ge m_E-o(1)$ in \eqref{schur:velocity}.

For the displacement we follow the same ordered eigenvalue.
It is simple at every real phase by the Jacobi recurrence \eqref{s4:recurrence}. Let $u_h$
be a unit eigenvector for $\mu_{s,j}(x_*+h)$ and let
$Q=\mathbf1_{B_{\eta_{m_{\mathrm{loc}}}}(E)}(H_s(x_*))$.
For $|h|\le4\delta_\lambda/m_E$, the min--max principle and
the spectral theorem give, as in \eqref{s3:projection},
\begin{align}
 |\mu_{s,j}(x_*+h)-\lambda|&\le\|v'\|_\infty |h|, \notag\\*
 \eta_{m_{\mathrm{loc}}}\|(1-Q)u_h\|&\le\|(H_s(x_*)-E)u_h\| \notag\\*
 &\le\delta_\lambda+2\|v'\|_\infty |h|=O_E(N^{-b}). \label{s6:same-rank}
\end{align}
Since $Qu_0=u_0$, the velocities of $u_0$ and $Qu_h/\|Qu_h\|$
at $x_*$ differ by at most $\omega_{m_{\mathrm{loc}}}$ by \eqref{vp:diameter}. Using
$\big\|u_h-Qu_h/\|Qu_h\|\big\|\le2\|(1-Q)u_h\|$ in the
Hellmann--Feynman formula gives
\begin{align*}
 &|\mu_{s,j}'(x_*+h)-\mu_{s,j}'(x_*)|\\
 &\qquad\le \|v''\|_\infty |h|+4\|v'\|_\infty\|(1-Q)u_h\|
                   +\omega_{m_{\mathrm{loc}}}=o(1).
\end{align*}
With $\sigma=\operatorname{sgn}\mu_{s,j}'(x_*)$ we thus have
$\sigma\mu_{s,j}'(x_*+h)\ge m_E/3$ throughout the interval, as in \eqref{s3:speed}.
For $\delta_\lambda>0$ take $\epsilon=\operatorname{sgn}(\lambda-E)$
and $\ell_\lambda=4\delta_\lambda/m_E$. Integration gives
\begin{align*}
 &\epsilon\big(\mu_{s,j}(x_*-\epsilon\sigma\ell_\lambda)-E\big)\\
 &\qquad=\delta_\lambda-\int_0^{\ell_\lambda}
       \sigma\mu_{s,j}'(x_*-\epsilon\sigma t)\,\dd t\le-\delta_\lambda/3 .
\end{align*}
The initial signed difference is $\delta_\lambda>0$. The intermediate
value theorem and the strict derivative bound prove \eqref{assign:rootshift}
with a unique root on this segment. If $\lambda=E$ take $d=0$.

At the crossing, \eqref{schur:tail} permits a cut with full-line
residual $O_E(e^{-\cst_E\Rloc})<a_0$. Translating site $s$ to
zero exhibits $x_*+d+s\alpha$ as a test phase by \eqref{s6:witness}. Consequently, by maximality in \eqref{s6:family},
$x_*+d+s\alpha=Z_i+h\alpha+O(\rho_0)$ modulo one for some
$i\in I$ and $|h|\le10\Ltest$. Inserting
$Z_i=Y_I+h_i\alpha+O(N^{-2c_0})$ from \eqref{s6:shifts} and taking
$n=s-h-h_i$, we obtain
\[
 \|x_*+n\alpha-Y_I+d\|_\T
 \le \|x_*+d+s\alpha-Z_i-h\alpha\|_\T+\|Z_i-Y_I-h_i\alpha\|_\T
 \le\rho_0+N^{-2c_0}.
\]
Thus
\begin{equation}\label{assign:assign}
 |s-n|\le10\Ltest+\max_i|h_i|=o(S),\qquad
 x_*+n\alpha-Y_I=-d+O(N^{-c_0})\pmod 1 .
\end{equation}
In particular,
\[
 \|x_*+n\alpha-Y_I\|_{\T}
 \le |d|+\C N^{-c_0}
 \le 8N^{-b}/m_E+\C N^{-c_0}=O_E(N^{-b}).
\]
For any two assignments $(I,n),(J,n')$ we obtain
\begin{align*}
 \|Y_I-Y_J-(n-n')\alpha\|_{\T}
 &\le\|x_*+n\alpha-Y_I\|_{\T}+\|x_*+n'\alpha-Y_J\|_{\T}\\
 &=O_E(N^{-b})<N^{-b/2}.
\end{align*}
At a common $s$, even for different eigenvalues,
$|n-n'|\le2(10\Ltest+\max_i|h_i|)=o(S)=o(N^{\delta_b})$,
so \eqref{assign:sep} forces the assignments to agree.
For distinct assignments the same separation bound forces
$|n-n'|>10N^{\delta_b}$, hence
$|s-s'|\ge|n-n'|-|s-n|-|s'-n'|\ge N^{\delta_b}$.
We call the active sites assigned to one pair a \emph{group}.
They lie in $[n-o(S),n+o(S)]$, of length less than $10N^{\delta_b}$.
The count in Section~\ref{sec:multischur} with
$\delta_{\mathrm{act}}=\delta_b<b/(2\tau)$ gives
$\sum_{s\text{ in the group}}k_s\le\#\{s\text{ in the group}\}\max_s k_s=O_E(1)$.

\subsection{Individual inverse phases on the reference intervals}

\paragraph{Counting the levels at $Y_I$.}
In either reference interval $D$ the witness $\psi$ for $Y_I$ satisfies
\[
 \operatorname{dist}(E,\sigma(H_D(Y_I)))\le\|(H_D(Y_I)-E)\psi\|
 \le a_0=o(N^{-6b}).
\]
By \eqref{schur:exact} there is an active site, since otherwise the
Schur determinant would be one and the complementary determinant nonzero.
Every assignment satisfies
$|n|\le |s|+o(S)=O(S^2)=o(N^{\delta_b})$ and
$\|Y_I+n\alpha-Y_J\|_{\T}=O_E(N^{-b})<N^{-b/2}$.
Thus \eqref{assign:sep} leaves only $(J,n)=(I,0)$. In particular
every assigned site lies within $o(S)$ of zero by \eqref{assign:assign}. Use the
same short spaces at $Y_I$ for both intervals. Their supports
lie inside the smaller one. For each retained $\lambda=\mu_{s,j}(Y_I)$
the shift in \eqref{assign:assign} satisfies $\|d\|_{\T}=O(N^{-c_0})$
since $x_*+n\alpha-Y_I=0$. As $|d|\le8N^{-b}/m_E=o(1)$ by \eqref{assign:rootshift}, we have
$|d|=\|d\|_{\T}$. The Lipschitz bound in \eqref{s6:same-rank} for the same ordered level gives
\begin{equation}\label{s6:short-levels}
 |\lambda-E|=|\mu_{s,j}(Y_I)-\mu_{s,j}(Y_I+d)|
 \le \|v'\|_\infty |d|=O_E(N^{-c_0}).
\end{equation}

The direct sum $G(Y_I)$ of the short matrices in \eqref{s4:blocks} is real symmetric.
Write $G_*=G(Y_I)$. For $N^{-c_0/2}\le|w-E|\le N^{-6b}/2$,
\eqref{s6:short-levels} gives
$\operatorname{dist}(w,\sigma(G_*))\ge |w-E|-\C_E N^{-c_0}\ge|w-E|/2$.
Hence by \eqref{schur:exact} and \eqref{s6:assignment-scales},
\begin{equation}\label{s6:annulus}
 \|(G_*-w)^{-1}(S_D(Y_I,w)-(G_*-w))\|
    \le 2\C_E e^{-\cst_E\Rloc}/|w-E|=o(1).
\end{equation}
For $0\le t\le1$ the homotopy
$G_*-w+t(S_D(Y_I,w)-(G_*-w))$ is therefore invertible throughout
the annulus by the Neumann series. If $k_I$ denotes the total retained
dimension, the argument principle gives, with multiplicities,
\[
 \#\{\det S_D(Y_I,w)=0:|w-E|<N^{-c_0/2}\}
 =\#\{\lambda\in\sigma(G_*):|\lambda-E|<N^{-c_0/2}\}=k_I .
\]
There are no further levels up to $N^{-6b}/2$.
The same short spaces give $1\le k_I\le\C_E$ for both intervals.
At a zero with unit null vector $a$ of $S_D(Y_I,w)$,
\[
 |w-E|\le\|G_*-E\|+\|(G_*-w)a\|
 \le\C_E(N^{-c_0}+e^{-\cst_E\Rloc})=O_E(N^{-c_0}).
\]
Both physical matrices and the defining circle $|w-E|=N^{-c_0/2}$
are independent of $b$, hence so are the lists.

\paragraph{Transferring a sign to the whole group.}
For $m_D=|D|=O(S^2)$ the relation $S=N^{o(1)}$ in \eqref{s6:lengths} gives
\[
 m_D^{112}(a_0+N^{-c_0})\le\C S^{224} N^{-c_0}=o(1).
\]
The witness for $Y_I$ is supported strictly inside both intervals.
Projecting it and any selected eigenvector into the same
$m_D^{-112}$ window as in \eqref{s6:velocity} thus bounds their velocity difference by
\[
 m_D^{-14}+\C_E m_D^{112}(a_0+N^{-c_0})=o(1).
\]
Moreover, for a witness $\psi_i$ at $Z_i$, the translate $v_i=T_{-h_i}\psi_i$
from \eqref{s6:shifts} fits in either interval since $|h_i|+\Ltest=o(S)$.
At $Y_I$,
\begin{align*}
 \|(H_D(Y_I)-E)v_i\|&\le a_0+\|v'\|_\infty N^{-2c_0},\\*
 |\langle v_i,V'_{Y_I}v_i\rangle-\langle\psi_i,V'_{Z_i}\psi_i\rangle|
 &\le\|v''\|_\infty N^{-2c_0}.
\end{align*}
As $m_D^{112}N^{-2c_0}=N^{-2c_0+o(1)}$, the same projection estimate
gives the common sign throughout $I$. The selected levels in both
intervals have speed at least $m_E-o(1)\ge m_E/3$ in modulus.
Since the witnesses have both signs
over all classes, both orientations occur among the selected levels.

\paragraph{Scale hierarchy guide.}
For any fixed $\zeta>0$,
\begin{equation}\label{s6:accuracy}
 e^{-\cst S^4}\ll e^{-\cst S^2}\ll e^{-\C_E S}\ll N^{-\zeta}.
\end{equation}
Indeed $S\ge\Tlog\Ltest$ gives
\[
 \frac{e^{-\cst S^4}}{e^{-\cst S^2}}=e^{-\cst S^2(S^2-1)}\to0,\qquad
 N^\zeta e^{-\C_E S}\le\exp\big((\zeta-\C_E\Tlog^5)\Tlog\big)\to0 .
\]
For any common energy radius $r_{\mathrm{germ}}=N^{-o(1)}\le1$,
\begin{equation}\label{s6:radii}
 N^{-\zeta}\ll r_{\mathrm{germ}}^2/(10\Tlog)
                 \ll r_{\mathrm{germ}}.
\end{equation}
Indeed $\Tlog\,r_{\mathrm{germ}}^{-2}=N^{o(1)}$ and
$r_{\mathrm{germ}}/(10\Tlog)\le1/(10\Tlog)$.

\paragraph{Inverse and direct charts.}
For the moment restrict attention to $D_{I,\mathrm{ref}}$.
In applying Lemma~\ref{lem:germs}, use the Fourier truncation \eqref{s5:cutoff} with
$\Ldeg=\lceil10S^2\rceil>|D_{I,\mathrm{ref}}|$ to define
the phase charts. By \eqref{s5:tail} and Fourier decay on a smaller
strip of half width, the matrix and its derivative change in norm by at most
\[
 \C_v\sum_{k>\Ldeg^2}(1+k)e^{-\pi h_{\mathrm{an}} k}
 \le\C'_v e^{-\pi h_{\mathrm{an}}\Ldeg^2/2}\le e^{-\cst S^4}.
\]
Weyl's inequality at $Y_I$ gives $k_I$ truncated levels within
$\C_0 N^{-c_0}$ of $E$ for fixed $\C_0=\C_0(E)$. Denote such an ordered
branch by $\widetilde\lambda$ and the truncated matrix by $\widetilde H$.
Fix $A>3\C_0/m_E$ depending only on $E$. For real $|h|\le A N^{-c_0}$
and a unit eigenvector $u_h$ of this branch at $Y_I+h$,
\begin{align*}
 \|(H^t_{Y_I,D_{I,\mathrm{ref}}}-E)u_h\|
 &\le|\widetilde\lambda(Y_I+h)-E|
       +\|H^t_{Y_I,D_{I,\mathrm{ref}}}-\widetilde H(Y_I+h)\|\\*
 &\le \C_0N^{-c_0}+2\|\widetilde H'\|_\infty|h|+e^{-\cst S^4}=O_E(N^{-c_0}).
\end{align*}
With $D=D_{I,\mathrm{ref}}$, $m_D=|D|$ and $\psi$ the witness at $Y_I$,
\eqref{s6:velocity} gives
\begin{align*}
 |\widetilde\lambda'(Y_I+h)-\langle\psi,V'_{Y_I}\psi\rangle|
 &\le\|\widetilde H'(Y_I+h)-H_D'(Y_I)\|
      +m_D^{-14}+\C_E m_D^{112}N^{-c_0}\\*
 &\le e^{-\cst S^4}+\|v''\|_\infty |h|
      +m_D^{-14}+\C_E m_D^{112}N^{-c_0}=o(1).
\end{align*}
Thus
$\sigma\widetilde\lambda'\ge m_E/3$ throughout, where $\sigma$ is
the witness sign. For $h_0=A N^{-c_0}$,
\[
 \pm(\widetilde\lambda(Y_I\pm\sigma h_0)-E)
 \ge-\C_0N^{-c_0}+\int_0^{h_0}\sigma\widetilde\lambda'(Y_I\pm\sigma t)\,\dd t
 \ge (A m_E/3-\C_0)N^{-c_0}>0 .
\]
Strict monotonicity gives a unique crossing of $E$ in this interval.

Number the selected truncated levels by $1\le l\le k_I$ in increasing order at
$Y_I$. Let $f_{Il}(w)$ be the corresponding inverse phase germ
at energy $E$, with the lift nearest $Y_I$ taken in phase
coordinates at site zero, undoing the integer translation of the
interval in Lemma~\ref{lem:germs} as in \eqref{s5:origins}.
The speed estimates and the reciprocal derivative formula \eqref{s5:reciprocal} give
\begin{equation}\label{assign:chart}
       |f_{Il}(E)-Y_I|\le\C_E N^{-c_0},\qquad
       \cst_E\le|f_{Il}'(E)|\le\C_E .
\end{equation}
In particular the charts are determined by the fixed reference
data, independently of $b$.

For inversion choose a common radius
$r_{\mathrm{germ}}=N^{-o(1)}\le1$ on which Lemma~\ref{lem:germs}
gives $|f_{Il}'|\le r_{\mathrm{germ}}^{-1}$ for all selected
charts, using $\Ldeg=N^{o(1)}$ in \eqref{s5:radius}. For $f=f_{Il}$, Cauchy's
estimate on the half disk gives, with $r_{\mathrm{inv}}=r_{\mathrm{germ}}^2/(10\Tlog)$,
\[
 \sup_{|w-E|\le r_{\mathrm{inv}}}|f'(w)-f'(E)|
 \le r_{\mathrm{inv}}\sup_{|w-E|\le r_{\mathrm{germ}}/2}|f''(w)|
 \le 2r_{\mathrm{inv}} r_{\mathrm{germ}}^{-2}=1/(5\Tlog).
\]
Integrating on straight segments gives
\begin{align}
 |f(w)-f(w')-f'(E)(w-w')|
 &=\left|\int_{w'}^w(f'(\zeta)-f'(E))\,\dd\zeta\right| \notag\\*
 &\le(\C/\Tlog)|w-w'|. \label{s6:linearization}
\end{align}
Thus $|f(w)-f(w')|\ge(\cst_E-\C/\Tlog)|w-w'|$ by \eqref{assign:chart},
which proves injectivity.
On $|w-E|=r_{\mathrm{inv}}$, for $|x-Y_I|\le\cst_E r_{\mathrm{inv}}$
with a sufficiently small constant,
\begin{align}
 |f(w)-x-f'(E)(w-E)|
 &\le |f(E)-x|+(\C/\Tlog)r_{\mathrm{inv}} \notag\\*
 &\le \C_E N^{-c_0}+|x-Y_I|+(\C/\Tlog)r_{\mathrm{inv}}
 <|f'(E)|r_{\mathrm{inv}}, \label{s6:inversion}
\end{align}
since $N^{-c_0}=o(r_{\mathrm{inv}})$. In view of \eqref{s6:linearization} and \eqref{s6:inversion}, Rouch\'e's theorem applied
to $f(w)-x$ and $f'(E)(w-E)$ puts the phase disk in the image.
Denote the inverse of $f_{Il}$ on this image by
$\lambda_{Il}=f_{Il}^{-1}$. Both $f_{Il}$ and $\lambda_{Il}$
have first derivatives bounded above and away from zero
on the energy and phase disks, respectively. Indeed, by \eqref{assign:chart} and \eqref{s6:linearization},
\begin{equation}\label{s6:slopes}
 |f_{Il}'(w)|\asymp_E1,\qquad
 |\lambda_{Il}'(x)|=\frac1{|f_{Il}'(\lambda_{Il}(x))|}\asymp_E1 .
\end{equation}
After halving the radii once more, Cauchy's estimate applied to \eqref{s6:slopes} gives
\begin{equation}\label{s6:second}
 |f_{Il}''(w)|+|\lambda_{Il}''(x)|
 \le\frac{2\C_E}{r_{\mathrm{inv}}}+\frac{2\C_E}{\cst_E r_{\mathrm{inv}}}
 \le\C_E'\Tlog\,r_{\mathrm{germ}}^{-2}=N^{o(1)} .
\end{equation}
In particular by \eqref{s6:radii} the bounds hold on disks of every fixed
inverse-power radius $N^{-\zeta}$ about $E$ and $Y_I$,
respectively, for all sufficiently large $N$.

\paragraph{Spacing from a common core.}
The comparison of the two physical intervals by
\eqref{schur:physical} costs $O_E(e^{-\cst_E S})$.
The rate $\cst_E$ need not exceed the rate in the spacing bound from \eqref{s4:spacing}
on the smaller interval. We therefore measure the spacing
directly in the larger interval.

\begin{lemma}[Spacing on a common core]\label{lem:core-gap}
Let a real Jacobi matrix on a finite integer interval have
unit off-diagonal entries and diagonal bounded in modulus by
$B_{\mathrm{diag}}$. Suppose two real orthonormal eigenvectors
$\psi,\widetilde\psi$ of eigenvalues $w,\widetilde w$ have
norm at most $1/4$ outside a common subinterval $J_{\mathrm{core}}$
of length $\ell_{\mathrm{core}}$. Then
\begin{equation}\label{s6:core-gap}
       |w-\widetilde w|\ge e^{-\C\ell_{\mathrm{core}}},
       \qquad \C=\C(B_{\mathrm{diag}}),
\end{equation}
independently of the location of the core and the length of the
ambient interval.
\end{lemma}

\begin{proof}
For integers $i<j$ define
$D_{ij}=\psi_i\widetilde\psi_j-\widetilde\psi_i\psi_j$.
Let $U=(\psi,\widetilde\psi)$ and $B=U^{\mathsf T}\chi_{J_{\mathrm{core}}^c}U$.
Then $0\le B\le(\operatorname{Tr} B)\,\mathrm{Id}\le(2/4^2)\,\mathrm{Id}$.
By Cauchy--Binet,
\begin{equation}\label{s6:minors}
     \sum_{\substack{i<j\\ i,j\in J_{\mathrm{core}}}}D_{ij}^2
       =\det(\mathrm{Id}-B)\ge (7/8)^2 .
\end{equation}
The core contains at least two sites, since otherwise the minor sum
vanishes. As there are $\binom{\ell_{\mathrm{core}}}2$ terms,
\[
 \max_{i<j\text{ in the core}}|D_{ij}|
 \ge\frac{7}{8}\binom{\ell_{\mathrm{core}}}2^{-1/2}
 \ge\frac{\cst}{\ell_{\mathrm{core}}}.
\]
Let $j_-$ be the left endpoint of the ambient interval and $V_j$
the diagonal at $j$. Extend both vectors by zero at $j_--1$.
Then $D_{j_--1,j_-}=0$ and
\begin{align*}
 D_{j,j+1}-D_{j-1,j}
 &=\psi_j(\widetilde\psi_{j+1}+\widetilde\psi_{j-1})
   -\widetilde\psi_j(\psi_{j+1}+\psi_{j-1})\\*
 &=\big((\widetilde w-V_j)-(w-V_j)\big)\psi_j\widetilde\psi_j .
\end{align*}
Summation and $\sum_k|\psi_k\widetilde\psi_k|\le\|\psi\|\|\widetilde\psi\|=1$ give
\begin{equation}\label{s6:wronskian}
   D_{j,j+1}=(\widetilde w-w)
       \sum_{k=j_-}^{j}\psi_k\widetilde\psi_k,\qquad
   |D_{j,j+1}|\le |\widetilde w-w|.
\end{equation}
For fixed $i$ the recurrence in the second index is
\begin{align}
 D_{i,j+1}
 &=\psi_i\big((\widetilde w-V_j)\widetilde\psi_j-\widetilde\psi_{j-1}\big)
   -\widetilde\psi_i\big((w-V_j)\psi_j-\psi_{j-1}\big) \notag\\*
 &=(w-V_j)D_{ij}-D_{i,j-1}+(\widetilde w-w)\psi_i\widetilde\psi_j . \label{s6:minor-recurrence}
\end{align}
Start with $D_{ii}=0$ and $|D_{i,i+1}|\le|\widetilde w-w|$ by \eqref{s6:wronskian}.
Let $A=2B_{\mathrm{diag}}+4$. The two shifts in the Jacobi matrix
are contractions, so $|w|\le B_{\mathrm{diag}}+1+1$ and
$|w-V_j|\le A-2$. For $r=j-i\ge1$, induction in \eqref{s6:minor-recurrence}
using $|\psi_i\widetilde\psi_j|\le1$ gives
\[
 |D_{i,j+1}|\le\big((A-2)A^r+A^{r-1}+1\big)|\widetilde w-w|
 \le A^{r+1}|\widetilde w-w|.
\]
Thus \eqref{s6:minors} yields
$|\widetilde w-w|\ge\cst A^{-\ell_{\mathrm{core}}}/\ell_{\mathrm{core}}
\ge e^{-\C\ell_{\mathrm{core}}}$.
\end{proof}

Taking $J_{\mathrm{core}}$ to be the entire interval of length
$r$ in \eqref{s6:core-gap} of Lemma~\ref{lem:core-gap} recovers the Jacobi spacing bound $e^{-\C r}$ from \eqref{s4:spacing}, including
bounded changes to the two endpoint diagonals. The gain from
a smaller common core is important when the cuts are far from
the mass of both eigenvectors.

For $D=D_{I,\mathrm{ref}}$, consider a selected level $w$ of
the untruncated matrix at a real phase
$x=Y_I+O_E(N^{-c_0})$. The level remains $O_E(N^{-c_0})$ from
$E$ by the Lipschitz bound, so $(x,w)$ belongs to the domain of
\eqref{schur:exact} at $Y_I$. The complementary equation in \eqref{s4:lift} for a
normalized eigenvector $\psi$ is
\begin{equation}\label{s6:outside}
 P^\perp\psi=-B_D^{-1}P^\perp H_D\Psi\,\Psi^{\mathsf T}\psi .
\end{equation}
The columns of $\Psi$ and the sources $P^\perp H_D\Psi$ are
supported within $o(S)$ of zero by \eqref{s4:frame} and \eqref{assign:assign}.
The source supports have distance at least $S/8$ from
$D\setminus[-S/4,S/4]$. Since $\Rloc=o(S)$ by \eqref{s6:lengths}, the entrywise
estimate \eqref{schur:rate} of Lemma~\ref{lem:resolvent} and the bounded source norm give, upon substitution in \eqref{s6:outside},
\[
 \|\chi_{D\setminus[-S/4,S/4]}\psi\|
 \le\C_E\big(|D|^2 e^{-2\cst_E S/8}\big)^{1/2}
 =\exp\{-\cst_E S/8+O_E(\log S)\}\le e^{-\cst_E' S} .
\]
Indeed $P\psi$ vanishes there and at most $|D|^2$ entries occur in the
restricted resolvent. Since the last bound is below $1/4$ and the
core has length at most $S/2+1$, by \eqref{s6:core-gap} of Lemma~\ref{lem:core-gap}
the selected real gaps are at least $e^{-\C_E S}$. Weyl's inequality
and \eqref{s5:tail} give for each truncated gap the lower bound
\[
 e^{-\C_E S}-2\C_E e^{-\cst S^4}
 =e^{-\C_E S}(1-2\C_E e^{-\cst S^4+\C_E S})\ge e^{-\C_E S}/2 .
\]

Absorbing $1/2$ into the exponent by increasing $\C_E$, we see that
at the crossing of one truncated level the other selected levels are at
distance at least $e^{-\C_E S}$ from $E$. The unselected levels remain at
distance at least $N^{-6b}/2-O_E(N^{-c_0})$
by Weyl's inequality. Let $\widetilde\lambda$ denote the ordered truncated
branch through $(f_{Il'}(E),E)$. The uniform Lipschitz bound from \eqref{s5:reciprocal} gives
\[
 e^{-\C_E S}\le
 |\widetilde\lambda(f_{Il}(E))-\widetilde\lambda(f_{Il'}(E))|
 \le \C_v |f_{Il}(E)-f_{Il'}(E)|,
\]
hence
\begin{equation}\label{s6:phase-gap}
 |f_{Il}(E)-f_{Il'}(E)|\ge e^{-\C_E S}
\end{equation}
for $l\ne l'$,
enlarging $\C_E$ if necessary. Since both inverse charts come
from the same interval, the translation to the standard box
cancels in their difference by \eqref{s5:origins}. Taking zero shift in
\eqref{germs:g} of Lemma~\ref{lem:germs} preserves the lower bound up to a factor
$9/10$ on every disk $|w-E|\le N^{-\zeta}$ with fixed $\zeta>0$.
For $|x-Y_I|\le N^{-\zeta}$ let $w=\lambda_{Il}(x)$ and
$w'=\lambda_{Il'}(x)$. By \eqref{assign:chart} and the derivative bounds,
\[
 |w-E|=|\lambda_{Il}(x)-\lambda_{Il}(f_{Il}(E))|
 \le\C_E(N^{-\zeta}+\C_E N^{-c_0})\le N^{-\min(c_0,\zeta)/2},
\]
with the same estimate for $w'$. Comparing the two inverse phases at $w$ via
\begin{equation}\label{s6:chart-distance}
   |f_{Il}(w)-f_{Il'}(w)|
    =|f_{Il'}(w')-f_{Il'}(w)|\le \C_E|w'-w|
\end{equation}
gives, by \eqref{s6:phase-gap} and \eqref{germs:g}, the complex separation
\begin{equation}\label{s6:level-gap}
 |\lambda_{Il}(x)-\lambda_{Il'}(x)|\ge e^{-\C_E S}
\end{equation}
on the stated phase disk.

\subsection{Uniform comparison in a physical interval}

\paragraph{Scale hierarchy guide.}
Fix an admissible $b$ and the exponent $\delta_b$ in
\eqref{assign:sep}. We use
\begin{align}
 S^2 &\ll N^{\delta_b}, \notag\\*
 e^{-\cst S^2}&\ll e^{-\C S}\ll N^{-12b}\ll N^{-11b}
                 \ll N^{-10b}\ll N^{-7b}\ll N^{-6b}. \label{s6:comparison-scales}
\end{align}
Indeed $S^2/N^{\delta_b}=N^{-\delta_b+o(1)}$ and the ratio of
the comparison error to the spacing is $e^{-\cst S^2+\C S}=o(1)$.
For offsets $N^{-12b}$, phase radius $N^{-11b}$ and energy radius $N^{-10b}$,
\[
 \frac{N^{-12b}+N^{-11b}}{N^{-10b}}=N^{-2b}+N^{-b},\qquad
 \frac{N^{-10b}}{N^{-7b}}=N^{-3b},\qquad
 \frac{N^{-7b}}{N^{-6b}/4}=4N^{-b}.
\]

For a real reference phase $x_*$ let $\theta_{I,n}$ be the lift
of $x_*+n\alpha-Y_I$ nearest zero. Consider a physical interval
$D$ of polynomial length with the endpoint signs and mark
avoidance of Section~\ref{sec:multischur}. Require each endpoint
to be farther than $3S^2$ from every integer $n$ with
$|\theta_{I,n}|\le N^{-7b}$ for some $I$, including integers
outside $D$. If two such pairs have $|n-n'|\le10N^{\delta_b}$, then
\[
 \|Y_I-Y_J-(n-n')\alpha\|_\T
 \le|\theta_{I,n}|+|\theta_{J,n'}|\le2N^{-7b}<N^{-b/2}.
\]
By \eqref{assign:sep} the pairs coincide. In a range of length $12S^2$
for a cut, the enlargement by $3S^2$ on both sides has length
$18S^2<N^{\delta_b}$. At most one center excludes at most $6S^2+1$
integers. One of the two remaining ranges has length at least
$3S^2-2\gg\Rloc$, allowing the $O_E(\Rloc)$ adjustment in
\eqref{s4:marks}. The intended lengths are much larger than $S^2$.
We call the resulting cuts and signs
\emph{admissible at $x_*$}. All reductions in the present
subsection use the fixed short spaces chosen at $x_*$.
The complex variables lie in
\begin{equation}\label{s6:domain}
        |z-x_*|\le N^{-11b},\qquad |w-E|\le N^{-10b}.
\end{equation}

\paragraph{Elimination of distant levels.}
In $S_D(z,w)$ from \eqref{schur:exact}, eliminate the groups
with $|\theta_{I,n}|>N^{-7b}$. By \eqref{assign:assign} and \eqref{assign:rootshift}
each of their short levels satisfies
\[
 |\lambda-E|\ge m_E|d|/4
 \ge(m_E/4)(|\theta_{I,n}|-\C_E N^{-c_0})\ge m_E N^{-7b}/8.
\]
The short matrices at $x_*$ are real symmetric. Varying $(z,w)$ from $(x_*,E)$ using \eqref{s4:variation}
and adding the error in \eqref{schur:exact} costs
\begin{align}
 &O_E\bigl(N^{-11b}+N^{-10b}+e^{-\cst_E\Rloc}\bigr) \notag\\*
 &\qquad=N^{-7b}O_E\bigl(N^{-4b}+N^{-3b}
         +e^{7b\Tlog-\cst_E\Rloc}\bigr)=o(N^{-7b}) \label{s6:far-error}
\end{align}
in operator norm. For each diagonal block $A_{\mathrm{blk}}$ to be eliminated,
the Neumann series and \eqref{s6:far-error} therefore give
\begin{equation}\label{s6:far-inverse}
    \|A_{\mathrm{blk}}^{-1}\|\le (m_E N^{-7b}/8-o(N^{-7b}))^{-1}\le\C_E N^{7b}.
\end{equation}
Between distinct groups
at positions $n,n'$ the off-diagonal blocks have norm at most
$\C_E e^{-\cst_E|n-n'|}$ by Lemma~\ref{lem:resolvent} (see \eqref{schur:rate}), since
$|n-n'|\ge N^{\delta_b}$ and the supports lie within $o(S)$ of
their positions.

Suppose $|D|\le N^{B_{\mathrm{vol}}}$ with $B_{\mathrm{vol}}>0$
fixed. Denote the groups to be eliminated by $\mathcal F$ and
the remaining groups by $\mathcal B$. Decompose
$(S_D)_{\mathcal F\mathcal F}=A+U$ with $A$ block diagonal
and $U$ off-diagonal. The Schur correction to
$(S_D)_{\mathcal B\mathcal B}$ has the formal Neumann expansion
\begin{equation}\label{s6:elimination}
 -(S_D)_{\mathcal B\mathcal F}
   \sum_{p\ge0}(-A^{-1}U)^p A^{-1}(S_D)_{\mathcal F\mathcal B}.
\end{equation}
For $j=p+2$ let $\pi=(n_0=n,n_1,\ldots,n_{j-1},n_j=n')$
be a path with intermediate groups in $\mathcal F$ and distinct
successive positions. By \eqref{s6:far-inverse} its term $T_\pi$ satisfies
\begin{align*}
 L_\pi&:=\sum_{i=1}^j|n_i-n_{i-1}|
   \ge\max\{|n-n'|,jN^{\delta_b}\}
   \ge (|n-n'|+jN^{\delta_b})/2,\\*
 \|T_\pi\|&\le(\C_E N^{7b})^{j-1}\C_E^j e^{-\cst_E L_\pi}.
\end{align*}
Each group contains at least one active site of $D$, so there are at most
$|D|^{j-1}\le N^{(j-1)B_{\mathrm{vol}}}$ choices of the intermediate groups.
Thus, enlarging $\C_E$,
\begin{equation}\label{s6:paths}
 \sum_{\pi=(n_0,\ldots,n_j)}\|T_\pi\|
 \le e^{-\cst_E|n-n'|/2}
     \bigl(\C_E N^{B_{\mathrm{vol}}+7b}
                    e^{-\cst_E N^{\delta_b}/2}\bigr)^j .
\end{equation}
With $r_{\mathrm{far}}=\C_E N^{B_{\mathrm{vol}}+7b}e^{-\cst_E N^{\delta_b}/2}$,
\begin{align*}
 \max_n\sum_{n'}\|(A^{-1}U)_{nn'}\|
 &\le\C_E |D|N^{7b}e^{-\cst_E N^{\delta_b}}\le r_{\mathrm{far}},\\*
 \log r_{\mathrm{far}}&=-\cst_E N^{\delta_b}/2+O_{E,B_{\mathrm{vol}}}(\log N)
 \le -\cst_E N^{\delta_b}/3 .
\end{align*}
The Neumann series $\sum_{j\ge0}(-A^{-1}U)^j$ converges uniformly in the block row norm.
The elimination is holomorphic and the correction at $(n,n')$ has norm at most
\[
 e^{-\cst_E|n-n'|/2}\sum_{j\ge2}r_{\mathrm{far}}^j
 =e^{-\cst_E|n-n'|/2}\frac{r_{\mathrm{far}}^2}{1-r_{\mathrm{far}}}
 \le e^{-\cst_E|n-n'|/2-\cst_E N^{\delta_b}/2}.
\]
For the reduced matrix $M$ the block determinant identity gives
$\det S_D=\det A\,\det(1+A^{-1}U)\det M$.
Both prefactors are nonzero, so by \eqref{schur:exact} the reduced
and physical determinants differ by a holomorphic unit.

\paragraph{Which groups remain.}
The remaining groups are in bijection with the \emph{occurrences}
\begin{equation}\label{s6:occurrence}
       (I,n),\qquad n\in D,\qquad |\theta_{I,n}|\le N^{-7b}.
\end{equation}
For a remaining group, \eqref{assign:assign} puts its sites within
$o(S)$ of $n$, so the endpoint condition implies $n\in D$.
Conversely, for each listed pair the interval $n+D_{I,\mathrm{ref}}$
is contained in $D$. Its endpoint signs are valid at $x_*$ because
$|\theta_{I,n}|\le N^{-7b}$ and the signs were selected with
tolerance $\sigma_{\mathrm{end}}$ in \eqref{s4:tolerance}. For a translated
$4\rho$ mark at $s$, the distance to its defining phase in the original
coordinates increases by at most $|\theta_{I,n}|$, so
$4\rho+N^{-7b}<8\rho$. The endpoints thus retain clearance $6\Rloc$.
For a selected level $\lambda$ on $D_{I,\mathrm{ref}}$ the real phase
Lipschitz bound gives
\[
 |\lambda(Y_I+\theta_{I,n})-E|
 \le \C_E N^{-c_0}+\|v'\|_\infty N^{-7b}=o(N^{-6b}).
\]
If the interval contained no active site, the short determinant
would be $1$, contradicting \eqref{schur:exact} at this eigenvalue.
If the assignment of such a site is $(J,n')$, then
$|n'-n|=O(S^2)$ and
$\|Y_I-Y_J-(n-n')\alpha\|_\T=O_E(N^{-b})$.
By \eqref{assign:sep} the only possibility is $(J,n')=(I,n)$.
All sites assigned to $(I,n)$ belong to the translated interval
by \eqref{assign:assign}. The bijection thus uses only the
short spaces at $x_*$.

\paragraph{The monic factor at an occurrence.}
Denote by $M_{I,n}$ the diagonal block of the reduced matrix at
$(I,n)$. Uniformly on the polydisk \eqref{s6:domain} there is a nonvanishing
holomorphic function $U_{I,n}$ with
$|U_{I,n}|+|U_{I,n}|^{-1}\le N^{\C_E}$ such that
\begin{equation}\label{assign:factor}
 \det M_{I,n}(z,w)=
 U_{I,n}(z,w)\prod_{l=1}^{k_I}
    \bigl(w-\lambda_{Il}(z+n\alpha)\bigr)
          +O_E(e^{-\cst_E S^2}).
\end{equation}
Here the lift of $z+n\alpha$ is taken near $Y_I$.
To verify the factorization, put $D'=n+D_{I,\mathrm{ref}}$ and
let $F$ be the active sites of the group. Compare $(S_D)_{FF}$
with the physical Schur matrix $S_{D'}$ by \eqref{schur:physical}.
For $s\in F$ both matrices use the same local boxes, local
signs and frames at $x_*$. The physical endpoint signs of $D'$ are those chosen
at $Y_I$. The distance of the assigned supports from the new cuts
is at least $S^2-O_E(\Rloc)-o(S)\ge S^2/2$. Adding the diagonal
correction from \eqref{s6:elimination}, bounded by summing \eqref{s6:paths}, gives on the polydisk
\begin{equation}\label{s6:block-error}
 \|M_{I,n}-S_{D'}\|\le
 \C_E(e^{-\cst_E S^2/2}+e^{-\cst_E N^{\delta_b}})
       =O_E(e^{-\cst_E' S^2}).
\end{equation}
For $k=O_E(1)$ columns denote $M_{I,n}=[u_i]$ and $S_{D'}=[v_i]$.
Telescoping one column at a time and expanding over permutations give
\begin{align*}
 |\det M_{I,n}-\det S_{D'}|
 &\le\sum_{i=1}^k
 |\det[v_1,\ldots,v_{i-1},u_i-v_i,u_{i+1},\ldots,u_k]|\\*
 &\le k\,k!\,N^{(k-1)\C_E}\|M_{I,n}-S_{D'}\|\\*
 &\le \exp(-\cst_E' S^2+O_E(\log N))=O_E(e^{-\cst_E''S^2}).
\end{align*}

Use the larger circle $|w-E|=N^{-6b}/4$ for the physical
matrix of the translated reference interval alone. For each short
level $\lambda=\mu_{s,j}(x_*)$ assigned to $(I,n)$,
\eqref{assign:assign} and the choice of $d=d_{s,j}=o(1)$ in \eqref{assign:rootshift} give
\begin{align*}
 |d|&\le|\theta_{I,n}|+\C_E N^{-c_0}\le2N^{-7b},\\
 |\lambda-E|&=|\mu_{s,j}(x_*)-\mu_{s,j}(x_*+d)|\\
       &\le \|v'\|_\infty |d|=O_E(N^{-7b}).
\end{align*}
Hence, by \eqref{s4:annulus}, \eqref{schur:unit} applies on the circle and its
interior at $|z-x_*|\le N^{-11b}$. In translated coordinates let
$z_{I,n}=Y_I+\theta_{I,n}+z-x_*$ and denote the physical and truncated
matrices on $D_{I,\mathrm{ref}}$ by $H(z_{I,n}),\widetilde H(z_{I,n})$.
By the count following \eqref{s6:annulus}, at $Y_I$ the circle encloses $k_I$ eigenvalues of $H(Y_I)$,
with all other levels outside $|w-E|\le N^{-6b}/2$. Thus on
the circle
\begin{equation}\label{s6:circle-gap}
 \operatorname{dist}(w,\operatorname{spec}H(Y_I))
 \ge N^{-6b}/4-\C_E N^{-c_0}\ge N^{-6b}/8 .
\end{equation}
Since, by the phase bound in \eqref{s6:occurrence} and Fourier decay as in \eqref{s5:tail},
\begin{align*}
 &\|H(z_{I,n})-H(Y_I)\|+\|H(z_{I,n})-\widetilde H(z_{I,n})\|\\
 &\qquad\le\C_E(N^{-7b}+e^{-\cst S^4})=o(N^{-6b}),
\end{align*}
the resolvent identity with \eqref{s6:circle-gap} gives, for $H_t$ on the
two line segments joining these matrices in order,
\[
 \|(w-H_t)^{-1}\|\le
 \frac{8N^{6b}}{1-8N^{6b}\|H_t-H(Y_I)\|}\le16N^{6b}.
\]
The trace of the Riesz projection is continuous and integer-valued
along both segments, hence equals $k_I$. For the truncated matrix,
\[
 |\lambda_{Il}(z_{I,n})-E|
 \le\C_E|z_{I,n}-f_{Il}(E)|
 \le\C'_E(N^{-7b}+N^{-11b}+N^{-c_0})=o(N^{-6b}).
\]
The characteristic equation holds on these charts by analytic continuation
from the real interval. By \eqref{s6:chart-distance} and \eqref{s6:level-gap}
the $k_I$ values $\lambda_{Il}(z+n\alpha)$ are distinct, so they exhaust the
enclosed levels.

On the circle, the power sum of order $1\le j\le k_I$ is
$(2\pi\mathrm{i})^{-1}\oint w^j\operatorname{Tr}((w-H)^{-1})\,\dd w$
by the argument principle. Denote the two resolvents at $z_{I,n}$ by
$R,\widetilde R$. By the resolvent identity in dimension $O(S^2)$,
\begin{align}
 \big|\operatorname{Tr}(R-\widetilde R)\big|
 &=\big|\operatorname{Tr}\big(R(H(z_{I,n})-\widetilde H(z_{I,n}))\widetilde R\big)\big| \notag\\*
 &\le |D'|\|R\|\,\|H(z_{I,n})-\widetilde H(z_{I,n})\|\|\widetilde R\| \notag\\*
 &\le\C_E S^2 N^{12b}e^{-\cst S^4}. \label{s6:traces}
\end{align}
Use a tilde for the truncated power sums and elementary symmetric
functions. Since $|w|^j\le(1+|E|)^{k_I}$, \eqref{s6:traces} and
Newton's identities give
\begin{align*}
 |p_j-\widetilde p_j|&\le (N^{-6b}/4)(1+|E|)^{k_I}
       \sup_{|w-E|=N^{-6b}/4}|\operatorname{Tr}(R-\widetilde R)|
       \le\C_E S^2N^{12b}e^{-\cst S^4},\\*
 j|e_j-\widetilde e_j|&\le\sum_{i=1}^j\big(
 |p_i|\,|e_{j-i}-\widetilde e_{j-i}|+
 |\widetilde e_{j-i}|\,|p_i-\widetilde p_i|\big)
 \le\C_E S^2N^{12b}e^{-\cst S^4}.
\end{align*}
The last inequality follows inductively from $e_0=\widetilde e_0=1$,
$|p_i|\le k_I(1+|E|)^i$ and
$|\widetilde e_i|\le\binom{k_I}{i}(1+|E|)^i$.
Including the unit in \eqref{schur:unit}, \eqref{s6:accuracy} gives
\[
 S^2N^{12b+\C_E}e^{-\cst S^4+\cst_E S^2}
 =\exp(-\cst S^4+O_E(S^2+\log N))=o(1).
\]
The comparison of Schur matrices in \eqref{s6:block-error} now gives, as in \eqref{s4:factor},
\eqref{assign:factor}.

\paragraph{Individual labels within a diagonal block.}
When $|\theta_{I,n}|\le N^{-12b}$, the same bound with \eqref{assign:chart} gives
$|\lambda_{Il}(z+n\alpha)-E|\le\C_E(N^{-12b}+N^{-11b}+N^{-c_0})=O_E(N^{-11b})$
for $|z-x_*|\le N^{-11b}$.
On a circle $|w-\lambda_{Il}|=e^{-\cst' S^2}$ with $\cst'>0$ small,
\begin{align*}
 |w-E|&\le e^{-\cst' S^2}+\C_E N^{-11b}<N^{-10b}
                       \qquad\text{by \eqref{s6:comparison-scales}},\\*
 |w-\lambda_{Il'}|&\ge e^{-\C_E S}-e^{-\cst' S^2}
                \ge e^{-\C_E S}/2\quad(l'\ne l)
                       \qquad\text{by \eqref{s6:level-gap}}.
\end{align*}
The disks are disjoint. The leading term in \eqref{assign:factor} thus has modulus at least
\begin{equation}\label{s6:circle}
     N^{-\C_E}e^{-\cst' S^2}
           \bigl(e^{-\C_E S}/2\bigr)^{k_I-1}.
\end{equation}
For $\cst'<\cst_E$ with $\cst_E$ the error rate in
\eqref{assign:factor}, the ratio of the error to this lower
bound is at most
\begin{equation}\label{s6:root-error}
 \exp\bigl(-(\cst_E-\cst')S^2+O_E(S+\log N)\bigr)=o(1).
\end{equation}
Rouch\'e's theorem gives a single simple zero in each disk.
The holomorphic implicit function theorem gives a local root,
which stays in the corresponding moving disk by continuity.
Uniqueness in each disk identifies the local roots on overlaps.
The resulting holomorphic roots are the levels of one diagonal
block before restoring the couplings to the other occurrences.
All estimates on the phase and energy polydisk tolerate fixed
multipliers of the radii for sufficiently large $N$.

\subsection{Inverse phases in long physical intervals}

\paragraph{Scale hierarchy guide.}
Let $b_0$ be admissible and choose
$0<a<\min(\delta_{b_0}/4,b_0/4)$. For every fixed $0<b\le b_0$
we have
\begin{align}
 S^2&\ll N^{a/2}\ll N^a\ll N^{\delta_{b_0}}, \notag\\*
 e^{-\cst N^a}&\ll e^{-\cst S^2}\ll e^{-\C S}
    \ll N^{-13b_0}\ll N^{-12b_0}\ll N^{-b_0/2}. \label{s6:anchor-scales}
\end{align}
The reference radius $S^2$ fixes the charts. Recentering by at most
$N^{a/2}$ costs $N^{a/2}/N^a=N^{-a/2}$ of the physical scale.
Separation here is at $b_0$, even when the short spaces are chosen at $b$.
For the two accuracies and the phase and energy radii,
\[
 \frac{e^{-\cst N^a}}{e^{-\cst S^2}}=e^{-\cst N^a(1-o(1))},\qquad
 \frac{N^{-13b_0}}{N^{-12b_0}}=N^{-b_0},\qquad
 \frac{N^{-12b_0}}{N^{-b_0/2}}=N^{-23b_0/2}.
\]

From now on use $i=(I,l)$ for an individual level and abbreviate
$f_i=f_{Il}$ and $\lambda_i=\lambda_{Il}$. Fix for each $I$
a physical interval $D_I$ about zero of nominal radius $N^a/4$
with admissible cuts and signs at phase $Y_I$ and exponent
$b_0$. Its endpoints need only be moved by $O_E(\Rloc)$,
since \eqref{assign:sep} excludes all other occurrences in
the range at exponent $b_0$.

Let $D$ be any interval of length at most $2N^a$ with
admissible cuts and signs at a real phase $x_*$ and exponent
$b\in(0,b_0]$. Assume
\begin{equation}\label{s6:recentering}
 |d|\le N^{a/2},\qquad d\in D,\qquad
 \operatorname{dist}(d,\partial D)\ge N^a/10,\qquad
 \|x_*+d\alpha-Y_I\|_{\T}\le N^{-12b}.
\end{equation}
The phase at site $d$ is denoted by $u$, so the physical
matrix is $H^t_{u-d\alpha,D}$. The choice $d=0$, $x_*=Y_I$
and $b=b_0$ includes $D_I$. Phase differences use the lift at
$Y_I$.

\begin{lemma}\label{lem:anchors}
For $|u-Y_I|\le2N^{-13b_0}$ the levels of $H^t_{u-d\alpha,D}$
in $|w-E|\le N^{-12b_0}$ are exactly $k_I$ simple holomorphic
branches $\lambda_i^D(u)$ with
\begin{equation}\label{s6:branch}
 |\lambda_i^D(u)-\lambda_i(u)|\le e^{-\cst S^2},\qquad
 \cst_E\le |(\lambda_i^D)'(u)|\le\C_E .
\end{equation}
Each branch takes the value $E$ at a unique point $X_i^D$
in the phase disk, with $X_i^D\in\R$. For $X_i=X_i^{D_I}$
one has
\begin{equation}\label{anchors:comparison}
 |X_i-f_i(E)|\le e^{-\cst S^2},\qquad
 |X_i^D-X_i|+
 \sup_{\substack{u\in\R\\|u-Y_I|\le2N^{-13b_0}}}
 |\lambda_i^D(u)-\lambda_i^{D_I}(u)|\le e^{-\cst N^a}.
\end{equation}
In particular, on the real phase interval,
\begin{equation}\label{anchors:both}
 \cst_E|u-X_i|-e^{-\cst N^a}
       \le |\lambda_i^D(u)-E|\le \C_E|u-X_i|+e^{-\cst N^a}.
\end{equation}
For each fixed $0<\epsilon<a$, in particular $p=a/20$,
a phase or energy error at most $e^{-N^\epsilon}$ thus gives
an error $O_E(e^{-N^\epsilon})$ in the other variable.
\end{lemma}

\begin{proof}
We first work on $|u-Y_I|\le8N^{-13b_0}$, $|w-E|\le N^{-12b_0}$.
In the lift at $x_*$ we have by \eqref{s6:recentering}
\begin{equation}\label{s6:phase-range}
 |u-d\alpha-x_*|\le 8N^{-13b_0}+N^{-12b}
                    \le 2N^{-12b}=o(N^{-11b}).
\end{equation}
Thus $(I,d)$ is retained by \eqref{s6:occurrence} and \eqref{assign:factor} applies,
since $N^{-12b_0}=o(N^{-10b})$. For every other remaining group
$(J,n)$, the inequality $|n-d|\le2N^a$ and \eqref{assign:sep}
at $b_0$ give
\[
    \|Y_I+(n-d)\alpha-Y_J\|_{\T}\ge N^{-b_0/2}.
\]
Denote by $u_n$ the lift of $u+(n-d)\alpha$ at $Y_J$. By the retention
criterion \eqref{s6:occurrence}, \eqref{s6:phase-range} and \eqref{assign:chart}, for every label $j$ of $(J,n)$,
\begin{align*}
 |u_n-Y_J|&\le N^{-7b}+2N^{-12b},\\
 |u_n-f_j(E)|&\ge N^{-b_0/2}-8N^{-13b_0}-\C_E N^{-c_0}
                    \ge\tfrac12 N^{-b_0/2}.
\end{align*}
As $|\lambda_j(u_n)-E|\le\C_E(|u_n-Y_J|+N^{-c_0})=o(N^{-3b})$,
the derivative bound in \eqref{s6:slopes} gives
\[
 \tfrac12 N^{-b_0/2}\le |f_j(\lambda_j(u_n))-f_j(E)|
                   \le \C_E|\lambda_j(u_n)-E|.
\]
The reverse triangle inequality now gives
$|w-\lambda_j(u_n)|\ge (2\C_E)^{-1}N^{-b_0/2}-N^{-12b_0}\ge\cst_E N^{-b_0/2}$.
Thus \eqref{assign:factor} and the adjugate formula give
\begin{align}
 |\det M_{J,n}|&\ge N^{-\C_E}(\cst_E N^{-b_0/2})^{k_J}
                       -\C_E e^{-\cst_E S^2}\ge N^{-\C_1}, \notag\\*
 \|M_{J,n}^{-1}\|&\le N^{\C_1}\|\operatorname{adj}M_{J,n}\|
                         \le N^{\C_2}, \label{s6:exterior-inverse}
\end{align}
since a block of size $k=O_E(1)$ satisfies
$\|\operatorname{adj}M_{J,n}\|\le k(k-1)!\max(1,\|M_{J,n}\|)^{k-1}$
and $S^2/\log N\to\infty$. Write $M$ for the matrix after the
first elimination, $T$ for the block $(I,d)$ and $F$ for the
remaining exterior blocks. If $F$ is nonempty, let $A_F$ be
the block diagonal part of $M_{FF}$. For a block matrix $B=(B_{nm})$
Cauchy--Schwarz gives
\[
 \|Bv\|^2\le\sum_n\Big(\sum_m\|B_{nm}\|\|v_m\|\Big)^2
 \le\sum_{n,m}\|B_{nm}\|^2\,\|v\|^2 .
\]
With at most $|D|^2$ pairs and $|D|\le2N^a$, \eqref{s6:paths} and
\eqref{s6:exterior-inverse} therefore yield
\begin{align*}
 \|M_{FF}-A_F\|+\|M_{TF}\|+\|M_{FT}\|&\le\C N^a e^{-\cst N^{\delta_b}},\\*
 \|A_F^{-1}(M_{FF}-A_F)\|&\le \C N^{a+\C_2}e^{-\cst N^{\delta_b}}<1/2 .
\end{align*}
The Neumann series and multiplication of the three factors give
\begin{equation}\label{s6:second-elimination}
 \|M_{FF}^{-1}\|\le 2N^{\C_2},\qquad
 \|M_{TF}M_{FF}^{-1}M_{FT}\|
 \le \C N^{2a+\C_2}e^{-2\cst N^{\delta_b}}
 \le e^{-\cst' N^{\delta_b}}.
\end{equation}
By separation \eqref{assign:sep} at $b$ and $S^2=o(N^{\delta_b})$, the
correction in \eqref{s6:second-elimination} contributes at most
$N^{\C}e^{-\cst' N^{\delta_b}}$ to the determinant in \eqref{assign:factor}, with
\[
 \log\frac{N^{\C}e^{-\cst' N^{\delta_b}}}{e^{-\cst_E S^2}}
 =-N^{\delta_b}\big(\cst'-(\C\log N+\cst_E S^2)/N^{\delta_b}\big)
 \longrightarrow-\infty .
\]
By \eqref{schur:exact} the reduced determinant
has the physical zeros with multiplicity and equals
\begin{equation}\label{s6:target}
 U_{I,d}(u-d\alpha,w)\prod_{i=(I,l)}
     (w-\lambda_i(u))+O(e^{-\cst S^2}).
\end{equation}

By \eqref{assign:chart}, $|\lambda_i(u)-E|\le
\C_E(N^{-13b_0}+N^{-c_0})=o(N^{-12b_0})$. The mutual distances
are at least $g_{\mathrm{sep}}=e^{-\C_E S}$ by \eqref{s6:level-gap}. Set $R_{\mathrm{en}}=N^{-12b_0}$ and
$r_{\mathrm{iso}}=e^{-\cst' S^2}$ with $0<\cst'<\cst$, where $\cst$ is the rate
in the remainder of \eqref{s6:target}. On the outer circle $|w-E|=R_{\mathrm{en}}$ and on
each inner circle $|w-\lambda_i(u)|=r_{\mathrm{iso}}$, respectively, the ratios
of the remainder to the main term are bounded in modulus, as in \eqref{s6:circle} for the inner circles, by
\begin{align}
  &\C N^{\C_E}e^{-\cst S^2}(2/R_{\mathrm{en}})^{k_I}
   =\exp(-\cst S^2+O_E(\log N))=o(1), \notag\\*
  &\C N^{\C_E}e^{-(\cst-\cst')S^2}(2/g_{\mathrm{sep}})^{k_I-1}
   =\exp(-(\cst-\cst')S^2+O_E(S+\log N))=o(1). \label{s6:root-count}
\end{align}
Indeed $r_{\mathrm{iso}}=o(g_{\mathrm{sep}})$ and $\log N+S=o(S^2)$.
Rouch\'e's theorem on the outer circle and on each of the
inner circles counts precisely $k_I$ levels and identifies
one simple root per label. The roots are holomorphic in $u$
by local uniqueness and are real at real $u$ by self-adjointness.
For $|u-Y_I|\le2N^{-13b_0}$, the circle $|\zeta-u|=4N^{-13b_0}$
lies in $|\zeta-Y_I|\le6N^{-13b_0}$. Applying Cauchy's estimate
to $\lambda_i^D-\lambda_i$ there and using \eqref{s6:second} gives
\begin{align}
 |(\lambda_i^D)'(u)-\lambda_i'(Y_I)|
 &\le \tfrac14 N^{13b_0}r_{\mathrm{iso}}+2N^{-13b_0}\sup|\lambda_i''| \notag\\*
 &\le N^{13b_0}e^{-\cst' S^2}+N^{-13b_0+o(1)}=o(1). \label{s6:derivative}
\end{align}
Thus by \eqref{s6:derivative}, for $u\ne u'$ in this disk,
\begin{equation}\label{s6:secant}
 \frac{\lambda_i^D(u)-\lambda_i^D(u')}{u-u'}
 =\int_0^1(\lambda_i^D)'(u'+t(u-u'))\,\dd t
 =\lambda_i'(Y_I)+o(1).
\end{equation}
The lower bound on $|\lambda_i^\prime(Y_I)|$ gives injectivity
and the two-sided derivative bounds in \eqref{s6:branch}.
Let $u_0=f_i(E)$, $h=N^{-13b_0}$ and
$\sigma=\operatorname{sgn}\lambda_i'(Y_I)$. By \eqref{assign:chart},
$|u_0-Y_I|\le\C_E N^{-c_0}<h$. On the real interval,
$\sigma(\lambda_i^D)'\ge\cst_E$ and $|\lambda_i^D(u_0)-E|\le r_{\mathrm{iso}}$.
Hence
\[
 \pm\sigma(\lambda_i^D(u_0\pm h)-E)
 \ge-r_{\mathrm{iso}}+\int_0^h\sigma(\lambda_i^D)'(u_0\pm t)\,\dd t
 \ge-r_{\mathrm{iso}}+\cst_E h>0 .
\]
The unique crossing $X_i^D$ is real and satisfies
\[
 |X_i^D-f_i(E)|\le\frac{|\lambda_i^D(f_i(E))-E|}
 {\inf_{\text{real interval}}|(\lambda_i^D)'|}
 \le\C_E e^{-\cst S^2}=o(N^{-13b_0}),
\]
giving the first bound in \eqref{anchors:comparison} for $D_I$ at a reduced rate.

For the sharper comparison of physical levels, fix a real $u$
in the stated interval and a real unit eigenvector $\psi$ at
$w=\lambda_i^D(u)$. In the original short spaces let
$h=\Psi^{\mathsf T}\psi$. The Schur equations from \eqref{s4:schur} give $S_D h=0$
and $\|h\|^2=\langle\psi,P\psi\rangle\le1$. For every original group $(J,n)\ne(I,d)$,
back substitution gives
\begin{equation}\label{s6:coefficients}
                  \|h_{J,n}\|\le \C e^{-\cst|n-d|}.
\end{equation}
In fact, if $A$ indexes the groups removed in the first elimination,
the two equations to be solved, in this order, are
\begin{align}
 h_F&=-M_{FF}^{-1}M_{FT}h_T, \notag\\*
 h_A&=-(S_D)_{AA}^{-1}
        \big((S_D)_{AT}h_T+(S_D)_{AF}h_F\big). \label{s6:substitution}
\end{align}
Empty blocks are omitted. Expand both inverses about their block
diagonals. As in \eqref{s6:paths}, a path of $m$ edges from $n$ to $d$ changes from
$S_D$ to $M$ at most once. Its length is at least
$\max(|n-d|,mN^{\delta_b})$. Using half the decay for each
bound, we obtain
\begin{equation}\label{s6:path-sum}
 \|h_{J,n}\|\le e^{-\cst|n-d|/2}
       \sum_{m\ge1}(m+1)
        \big(\C N^{a+\C_3}e^{-\cst N^{\delta_b}/2}\big)^m .
\end{equation}
Here $m+1$ accounts for the possible change of matrix and
by \eqref{s6:exterior-inverse} and \eqref{s6:far-inverse}, $N^{\C_3}$ bounds the diagonal inverses in both expansions.
For $r_{\mathrm{path}}=\C N^{a+\C_3}e^{-\cst N^{\delta_b}/2}=o(1)$,
differentiating the geometric series gives
\[
 \sum_{m\ge1}(m+1)r_{\mathrm{path}}^m
 =\frac{1}{(1-r_{\mathrm{path}})^2}-1
 =\frac{2r_{\mathrm{path}}-r_{\mathrm{path}}^2}{(1-r_{\mathrm{path}})^2}
 \le 8r_{\mathrm{path}}.
\]

The complementary equation \eqref{s4:lift} gives
\[
          \psi=\Psi h-B_D^{-1}P^\perp H_D\Psi h .
\]
Each source in $P^\perp H_D\Psi$ has bounded norm and support
within $o(S)$ of its group center $n$ by \eqref{s4:frame} and \eqref{assign:assign}. For $|j-d|\ge N^a/25$,
either $|j-n|\ge |j-d|/2$ or $|n-d|\ge |j-d|/2$.
In the first case every source point $k$ satisfies
$|j-k|\ge |j-d|/2-o(S)\ge |j-d|/3$, so \eqref{schur:rate} of Lemma~\ref{lem:resolvent}
applies. In the second we use the coefficient bound \eqref{s6:coefficients}
and $\|B_D^{-1}\|\le 2N^{3b}$ by \eqref{s4:inverse}. In the first case
the frame vanishes at $j$ and the restricted row norm is at most
$\C |D|^{1/2}e^{-\cst|j-d|/3}$. Reducing the common rate to at most one
third of the two rates, summing over at most $|D|$ groups and taking
the Euclidean norm over the sites gives
\begin{align}
 \|\chi_{\{|j-d|\ge N^a/25\}}\psi\|
 &\le \C |D|^{3/2}\big(|D|^{1/2}+1+2N^{3b}\big)e^{-\cst N^a/25} \notag\\*
 &\le N^{\C}e^{-\cst N^a/25}\le e^{-\cst' N^a}. \label{s6:tail}
\end{align}
Take $L_{\mathrm{cut}}=\lfloor N^a/20\rfloor$ and translate the restriction to
$D_I$ by setting $\widetilde\psi_j=\mathbf1_{\{|j|\le L_{\mathrm{cut}}\}}\psi_{d+j}$.
Both cut bonds lie in the tail of \eqref{s6:tail}, strictly inside the respective
intervals by \eqref{s6:recentering}. As in \eqref{s2:commutator}, with $t_I$ denoting the signs of $D_I$,
\begin{align*}
 \|\widetilde\psi\|^2&=1-\sum_{j\in D:\,|j-d|>L_{\mathrm{cut}}}|\psi_j|^2
                 \ge 1-e^{-2\cst' N^a},\\*
 \|(H_{u,D_I}^{t_I}-w)\widetilde\psi\|^2
  &=\sum_{\pm}\bigl(|\psi_{d\pm L_{\mathrm{cut}}}|^2+
                     |\psi_{d\pm(L_{\mathrm{cut}}+1)}|^2\bigr)
    \le \C e^{-2\cst N^a}.
\end{align*}
By the spectral theorem some level $w'$ of $H_{u,D_I}^{t_I}$ satisfies
\[
 |w'-w|\le\|(H_{u,D_I}^{t_I}-w)\widetilde\psi\|/\|\widetilde\psi\|
 \le\C e^{-\cst N^a}.
\]
Since $|w'-E|\le \C e^{-\cst N^a}+r_{\mathrm{iso}}
+\C_E(N^{-13b_0}+N^{-c_0})=o(N^{-12b_0})$, \eqref{s6:root-count} gives
$w'=\lambda_j^{D_I}(u)$ for some $j$.
If $j\ne i$, then by \eqref{s6:level-gap}, \eqref{s6:branch} and \eqref{s6:anchor-scales}
\begin{equation}\label{s6:matching}
 e^{-\C_E S}\le|\lambda_j(u)-\lambda_i(u)|
 \le 2e^{-\cst S^2}+\C e^{-\cst N^a}=o(e^{-\C_E S}),
\end{equation}
a contradiction. Taking $u=X_i$ and using \eqref{s6:secant} now gives
\[
 \cst_E|X_i^D-X_i|\le|\lambda_i^D(X_i)-E|
 =|\lambda_i^D(X_i)-\lambda_i^{D_I}(X_i)|\le\C e^{-\cst N^a},
\]
which proves \eqref{anchors:comparison} upon decreasing $\cst$.
For $u\ne X_i$ the mean value theorem applied to $\lambda_i^{D_I}$ gives
a point $u_\circ$ between $u$ and $X_i$ with
\[
 \big||\lambda_i^D(u)-E|-|(\lambda_i^{D_I})'(u_\circ)|\,|u-X_i|\big|
 \le |\lambda_i^D(u)-\lambda_i^{D_I}(u)|.
\]
The bound holds also at $u=X_i$ with $u_\circ=X_i$.
Now \eqref{s6:branch} and \eqref{anchors:comparison} yield \eqref{anchors:both}.
In either direction the additional error divided by $e^{-N^\epsilon}$ is
$e^{-\cst N^a+N^\epsilon}=\exp[-N^a(\cst-N^{\epsilon-a})]=o(1)$.
\end{proof}

\section{From distant peaks to a finite graph of translations}\label{sec:graph}

In this section, we fix an energy $E$ in the full $\nu\vert_{\Pos}$-measure set
$G_{\mathrm{spec}}\subset\Pos$ determined by Theorem~\ref{thm:vp},
Lemma~\ref{lem:germs} and Section~\ref{sec:assign}. Assuming that a
polynomially bounded solution exhibits distant local maxima, we extract a
finite directed graph of translations between inverse phase curves and verify
its stability under a controlled loss of precision. This graph is tested
against the lattice obstruction in Section~\ref{sec:lattice}.

\paragraph{Scale hierarchy guide.}
For a center at distance $N$ from the origin and an admissible $b_0$ in
\eqref{assign:sep}, the choices $0<a<\min(\delta_{b_0},b_0)/4$
and $p=a/20$ give
\begin{equation}\label{s7:scales}
  S^2=N^{o(1)}\ll \Hpeak=\lfloor N^p\rfloor
      \ll N^{2p}\ll N^\kappa\ll N^{a/2}\ll N^a\ll N
      \qquad(2p<\kappa<a/2)
\end{equation}
since $2p=a/10<a/2$. Here $S^2$ is the reference radius,
$\Hpeak$ the cut radius and $N^a$ the scale of the physical interval.
For $|t|\le N^\kappa$, $(|t|+\Hpeak)/N^{a/2}=O(N^{\kappa-a/2})=o(1)$.
For every fixed $0<p<1/4$ the cut interval fits in a window of
radius $\lfloor N^{1/4}\rfloor$ about its center.

\subsection{A deterministic consequence of a failure of decay}
Fix $E$ in the intersection $G_{\mathrm{spec}}\subset\Pos$ of the relatively full
$\nu$-measure sets of Theorem~\ref{thm:vp},
Lemma~\ref{lem:germs} and Section~\ref{sec:assign}, including the
dyadic boundary estimate \eqref{s6:summability}. The energy conditions are Borel or admit
Borel subsets of the same measure by regularity.
We intersect with $\Sigma$ as well, since $\mathbf1_{\R\setminus\Sigma}(H_x)=0$
for every $x$ gives $\nu(\R\setminus\Sigma)=0$.
In particular $G_{\mathrm{spec}}$ is fixed before any choice of phase.
Fix $x$ and a nonzero polynomially bounded solution $u$ of $H_xu=Eu$.
For a translate of $u$ nonzero at the origin, the cuts in \eqref{s6:cut-gain}
give a witness in \eqref{s6:witness} at the translated phase for all large $N$.
For a center $r\in\Z$ and $y=x+r\alpha$ the covariance
\eqref{s1:covariance} holds componentwise,
\[
 ((H_y-E)T_ru)_l=((H_x-E)u)_{l+r}=0.
\]
At the origin we have $\|\mathbf U_0(u)\|>0$, even if $u_0=0$.

Suppose first that $u$ fails to decay exponentially.
For each $m\ge1$, boundedness of $e^{|j|/m}|u_j|$ would give
$|u_j|\le\C_m e^{-|j|/m}$ for all $j$. Thus the weighted sequence
is unbounded even after any finite set is removed. Since
$m\log(2+r)/r\to0$ for fixed $m$, we may choose $j=j_m$ with
$|j_m|$ strictly increasing so that
\begin{equation}\label{s7:peaks}
 |u_j|\ge e^{-|j|/m},\qquad
 \log(2+|j|)\le |j|/m.
\end{equation}
With $|u_j|\le\C_u(1+|j|)^{d_u}$, $\C_u\ge1$, \eqref{s7:peaks} yields
$-|j|/m\le\log|u_j|\le\log\C_u+d_u\log(1+|j|)$. For
$\sigma_j=m^{-1/2}$ we have $(m\sigma_j)^{-1}=m^{-1/2}\to0$, whence
\begin{equation}\label{s7:loss}
 \log(2+|j|)+\big|\log|u_j|\big|
 \le\C_u(\log(2+|j|)+|j|/m)
 =O_u(|j|/m)=o(\sigma_j|j|).
\end{equation}
Let $n$ maximize $|u_k|e^{-\sigma_j|k-j|}$ over $|k-j|\le |j|/2$.
Comparison with $k=j$ and \eqref{s7:loss} give
\[
 \sigma_j|n-j|\le
    \log\big(\C_u(1+2|j|)^{d_u}\big)-\log|u_j|
      =o(\sigma_j|j|).
\]
Hence $N=|n|=(1+o(1))|j|\to\infty$. Since
$|n-j|+N/4<|j|/2$, maximality gives
\begin{equation}\label{s7:envelope}
 \frac{|u_{n+l}|}{|u_n|}
 \le \exp\big(\sigma_j(|n+l-j|-|n-j|)\big)
 \le e^{\sigma_j|l|} \qquad (|l|\le N/4).
\end{equation}

The essential feature of these centers is a relative bound on a
shorter interval. Even for an exponentially decaying solution we
must consider the possibility of \hypertarget{rate:peak}{local maxima}
on a sequence of windows,
\[
 |u_n|=\max_{|l|\le\lfloor N^{1/4}\rfloor}|u_{n+l}|,\qquad
 N=|n|\longrightarrow\infty .
\]
Ties are included. For $N\ge1$ a zero maximum would force
$u_n=u_{n+1}=0$ and hence $u=0$. Either hypothesis therefore
provides a sequence of centers with $|u_n|>0$ and
\[
 \max_{|l|\le h}|u_{n+l}|\le e^{\eta_{\mathrm{pk}}h}|u_n|
 \qquad(0\le h\le\lfloor N^{1/4}\rfloor),
 \qquad \eta_{\mathrm{pk}}\longrightarrow0 .
\]
Indeed take $\eta_{\mathrm{pk}}=\sigma_j$ in \eqref{s7:envelope},
since $N^{1/4}\le N/4$ for large $N$, or take $\eta_{\mathrm{pk}}=0$
at a local maximum. In the latter case the size of $|u_n|$ is unrestricted.

At each $y\in\{x,x+n\alpha\}$ and for every fixed $0<p<1/4$
we now obtain a unit vector $w_y$ supported on
$[-\Hpeak,\Hpeak]$, $\Hpeak=\lfloor N^p\rfloor$, with
\begin{equation}\label{bridge:quasi}
             \|(H_y-E)w_y\|\le e^{-\cst_E\Hpeak}.
\end{equation}
Apply the packing estimate of Section~\ref{sec:charts} on
$D=[-\Hpeak,\Hpeak]$ with reference phase $x_*=y$,
$\rmk=\lfloor\Hpeak^{1/3}\rfloor$ and solution $T_ru$, $r=0,n$.
Here $w=E$ and the residual on $D^\circ$ vanishes.
Since $\rmk^{40}\ge2^{-40}\Hpeak^{40/3}>2\Hpeak+1$,
two marks for one label would give a nonzero solution of
\eqref{s3:differences} with $i=j$, in addition to $d=0$.
Thus the number of marks in $D$ is bounded by a constant $K_E$.
On each side between distances $\Hpeak/3$ and
$2\Hpeak/3$ from zero, at least
\[
 \Hpeak/3-2-K_E(2\cst_E\Hpeak+4)
 \ge \Hpeak/12-2-4K_E>0
\]
bonds have both sites at distance at least $\cst_E\Hpeak$ from all marks
and endpoints, taking $2(K_E+1)\cst_E\le1/4$.
For either site on such a bond,
\[
 d_j-\C_E\rmk(1+\mcut^{3/2})
 \ge\cst_E\Hpeak-\C_E\Hpeak^{1/3}(1+\Hpeak^{1/8})
 \ge\cst_E\Hpeak/2,
\]
since $1/3+1/8=11/24<1$. Thus \eqref{charts:walk} of Lemma~\ref{lem:iteration}
with zero residual bounds both amplitudes by $e^{-\cst_E'\Hpeak}$
times the maximum on $[-\Hpeak,\Hpeak]$.
Both $0$ and $1$ belong to the interval $[A,B]$ between the cuts
in the translated coordinates. For $V_r=\chi_{[A,B]}T_ru$ extended
by zero we therefore have
\[
 \|V_0\|\ge\|\mathbf U_0(u)\|,\qquad
 \|V_n\|\ge|u_n| .
\]
Since $\Hpeak\le\lfloor N^{1/4}\rfloor$, polynomial boundedness
at the origin and the relative bound from \eqref{s7:envelope}
or local maximality at $n$ give
\begin{align}
 \frac{\max_{|l|\le\Hpeak}|u_l|}{\|V_0\|}
 &\le \frac{\C_u(1+\Hpeak)^{d_u}}{\|\mathbf U_0(u)\|}
        =e^{o(\Hpeak)}, \notag\\*
 \frac{\max_{|l|\le\Hpeak}|u_{n+l}|}{\|V_n\|}
 &\le e^{\eta_{\mathrm{pk}}\Hpeak}=e^{o(\Hpeak)}. \label{s7:heights}
\end{align}
With the cuts chosen separately for $r=0,n$, the commutator identity
\eqref{s2:commutator} and \eqref{s7:heights} yield
\begin{align*}
 \frac{\|(H_y-E)V_r\|^2}{\|V_r\|^2}
 &=\sum_{l\in\{A-1,A,B,B+1\}}\frac{|u_{r+l}|^2}{\|V_r\|^2}\\*
 &\le 4 e^{-2\cst'_E\Hpeak+o(\Hpeak)}\le e^{-\cst'_E\Hpeak}.
\end{align*}
Here $\log4+o(\Hpeak)\le\cst'_E\Hpeak$ eventually for each fixed $p$.
Taking square roots proves \eqref{bridge:quasi} for $w_y=V_r/\|V_r\|$
with rate $\cst'_E/2$. Each cut is normalized by its
own retained mass, independently of the ratio $|u_n|/\|\mathbf U_0(u)\|$.

\subsection{Velocity classes and separation of occurrences}
Apply Section~\ref{sec:assign} to the chosen sequence $N$.
For a label $i=(I,l)$ denote its group by $I(i)=I$ and use the
abbreviations $f_i=f_{Il}$ and $\lambda_i=f_i^{-1}$.
The two slopes are $b_{i,\mathrm{inv}}=f_i'(E)$ and $v_i=1/b_{i,\mathrm{inv}}$. Both have
moduli bounded above and away from zero by \eqref{assign:chart}.
Passing to a subsequence fixes the finite set of labels. For each
pair we may further assume that
\begin{equation}\label{s7:class}
       \frac{-\log |b_{i,\mathrm{inv}}-b_{j,\mathrm{inv}}|}{\log N}
\end{equation}
has a limit in $[0,\infty]$, interpreting a zero difference as
$+\infty$ for the logarithmic quotient. Indeed for a nonzero difference
the quotient is bounded below by $-\log(2\C_E)/\log N\to0$, so each
subsequential limit is nonnegative. Place two labels in the
same class if the limit in \eqref{s7:class} is positive. Indeed if the limits for
$(i,j)$ and $(j,l)$ exceed $\theta>0$, then
$|b_{i,\mathrm{inv}}-b_{l,\mathrm{inv}}|\le 2N^{-\theta}$. The third
limit is at least $\lim(\theta-\log 2/\log N)=\theta$, proving
transitivity. Choose $\bvel>0$ smaller than every finite positive
limit, arbitrarily if there is none. Finiteness of the list gives
\begin{equation}\label{s7:within}
 |b_{i,\mathrm{inv}}-b_{j,\mathrm{inv}}|\le N^{-\bvel}
\end{equation}
within each class. For distinct classes
\begin{equation}\label{s7:speeds}
 |b_{i,\mathrm{inv}}-b_{j,\mathrm{inv}}|\ge N^{-o(1)},\qquad
 |v_i-v_j|=\frac{|b_{i,\mathrm{inv}}-b_{j,\mathrm{inv}}|}{|b_{i,\mathrm{inv}} b_{j,\mathrm{inv}}|}\ge N^{-o(1)} .
\end{equation}
Within a class the reciprocal identity also gives
$|v_i-v_j|\le\C_E N^{-\bvel}=o(1)$.
Since $\min_i |v_i|\ge\cst_E$ and $N^{-\bvel}/N^{-o(1)}\to0$,
each class has one sign and disjoint velocity ranges are strictly
ordered after a further subsequence. Both signs occur by the
finite-interval crossing count of Section~\ref{sec:assign}.

In Lemma~\ref{lem:germs}, if the reference intervals for $i,j$ have
origins $j_1,j_2$, respectively, then by \eqref{s5:origins}
\[
 f_i-f_j-s\alpha=(f_i+j_1\alpha)-(f_j+j_2\alpha)-(s+j_1-j_2)\alpha .
\]
The new shift $s'=s+j_1-j_2$ satisfies $|s'|\le|s|+O(S^2)$,
preserving polynomial bounds. Within each group $s'=s$. Choose
\begin{equation}\label{s7:choice}
  1000b_0<\min(c_0,\bvel,1),\qquad
  0<a<\tfrac14\min(\delta_{b_0},b_0),\qquad p=a/20
\end{equation}
with $b_0>0$ admissible in \eqref{assign:sep}. In particular
\[
 0<p=a/20<b_0/80<1/4,\qquad
 N^p/N^{1/4}=N^{p-1/4}\longrightarrow0.
\]
The exponents are now fixed along the subsequence. Thus
\eqref{bridge:quasi} applies for this $p$ after deleting a finite
initial segment.

An occurrence $(i,d)$ denotes label $i$ at the integer site $d$.
Its inverse phase in the original coordinates is $f_i(w)-d\alpha$.
For two distinct occurrences $(i,d),(j,d')$ of the same velocity
class with $|d|,|d'|\le 4N^a$, every fixed $\zeta>0$ gives
\begin{equation}\label{bridge:same}
 \inf_{r\in\Z}|f_i(w)-f_j(w)-(d-d')\alpha-r|
       \ge e^{-\C_E S}\qquad (|w-E|\le N^{-\zeta}).
\end{equation}
For distinct groups or distinct positions, \eqref{assign:sep} and
\eqref{assign:chart} give, since $|d-d'|\le8N^a<10N^{\delta_{b_0}}$
by \eqref{s7:choice},
\[
 \|f_i(E)-f_j(E)-(d-d')\alpha\|_\T
 \ge N^{-b_0/2}-2\C_E N^{-c_0}\ge N^{-b_0/2}/2 .
\]
Integrating \eqref{germs:u} of Lemma~\ref{lem:germs} on the segment
from $E$ to $w$ and using \eqref{s7:within} gives
\begin{align*}
 |(f_i-f_j)(w)-(f_i-f_j)(E)|
 &\le |w-E|\int_0^1 |(f_i'-f_j')(E+t(w-E))|\,\dd t\\*
 &\le \tfrac{11}{10}|b_{i,\mathrm{inv}}-b_{j,\mathrm{inv}}|\,|w-E|
 \le 2N^{-\bvel-\zeta}=o(N^{-b_0/2}).
\end{align*}
When both the group and position agree, the reference levels
are separated at $E$ by $e^{-\C_E S}$ according to \eqref{s6:phase-gap}.
Since $|f_i(E)-f_j(E)|\le 2\C_E N^{-c_0}<1/2$, its nearest integer is zero.
Applying \eqref{germs:g} of Lemma~\ref{lem:germs} with $s=0$ on the common
reference interval gives, for every $r\in\Z$,
\[
 |f_i(w)-f_j(w)-r|\ge\tfrac9{10}|f_i(E)-f_j(E)-r|
 \ge\tfrac9{10}e^{-\C_E S}.
\]
Increasing $\C_E$ absorbs the fixed factor.

\subsection{From a quasimode to a pair of physical roots}
For each $y$ in \eqref{bridge:quasi} take a physical box with both
endpoints between $2\Hpeak$ and $3\Hpeak$ from zero, using the cuts
and signs of Section~\ref{sec:assign} at $y$ with exponent $b_0$.
By \eqref{s7:scales} the $O_E(S^2)$ adjustments are $o(\Hpeak)$,
so $w_y$ misses the ends. For the resulting matrix $H$ the spectral theorem gives
\begin{align*}
 |w-E|&=\operatorname{dist}(E,\sigma(H))\le\|(H-E)w_y\|\le e^{-\cst_E\Hpeak}\\*
 &\le N^{-11b_0}\exp(11b_0\log N-\cst_E N^p/2)=o(N^{-11b_0})
\end{align*}
for some real eigenvalue $w$. At most one group remains after the elimination
in Section~\ref{sec:assign} by \eqref{s6:occurrence} and \eqref{assign:sep}, since the interval has length
$O(\Hpeak)=o(N^{\delta_{b_0}})$ by \eqref{s7:choice}. The determinant identity
\eqref{schur:exact} and invertibility of all eliminated blocks
exclude a zero-group configuration.

Let $(I,d)$ be the remaining group. Its diagonal determinant vanishes
at $w$. Dividing \eqref{assign:factor} by its nonvanishing factor
gives
\[
       \prod_{l=1}^{k_I}|w-\lambda_{Il}(y+d\alpha)|
              \le N^{\C_E}e^{-\cst_E S^2}.
\]
Since the $k_I$th power of the smallest factor is at most the
product, some label $i=(I,l)$ satisfies
\begin{equation}\label{s7:coarse}
 |w-\lambda_i(y+d\alpha)|
 \le \exp\left(\frac{\C_E\log N-\cst_E S^2}{k_I}\right)
 \le e^{-\cst_E' S^2},
\end{equation}
since $k_I$ is bounded. The derivative bound \eqref{s6:slopes} gives
\begin{align}
 |d|&\le3\Hpeak, \notag\\*
 \|y+d\alpha-f_i(E)\|_\T
  &=\|f_i(\lambda_i(y+d\alpha))-f_i(E)\|_\T \notag\\*
 &\le\C_E\big(|\lambda_i(y+d\alpha)-w|+|w-E|\big)
 \le e^{-\cst_E' S^2} \label{s7:phase}
\end{align}
after decreasing $\cst_E'$, since $|w-E|\le e^{-\cst_E\Hpeak}$ and $S^2=o(\Hpeak)$.

Translate $d$ to the origin by \eqref{s1:covariance}. Since $|d|+\Hpeak\le4\Hpeak=o(N^a)$,
the same vector fits strictly inside $D_I$ at phase $y+d\alpha$,
with its original residual. By \eqref{s7:phase} and \eqref{assign:chart},
\begin{equation}\label{s7:center}
 \|y+d\alpha-Y_I\|_\T\le e^{-\cst_E' S^2}+\C_E N^{-c_0}
                         =o(N^{-13b_0}).
\end{equation}
Let $u_*$ be the lift of $y+d\alpha$ at $Y_I$. The spectral theorem
now gives a level $w'$ of $D_I$ with
$|w'-E|\le e^{-\cst_E\Hpeak}=o(N^{-12b_0})$. By
\eqref{s7:center} and Lemma~\ref{lem:anchors}, $w'=\lambda_j^{D_I}(u_*)$ for some $j$
in the group. If $j\ne i$, then by \eqref{s7:coarse} and \eqref{s6:branch}, as in \eqref{s6:matching},
\begin{align*}
 e^{-\C_E S}
 &\le|\lambda_i(u_*)-\lambda_j(u_*)|\\
 &\le|\lambda_i(u_*)-w|+|w-E|+|E-w'|+|w'-\lambda_j(u_*)|\\
 &\le\C_E e^{-\cst_E' S^2},
\end{align*}
which is impossible. Thus $j=i$ and the lower bound in
\eqref{anchors:both} gives
\begin{equation}\label{s7:fine}
 \cst_E\|y+d\alpha-X_i\|_\T
 \le |w'-E|+e^{-\cst N^a}\le\C_E e^{-\cst_E\Hpeak}.
\end{equation}
Let $d_1,d_2$ denote the positions at $x,x+n\alpha$ and take $t=d_2-d_1$.
With the respective labels $i,j$, the triangle inequality in
\eqref{s7:fine} and the position bound in \eqref{s7:phase} give
\begin{align}
 \|X_j-X_i-(n+t)\alpha\|_{\T}
 &\le\|X_j-x-(n+d_2)\alpha\|_\T+\|x+d_1\alpha-X_i\|_\T \notag\\*
 &\le e^{-\cst_E'\Hpeak},\qquad |t|\le|d_1|+|d_2|\le6\Hpeak . \label{bridge:initial}
\end{align}
The error in \eqref{s7:coarse} identifies the label. The precision
in \eqref{bridge:initial} comes from the original residual in the longer box.

\subsection{Stability under a loss of precision}
For each ordered pair $(i,j)$ minimize the discrepancy
$\|X_j-X_i-(n+t)\alpha\|_\T$ over integers $|t|\le N^{a/2}$.
Let $t_{ij}$ attain the minimum $\Delta_{ij}$, resolving ties by
the smaller integer. Pass to a subsequence along which the two
quantities
\begin{equation}\label{s7:limits}
      \frac{\log(1+|t_{ij}|)}{\log N},\qquad
      \frac{\log(1+|\log\Delta_{ij}|)}{\log N}
\end{equation}
converge for every pair, allowing $+\infty$ in the second expression
and assigning $+\infty$ when $\Delta_{ij}=0$.
Choose $\kappa\in(2p,a/2)$ avoiding all first limits. Choose
$\beta\in(0,p/2)$ strictly below every positive second limit.
Such choices are possible by finiteness. The graph on the labels
has an edge $e:i\to j$ precisely when some integer $t_e$ satisfies
\begin{equation}\label{bridge:edge}
 |t_e|\le N^\kappa,\qquad
 \|X_j-X_i-(n+t_e)\alpha\|_\T\le e^{-N^\beta}.
\end{equation}
The edge in \eqref{bridge:initial} persists since
$6\Hpeak/N^\kappa=O(N^{p-\kappa})$ and $N^\beta/\Hpeak=O(N^{\beta-p})$
both tend to zero. For fixed $\beta'>0$ two different shifts $t,t'$
in the larger range with errors $\le e^{-N^{\beta'}}$ would imply,
by \eqref{eq:dc},
\begin{equation}\label{s7:unique}
 \gamma(2N^{a/2})^{-\tau}
 \le\|(t-t')\alpha\|_\T\le2e^{-N^{\beta'}}
 =o(N^{-a\tau/2}).
\end{equation}
Thus any such shift must be the unique minimizer.

Denote the limits of the two quantities in \eqref{s7:limits} by $\theta_{ij}^{\mathrm{sh}}$ and $\theta_{ij}^{\mathrm{err}}$, respectively.
By the choice of $\kappa$ and $\beta$, for every fixed
$0<\beta'\le\beta$ and all sufficiently large $N$,
\begin{align}
 |t_{ij}|\le N^\kappa &\quad\Longleftrightarrow\quad \theta_{ij}^{\mathrm{sh}}<\kappa, \notag\\*
 \Delta_{ij}\le e^{-N^{\beta'}}&\quad\Longleftrightarrow\quad \theta_{ij}^{\mathrm{err}}>0. \label{s7:stability}
\end{align}
Indeed $(1+|t_{ij}|)/N^\kappa=N^{\theta_{ij}^{\mathrm{sh}}-\kappa+o(1)}$
and $\theta_{ij}^{\mathrm{sh}}\ne\kappa$. If $\theta_{ij}^{\mathrm{err}}=0$,
then $1+|\log\Delta_{ij}|<N^{\beta'/2}$. Otherwise take
$\beta<r<\theta_{ij}^{\mathrm{err}}$ to get $|\log\Delta_{ij}|\ge N^r-1>N^\beta$, with the same convention
at zero. Since there are only finitely many label pairs, \eqref{s7:stability} shows that the graph is
eventually fixed and is unchanged
if $\beta$ is replaced by $\beta'$. For each edge, \eqref{s7:unique} and \eqref{s7:stability} give
\begin{equation}\label{s7:edge-loss}
 1+|t_e|=N^{\theta_{ij}^{\mathrm{sh}}+o(1)}=o(N^\kappa),
\end{equation}
although $t_e$ may
still depend on $N$.

To see that the graph is a partial injection, consider two edges
from $i$ to $j,j'$. Subtracting \eqref{bridge:edge} and applying
\eqref{anchors:comparison} of Lemma~\ref{lem:anchors} gives
\begin{equation}\label{s7:targets}
 \|f_j(E)-f_{j'}(E)-(t_{ij}-t_{ij'})\alpha\|_\T
 \le 2e^{-\cst S^2}+2e^{-N^\beta}\le\C_E e^{-\cst_E S^2}.
\end{equation}
Writing $h=t_{ij}-t_{ij'}$, we have $|h|\le2N^\kappa$ and by \eqref{assign:chart}
\begin{equation}\label{s7:groups}
 \|Y_{I(j)}-Y_{I(j')}-h\alpha\|_\T
 \le\C_E\big(e^{-\cst_E S^2}+N^{-c_0}\big)=o(N^{-b_0/2}).
\end{equation}
By \eqref{assign:sep} at $b_0$, $h=0$ and $I(j)=I(j')$.
Returning to \eqref{s7:targets} for $f_j,f_{j'}$ and using
$\C_E e^{-\cst_E S^2}=o(e^{-\C_E S})$ gives $j=j'$ by the
spacing within the group in \eqref{s6:phase-gap}. For $i,i'\to j$,
subtraction instead gives
\[
 \|X_i-X_{i'}+(t_{ij}-t_{i'j})\alpha\|_\T
 \le2e^{-N^\beta}.
\]
Replacing the two anchors by their inverse phases gives \eqref{s7:targets}
with $h=t_{i'j}-t_{ij}$. Now \eqref{s7:groups} and \eqref{assign:sep}
force $h=0$ and $I(i)=I(i')$, whence $i=i'$ by the same spacing.

For every edge let $n_e=n+t_e$. With an appropriate integer $p_e$,
the inverse phases satisfy, for every fixed $\zeta>0$,
\begin{equation}\label{bridge:flat}
   \sup_{|w-E|\le N^{-\zeta}}
        |f_j(w)-f_i(w)-n_e\alpha+p_e|
                    \le e^{-\cst_E S^2}.
\end{equation}
Indeed, writing $g=f_j-f_i-n_e\alpha+p_e$, we obtain from
\eqref{anchors:comparison} of Lemma~\ref{lem:anchors} and \eqref{bridge:edge}
\begin{equation}\label{s7:flat-center}
 |g(E)|\le 2e^{-\cst S^2}+e^{-N^\beta}.
\end{equation}
In \eqref{germs:large} of Lemma~\ref{lem:germs} both cutoff indices are $O(S^2)$ and the
shift is $O(N)$ even after changing origins. Hence
$N^{-\zeta}/\rhol\le\C_E N^{-\zeta}S^{84}=N^{-\zeta+o(1)}$
by \eqref{s5:radius} and
\[
 \sup_{|w-E|\le N^{-\zeta}}|g(w)|
 \le \C N^2 |g(E)|
 \le\C N^2(2e^{-\cst S^2}+e^{-N^\beta})\le e^{-\cst_E S^2}
\]
by \eqref{s7:flat-center}, since $\log N=o(S^2)$ and $S^2=o(N^\beta)$.
For every fixed $A>0$, Cauchy's estimate gives
\[
 N^A|b_{j,\mathrm{inv}}-b_{i,\mathrm{inv}}|=N^A|g'(E)|
 \le N^{A+\zeta}\max_{|w-E|=N^{-\zeta}}|g(w)|
 \le e^{(A+\zeta)\log N-\cst_E S^2}=o(1).
\]
Thus edges preserve classes by \eqref{s7:class}. Since $|t_e|=o(N)$ by \eqref{s7:edge-loss}, all
$n_e$ have the sign of $n$. Either sequence of centers gives a
nonempty partial injection with the required sign.

\section{A lattice obstruction to persistent translations}\label{sec:lattice}

In this section, we establish the deterministic arithmetic obstruction that
rules out persistent translations within a single velocity class. Using
interpolation along two consecutive continued fraction directions of $\alpha$
and rank preservation across edges (Lemmas~\ref{lem:cycle} and
\ref{lem:colours}), we show that no alternating cycle of translations can
persist; we then select the test scales applied to the graph from
Section~\ref{sec:graph}.

\paragraph{Scale hierarchy guide.}
For $\alpha\in(0,1)$ satisfying \eqref{eq:dc}, let $q$ run
through its continued fraction denominators.
For a positive integer bound $K$ on the number of auxiliary labels and an exponent
$A\ge2$ for the local displacements, choose
\begin{align}
 D_{\mathrm{int}}&=1+\lfloor20(\tau+1)(A+2)\rfloor,
 &\eta_*&=(100D_{\mathrm{int}}^2)^{-1}, \notag\\*
 \C_*&=2K(A+9)+2,
 & B&>\C_* . \label{s8:parameters}
\end{align}
Here $D_{\mathrm{int}}$ is the interpolation degree.
For $0<\eta\le\eta_*$, $0<\delta\le1/100$ and $M>B\tau+2$ the
relevant lengths and radii satisfy
\begin{align}
 1 &\ll H_{\mathrm{grid}}:=\lfloor q^\eta\rfloor
       \ll q\ll q^{1+\eta}\ll q^A\ll q^{\C_*}\ll q^B, \notag\\*
 q^{-M}&\ll q^{-\tau}\le q^{-1}\ll q^{-1+\eta}
       \ll q^{-1+\eta+\delta}\ll q^{-2/3} \notag\\*
 &\hspace{34mm}\ll q^{-1/2}\ll q^{-1/3}\ll q^{-\delta}. \label{s8:scales}
\end{align}
The grid has $H_{\mathrm{grid}}$ points per side. The test shifts
range from $q$ to $4q^{1+\eta}$ and the auxiliary shifts have
modulus at most $q^A$. The long displacement satisfies
$q^{\C_*}\le |n_{\mathrm{far}}|\le q^B$. With the local correction
$|d_{\mathrm{loc}}|\le q^A$ the full integer shift satisfies
\begin{equation}\label{s8:shift}
 q^{\C_*}-q^A\le |n_{\mathrm{far}}+d_{\mathrm{loc}}|\le q^B+q^A .
\end{equation}
The margins for the displacement, precision and grid size are
\[
 \frac{2q^{2K(A+9)}}{q^{\C_*}-q^A}
 =\frac{2q^{-2}}{1-q^{A-\C_*}}\to0,\qquad
 q^{B\tau-M}<q^{-2},\qquad
 H_{\mathrm{grid}}/q\le q^{-1+\eta}.
\]
Dividing the radius $4q^{-1+\eta}$ by the slope threshold
$q^{-\delta}/4$ gives $16q^{-1+\eta+\delta}=o(q^{-2/3})$.
The successive ratios from $q^{-2/3}$ to $q^{-1/2}$ and then to
$q^{-1/3}$ are both $q^{-1/6}$.

For a pair of charts related by a translation as in \eqref{bridge:flat},
we test crossings with a third chart. A further chart and its integer
shift may vary from test to test. We show that the translated pair cannot
have a partner on the opposite side in velocity order at \emph{every} tested crossing.

\subsection{Tests of two translated charts}

Throughout the section the energy variable is $w$ and $E_*\in\R$
is the center of the charts. For each label $i$ let $F_i$ be
holomorphic on $|w-E_*|<q^{-\delta}$, real on the real diameter
and bounded in modulus by $q^\delta$. We use real lifts of the
phases. Assume that the derivative $\widehat b_i=F_i'(E_*)$ satisfies
$q^{-\delta}\le |\widehat b_i|\le q^\delta$ and denote the corresponding
direct velocity by $v_i=1/\widehat b_i$.

An integer $k$ is a test for the ordered pair $(i,j)$ if
\begin{equation}\label{lat:test}
 q\le k\le 4q^{1+\eta},\qquad
 \|F_j(E_*)-F_i(E_*)-k\alpha\|_{\T}\le4q^{-1+\eta}.
\end{equation}
Every pair admits a test. Indeed, for the convergent $p_q/q$,
\[
 |r\alpha-rp_q/q|\le r/q^2<1/q,\qquad
 \{rp_q\bmod q:0\le r<q\}=\{0,\ldots,q-1\}
\]
by coprimality. Choose $r$ with $rp_q/q$ nearest modulo one to
$F_j(E_*)-F_i(E_*)-q\alpha$. The mesh is $1/q$, so the distance is at most $1/(2q)$.
For $k_{\mathrm{base}}=q+r$ and a suitable lift $a_{\mathrm{base}}\in\Z$,
\begin{align}
 q&\le k_{\mathrm{base}}<2q, \notag\\*
 |k_{\mathrm{base}}\alpha-a_{\mathrm{base}}-F_j(E_*)+F_i(E_*)|
 &\le (2q)^{-1}+r|\alpha-p_q/q|\le 2/q . \label{lat:base}
\end{align}

If $|\widehat b_j-\widehat b_i|\ge q^{-\delta}/2$, each test determines a unique
real crossing $E_k$ in $|w-E_*|\le q^{-1/2}$ for the nearest lift
$t=k\alpha-a$ of $k\alpha$ to $F_j(E_*)-F_i(E_*)$. We suppress
the dependence of $E_k$ on the pair. To verify existence and
uniqueness, observe that $q^{-1/3}<q^{-\delta}/2$ for large $q$.
Cauchy's estimate on circles of radius $q^{-\delta}/2$ then gives
\begin{equation}\label{s8:curvature}
 \sup_{|w-E_*|\le q^{-1/3}} |F_i''(w)|
 \le 2q^\delta(q^{-\delta}/2)^{-2}=8q^{3\delta}.
\end{equation}
Let $D(w)=F_j(w)-F_i(w)-t$ and $\sigma=\operatorname{sgn}D'(E_*)$.
For $|w-E_*|\le q^{-1/2}$,
\begin{align*}
 |D'(w)-D'(E_*)|
 &\le |w-E_*|\sup|F_j''-F_i''|
 \le16q^{-1/2+3\delta}\le q^{-\delta}/4,\\*
 |D'(w)|&\ge q^{-\delta}/2-q^{-\delta}/4=q^{-\delta}/4 .
\end{align*}
In particular $\sigma D'\ge q^{-\delta}/4$ on the real diameter. By \eqref{lat:test},
\begin{align*}
 \pm\sigma D(E_*\pm q^{-1/2})
 &\ge-|D(E_*)|+\int_0^{q^{-1/2}}\sigma D'(E_*\pm s)\,\dd s\\*
 &\ge q^{-1/2-\delta}\big(1/4-4q^{-1/2+\eta+\delta}\big)>0 .
\end{align*}
Strict monotonicity gives a unique real zero $E_k$. The mean value theorem yields
$|E_k-E_*|\le4q^\delta |D(E_*)|\le16q^{-1+\eta+\delta}$.

\begin{lemma}[Alternating cycle obstruction]\label{lem:cycle}
For fixed $K,A,B,\eta,\delta$ as in the scale guide \eqref{s8:parameters}--\eqref{s8:scales}, there
exist a finite $M>B\tau+2$ and a threshold $q_0$, both depending
only on $K,A,B,\eta,\delta,\gamma,\tau$,
such that the following three conditions are incompatible at any
denominator $q\ge q_0$.
\begin{enumerate}
\item Two distinguished charts $F_0,F_1$ and auxiliary charts
$(F_j)_{j\in J}$ satisfy the bounds just imposed, with
$1\le |J|\le K$, $0,1\notin J$ and $|\widehat b_j-\widehat b_0|\ge q^{-\delta}$
for $j\in J$.
\item There are integers $n_{\mathrm{far}},d_{\mathrm{loc}},p_{\mathrm{tr}}$
with $q^{\C_*}\le |n_{\mathrm{far}}|\le q^B$ and
$|d_{\mathrm{loc}}|\le q^A$ such that, for
$h_{\mathrm{tr}}=(n_{\mathrm{far}}+d_{\mathrm{loc}})\alpha-p_{\mathrm{tr}}$,
\begin{equation}\label{lat:translation}
 |F_1(w)-F_0(w)-h_{\mathrm{tr}}|\le q^{-M}
 \qquad (w\in\R,\ |w-E_*|\le q^{-1/2}).
\end{equation}
\item Assign $s_j=0$ when $v_j>v_0$ and $s_j=1$ when $v_j<v_0$.
For each $j\in J$ and each test $k$ in \eqref{lat:test} for $(s_j,j)$ there are
$l\in J$ with $s_l\ne s_j$ and $m\in\Z$ with $|m|\le q^A$
such that at the crossing $E_k$,
\begin{equation}\label{lat:arrival}
      \|F_l(E_k)-F_{s_j}(E_k)-m\alpha\|_{\T}\le q^{-M}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $M>B\tau+2$ the crossings in condition (3) are well defined.
Indeed, for $U_{\mathrm{tr}}=F_1-F_0-h_{\mathrm{tr}}$ the real
difference quotient in \eqref{lat:translation} with step $q^{-1}$
and Taylor's formula with \eqref{s8:curvature} give
\begin{align*}
 |\widehat b_1-\widehat b_0|
 &\le q|U_{\mathrm{tr}}(E_*+q^{-1})-U_{\mathrm{tr}}(E_*)|\\
 &\quad+\frac{1}{2q}\sup_{0\le s\le q^{-1}}
                      |U_{\mathrm{tr}}''(E_*+s)|\\
 &\le 2q^{1-M}+8q^{-1+3\delta}=o(q^{-\delta}).
\end{align*}
Indeed $2q^{1-M+\delta}+8q^{-1+4\delta}\to0$. Thus
$|\widehat b_j-\widehat b_{s_j}|
\ge q^{-\delta}-|\widehat b_1-\widehat b_0|\ge q^{-\delta}/2$.

Suppose the conclusion fails. For each successive integer
$M>B\tau+2$ choose a larger denominator with data satisfying
all three conditions. To obtain uniformity we may allow $\alpha$
to vary along this sequence, keeping $\gamma,\tau$ fixed.
Both $q$ and $M$ tend to infinity. After relabeling and passage to a
subsequence we can fix $J$ and all $s_j$. An error is called
negligible if for every fixed $P>0$ its modulus is $O_P(q^{-P})$.
We write $a\simeq b$ when $a-b$ is negligible, entrywise for
vectors and matrices and uniformly on the indicated sets for
functions. All bounds are uniform in the charts and $E_*$.
For each fixed $L\ge0$, $q^L O_{P+L}(q^{-P-L})=O_{P,L}(q^{-P})$,
so polynomial losses preserve negligibility.

For the following consequence of \eqref{eq:dc}, the height of a rational
is the maximum of its absolute numerator and positive denominator in lowest terms.
Fix $\C>0$ and allow the rationals $a,b$ to vary with $q$
subject to the height bound $q^{\C}$. Then
\begin{equation}\label{lat:exact}
 a\alpha+b\simeq0\quad\Longrightarrow\quad a=b=0
       \quad\text{for all sufficiently large }q .
\end{equation}
Multiplication by the product of the two denominators gives
$r\alpha+s\simeq0$ with integers $|r|,|s|\le q^{2\C}$. Yet by \eqref{eq:dc}
\[
 (r,s)\ne(0,0)\quad\Longrightarrow\quad
 |r\alpha+s|\ge
 \begin{cases}\gamma |r|^{-\tau}\ge\gamma q^{-2\C\tau},&r\ne0,\\
 1,&r=0 .\end{cases}
\]

\paragraph{Inverting the phase differences.}
For $j\in J$ denote the phase difference by $\phi_j=F_j-F_0$,
its central derivative by $\omega_j=\widehat b_j-\widehat b_0$ and the translated
difference by $\Phi_j=\phi_j-s_jh_{\mathrm{tr}}$.
At $E_*$, \eqref{lat:translation} gives
$|h_{\mathrm{tr}}|\le |F_1(E_*)|+|F_0(E_*)|+q^{-M}\le3q^\delta$.
For $|w-E_*|\le q^{-1/3}$, \eqref{s8:curvature} yields
\begin{equation}\label{s8:slope}
 |\Phi_j'(w)-\omega_j|\le (8+8)q^{3\delta}|w-E_*|
 \le16q^{-1/3+3\delta}=o(q^{-\delta}).
\end{equation}
Integrating $\Phi_j'-\omega_j$ along a segment in the disk gives
\begin{equation}\label{s8:univalence}
 |\Phi_j(w)-\Phi_j(w')-\omega_j(w-w')|
 \le \tfrac12|\omega_j||w-w'|.
\end{equation}
Thus $|\Phi_j(w)-\Phi_j(w')|\ge |\omega_j||w-w'|/2$, proving univalence.
For $|t-\Phi_j(E_*)|<q^{-1/2}$ and $|w-E_*|=q^{-1/3}$,
\[
 |(\Phi_j(w)-t)-(\Phi_j(w)-\Phi_j(E_*))|
 <q^{-1/2}<\tfrac12 q^{-1/3-\delta}\le|\Phi_j(w)-\Phi_j(E_*)|.
\]
Rouch\'e's theorem counts one zero with multiplicity for $\Phi_j-t$,
as for $\Phi_j-\Phi_j(E_*)$. The local holomorphic inverses therefore
agree on overlaps throughout $|t-\Phi_j(E_*)|<q^{-1/2}$.

For a possible partner $l$ in \eqref{lat:arrival} consider
\begin{equation}\label{s8:partner}
 g_{jl}(t)=\phi_l(\Phi_j^{-1}(t))-s_jh_{\mathrm{tr}},
      \qquad |t-\Phi_j(E_*)|<q^{-1/2}.
\end{equation}
The chart bounds give $|g_{jl}|\le2q^\delta+3q^\delta=5q^\delta$.
At a test with lift $t=k\alpha-a$,
$|\Phi_j(E_k)-t|=s_j|U_{\mathrm{tr}}(E_k)|\le q^{-M}$ by \eqref{lat:translation}.
By \eqref{s8:univalence},
\[
 |\Phi_j^{-1}(t)-E_k|
 \le 2|\omega_j|^{-1}|t-\Phi_j(E_k)|\le2q^{\delta-M}
\]
whenever $|t-\Phi_j(E_*)|<q^{-1/2}$. Indeed,
$|t-\Phi_j(E_*)|\le4q^{-1+\eta}+q^{-M}<q^{-1/2}$ by
\eqref{lat:test} and \eqref{lat:translation}. If $l$ satisfies \eqref{lat:arrival} at
the test, take $c\in\Z$ with
$|F_l(E_k)-F_{s_j}(E_k)-m\alpha+c|\le q^{-M}$.
Since $|\phi_l'|\le \C q^\delta$ on $|w-E_*|\le q^{-1/3}$ by \eqref{s8:slope},
\begin{align*}
 |g_{jl}(t)-m\alpha+c|
 &\le |\phi_l(\Phi_j^{-1}(t))-\phi_l(E_k)|+2q^{-M}\\
 &\le \sup_{|w-E_*|\le q^{-1/3}}|\phi_l'(w)|\,2q^{\delta-M}+2q^{-M}
 \le \C q^{2\delta-M}+2q^{-M}.
\end{align*}
In particular,
\begin{equation}\label{lat:grid-output}
 g_{jl}(t)\simeq m\alpha-c,\qquad |m|+|c|\le 4q^A .
\end{equation}
Indeed $|m|+|c|\le 2|m|+|g_{jl}(t)|+o(1)\le 2q^A+5q^\delta+o(1)$.

\paragraph{Two independent directions.}
Let $p_{q'}/q'$ immediately precede $p_q/q$ in the sequence of
convergents. Their errors
$\epsilon=q\alpha-p_q$ and $\epsilon'=q'\alpha-p_{q'}$
satisfy
\begin{equation}\label{s8:basis}
 \gamma q^{-\tau}\le |\epsilon|,|\epsilon'|\le q^{-1},
 \qquad
 W_q=\begin{pmatrix}q&-p_q\\q'&-p_{q'}\end{pmatrix},
 \qquad |\det W_q|=1 .
\end{equation}
Indeed \eqref{eq:dc} gives $|r\alpha-p_r|\ge\gamma r^{-\tau}\ge\gamma q^{-\tau}$
for $r=q',q$. For the next denominator $q_+$ the convergent bounds give
$|\epsilon|<1/q_+<1/q$ and $|\epsilon'|<1/q$. If $p_{q''}/q''$
precedes $p_{q'}/q'$ and $a_*$ is the next partial quotient, then
\[
 p_q q'-p_{q'}q=(a_*p_{q'}+p_{q''})q'-p_{q'}(a_*q'+q'')
 =-(p_{q'}q''-p_{q''}q').
\]
Starting from the columns $(p,q)=(1,0),(0,1)$ gives $|\det W_q|=1$.
For each $j$, use \eqref{lat:base} for $(s_j,j)$ to form the grid
\begin{equation}\label{s8:grid}
 t_{ab}=k_{\mathrm{base}}\alpha-a_{\mathrm{base}}+a\epsilon+b\epsilon',
      \qquad 0\le a,b<H_{\mathrm{grid}},\quad a,b\in\Z .
\end{equation}
Here $a,b$ are grid indices. The shifts
$k_{ab}=k_{\mathrm{base}}+aq+bq'$ and their lifts satisfy
\begin{align}
 q\le k_{ab}&<2q+(H_{\mathrm{grid}}-1)(q+q')\le 2qH_{\mathrm{grid}}, \notag\\*
 |t_{ab}-F_j(E_*)+F_{s_j}(E_*)|
 &\le 2/q+(a+b)/q\le 2H_{\mathrm{grid}}/q<1/2 . \label{s8:gridbounds}
\end{align}
Thus $k_{ab}$ is a test in the sense of \eqref{lat:test} with nearest lift $t_{ab}$. Equality of
two lifts would give
$(a-\widetilde a,b-\widetilde b)W_q(\alpha,1)^{\mathsf T}=0$.
The irrationality of $\alpha$ forces the integer row
$(a-\widetilde a,b-\widetilde b)W_q$ to vanish. By unimodularity in \eqref{s8:basis}
the index pairs coincide.

At each grid point choose one label satisfying \eqref{lat:arrival}.
For the set $A_l$ assigned to $l$, we have $\sum_l|A_l|=H_{\mathrm{grid}}^2$.
Choose $l=l(j)$ maximizing $|A_l|$ and call its points selected. Then
\[
 \min\left\{\max_b\#\{a:(a,b)\in A_l\},
             \max_a\#\{b:(a,b)\in A_l\}\right\}
 \ge\frac{|A_l|}{H_{\mathrm{grid}}}\ge\frac{H_{\mathrm{grid}}}{K}.
\]
The intersection of the chosen row and column need not be selected.
Only finitely many maps $j\mapsto l(j)$ are possible, so we pass
to a subsequence on which the map is fixed.

\paragraph{One polynomial for both directions.}
For a given $j$ consider the selected row, keeping $b$ fixed.
Denote the output
in \eqref{lat:grid-output} at a selected index $a$ by
$y_a=m_a\alpha-c_a$. Since $H_{\mathrm{grid}}/K\to\infty$ by \eqref{s8:scales},
the row contains at least $D_{\mathrm{int}}+2$ selected indices
for large $q$. For any choice of
$D_{\mathrm{int}}+2$ such indices form the determinant
$\Delta_{\mathrm{int}}$ with rows
\begin{equation}\label{s8:rows}
             (1,a,\ldots,a^{D_{\mathrm{int}}},y_a).
\end{equation}
Expansion in the last column bounds the integer coefficients in
$\Delta_{\mathrm{int}}=r+s\alpha$ by
\begin{equation}\label{s8:height}
 |r|+|s|\le\C_{D_{\mathrm{int}}}q^{A+\Lambda_{\mathrm{int}}},
 \qquad
 \Lambda_{\mathrm{int}}=\eta D_{\mathrm{int}}(D_{\mathrm{int}}+1)/2
 \le 1/100 .
\end{equation}
Indeed each cofactor $C_a$ of the last column is a Vandermonde determinant up to sign, so
\begin{align*}
 |C_a|&=\prod_{i<j}|a_j-a_i|
 \le H_{\mathrm{grid}}^{D_{\mathrm{int}}(D_{\mathrm{int}}+1)/2}
 \le q^{\Lambda_{\mathrm{int}}},\\*
 |r|+|s|&=\left|\sum_a C_ac_a\right|+\left|\sum_a C_am_a\right|
 \le4(D_{\mathrm{int}}+2)q^{A+\Lambda_{\mathrm{int}}}.
\end{align*}

Subtract from the last column the Taylor polynomial of $g_{jl}$
of degree $D_{\mathrm{int}}$ at $\Phi_j(E_*)$, evaluated at
$t_{ab}$. Since $t_{ab}$ is affine in $a$ by \eqref{s8:grid}, the subtraction leaves
the determinant unchanged. With $t_*=\Phi_j(E_*)$ and
$r_{\mathrm{int}}=q^{-1/2}/2$ we have
$|t_{ab}-t_*|\le 2H_{\mathrm{grid}}/q+q^{-M}$ by \eqref{s8:gridbounds} and \eqref{lat:translation}.
By Cauchy's estimate for \eqref{s8:partner} on $|t-t_*|=r_{\mathrm{int}}$,
\[
 \frac{|g_{jl}^{(\iota)}(t_*)|}{\iota!}\le5q^\delta r_{\mathrm{int}}^{-\iota},
 \qquad
 x_{ab}:=\frac{|t_{ab}-t_*|}{r_{\mathrm{int}}}
 \le4q^{-1/2+\eta}+2q^{1/2-M}\le6q^{-1/2+\eta}<1/2 .
\]
The Taylor remainder is thus bounded by
\begin{equation}\label{s8:taylor}
 5q^\delta\sum_{\iota>D_{\mathrm{int}}} x_{ab}^\iota
 =5q^\delta\frac{x_{ab}^{D_{\mathrm{int}}+1}}{1-x_{ab}}
 \le 10q^\delta(6q^{-1/2+\eta})^{D_{\mathrm{int}}+1}.
\end{equation}
By \eqref{lat:grid-output}, $q^{\Lambda_{\mathrm{int}}}
\max_a|y_a-g_{jl}(t_{ab})|\simeq0$ over the selected row.
The minor bounds and \eqref{s8:taylor} give the first estimate,
while \eqref{eq:dc} and \eqref{s8:height} give the second.
\begin{align}
 |\Delta_{\mathrm{int}}|
 &\le \C_{D_{\mathrm{int}}}
 q^{\Lambda_{\mathrm{int}}+\delta+(-1/2+\eta)(D_{\mathrm{int}}+1)}
       +O_{D_{\mathrm{int}}}(q^{-D_{\mathrm{int}}})
 \le \C_{D_{\mathrm{int}}}q^{-D_{\mathrm{int}}/3}, \notag\\*
 |\Delta_{\mathrm{int}}|
 &\ge \cst_{D_{\mathrm{int}},\gamma,\tau}
       q^{-\tau(A+\Lambda_{\mathrm{int}})}
       \qquad\text{if }\Delta_{\mathrm{int}}\ne0 . \label{s8:determinant}
\end{align}
For the upper bound,
$\Lambda_{\mathrm{int}}+\delta-(1/2-\eta)(D_{\mathrm{int}}+1)
\le 1/50-49(D_{\mathrm{int}}+1)/100<-D_{\mathrm{int}}/3$.
For the lower bound use $|r+s\alpha|\ge\gamma|s|^{-\tau}$ if $s\ne0$
and $|r|\ge1$ otherwise. Since, by \eqref{s8:parameters},
\[
 D_{\mathrm{int}}/3>\tfrac{20}{3}(\tau+1)(A+2)
     >\tau(A+\Lambda_{\mathrm{int}}),
\]
\eqref{s8:determinant} implies that every such determinant vanishes for large $q$, uniformly in
the choice of indices.

The first $D_{\mathrm{int}}+1$ selected points in the row
determine a polynomial $P_j(t)$ of degree at most
$D_{\mathrm{int}}$ with $P_j(t_{ab})=y_a$. For any additional selected
index $a$, subtracting $P_j$ in the last column of \eqref{s8:rows}
gives $0=\pm(y_a-P_j(t_{ab}))\prod_{\iota<k}|a_\iota-a_k|$
with the product over the first indices. Thus $P_j$ fits the entire
selected row. By \eqref{s8:basis}--\eqref{s8:gridbounds} its nodes $t_\iota$
satisfy $|t_\iota-t_k|=|a_\iota-a_k|\,|\epsilon|\ge\gamma q^{-\tau}$
for $\iota\ne k$ and $|t_\iota|\le\C q^\delta$.
For $0\le h\le D_{\mathrm{int}}$, the Lagrange formula and
\eqref{lat:grid-output} give
\begin{align}
 |[t^h]P_j|
 &\le\sum_\iota |y_{a_\iota}|
  \frac{|[t^h]\prod_{k\ne\iota}(t-t_k)|}{\prod_{k\ne\iota}|t_\iota-t_k|} \notag\\*
 &\le\sum_\iota 4q^A\prod_{k\ne\iota}\frac{1+|t_k|}{\gamma q^{-\tau}} \notag\\*
 &\le4(D_{\mathrm{int}}+1)q^A
  \big((1+\C q^\delta)\gamma^{-1}q^\tau\big)^{D_{\mathrm{int}}}. \label{s8:coefficients}
\end{align}

To transfer the polynomial to the selected column, we claim that
\begin{equation}\label{lat:interpolation}
     g_{jl}(t)\simeq P_j(t)
          \qquad (|t-\Phi_j(E_*)|\le q^{-2/3}).
\end{equation}
The polynomial $P_j$ is independent of the interpolation order.
For any fixed integer $m_{\mathrm{int}}\ge 1$,
interpolate $G_{jl}=g_{jl}-P_j$ at $m_{\mathrm{int}}$ selected row
points $t_\iota$ once $H_{\mathrm{grid}}/K\ge m_{\mathrm{int}}$.
By \eqref{lat:grid-output} and the separation in \eqref{s8:basis},
on the smaller disk the Lagrange sum satisfies
\[
 \left|\sum_\iota G_{jl}(t_\iota)
   \prod_{k\ne\iota}\frac{t-t_k}{t_\iota-t_k}\right|
 \le m_{\mathrm{int}}\left(\frac{2q^{-2/3}}{\gamma q^{-\tau}}\right)^{m_{\mathrm{int}}-1}
    \max_\iota |G_{jl}(t_\iota)|\simeq0 .
\]
On $|z-t_*|=r_{\mathrm{int}}$, \eqref{s8:coefficients} gives
\[
 |G_{jl}(z)|\le5q^\delta+
 (D_{\mathrm{int}}+1)(1+\C q^\delta)^{D_{\mathrm{int}}}
 \max_h|[t^h]P_j|\le q^{\C_{\mathrm{row}}},
\]
independently of $m_{\mathrm{int}}$.
For $|t-t_*|\le q^{-2/3}$ the difference between $G_{jl}(t)$ and
the Lagrange sum is the Cauchy remainder, by the residues at $t$ and
the nodes (with equality at a node by continuity). Its bound is
\begin{equation}\label{s8:remainder}
 \left|\frac{1}{2\pi\mathrm{i}}
  \oint_{|z-t_*|=r_{\mathrm{int}}}\frac{G_{jl}(z)}{z-t}
     \prod_{\iota=1}^{m_{\mathrm{int}}}
     \frac{t-t_\iota}{z-t_\iota}\,\dd z\right|
 \le 2q^{\C_{\mathrm{row}}}(8q^{-1/6})^{m_{\mathrm{int}}}.
\end{equation}
Indeed $|t_\iota-t_*|\le \C q^{-1+\eta}=o(q^{-2/3})$ by \eqref{s8:gridbounds} and \eqref{lat:translation}.
On the circle,
\[
 \frac{r_{\mathrm{int}}}{|z-t|}\le\frac{r_{\mathrm{int}}}{r_{\mathrm{int}}-q^{-2/3}}\le2,
 \qquad \frac{|t-t_\iota|}{|z-t_\iota|}
 \le\frac{2q^{-2/3}}{r_{\mathrm{int}}/2}=8q^{-1/6}.
\]
For $m_{\mathrm{int}}>6(\C_{\mathrm{row}}+P+1)$ fixed before $q\to\infty$,
\eqref{s8:remainder} is $O_P(q^{\C_{\mathrm{row}}-m_{\mathrm{int}}/6})
=O_P(q^{-P-1})$. This proves \eqref{lat:interpolation} throughout a disk
containing the selected column. On $|w-E_*|\le q^{-1}$,
$|\Phi_j(w)-\Phi_j(E_*)|\le\C q^{-1+\delta}=o(q^{-2/3})$ by
\eqref{s8:slope}, so substitution of $t=\Phi_j(w)$ in \eqref{s8:partner} gives
\begin{equation}\label{lat:composition}
 \phi_{l(j)}(w)\simeq P_j(\phi_j(w)-s_jh_{\mathrm{tr}})+s_jh_{\mathrm{tr}}
             \qquad (|w-E_*|\le q^{-1}).
\end{equation}

\paragraph{An alternating cycle forces affine relations.}
Iteration of the map $j\mapsto l(j)$ on the nonempty finite set
$J$ produces a cycle $j_1,\ldots,j_{r_{\mathrm{cyc}}}$ of distinct
labels. Here $j_{r_{\mathrm{cyc}}+1}=j_1$ and $l(j_a)=j_{a+1}$.
Consecutive values of $s_{j_a}$ alternate, so
$2\le r_{\mathrm{cyc}}\le K$. Define the polynomials
\begin{equation}\label{s8:factors}
 Q_a(t)=P_{j_a}(t-s_{j_a}h_{\mathrm{tr}})+s_{j_a}h_{\mathrm{tr}},
      \qquad 1\le a\le r_{\mathrm{cyc}} .
\end{equation}
For $t_1=\phi_{j_1}(w)$ set $t_{a+1}=Q_a(t_a)$.
To iterate \eqref{lat:composition}, note that $|\phi_{j_a}(w)|\le2q^\delta$.
By \eqref{s8:factors} and \eqref{s8:coefficients}, the sum of the absolute
coefficients of each translated monomial of degree $h$ is
$\sum_{i=0}^h\binom hi|s_{j_a}h_{\mathrm{tr}}|^{h-i}
\le(1+3q^\delta)^{D_{\mathrm{int}}}$. Thus for $R\ge1$,
\[
 \max_{|t|\le R}(|Q_a(t)|+|Q_a'(t)|)
 \le q^{\C}(1+R)^{D_{\mathrm{int}}}.
\]
Starting with $R_1=1+2q^\delta$, take $R_{a+1}=q^{\C}(1+R_a)^{D_{\mathrm{int}}}$.
Then $|t_a|\le R_a$ and
$\log R_{a+1}\le\C\log q+D_{\mathrm{int}}(\log 2+\log R_a)$.
Since $a\le K$ this gives polynomial bounds for $t_a$ and for $Q_a'$
on the segment from $t_a$ to $\phi_{j_a}(w)$. Hence
\[
 |t_{a+1}-\phi_{j_{a+1}}(w)|\le
 q^{\C}|t_a-\phi_{j_a}(w)|+
 |Q_a(\phi_{j_a}(w))-\phi_{j_{a+1}}(w)|\simeq0
\]
inductively. In particular,
\begin{equation}\label{s8:identity}
 Q_{r_{\mathrm{cyc}}}\circ\cdots\circ Q_1(t)\simeq t
 \quad\text{for }t\in \phi_{j_1}([E_*-q^{-1},E_*+q^{-1}]).
\end{equation}
By \eqref{s8:slope}, $\phi_{j_1}'$ has constant sign there and
$\int_{E_*-q^{-1}}^{E_*+q^{-1}}|\phi_{j_1}'(w)|\,\dd w
\ge 2q^{-1}q^{-\delta}/2=q^{-1-\delta}$ is the image length. For the difference
$P$ in \eqref{s8:identity}, of degree at most $d=D_{\mathrm{int}}^K$,
interpolate at $d+1$ equally spaced points $u_i$ in the image.
Since $|u_i|\le2q^\delta$ and $|u_i-u_j|\ge q^{-1-\delta}/d$ for $i\ne j$,
\[
 |[t^l]P|\le(d+1)\big((1+2q^\delta)d q^{1+\delta}\big)^d
             \max_i|P(u_i)|\simeq0\qquad(0\le l\le d).
\]

Pass to a subsequence on which the logarithm of the modulus of
each coefficient of each $Q_a$, divided by $\log q$, has a limit
in the extended real line, with $\log 0=-\infty$. For a coefficient
with limit $-\infty$ the modulus is at most $q^{-P}$ eventually for each
$P>0$. For a finite limit $\xi_0$ it is at least $q^{\xi_0-1}$ eventually. Delete the
former coefficients. Each composition coefficient is a fixed sum of
monomials. For a monomial of degree $m$ with factors $c_h$ and their
replacements $\widetilde c_h$, the error satisfies
\[
 \left|\prod_{h=1}^m c_h-\prod_{h=1}^m\widetilde c_h\right|
 \le\sum_{h=1}^m|c_h-\widetilde c_h|
      \prod_{k<h}|c_k|\prod_{k>h}|\widetilde c_k|\simeq0 .
\]
The composition remains coefficientwise equal to the identity up to
negligible errors. A constant factor
would make the composition constant, contradicting the comparison
of the linear coefficients. Denote the degree and leading
coefficient of each factor after deletion by $d'_a$ and $\ell_a$.
Composing a polynomial of degree $d$ and leading coefficient $c$
on the left by this factor sends $(d,c)$ to $(d'_ad,\ell_a c^{d'_a})$.
Starting with $(1,1)$ gives leading coefficient
\begin{equation}\label{s8:leading}
     \prod_{a=1}^{r_{\mathrm{cyc}}}
            \ell_a^{\,\prod_{b>a}d'_b}.
\end{equation}
With empty product one and $|\ell_a|\ge q^{-\C_{\mathrm{lead}}}$,
the modulus in \eqref{s8:leading} is at least
$q^{-\C_{\mathrm{lead}}\sum_a\prod_{b>a}d'_b}
 \ge q^{-\C_{\mathrm{lead}}K D_{\mathrm{int}}^{K-1}}$.
If $\prod_a d'_a>1$ this coefficient would be negligible by comparison
with the identity. Hence each $d'_a=1$.
Undoing the translations by $s_{j_a}h_{\mathrm{tr}}$ in \eqref{s8:factors} preserves
negligible coefficient errors since $|h_{\mathrm{tr}}|\le3q^\delta$ by \eqref{lat:translation}.
In particular, for real $\mu_a,\zeta_a$ we have
$P_{j_a}(t)\simeq\mu_a t+\zeta_a$ coefficientwise.

Substituting the affine part of $P_{j_a}$ in
\eqref{lat:composition} costs a negligible error, since
$|\phi_{j_a}(w)-s_{j_a}h_{\mathrm{tr}}|\le 5q^\delta$
on the complex disk $|w-E_*|\le q^{-1}$. Thus
\[
 \phi_{j_{a+1}}(w)\simeq
 \mu_a\big(\phi_{j_a}(w)-s_{j_a}h_{\mathrm{tr}}\big)
       +\zeta_a+s_{j_a}h_{\mathrm{tr}} .
\]
Evaluation at $E_*$ and Cauchy's derivative estimate on a circle
of radius $q^{-1}/2$ now give
\begin{align}
 \phi_{j_{a+1}}(E_*)&\simeq \mu_a \phi_{j_a}(E_*)
              +(1-\mu_a)s_{j_a}h_{\mathrm{tr}}+\zeta_a,
                      \label{lat:affine}\\
 \mu_a&\simeq \omega_{j_{a+1}}/\omega_{j_a}. \label{lat:ratio}
\end{align}
Indeed, if $R_a$ denotes the difference in the preceding affine
approximation on the disk, then
\[
 \left|\frac{\omega_{j_{a+1}}}{\omega_{j_a}}-\mu_a\right|
 =\frac{|R_a'(E_*)|}{|\omega_{j_a}|}
 \le 2q^{1+\delta}\max_{|w-E_*|=q^{-1}/2}|R_a(w)|\simeq0 .
\]

\paragraph{Rational matrices from the two directions.}
For $X_\alpha=(\alpha,1)^{\mathsf T}$ the column $W_q X_\alpha$
has entries $\epsilon,\epsilon'$ by \eqref{s8:basis}. Fix a cycle step $a$.
At any selected point in the row or column for $j_a$ let
$\mathbf k,\mathbf y$ be the integer rows for the input and
the output, so that
\begin{equation}\label{s8:sample}
 t=\mathbf k X_\alpha,\qquad
 \mathbf y X_\alpha=m\alpha-c\simeq\mu_a t+\zeta_a .
\end{equation}
The approximation follows from \eqref{lat:grid-output} and
\eqref{lat:interpolation} for the common partner $j_{a+1}$
in both directions. For $t=k\alpha-a'$ we have by \eqref{lat:test},
\[
 |a'|\le |k|+|t|\le4q^{1+\eta}+\C q^\delta\le6q^2,
 \qquad\|\mathbf k\|_{\max}\le6q^2,\quad
 \|\mathbf y\|_{\max}\le|m|+|c|\le4q^A .
\]

Choose two selected points in each direction, possible once
$H_{\mathrm{grid}}/K\ge2$. Write $\Delta_1,\Delta_2\ne0$ for the index
differences in the row and column. Denote the corresponding inputs
and outputs by $t_i^\pm,\mathbf y_i^\pm$ and let
$\mathbf w_i=(\mathbf y_i^+-\mathbf y_i^-)/\Delta_i$.
By \eqref{s8:grid}, $(t_1^+-t_1^-)/\Delta_1=\epsilon$ and
$(t_2^+-t_2^-)/\Delta_2=\epsilon'$.
Subtracting in \eqref{s8:sample} cancels $\zeta_a$ and gives
\begin{align}
 \mathbf w_1 X_\alpha&\simeq \mu_a(t_1^+-t_1^-)/\Delta_1=\mu_a\epsilon, \notag\\*
 \mathbf w_2 X_\alpha&\simeq \mu_a(t_2^+-t_2^-)/\Delta_2=\mu_a\epsilon'. \label{s8:directions}
\end{align}
Consequently, by \eqref{s8:directions} and \eqref{s8:sample}, the rational matrix and row
\begin{equation}\label{s8:matrixdef}
 \mathsf U_a=W_q^{-1}\begin{pmatrix}\mathbf w_1\\ \mathbf w_2\end{pmatrix},
       \qquad \mathbf z_a=\mathbf y-\mathbf k \mathsf U_a
\end{equation}
satisfy
\begin{align}
 \mathsf U_a X_\alpha
      &\simeq \mu_a W_q^{-1}(\epsilon,\epsilon')^{\mathsf T}=\mu_a X_\alpha, \notag\\*
 \mathbf z_a X_\alpha&\simeq\mathbf y X_\alpha-\mu_a\mathbf k X_\alpha\simeq\zeta_a . \label{lat:matrix}
\end{align}
One selected pair suffices to define $\mathbf z_a$.
By \eqref{s8:basis},
\[
 W_q^{-1}=(\det W_q)^{-1}
 \begin{pmatrix}-p_{q'}&p_q\\-q'&q\end{pmatrix}\in\mathbb Z^{2\times2},
 \qquad\|W_q^{-1}\|_{\max}\le q .
\]
Hence $d_a=|\Delta_1\Delta_2|\le q^2$
clears the denominators of $\mathsf U_a$ and $\mathbf z_a$.
Since $|\Delta_i|\le H_{\mathrm{grid}}\le q$, we have
$\|d_a\mathbf w_i\|_{\max}\le 8q^A|\Delta_{3-i}|\le 8q^{A+1}$
for $i=1,2$. Multiplication by $W_q^{-1}$ in \eqref{s8:matrixdef} now gives
\begin{align}
 \|d_a \mathsf U_a\|_{\max}
 &\le 2q\cdot8q^{A+1}=16q^{A+2}, \notag\\*
 \|d_a\mathbf z_a\|_{\max}
 &\le d_a\|\mathbf y\|_{\max}
       +2\|\mathbf k\|_{\max}\|d_a\mathsf U_a\|_{\max} \notag\\*
 &\le4q^{A+2}+192q^{A+4}\le q^{A+7} \label{s8:cleared}
\end{align}
for large $q$. Neither numerator estimate involves $B$.

\paragraph{The long displacement in the cycle.}
Let $\mathsf V_a=\mathsf U_{r_{\mathrm{cyc}}}\cdots \mathsf U_{a+1}$ and
$\pi_a=\mu_{r_{\mathrm{cyc}}}\cdots\mu_{a+1}$ for
$0\le a\le r_{\mathrm{cyc}}$, starting with the empty products
$\mathsf V_{r_{\mathrm{cyc}}}=I_2$ and $\pi_{r_{\mathrm{cyc}}}=1$.
Here $I_2$ is the $2\times2$ identity matrix. By \eqref{lat:ratio},
\[
 \pi_a\simeq\prod_{l=a+1}^{r_{\mathrm{cyc}}}
 \frac{\omega_{j_{l+1}}}{\omega_{j_l}}=\frac{\omega_{j_1}}{\omega_{j_{a+1}}},
 \qquad \pi_0\simeq1 .
\]
Descending from the empty product gives $\mathsf V_a X_\alpha\simeq\pi_a X_\alpha$.
Indeed, for $a\ge1$ equation~\eqref{lat:matrix} gives
\begin{equation}\label{s8:products}
 \mathsf V_{a-1}X_\alpha
 =\mathsf V_a\mathsf U_a X_\alpha
 \simeq\mu_a\mathsf V_a X_\alpha
 \simeq\pi_{a-1}X_\alpha .
\end{equation}
Each $\mathsf V_a$ is a product of at most $K$ rational matrices
of polynomial height by \eqref{s8:cleared}.
Applying \eqref{lat:exact} to the rows of $\mathsf V_0-I_2$ yields
$\mathsf V_0=I_2$ for large $q$. Moreover, by \eqref{lat:matrix},
\[
 (\mathsf U_a\mathsf U_b-\mathsf U_b\mathsf U_a)X_\alpha
 \simeq(\mu_b\mu_a-\mu_a\mu_b)X_\alpha=0 .
\]
Thus the rational matrices commute by \eqref{lat:exact}.

The integer row
$\mathbf h=(n_{\mathrm{far}}+d_{\mathrm{loc}},-p_{\mathrm{tr}})$
satisfies $\mathbf h X_\alpha=h_{\mathrm{tr}}$. By \eqref{s8:shift} and \eqref{lat:translation},
$|p_{\mathrm{tr}}|\le |n_{\mathrm{far}}+d_{\mathrm{loc}}|\alpha+|h_{\mathrm{tr}}|
\le q^B+q^A+3q^\delta$, so $\|\mathbf h\|_{\max}=O(q^B)$.
Define the rational matrix $R_{\mathrm{cyc}}$ and the rational row
$\mathbf z_{\mathrm{cyc}}$ by
\begin{align}
 R_{\mathrm{cyc}}
   &=\sum_{a=1}^{r_{\mathrm{cyc}}}s_{j_a}(\mathsf V_a-\mathsf V_{a-1})
     =\sum_{a=1}^{r_{\mathrm{cyc}}}s_{j_a}(I_2-\mathsf U_a)\mathsf V_a, \notag\\*
 \mathbf z_{\mathrm{cyc}}
   &=\sum_{a=1}^{r_{\mathrm{cyc}}}\mathbf z_a \mathsf V_a . \label{s8:cycle}
\end{align}
Multiply \eqref{lat:affine} by $\pi_a$ and sum over $a$.
Since $\pi_a\mu_a=\pi_{a-1}$, the sum telescopes to
\begin{align}
 \sum_a\pi_a\big((1-\mu_a)s_{j_a}h_{\mathrm{tr}}+\zeta_a\big)
 &\simeq\sum_a\big(\pi_a\phi_{j_{a+1}}(E_*)-
                     \pi_{a-1}\phi_{j_a}(E_*)\big) \notag\\*
 &=(1-\pi_0)\phi_{j_1}(E_*)\simeq0 . \label{s8:telescope}
\end{align}
Since $\mathsf V_a X_\alpha\simeq\pi_a X_\alpha$ by \eqref{s8:products}
and multiplication by $\mathbf h$ costs at most a factor $\C q^B$,
we obtain from \eqref{s8:cycle}, \eqref{lat:matrix} and \eqref{s8:telescope}
\begin{align*}
 (\mathbf h R_{\mathrm{cyc}}+\mathbf z_{\mathrm{cyc}})X_\alpha
 &\simeq\sum_a\big(s_{j_a}(\pi_a-\pi_{a-1})h_{\mathrm{tr}}
                       +\pi_a\zeta_a\big)\\
 &=\sum_a \pi_a\big((1-\mu_a)s_{j_a}h_{\mathrm{tr}}+\zeta_a\big)
 \simeq0 .
\end{align*}
All entries of the rational row on the left have polynomial
height in $q$, possibly with exponent depending on $B$.
Using \eqref{lat:exact} once more gives the exact equation
\begin{equation}\label{lat:exact-row}
             \mathbf h R_{\mathrm{cyc}}+\mathbf z_{\mathrm{cyc}}=0 .
\end{equation}

\paragraph{Noncancellation from velocity order.}
By \eqref{s8:cycle}, \eqref{s8:products} and \eqref{lat:ratio} we have
\begin{equation}\label{s8:eigendirection}
 R_{\mathrm{cyc}}X_\alpha\simeq\sigma_{\mathrm{cyc}}X_\alpha
\end{equation}
with
\begin{equation}\label{s8:sigma}
 \sigma_{\mathrm{cyc}}
   =\sum_{a=1}^{r_{\mathrm{cyc}}}s_{j_a}(1-\mu_a)\pi_a
   \simeq \omega_{j_1}\sum_{a:\,s_{j_a}=1}
       \left(\frac{1}{\omega_{j_{a+1}}}-\frac{1}{\omega_{j_a}}\right).
\end{equation}
The sign of every summand follows from
\begin{equation}\label{s8:reciprocal}
 \frac1{\omega_j}+\frac1{\widehat b_0}
 =\frac{\widehat b_j}{\widehat b_0(\widehat b_j-\widehat b_0)}
 =\frac1{\widehat b_0^2(v_0-v_j)} .
\end{equation}
Indeed $s_{j_a}=1$ implies $v_{j_a}<v_0<v_{j_{a+1}}$. Thus by \eqref{s8:reciprocal}
\begin{equation}\label{s8:sign}
 \frac{1}{\omega_{j_{a+1}}}-\frac{1}{\omega_{j_a}}
 =-\frac{1}{\widehat b_0^2}
 \left(\frac{1}{v_{j_{a+1}}-v_0}+\frac{1}{v_0-v_{j_a}}\right)
 \le -q^{-3\delta},
\end{equation}
since $|\widehat b_0|\le q^\delta$ and the two positive differences
are at most $2q^\delta$, giving $q^{-2\delta}\cdot 2/(2q^\delta)=q^{-3\delta}$.
Alternation gives at least one such index. By \eqref{s8:sigma} and \eqref{s8:sign},
$|\sigma_{\mathrm{cyc}}|\ge|\omega_{j_1}|q^{-3\delta}-o(q^{-4\delta})
\ge q^{-4\delta}/2$.

The integer $d_{\mathrm{cyc}}=\prod_a d_a$ clears all denominators
in $R_{\mathrm{cyc}}$ and $\mathbf z_{\mathrm{cyc}}$ defined in \eqref{s8:cycle}. Each summand
contains at most one factor from each step. For instance,
\[
 d_{\mathrm{cyc}}\mathbf z_a\mathsf V_a
 =\Big(\prod_{b<a}d_b\Big)(d_a\mathbf z_a)
 (d_{r_{\mathrm{cyc}}}\mathsf U_{r_{\mathrm{cyc}}})\cdots
 (d_{a+1}\mathsf U_{a+1}).
\]
Each cleared factor has maximum entry at most $q^{A+7}$ by \eqref{s8:cleared}
and each omitted factor contributes $d_b\le q^2$. Expanding
$\mathsf V_a-\mathsf V_{a-1}$ separately and using
$\|AB\|_{\max}\le2\|A\|_{\max}\|B\|_{\max}$ for two inner indices gives
\begin{equation}\label{s8:norm}
 \max\big\{\|d_{\mathrm{cyc}}R_{\mathrm{cyc}}\|_{\max},
           \|d_{\mathrm{cyc}}\mathbf z_{\mathrm{cyc}}\|_{\max}\big\}
 \le 2K\,2^K q^{K(A+7)}\le q^{K(A+9)} .
\end{equation}
If $R_{\mathrm{cyc}}$ were singular along a subsequence,
$d_{\mathrm{cyc}}R_{\mathrm{cyc}}$ would admit a nonzero integer
left null vector $\mathbf r$ of polynomial size. Indeed, for
a nonzero column $(u_1,u_2)^{\mathsf T}$ take
$\mathbf r=(u_2,-u_1)$, or take $(1,0)$ for the zero matrix.
In the nonzero case singularity makes the other column proportional to
the chosen one. By \eqref{s8:eigendirection} and the lower bound on $|\sigma_{\mathrm{cyc}}|$,
\[
 |\mathbf r X_\alpha|\le 2q^{4\delta}
 |\mathbf r(\sigma_{\mathrm{cyc}}X_\alpha-R_{\mathrm{cyc}}X_\alpha)|\simeq0 ,
\]
contradicting \eqref{lat:exact}.

The determinant of $d_{\mathrm{cyc}}R_{\mathrm{cyc}}$ is therefore
a nonzero integer. Since the adjugate of a $2\times2$ matrix has
the same maximum entry norm as the matrix, \eqref{lat:exact-row}
together with \eqref{s8:shift} and \eqref{s8:norm} gives
\begin{align*}
 q^{\C_*}-q^A\le\|\mathbf h\|_{\max}
 &=\|\mathbf z_{\mathrm{cyc}}R_{\mathrm{cyc}}^{-1}\|_{\max}\\
 &\le \frac{2\|d_{\mathrm{cyc}}\mathbf z_{\mathrm{cyc}}\|_{\max}
              \|d_{\mathrm{cyc}}R_{\mathrm{cyc}}\|_{\max}}
             {|\det(d_{\mathrm{cyc}}R_{\mathrm{cyc}})|}
 \le 2q^{2K(A+9)} .
\end{align*}
Dividing by $q^{\C_*}$ gives $1-q^{A-\C_*}\le2q^{-2}$ by
\eqref{s8:parameters}, a contradiction for large $q$.
\end{proof}

\subsection{Preservation of marked ranks}

Consider a set $J_{\mathrm{all}}$ of at most $K$ labels satisfying
the individual chart and derivative bounds of the preceding
subsection. Assume that both signs of $v_i$ occur. Partition
the labels into linearly ordered classes, each of a single sign,
so that $v_i<v_j$ whenever the class of $i$ precedes the class of
$j$. We require $|\widehat b_i-\widehat b_j|\ge q^{-\delta}$ between different
classes. By the crossing calculation following \eqref{lat:test},
every test of labels from different classes has a unique crossing
for its nearest lift.

\begin{lemma}[Preservation of marked ranks]\label{lem:colours}
Use the constants from the scale guide \eqref{s8:parameters}--\eqref{s8:scales} and the exponent $M$ of Lemma~\ref{lem:cycle}.
For a sufficiently large denominator $q$ suppose a directed graph
on $J_{\mathrm{all}}$ has at most one incoming and at most one
outgoing edge at every label. All edges preserve the class.
For each edge $e=(i\to i')$ assume there are integers $n_e,p_e$
with $q^{\C_*}\le |n_e|\le q^B$ such that all $n_e$ have the
same sign and
\begin{equation}\label{lat:edge}
 |F_{i'}(w)-F_i(w)-n_e\alpha+p_e|\le q^{-M}
       \qquad(w\in\R,\ |w-E_*|\le q^{-1/2}).
\end{equation}
Let $J_{\mathrm{out}}$ denote the set of sources, meaning labels
with an outgoing edge. Let $J_{\mathrm{in}}$ denote the set of
targets, meaning labels with an incoming edge. A label may belong
to both sets.

Suppose the following crossing rule holds for every
$i\in J_{\mathrm{out}}\cup J_{\mathrm{in}}$, every $j$ from a
different class and every test $k$ in \eqref{lat:test} for $(i,j)$. There exists an
incident list $J_{\mathrm{hit}}$ of labels containing $i,j$ with
at most one label per class. At $E_k$ each $l\in J_{\mathrm{hit}}$
satisfies
\begin{equation}\label{s8:incident}
   \|F_l(E_k)-F_i(E_k)-m_l\alpha\|_{\T}\le q^{-M}
          \qquad\text{for some }m_l\in\Z,\quad |m_l|\le q^A .
\end{equation}
Form two orderings of $J_{\mathrm{hit}}$, one by decreasing class
and one by increasing class. Pair labels at equal ranks in the two
orders.
The partner of every source must be a source and the partner of
every target must be a target. Under the crossing rule the graph
has no edges.
\end{lemma}

\begin{proof}
On a directed cycle the shifts have one sign, so $0<|\sum_e n_e|\le Kq^B$.
Summing \eqref{lat:edge} at $E_*$ and applying \eqref{eq:dc} gives
\begin{align*}
 \gamma K^{-\tau}q^{-B\tau}
 &\le \Big\|\Big(\sum_e n_e\Big)\alpha\Big\|_\T\\*
 &\le\left|\sum_{e=(i\to i')}\big(F_{i'}(E_*)-F_i(E_*)-n_e\alpha+p_e\big)\right|
 \le Kq^{-M}=o(q^{-B\tau}),
\end{align*}
a contradiction since $M>B\tau+2$.
With both indegree and outdegree at most one, every nontrivial
connected component is therefore a finite directed chain.

The rank pairing $\pi_{\mathrm{hit}}$ is a permutation. For
$\mathcal J=J_{\mathrm{hit}}\cap J_{\mathrm{out}}$ or $J_{\mathrm{hit}}\cap J_{\mathrm{in}}$,
\[
 \pi_{\mathrm{hit}}(\mathcal J)\subset\mathcal J,\qquad
 |\mathcal J\setminus\pi_{\mathrm{hit}}(\mathcal J)|
 =|\mathcal J|-|\pi_{\mathrm{hit}}(\mathcal J)|=0 .
\]
Taking the difference of these invariant sets gives
\begin{equation}\label{s8:endpoints}
 \pi_{\mathrm{hit}}\big(J_{\mathrm{hit}}\cap
       (J_{\mathrm{out}}\setminus J_{\mathrm{in}})\big)
 =J_{\mathrm{hit}}\cap(J_{\mathrm{out}}\setminus J_{\mathrm{in}})
\end{equation}
and likewise for $J_{\mathrm{in}}\setminus J_{\mathrm{out}}$.
Thus chain beginnings and chain ends are preserved separately.
The argument requires a single incident list for all the labels
at the test, even though the list is allowed to vary between tests.

Suppose at least two classes carry edges. Choose a chain beginning
$i$ in the largest such class and a chain end $j$ in the smallest.
By \eqref{lat:base} the pair admits a test $k$. At the crossing
retain only the chain beginnings and ends in the two orderings.
By \eqref{s8:endpoints}, if the retained ranks in one order are
$r_1<\cdots<r_h$, then $r_{h+1-l}=|J_{\mathrm{hit}}|+1-r_l$ for $1\le l\le h$.
Thus the shorter lists still pair by equal ranks in opposite orders.
The first retained rank pairs $i$ with $j$, since there is only
one incident label per class. Pairing a beginning with an end
contradicts preservation of the two kinds of chain endpoints.

Suppose instead a single class carries edges. Choose one edge
$e$ and relabel its initial and terminal vertices $0$ and $1$.
Condition~\eqref{lat:translation} of Lemma~\ref{lem:cycle} follows from \eqref{lat:edge}
with $n_{\mathrm{far}}=n_e$, $d_{\mathrm{loc}}=0$ and
$p_{\mathrm{tr}}=p_e$. The set $J$ of all labels in other
classes is nonempty because both velocity signs occur. It has
at most $K$ elements and $|\widehat b_j-\widehat b_0|\ge q^{-\delta}$
for each $j\in J$ by the separation of classes. For each
$j\in J$ the choice of $s_j$ in Lemma~\ref{lem:cycle} selects
one endpoint of $e$ for testing. At every test of $(s_j,j)$,
the only incident label in the class carrying edges is $s_j$.
By preservation of source or target status, $s_j$ is paired with itself.
Its rank $r$ satisfies $2r=|J_{\mathrm{hit}}|+1$. Thus the list has odd
length, at least three since it contains both $s_j$ and $j$. Hence
\[
 \#\{\text{higher classes present}\}=r-1
 =|J_{\mathrm{hit}}|-r=(|J_{\mathrm{hit}}|-1)/2\ge1
\]
and as many lower classes occur. An incident label $l$ on the
side opposite $j$ belongs to $J$ and satisfies
$(v_l-v_0)(v_j-v_0)<0$, so $s_l\ne s_j$. The bound \eqref{s8:incident} for
$l$ gives \eqref{lat:arrival}.
All three conditions of Lemma~\ref{lem:cycle} now hold, a
contradiction.
\end{proof}

\subsection{Choice of test scales for the translation graph}
\paragraph{Scale hierarchy guide.}
For the graph \eqref{bridge:edge}, let $K\ge2$ bound the total number of
labels and fix an integer $\Dgap>4K+20$. For up to $2K+1$ intervals
of at most $K$ selected positions each, take
$\Lgap=1+(2K+1)K^2$ trials. The recursion
\begin{equation}\label{s8:trials}
         T_1=q^2,\qquad
         T_{j+1}=2T_j^{\Dgap}\quad(1\le j<\Lgap)
\end{equation}
gives $\log T_j=\Dgap^{j-1}\log T_1+
(\log 2)\sum_{h=0}^{j-2}\Dgap^h$, hence
$T_j=2^{(\Dgap^{j-1}-1)/(\Dgap-1)}q^{2\Dgap^{j-1}}$.
The trial intervals $[T_j,T_j^{\Dgap}]$ are disjoint since
$T_{j+1}-T_j^{\Dgap}=T_j^{\Dgap}$. For sets of positions $A_i$
in the given intervals,
\[
 \#\bigcup_i\{|s-t|:s,t\in A_i,\ s<t\}
 \le \sum_i\binom{|A_i|}2\le(2K+1)\binom K2<\Lgap .
\]
Taking $A>2\Dgap^{\Lgap}+2$ gives
\begin{equation}\label{s8:margin}
 100K T_{\Lgap}^{\Dgap}\le \C_{K,\Dgap}q^{2\Dgap^{\Lgap}}<q^A
\end{equation}
for sufficiently large $q$.
In particular $A$ is fixed before the choice of the denominator.

With $\C_*$ and $\eta_*$ as in \eqref{s8:parameters} for Lemma~\ref{lem:cycle} at $K,A,\tau$,
choose $0<\eta<\min(\eta_*,1/100)$ and $\delta=1/100$.
The test shifts in \eqref{lat:test} lie below the first trial scale. Even the largest
trial interval lies within the range of local displacements, since
\begin{equation}\label{s8:lengths}
 4q^{1+\eta}\ll q^2=T_1\le T_j
 \ll T_j^{\Dgap}\le T_{\Lgap}^{\Dgap}\ll q^A .
\end{equation}
For the fixed exponent $\beta$ of \eqref{bridge:edge} take
\begin{equation}\label{s8:xi}
   0<\xi<a/10,\qquad 10\tau\xi(A+\C_*+1)<\beta .
\end{equation}
For the first convergent denominator $q\ge N^{2\xi}$ and its predecessor $q'$,
\eqref{eq:dc} and the convergent bound give
\[
 \gamma(q')^{-\tau}\le\|q'\alpha\|_\T<1/q
 \quad\Longrightarrow\quad
 q<\gamma^{-1}(q')^\tau<\gamma^{-1}N^{2\tau\xi}\le N^{3\tau\xi}.
\]
Thus by \eqref{s8:xi},
\begin{equation}\label{eq:test-scales}
   N^{2\xi}\le q\le N^{3\tau\xi},\qquad
   q^A\le N^{3\tau\xi A}<N^{3\beta/10},\qquad
   q^{\C_*}<N^{3\beta/10}.
\end{equation}
With \eqref{s7:choice}, $\beta<p/2$ and $2p<\kappa<a/2$,
\[
 \frac{q^A}{N^{\beta/3}}<N^{-\beta/30},\qquad
 \frac{N^{\beta/3}}{N^\kappa}< N^{p/6-2p},\qquad
 \frac{N^\kappa}{N^{a/2}}=N^{\kappa-a/2}=o(1).
\]
Thus local displacements fit within the correction range in \eqref{bridge:edge}.
Choose $B>\C_*+2+1/\xi$ and then $M$ as in
Lemma~\ref{lem:colours}. Finally fix an admissible
$0<b<\min(\xi/40,b_0/40)$ in \eqref{assign:sep}.
No lower bound on $\delta_b$ in terms of $\xi$ is needed, since
$S^d/N^{\delta_b}=N^{-\delta_b+o(1)}\to0$ for fixed $d>0$ by \eqref{s6:lengths}.

For Lemma~\ref{lem:colours} take the charts $F_i=f_i$ with
$E_*=E$ and $\widehat b_i=b_{i,\mathrm{inv}}$. Choose lifts with
$F_i(E)\in[0,1)$ and adjust $p_e$ in \eqref{bridge:flat}.
More precisely, replacing $f_i$ by $f_i-r_i$ for integers $r_i$
replaces $p_e$ by $p_e+r_{i'}-r_i$ on $e=(i\to i')$. Since $q^{-\delta}\le N^{-2\xi\delta}$ by \eqref{eq:test-scales},
the inverse-function estimates \eqref{s6:slopes} and \eqref{s6:second} of Section~\ref{sec:assign} with
$\zeta=2\xi\delta$ cover the entire disk required for the test.
The first derivative bound in \eqref{s6:slopes} and \eqref{assign:chart} give
\[
 |F_i(w)|\le |F_i(E)|+|w-E|\sup|f_i'|
 \le1+\C_E q^{-\delta}\le q^\delta,\qquad
 q^{-\delta}\le\cst_E\le|\widehat b_i|\le\C_E\le q^\delta .
\]
For distinct classes we have by \eqref{s7:speeds}
$|b_{i,\mathrm{inv}}-b_{j,\mathrm{inv}}|\ge N^{-o(1)}\ge N^{-\xi\delta}\ge q^{-\delta}$.
By \eqref{s7:edge-loss} the shifts $n_e=n+t_e$ from \eqref{bridge:edge} have one sign with $|n_e|=(1+o(1))N$.
By \eqref{eq:test-scales} and the choice of $B$,
\[
 q^{\C_*}<N^{3\beta/10}=o(N),\qquad q^B\ge N^{2\xi B}>N^2,
\]
so $q^{\C_*}\le |n_e|\le q^B$. Lastly $q^{-1/2}\le N^{-\xi}$ and
\[
 q^M e^{-\cst_E S^2}
 \le \exp(3\tau\xi M\log N-\cst_E S^2)=o(1)
\]
since $M$ is fixed and $S\ge(\log N)^6$.
Consequently \eqref{bridge:flat} gives the agreement \eqref{lat:edge} required by Lemma~\ref{lem:colours}
for the translated charts on $|w-E|\le q^{-1/2}$. The remaining
hypothesis concerns the ranks at a
crossing.

\section{One list of real ranks for each test}\label{sec:ranks}

In this section, we realize each translation test from
Section~\ref{sec:lattice} on a common family of spatial intervals, count the
associated physical roots and order them consistently on both sides of the
crossing. The resulting spacing and cut-accuracy bounds provide the real
boundary data for the analytic continuation in
Section~\ref{sec:continuation}.

\paragraph{Scale hierarchy guide.}
The displacement $k$ in a test \eqref{lat:test} has modulus at most $4q^{1+\eta}$.
Let $\Tgap$ be any trial length in \eqref{s8:trials} and
$\rwin=e^{-\Hwin}$ a phase radius with $S^{6/5}\le\Hwin\le S^{7/5}$.
For $\cst_E$ as in \eqref{assign:factor} and $0<\cst'<\cst_E$,
\eqref{s8:lengths} and \eqref{eq:test-scales} give
\begin{align}
 S^2&\ll N^{\delta_b}\ll q^{1+\eta}\ll q^2\le\Tgap
       \ll\Tgap^{\Dgap}\ll q^A\ll N^{\beta/3}\ll N^a, \notag\\*
 S&\ll S^{11/10}\ll S^{6/5}\le\Hwin\le S^{7/5}\ll S^2, \notag\\*
 e^{-\cst \Tgap^{\Dgap}}&\ll e^{-\C \Tgap}\ll e^{-\cst N^{\delta_b}}
       \ll e^{-\cst_E S^2}\ll e^{-\cst' S^2}, \notag\\*
 e^{-\cst' S^2}&\ll\rwin^4\ll\rwin\ll\rwin^{1/2}
       \ll\rwin^{1/4}\ll e^{-S^{11/10}}, \notag\\*
 e^{-S^{11/10}}&\ll e^{-\C_E S}\ll N^{-\xi}\ll N^{-11b}\ll N^{-7b}. \label{s9:scales}
\end{align}
Indeed $\delta_b<b/(2\tau)<\xi$, so $S^2/N^{\delta_b}=N^{-\delta_b+o(1)}$
and $N^{\delta_b}/q\le N^{\delta_b-2\xi}$. For the remainder in \eqref{assign:factor} and the phase radius
we have uniformly over the trials
\begin{align*}
 \frac{e^{-\cst_E S^2}}{e^{-\cst' S^2}}&=e^{-(\cst_E-\cst')S^2},
 &\frac{e^{-\cst' S^2}}{\rwin^4}&\le e^{-\cst' S^2+4S^{7/5}}=o(1),\\*
 \rwin^{1/4}e^{S^{11/10}}&\le e^{-S^{6/5}/4+S^{11/10}}=o(1),
 &q^M\rwin^4&\le e^{3M\tau\xi\log N-4S^{6/5}}=o(1).
\end{align*}

\subsection{Simultaneous selection in the translated intervals}
Fix a source or target $i$ in \eqref{bridge:edge} and a label $j$
of a different velocity class. For any integer $k$ satisfying
\eqref{lat:test} for $(i,j)$, take the lift of $k\alpha$ nearest
to $f_j(E)-f_i(E)$. The crossing energy $E_k$ and
the phase $y$ satisfy
\begin{equation}\label{s9:crossing}
           f_j(E_k)-f_i(E_k)=k\alpha\pmod1,\qquad y=f_i(E_k).
\end{equation}
Indeed by \eqref{s7:speeds} the difference $F_{ij}=f_j-f_i$ satisfies $|F_{ij}'(E)|\ge N^{-o(1)}$.
By \eqref{s6:second} both $f_i''$ and $f_j''$ are bounded by $N^{o(1)}$ on the energy
disk of radius $q^{-1/2}\le N^{-\xi}$ (see \eqref{eq:test-scales}), whence
\begin{equation}\label{s9:slope}
 \sup_{|w-E|\le q^{-1/2}}|F_{ij}'(w)-F_{ij}'(E)|
       \le q^{-1/2}N^{o(1)}=o(|F_{ij}'(E)|).
\end{equation}
Thus $F_{ij}'$ has constant sign $\sigma$ on the real diameter. For the
chosen lift $t$ of $k\alpha$, the test gives $|F_{ij}(E)-t|\le4q^{-1+\eta}$.
In fact
\begin{align*}
 \frac{\pm\sigma(F_{ij}(E\pm q^{-1/2})-t)}{4q^{-1+\eta}}
 &\ge-1+\frac{\int_0^{q^{-1/2}}|F_{ij}'(E\pm s)|\,\dd s}{4q^{-1+\eta}}\\*
 &\ge-1+\tfrac18 q^{1/2-\eta}|F_{ij}'(E)|
 \ge -1+\tfrac18 N^{\xi(1-2\eta)-o(1)}\longrightarrow\infty .
\end{align*}
Strict monotonicity gives a unique crossing. By the mean value theorem
with \eqref{s9:slope} and \eqref{lat:test},
\begin{equation}\label{s9:location}
       |E_k-E|\le\frac{8q^{-1+\eta}}{|F_{ij}'(E)|}
        \le N^{-2\xi(1-\eta)+o(1)}=o(N^{-\xi}),\qquad |k|<q^2.
\end{equation}

For each edge $e$ use its displacement $n_e$ to define
$y_{e,+}=y+n_e\alpha$ and $y_{e,-}=y-n_e\alpha$.
Together with $y_0=y$ these phases index at most $2K+1$ long
physical intervals. For each index $\mu$ choose an interval
$J_\mu$ with endpoints $\pm N^a/3+O_E(S^2)$.
The endpoint adjustments allow admissible cuts and signs at
$y_\mu$ with exponent $b$ as in Section~\ref{sec:assign}.
We keep the cuts and signs fixed
as the phase changes by $h$. In $J_\mu$ we take as occurrences
all pairs $(l,d)$ for which the group $(I(l),d)$ is retained by \eqref{s6:occurrence}, namely
\begin{equation}\label{s9:occurrence}
 d\in J_\mu,\qquad \|y_\mu+d\alpha-Y_{I(l)}\|_\T\le N^{-7b}.
\end{equation}
The corresponding comparison level is
\begin{equation}\label{s9:level}
          \ell_{\mu,l,d}(h)=\lambda_l(y_\mu+d\alpha+h).
\end{equation}
Here $l$ is an individual label and $d$ is its integer position.
We abbreviate $\ell_{\mu,l,d}$ to $\ell$ only while its three indices
are fixed.

\paragraph{Separating the incident levels.}
Call an occurrence with $|\ell(0)-E_k|\le e^{-S^{11/10}}$ a
candidate. Since $f_l(\ell(0))=y_\mu+d\alpha$ modulo one, the bound
on $f_l'$ gives
\begin{align}
 \|f_l(E_k)-y_\mu-d\alpha\|_\T
  &\le |f_l(E_k)-f_l(\ell(0))|\le\C_E e^{-S^{11/10}}, \notag\\*
 \|y_\mu+d\alpha-Y_{I(l)}\|_\T
  &\le\C_E e^{-S^{11/10}}+|f_l(E_k)-f_l(E)|+|f_l(E)-Y_{I(l)}| \notag\\*
 &\le\C_E(e^{-S^{11/10}}+|E_k-E|+N^{-c_0})=o(N^{-\xi}), \label{s9:candidate}
\end{align}
where the second line uses \eqref{assign:chart}, $\xi<c_0$ and
\eqref{s9:location}. Two distinct candidates $(l,d),(l',d')$ of
the same class in one interval would give
\begin{equation}\label{s9:class}
 \|f_l(E_k)-f_{l'}(E_k)-(d-d')\alpha\|_\T
     \le 2\C_E e^{-S^{11/10}}<e^{-\C_E S},
\end{equation}
contrary to \eqref{bridge:same} with $\zeta=\xi$ since
$|d|,|d'|\le4N^a$ and
$2\C_E e^{-S^{11/10}+\C_E S}=2\C_E e^{-S(S^{1/10}-\C_E)}\to0$.
Hence each interval contributes at most $K$ candidates.

For $j_0=0,\ldots,(2K+1)K$ try $\Hwin=20^{j_0}S^{6/5}$.
For large $N$,
\[
 S^{11/10}<\Hwin/4<4\Hwin<(20\Hwin)/4,\qquad
 20^{(2K+1)K}S^{6/5}\le S^{7/5}.
\]
Thus the intervals $[\Hwin/4,4\Hwin]$ are disjoint. An occurrence
with $x=|\ell(0)-E_k|>0$ excludes a trial only if
$\Hwin/4\le-\log x\le4\Hwin$, which implies $x<e^{-S^{11/10}}$.
The number of available trials is at least
$1+(2K+1)K-\sum_\mu\#\{\text{candidates in }J_\mu\}\ge1$.
Exponentiating outside the excluded interval gives, also for $x=0$,
the following alternatives for a common $\rwin=e^{-\Hwin}$,
\begin{equation}\label{cross:gap}
    |\ell(0)-E_k|\le\rwin^4
               \quad\text{or}\quad
    |\ell(0)-E_k|\ge\rwin^{1/4}
\end{equation}
for every occurrence in every interval. We call the first alternative
\emph{incident}. For $(l,d)=(i,0),(j,k)$ the crossing equation \eqref{s9:crossing} and \eqref{assign:chart} give
\[
 \|y+d\alpha-Y_{I(l)}\|_\T
 =\|f_l(E_k)-Y_{I(l)}\|_\T
 \le\C_E(|E_k-E|+N^{-c_0})=o(N^{-\xi}).
\]
As $|k|<q^2$ by \eqref{s9:location} and $\xi>40b$, both pairs occur in $J_0$
by the criterion of Section~\ref{sec:assign} in the form \eqref{s9:occurrence}. Both are incident
since $\ell(0)=E_k$ for each.

Suppose $(l,d)$ is incident in $J_0$ with $|d|\le q^A$ and
$e:l\to l'$ is an edge. By \eqref{cross:gap} and \eqref{bridge:flat} at $E_k$,
\begin{align}
 \|f_{l'}(E_k)-y_{e,+}-d\alpha\|_\T
 &\le\|f_l(E_k)-y-d\alpha\|_\T \notag\\*
 &\quad+\|f_{l'}(E_k)-f_l(E_k)-n_e\alpha\|_\T \notag\\*
 &\le\C_E\rwin^4+e^{-\cst_E S^2}=O_E(\rwin^4). \label{s9:partner}
\end{align}
By \eqref{eq:test-scales}, $d$ is interior to $J_{e,+}$.
By \eqref{assign:chart} and the bound on $\lambda_{l'}'$,
\begin{align*}
 \|y_{e,+}+d\alpha-Y_{I(l')}\|_\T
   &\le\C_E(\rwin^4+|E_k-E|+N^{-c_0})=o(N^{-\xi})<N^{-7b},\\
 \frac{|\ell_{(e,+),l',d}(0)-E_k|}{\rwin^{1/4}}
   &\le\C_E\rwin^{15/4}=o(1).
\end{align*}
Thus the group is present and \eqref{cross:gap} forces incidence.
For $e:l'\to l$, reversing the difference in \eqref{bridge:flat} gives
\[
 \|f_{l'}(E_k)-y_{e,-}-d\alpha\|_\T
 \le\|f_l(E_k)-y-d\alpha\|_\T+\|f_l(E_k)-f_{l'}(E_k)-n_e\alpha\|_\T
 =O_E(\rwin^4).
\]
The position remains $d$. The two bounds $o(N^{-\xi})$ and
$O_E(\rwin^{15/4})$ thus give incidence in $J_{e,-}$ by
\eqref{s9:occurrence} and \eqref{cross:gap}.

\paragraph{Common spatial choice.}
For large $q$ we have $T_1=q^2>10Kq^{1+\eta}$. Each interval
has at most $K$ incident positions. The total number of pairwise
distances within the main interval and within the translates is at most
$(2K+1)\binom K2<1+(2K+1)K^2=\Lgap$.
The $\Lgap$ intervals $[T_j,T_j^{\Dgap}]$ are disjoint by
\eqref{s8:trials}. Choose $\Tgap=T_j$ for a trial containing no such distance.

In each interval link positions at distance less than $\Tgap$.
For two positions joined by a simple path $d_0,\ldots,d_r$,
\[
 |d_r-d_0|\le\sum_{h=1}^r |d_h-d_{h-1}|
 \le(K-1)\Tgap<\Tgap^{\Dgap}.
\]
The missing range forces $|d_r-d_0|<\Tgap$. Positions in different
components are unlinked and hence more than $\Tgap^{\Dgap}$ apart.
Moving each member of a matched pair within its component changes
the displacement by at most $\Tgap+\Tgap=2\Tgap$.
The common choice of $\Tgap$ allows one to keep the main
component fixed while choosing a separate partner component
in each translated interval.

Let $P_{\mathrm{main}}$ consist of the incident occurrences in the
component of $0$ in $J_0$. Since $|k|<q^2\le\Tgap$ by \eqref{s9:location} and \eqref{s8:lengths}, the occurrences
$(i,0)$ and $(j,k)$ belong to $P_{\mathrm{main}}$. Their component
gives the list $J_{\mathrm{hit}}$ of Lemma~\ref{lem:colours} by
forgetting positions. By \eqref{s9:class} and \eqref{bridge:same} each class occurs at most once and for
$(l,d)\in P_{\mathrm{main}}$ we obtain \eqref{s8:incident} from the bound on $f_l'$ and $q^M\rwin^4=o(1)$,
\begin{equation}\label{s9:hit}
 |d|<\Tgap,\qquad
 \|f_l(E_k)-f_i(E_k)-d\alpha\|_\T\le\C_E\rwin^4<q^{-M}.
\end{equation}
For each edge to be tested at $(l,d)$ take the component containing
its partner at $d$ in the appropriate translated interval as in the argument following \eqref{s9:partner}. Every
position $d'$ of this component satisfies
\begin{equation}\label{s9:position}
 |d'|\le |d|+|d'-d|<2\Tgap.
\end{equation}

For each chosen component in $J_\mu$ let $J_\mu^{\mathrm{sh}}$
extend beyond both extreme positions by
$\Tgap^{\Dgap}/4+O_E(S^2)$, using admissible cuts and signs at
$y_\mu$ with exponent $b$. In particular we use just one
$J_0^{\mathrm{sh}}$ for all edges tested at the fixed crossing
$(i,j,k)$. Since $S^2=o(\Tgap^{\Dgap})$, both extensions lie in
$[\Tgap^{\Dgap}/5,\Tgap^{\Dgap}/3]$. By \eqref{s8:margin}, each cut
has absolute position at most $2\Tgap+\Tgap^{\Dgap}/3<100K\Tgap^{\Dgap}<q^A$
and hence lies inside $J_\mu$.
The occurrence criterion \eqref{s9:occurrence} at each position between the cuts is
unchanged, as the reference phase is still $y_\mu$. For the set
$P_{\mathrm{comp}}$ of positions in the chosen component, we have
\[
 \max_{s\in J_\mu^{\mathrm{sh}}}\operatorname{dist}(s,P_{\mathrm{comp}})
 \le\max(\Tgap,\Tgap^{\Dgap}/3)<\Tgap^{\Dgap}
 <\operatorname{dist}(d',P_{\mathrm{comp}})
\]
for each incident position $d'$ in any other component. Thus precisely
the incident occurrences in the chosen component remain.

\subsection{Counting the physical roots and ordering them on both sides}
Consider any one of the long or short physical matrices with phase
$y_\mu+h$ and fixed endpoint signs. For $|w-E_k|=\rwin^{1/2}$
and $|h|\le5\rwin$ we are in \eqref{s6:domain}, since by \eqref{s9:location}
\[
 |w-E|\le\rwin^{1/2}+o(N^{-\xi})=o(N^{-11b}),\qquad
 5\rwin=o(N^{-11b})\qquad(\xi>40b).
\]
By \eqref{s9:level} and \eqref{s6:slopes} the bounds on $\lambda_l'$ give $|\ell(h)-\ell(0)|\le5\C_E\rwin$.
By \eqref{cross:gap} the circle stays at distance at least
$\rwin^{1/2}/2$ from every comparison level. Indeed
\begin{align}
 |w-\ell(h)|&\ge \rwin^{1/2}-\rwin^4-5\C_E\rwin\ge\rwin^{1/2}/2
   &&\text{for incident levels}, \notag\\*
 |w-\ell(h)|&\ge \rwin^{1/4}-\rwin^{1/2}-5\C_E\rwin\ge\rwin^{1/4}/2
   &&\text{otherwise}. \label{s9:circle}
\end{align}

For each block in \eqref{assign:factor} the leading product satisfies
\[
 \left|U_{I,n}\prod_{I(l)=I}(w-\ell_{\mu,l,n}(h))\right|
 \ge N^{-\C_E}(\rwin^{1/2}/2)^{k_I}\ge N^{-\C_E}\rwin^{\C_E},
\]
where the product ranges over the labels of $I$. For fixed $B_{\mathrm{err}}>0$,
\begin{equation}\label{s9:error}
 e^{-\cst_E S^2}N^{B_{\mathrm{err}}}\rwin^{-B_{\mathrm{err}}}
   =\exp\bigl(-\cst_E S^2+B_{\mathrm{err}}(\log N+\Hwin)\bigr)=o(1).
\end{equation}
Rouch\'e's theorem counts the incident factors with multiplicity.
Since $k_I$ is bounded, $|\det M_{I,n}|$ is at least half the product
bound and the adjugate estimate gives
\[
 \|M_{I,n}^{-1}\|
 \le\frac{k_I!\max(1,\|M_{I,n}\|)^{k_I-1}}
 {\tfrac12 N^{-\C_E}(\rwin^{1/2}/2)^{k_I}}
 \le N^{\C_E}\rwin^{-\C_E}\le e^{\C_E\Hwin}.
\]
For the block diagonal and off-diagonal parts of the reduced matrix,
\eqref{s6:paths} and the polynomial number of blocks give, with a reduced rate,
\begin{align}
 \|M_{\mathrm{off}}\|&\le
   \left(\sum_{n,n'}\|(M_{\mathrm{off}})_{nn'}\|^2\right)^{1/2}
   \le N^{\C_E}\max_{n,n'}\|(M_{\mathrm{off}})_{nn'}\| \notag\\*
 &\le\exp(O_E(\log N)-\cst_E N^{\delta_b})
       \le\C_E e^{-\cst_E' N^{\delta_b}}, \notag\\*
 \|M_{\mathrm{diag}}^{-1}M_{\mathrm{off}}\|
       &\le\C_E e^{\C_E\Hwin-\cst_E N^{\delta_b}}=o(1). \label{s9:coupling}
\end{align}
For $M_t=M_{\mathrm{diag}}+tM_{\mathrm{off}}$ with $0\le t\le1$
the Neumann series gives invertibility on the circle. Thus
\[
 \frac1{2\pi\mathrm i}\oint_{|w-E_k|=\rwin^{1/2}}
 \frac{\partial_w\det M_t}{\det M_t}\,\dd w
\]
is integer-valued and continuous in $t$. The argument principle
and \eqref{schur:exact} transfer the count at $t=0$ to the physical matrix.

Denote the physical characteristic polynomial by $P_\mu(h,w)$, with the
interval understood. For each integer $m\ge1$ the contour integral
\begin{equation}\label{s9:moments}
 \frac{1}{2\pi\mathrm{i}}\int_{|w-E_k|=\rwin^{1/2}}
        w^m\frac{\partial_w P_\mu(h,w)}{P_\mu(h,w)}\,\dd w
\end{equation}
is the power sum $p_m(h)$ of the enclosed roots, since at fixed $h$,
$\partial_w P_\mu/P_\mu=\sum_{\lambda} (w-\lambda)^{-1}$ with multiplicity.
The contour avoids zeros for all $h$, so each $p_m$ is holomorphic.
For $d\le K$ incident occurrences let $\zeta_1,\ldots,\zeta_d$ be
the enclosed roots at fixed $h$, counted with multiplicity. Newton's
identities give
\begin{align*}
 e_0&=1,\qquad e_j(h)=\frac1j\sum_{s=1}^j(-1)^{s-1}p_s(h)e_{j-s}(h)
       \quad(1\le j\le d),\\*
 \prod_{r=1}^d(w-\zeta_r)&=\sum_{j=0}^d(-1)^j e_j(h)w^{d-j}.
\end{align*}
Thus the monic polynomial has holomorphic coefficients even at multiple
roots. We call its roots the selected roots.

For a more precise comparison, surround each incident level $\ell(h)$ by a
disk of radius $r_{\mathrm{cmp}}=e^{-\cst' S^2}$ with $\cst'>0$
small enough that $K\cst'$ is less than half the decay rate in
\eqref{assign:factor}. The boundary of each connected component
of the union is at distance at least $r_{\mathrm{cmp}}$ from all
centers. At coincident centers draw one disk, retaining all
multiplicities in the products. For distinct centers a tangency
requires a radius equal to half a pair distance and a triple
intersection requires the circumradius of a noncollinear triple.
Choose a common radius in $(r_{\mathrm{cmp}},2r_{\mathrm{cmp}})$
outside these finitely many values. For $w$ in the enlarged disks
and a nonincident level $\ell_{\mathrm{out}}$ we have by \eqref{cross:gap}
\begin{align*}
 |w-E_k|&\le2r_{\mathrm{cmp}}+\rwin^4+5\C_E\rwin<\rwin^{1/2},\\*
 |w-\ell_{\mathrm{out}}(h)|&\ge\rwin^{1/4}-5\C_E\rwin-|w-E_k|\ge\rwin^{1/4}/2 .
\end{align*}
On the boundary each leading product including its unit is at least
$N^{-\C_E}r_{\mathrm{cmp}}^K$ in modulus. In \eqref{assign:factor} the relative error is at most
\[
 \frac{\C_E e^{-\cst_E S^2}}{N^{-\C_E}r_{\mathrm{cmp}}^K}
   =\C_E N^{\C_E}e^{-(\cst_E-K\cst')S^2}
   \le\C_E N^{\C_E}e^{-\cst_E S^2/2}=o(1).
\]
The adjugate formula on these contours together with the off-diagonal bound in \eqref{s9:coupling} gives
\begin{align}
 \|M_{\mathrm{diag}}^{-1}\|
 &\le N^{\C_E}r_{\mathrm{cmp}}^{-K}\le e^{\C'_E S^2}, \notag\\*
 \|M_{\mathrm{diag}}^{-1}M_{\mathrm{off}}\|
 &\le\C_E\exp(\C'_E S^2-\cst_E N^{\delta_b})
 \le e^{-\cst_E N^{\delta_b}/2}, \label{s9:components}
\end{align}
since $S^2=N^{o(1)}$ and $\delta_b>0$ is fixed. Apply Rouch\'e's theorem and the
preceding homotopy on the full oriented boundary of each component,
including any inner boundary curves with clockwise orientation.
A simple chain of overlapping disks in a component $U_{\mathrm{cmp}}$
has at most $K$ centers with successive distances at most $4r_{\mathrm{cmp}}$.
Thus \eqref{s9:components} and the disk construction give, with multiplicities,
\begin{align}
 \#\{\text{selected roots in }U_{\mathrm{cmp}}\}
 &=\#\{\text{incident levels in }U_{\mathrm{cmp}}\}, \notag\\*
 \operatorname{diam}U_{\mathrm{cmp}}&\le 2(2r_{\mathrm{cmp}})
 +(K-1)4r_{\mathrm{cmp}}=4K r_{\mathrm{cmp}} . \label{s9:count}
\end{align}
Summing the component
counts exhausts the roots inside the original circle.

On the real intervals
\begin{equation}\label{s9:sides}
      I_-=[-\rwin,-\rwin/2],\qquad I_+=[\rwin/2,\rwin]
\end{equation}
the approximation distinguishes individual levels. For an incident
$(l,d)$ let $u_*=y_\mu+d\alpha$ in the lift at $f_l(E)$.
The bound on $f_l'$ in \eqref{s6:slopes} gives
$|u_*-f_l(E)|\le\C_E(|E_k-E|+\rwin^4)$. Since
$v_l=\lambda_l'(f_l(E))$, integration in \eqref{s9:level} using \eqref{s6:second} yields
\begin{align}
 \ell(h)-\ell(0)-v_lh
  &=\int_0^h\bigl(\lambda_l'(u_*+s)-\lambda_l'(f_l(E))\bigr)\,\dd s, \notag\\*
 |\ell(h)-E_k-v_lh|
  &\le\rwin^4+N^{o(1)}(|E_k-E|+\rwin^4+|h|)|h|. \label{s9:velocity}
\end{align}
Distinct incident labels $l,l'$ in the same interval belong to
different classes by \eqref{s9:class} and \eqref{bridge:same}, so $|v_l-v_{l'}|\ge N^{-o(1)}$
by \eqref{s7:speeds}. For the corresponding occurrences $(l,d),(l',d')$,
$|h|\ge\rwin/2$ gives
\begin{align}
 &\frac{|\ell_{\mu,l,d}(h)-\ell_{\mu,l',d'}(h)-(v_l-v_{l'})h|}{|v_l-v_{l'}|\,|h|} \notag\\*
 &\qquad\le \frac{2\rwin^4/|h|+N^{o(1)}(|E_k-E|+\rwin^4+|h|)}{|v_l-v_{l'}|} \notag\\*
 &\qquad\le N^{o(1)}\big(\rwin^3+|E_k-E|+\rwin\big)=o(1) \label{s9:relative}
\end{align}
by \eqref{s9:location}. The separation is therefore at least
$\rwin N^{-o(1)}$, whereas the diameter bound in \eqref{s9:count} satisfies
\[
 \frac{4K r_{\mathrm{cmp}}}{\rwin N^{-o(1)}}
 =4K\exp(-\cst' S^2+\Hwin+o(\log N))=o(1).
\]
Each incident occurrence determines a simple root, real by
self-adjointness. For the roots $w_l,w_{l'}$ so obtained,
\[
 w_l-w_{l'}=(v_l-v_{l'})h(1+o(1))+O(Kr_{\mathrm{cmp}})
            =(v_l-v_{l'})h(1+o(1)).
\]
Increasing energy therefore orders the occurrences by decreasing
velocity on $I_-$ and by increasing velocity on $I_+$.

\subsection{Spacing on the core and accuracy at the cuts}
Two estimates with different exponents are needed. For a selected
root in a short interval at any real $|h|\le\rwin$, retain the
groups of all incident occurrences. For a selected root in a long
interval at $h\in I_-\cup I_+$ retain just the group containing
its occurrence. Let $P_0$ be the set of retained positions.
In either case the diagonal block of each other group in the
reduced matrix has inverse norm at most $e^{\C_E\Hwin}$ at the
selected energy $w$. Indeed $|w-\ell(h)|\ge\rwin^{1/4}/2$
for nonincident factors by \eqref{cross:gap}, as in \eqref{s9:circle}. For an incident
factor in a different group on either side we have
$|w-\ell(h)|\ge\rwin N^{-o(1)}$ by the velocity estimate \eqref{s9:velocity} and \eqref{s9:relative}.
In view of \eqref{s9:error}, the adjugate bound for \eqref{assign:factor}
as in \eqref{s6:exterior-inverse} yields for any discarded block
\[
 \|M_{I,n}^{-1}\|\le N^{\C_E}(\rwin N^{-o(1)})^{-k_I}
 \le \exp(k_I\Hwin+O_E(\log N))\le e^{\C_E\Hwin}.
\]

Let $u$ be a normalized physical eigenvector and write
$\varphi=\Psi^{\mathsf T}u$, with block $\varphi_d$ at position $d$.
We have $\|\varphi\|\le1$. Solve the equations at the other groups
by the Neumann expansion leading to \eqref{s6:path-sum} in the proof of Lemma~\ref{lem:anchors}.
By \eqref{assign:sep} a path of $m\ge1$ edges from a position
$d$ to $P_0$ has length at least
$\max(mN^{\delta_b},\operatorname{dist}(d,P_0))$.
Splitting the exponential decay between the two lower bounds
leaves a series bounded by
\begin{equation}\label{s9:series}
 e^{-\cst_E\operatorname{dist}(d,P_0)}
 \sum_{m\ge1}\bigl(N^{\C_E}e^{\C_E\Hwin-\cst_E N^{\delta_b}}\bigr)^m .
\end{equation}
The ratio $r=\exp(-\cst_E N^{\delta_b}+O_E(\log N+\Hwin))$
is $o(1)$ since $\Hwin\le S^{7/5}=N^{o(1)}$. With
$\sum_{m\ge1}r^m=r/(1-r)\le 2r$ and $\|\varphi_d\|\le1$ on $P_0$,
we obtain $\|\varphi_d\|\le\C_E e^{-\cst_E\operatorname{dist}(d,P_0)}$
at every remaining position.
By back substitution as in \eqref{s6:substitution} the same bound holds for the groups eliminated in
Section~\ref{sec:assign}. Indeed a path of length $L_{\mathrm{path}}$
with $m$ edges from such a group at $d$ to a remaining group at $d'$ satisfies
\begin{align}
 L_{\mathrm{path}}+\operatorname{dist}(d',P_0)
 &\ge\max\{|d-d'|+\operatorname{dist}(d',P_0),mN^{\delta_b}\} \notag\\*
 &\ge \tfrac12\big(\operatorname{dist}(d,P_0)+mN^{\delta_b}\big). \label{s9:backward}
\end{align}
By \eqref{s9:backward}, the series \eqref{s9:series} with a reduced decay rate bounds the back
substitution, with inverse costs at most $\C_E N^{7b}$ per edge by \eqref{s6:far-inverse}.

For the physical interval $J$ the complementary equation \eqref{s4:lift} gives
$u=\Psi\varphi-B_J^{-1}P^\perp H_J\Psi\varphi$. By
\eqref{s4:frame} and \eqref{assign:assign} the columns of $\Psi$ at $d$ are supported
within $o(S)$ of $d$. The same holds for $P^\perp H_J\Psi$ since
the enlarged supports of distinct groups are disjoint.
Using \eqref{schur:rate} of Lemma~\ref{lem:resolvent} for
$|s-s'|\ge\C_E\Rloc$ and $\|B_J^{-1}\|\le2N^{3b}$ from \eqref{s4:inverse} for shorter
distances gives, for all $s,s'\in J$,
\begin{equation}\label{s9:kernel}
 |(B_J^{-1})_{ss'}|\le 2N^{3b}e^{\C_E\Rloc-\cst_E|s-s'|}.
\end{equation}
Indeed, writing $\C_0\Rloc$ for the threshold, take $\C_E\ge\cst_E\C_0$ so that
$\C_E\Rloc-\cst_E|s-s'|\ge(\C_E-\cst_E\C_0)\Rloc\ge0$ at shorter distances.
For a source site $s'$ in the block at $d$,
\[
 \operatorname{dist}(s,P_0)
 \le |s-s'|+|s'-d|+\operatorname{dist}(d,P_0)
 \le |s-s'|+o(S)+\operatorname{dist}(d,P_0).
\]
With at most $|J|$ groups and $|J|$ source sites per group,
\eqref{s9:kernel} and the coefficient estimate give
\begin{align*}
 |u_s|
 &\le\C_E\big(|J|+2|J|^2N^{3b}e^{\C_E\Rloc}\big)
             e^{-\cst_E(\operatorname{dist}(s,P_0)-o(S))}\\*
 &\le N^{\C_E}e^{\C_E S-\cst_E\operatorname{dist}(s,P_0)}.
\end{align*}
For $L_{\mathrm{tail}}\ge\Tgap/10$ we have $\Tgap\ge N^{4\xi}$ by
\eqref{s8:lengths} and \eqref{eq:test-scales}. Hence
\[
 \log\big(|J|^{1/2}N^{\C_E}e^{\C_E S}\big)
 =O_E(\log N+S)=o(L_{\mathrm{tail}}).
\]
Taking the $\ell^2$ norm and decreasing $\cst_E$ gives
\begin{equation}\label{cross:tail}
 \|u\|_{\{s:\operatorname{dist}(s,P_0)\ge L_{\mathrm{tail}}\}}
       \le e^{-\cst_E L_{\mathrm{tail}}}
                \qquad(L_{\mathrm{tail}}\ge\Tgap/10).
\end{equation}

For the short interval, enlarge the hull of $P_0$ by $\Tgap$
at both ends. Since $P_0$ is the same component for every selected
root and has diameter less than $\Tgap$, this common core has
length at most $3\Tgap+1\le4\Tgap$ and lies between the cuts.
By \eqref{cross:tail} every normalized selected eigenvector has norm
below $1/4$ off the core. The physical matrix is a real Jacobi
matrix with unit off-diagonal entries and uniformly bounded diagonal.
The bound \eqref{s6:core-gap} of Lemma~\ref{lem:core-gap} now gives, for any
two distinct selected roots of the same short interval,
\begin{equation}\label{cross:spacing}
 |w_1(h)-w_2(h)|\ge e^{-\C_E\Tgap}
                         \qquad(-\rwin\le h\le\rwin).
\end{equation}
In particular the length entering the spacing estimate is the
length of the core.

On either side let $w_{\mu,l,d}^{\mathrm{lg}}(h)$ and
$w_{\mu,l,d}^{\mathrm{sh}}(h)$ denote the selected roots at
$(l,d)$ in the long and short intervals of its component.
Restrict the normalized long eigenvector $u$ to the short interval. Each cut
is at distance at least $\Tgap^{\Dgap}/5$ from $d$.
If $a_-,a_+$ are the new endpoints and $t_-,t_+$ their signs,
the only residual terms are
\[
 t_-u_{a_-}-u_{a_--1},\qquad t_+u_{a_+}-u_{a_++1}.
\]
Let $u^{\mathrm{sh}}$ be the restriction, $H^{\mathrm{sh}}$ the short
matrix and $w=w_{\mu,l,d}^{\mathrm{lg}}(h)$. For $P_0=\{d\}$ and
$L_{\mathrm{tail}}=\Tgap^{\Dgap}/5$, \eqref{cross:tail} gives
\begin{align*}
 \|u^{\mathrm{sh}}\|^2&\ge 1-e^{-2\cst_E L_{\mathrm{tail}}},\\*
 \|(H^{\mathrm{sh}}-w)u^{\mathrm{sh}}\|^2
 &\le 2\sum_{\pm}(|u_{a_\pm}|^2+|u_{a_\pm\pm1}|^2)
 \le2e^{-2\cst_E L_{\mathrm{tail}}}.
\end{align*}
By the spectral theorem,
\[
 \operatorname{dist}(w,\operatorname{spec}H^{\mathrm{sh}})
 \le\frac{\|(H^{\mathrm{sh}}-w)u^{\mathrm{sh}}\|}{\|u^{\mathrm{sh}}\|}
 \le \C_E e^{-\cst_E\Tgap^{\Dgap}}=o(r_{\mathrm{cmp}})
\]
since $-\cst_E\Tgap^{\Dgap}+\cst' S^2\to-\infty$ by \eqref{s9:scales}.
The nearest short root $w'$ is selected since
$|w'-E_k|\le|w'-w|+|w-E_k|=o(r_{\mathrm{cmp}})+O_E(\rwin)<\rwin^{1/2}$. For the comparison levels
$\ell_1,\ell_2$ of $w,w'$ the component diameter bound gives
\begin{align*}
 |\ell_1(h)-\ell_2(h)|
 &\le|\ell_1(h)-w|+|w-w'|+|w'-\ell_2(h)|\\*
 &\le 8K r_{\mathrm{cmp}}+|w-w'|=o(\rwin N^{-o(1)}).
\end{align*}
By \eqref{s9:relative} their labels coincide. Decreasing $\cst_E$ gives
\begin{equation}\label{cross:precision}
 |w_{\mu,l,d}^{\mathrm{lg}}(h)-w_{\mu,l,d}^{\mathrm{sh}}(h)|
       \le e^{-\cst_E\Tgap^{\Dgap}}\qquad(h\in I_-\cup I_+).
\end{equation}

% The hull, the common core and the two cuts.
\begin{localfigure}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
                    every node/.style={font=\footnotesize,inner sep=2pt}]
 \fill[black!10] (-2.3,-.18) rectangle (2.3,.18);
 \draw (-6.2,0)--(6.2,0);
 \draw[line width=1pt] (-5.35,0)--(5.35,0);
 \foreach \side in {-1,1}{
    \draw[line width=.85pt] (\side*5.35,-.19)--(\side*5.35,.19);
    \draw (\side*2.30,-.18)--(\side*2.30,.18);
    \draw[black!60] (\side*5.35,.25)--(\side*5.35,1.25)
                     (\side*.64,.18)--(\side*.64,1.25)
                     (\side*2.30,-.25)--(\side*2.30,-.92);
    \draw[<->] (\side*.64,1.15)--node[above] {$\ge \Tgap^{\Dgap}/5$} (\side*5.35,1.15);
    \draw[<->] (\side*.64,.48)--node[above] {$\Tgap$} (\side*2.30,.48);
    \node[below] at (\side*5.35,-.24) {cut};
 }
 \foreach \x in {-.64,-.19,.15,.64}{\fill (\x,0) circle[radius=2.1pt];}
 \node at (0,.55) {$P_0$};
 \draw[<->] (-2.30,-.83)--node[fill=white] {core} (2.30,-.83);
 \node[right] at (6.22,0) {$J_\mu$};
\end{tikzpicture}
\captionof{figure}{The two lengths in \eqref{cross:spacing} and
\eqref{cross:precision}. The shaded core contains all the incident
positions $P_0$ (dots) of the short interval $J_\mu^{\mathrm{sh}}$. The cuts defining
$J_\mu^{\mathrm{sh}}$ lie much farther out. Distances are schematic.}
\end{localfigure}

\section{Analytic continuation of a spectral cluster outside small disks}\label{sec:continuation}

In this section, we analytically continue the local spectral cluster across
the crossing disk outside a union of small excluded disks
(Lemmas~\ref{lem:puncture}--\ref{lem:central-levels}). Using covering
estimates by interpolation and Rouch\'e's theorem, we propagate single-valued
labels from the real boundary data of Section~\ref{sec:ranks} and obtain
agreement of prescribed ranks on the negative side of the crossing.

\paragraph{Scale hierarchy guide.}
Consider a matrix with at most $1+N^{A_{\mathrm{bl}}}$ blocks of size
at most $K_{\mathrm{bl}}$. Fix $K_{\mathrm{bl}}\in\mathbb{N}$,
$0<\delta_{\mathrm{bl}}\le A_{\mathrm{bl}}$, a decay rate
$\mu_{\mathrm{bl}}>0$, a covering exponent $B_{\mathrm{cov}}>0$
and $P_{\mathrm{in}}>1$. For
$W_{\mathrm{log}}=1+\log N$ define
\begin{align}
 U_{\mathrm{log}}&=W_{\mathrm{log}}^{P_{\mathrm{in}}+3},
 & \rho_{\mathrm{cov}}&=N^{-B_{\mathrm{cov}}}, \notag\\*
 r_{\mathrm{sam}}&=N^{-(B_{\mathrm{cov}}+A_{\mathrm{bl}}+11)},
 &\kappa_{\mathrm{iso}}&=\frac{\mu_{\mathrm{bl}}}{12(K_{\mathrm{bl}}+1)} . \label{s10:parameters}
\end{align}
For a distance $N^{\delta_{\mathrm{bl}}}\le d\le N^{A_{\mathrm{bl}}}$
and a sufficiently large fixed $A_{\mathrm{tube}}$, the working radii satisfy
\begin{equation}\label{s10:radii}
 e^{-\mu_{\mathrm{bl}}d/2}
 \ll e^{-3\kappa_{\mathrm{iso}}d}
 \ll \underbrace{e^{-A_{\mathrm{tube}}U_{\mathrm{log}}}}_{\eta_{\mathrm{tube}}}
 \ll r_{\mathrm{sam}}
 \ll N^{A_{\mathrm{bl}}}W_{\mathrm{log}}^{P_{\mathrm{in}}}r_{\mathrm{sam}}
 \ll \rho_{\mathrm{cov}}\ll1 .
\end{equation}
Here $3\kappa_{\mathrm{iso}}=\mu_{\mathrm{bl}}/[4(K_{\mathrm{bl}}+1)]$
and $U_{\mathrm{log}}^2/d\le W_{\mathrm{log}}^{2P_{\mathrm{in}}+6}N^{-\delta_{\mathrm{bl}}}=o(1)$.
In particular, for fixed $\cst>0$,
\[
 \log\frac{e^{-3\kappa_{\mathrm{iso}}d}}{e^{-\cst d/U_{\mathrm{log}}}}
 =-d(3\kappa_{\mathrm{iso}}-\cst/U_{\mathrm{log}}),\qquad
 \log\frac{e^{-\cst d/U_{\mathrm{log}}}}{\eta_{\mathrm{tube}}}
 =-\frac d{U_{\mathrm{log}}}\left(\cst-\frac{A_{\mathrm{tube}}U_{\mathrm{log}}^2}{d}\right).
\]
Both tend to $-\infty$ uniformly in $d$, so
\begin{equation}\label{s10:exclusion}
 e^{-3\kappa_{\mathrm{iso}}d}
 \ll e^{-\cst d/U_{\mathrm{log}}}\ll \eta_{\mathrm{tube}},
 \qquad U_{\mathrm{log}}^2=o(N^{\delta_{\mathrm{bl}}}).
\end{equation}
The total diameter of $O(N^{A_{\mathrm{bl}}}W_{\mathrm{log}}^{P_{\mathrm{in}}})$
disks of radius $r_{\mathrm{sam}}$ is $o(\rho_{\mathrm{cov}})$, since
\[
 \frac{N^{A_{\mathrm{bl}}}W_{\mathrm{log}}^{P_{\mathrm{in}}}r_{\mathrm{sam}}}
      {\rho_{\mathrm{cov}}}
 =N^{-11} W_{\mathrm{log}}^{P_{\mathrm{in}}}.
\]
All constants and thresholds in the abstract matrix estimates may
depend on the fixed data in the scale guide. The estimates are uniform in
the phase, energy, block count and distances at a given $N$.
For $z_0\in\Cplx$ and $r>0$ denote by $D(z_0,r)$ the open complex disk
of center $z_0$ and radius $r$, with $D_r=D(0,r)$.

\paragraph{A covering estimate by interpolation.}
Suppose $f$ is holomorphic on $D_4$, with $|f|\le1$ there and
$|f(z_0)|\ge e^{-U}$ at some $|z_0|\le1$ for $U\ge1$.
There is an absolute constant $\C_{\mathrm{int}}$ such that for
$0<r<1$, any mutually $r$-separated family of points in
$\overline D_{4/3}$ satisfying
\begin{equation}\label{eq:puncture-product}
             |f(z)|\le\exp[-\C_{\mathrm{int}}U\log(4/r)]
\end{equation}
has cardinality at most $\C_{\mathrm{int}}U$.
Indeed, suppose there are $n=\lceil\C_0U\rceil$ such points
$z_1,\ldots,z_n$, with $\C_0$ an absolute constant to be chosen.
The Lagrange interpolation formula with the Cauchy integral remainder
gives
\begin{equation}\label{s10:interpolation}
 f(z_0)=\sum_{j=1}^n f(z_j)\prod_{i\ne j}
             \frac{z_0-z_i}{z_j-z_i}
   +\frac{1}{2\pi\mathrm{i}}\int_{|\zeta|=23/6}
     \frac{f(\zeta)}{\zeta-z_0}
       \prod_{j=1}^n\frac{z_0-z_j}{\zeta-z_j}\,\dd\zeta .
\end{equation}
On $|\zeta|=23/6$ we have
\[
 \frac{|z_0-z_j|}{|\zeta-z_j|}
 \le\frac{1+4/3}{23/6-4/3}=\frac{14}{15},\qquad
 \frac{23/6}{|\zeta-z_0|}\le\frac{23/6}{23/6-1}<2 .
\]
Using $|z_j-z_i|\ge r$ in the finite sum gives
\[
 e^{-U}\le n(7/(3r))^{n-1}e^{-\C_{\mathrm{int}}U\log(4/r)}
              +2(14/15)^n .
\]
For example, take $\C_0=50$ and then $\C_{\mathrm{int}}=128>\C_0+1$.
Since $n-1<50U\le n\le51U$, multiplication by $e^U$ gives
\begin{align*}
 n(7/(3r))^{n-1}e^{U-128U\log(4/r)}
 &\le51U e^{(1-78\log4)U}\le51e^{(2-78\log4)U}<1/2,\\*
 2e^U(14/15)^n&\le2e^{(1-50\log(15/14))U}<1/2
\end{align*}
for $U\ge1$, a contradiction.
Thus a maximal $r$-separated family in any subset of the small-value
set covers the subset by closed disks of radius $r$ about the selected
points.

\subsection{Selection of the perturbed roots}

We allow holomorphic dependence on energy and distinguish one
block whose zeros are to be continued.

\begin{lemma}\label{lem:puncture}
Let $\mathsf M(z,w)$ be holomorphic on $D_4\times D_4$.
Its blocks have indices $0,\ldots,m_{\mathrm{ext}}$ with
$m_{\mathrm{ext}}\le N^{A_{\mathrm{bl}}}$ and block sizes at most
$K_{\mathrm{bl}}$. Write $\mathsf M_j=\mathsf M_{jj}$ for the diagonal
blocks. Assume uniformly on the bidisk that
\begin{align}
 \|\mathsf M_j\|&\le N^{A_{\mathrm{bl}}}, \notag\\*
 \|\mathsf M_{ij}\|&\le e^{-\mu_{\mathrm{bl}}d_{ij}},
 & N^{\delta_{\mathrm{bl}}}&\le d_{ij}=d_{ji}\le N^{A_{\mathrm{bl}}}
             \quad (i\ne j). \label{s10:blocks}
\end{align}
For each $j\ge1$ assume that every path from block $0$ to $j$ has
total edge length at least $d_j$ with
$N^{\delta_{\mathrm{bl}}}\le d_j\le N^{A_{\mathrm{bl}}}$.
Suppose the distinguished block satisfies
\begin{equation}\label{s10:target}
 \det\mathsf M_0(z,w)=a_{\mathrm{tar}}(z,w)P_0(z,w),\qquad
 N^{-A_{\mathrm{bl}}}\le |a_{\mathrm{tar}}(z,w)|\le N^{A_{\mathrm{bl}}},
\end{equation}
where $a_{\mathrm{tar}}$ is holomorphic and $P_0$ is monic in $w$ of degree
$1\le k\le K_{\mathrm{bl}}$, with holomorphic coefficients in $z$
and all roots in $\overline D_1$.
For $1\le j\le m_{\mathrm{ext}}$ define
\begin{equation}\label{s10:products}
 F_j(z)=\prod_{P_0(z,\lambda)=0}\det\mathsf M_j(z,\lambda),
 \qquad
 Z_j^*=\{z\in\overline D_{4/3}:|F_j(z)|\le e^{-U_{\mathrm{log}}}\},
\end{equation}
counting roots with multiplicity. Assume
\begin{enumerate}
\item $\sup_{|z|\le1}|F_j(z)|\ge \exp(-W_{\mathrm{log}}^{P_{\mathrm{in}}})$
for each $j\ge1$.
\item Every disk of radius $100\rho_{\mathrm{cov}}$ centered in
$D_{3/2}$ meets $Z_j^*$ for at most $K_{\mathrm{bl}}$ indices $j$.
\end{enumerate}
For all sufficiently large $N$ there are closed disks
$\overline D(b_l,r_l)$ centered in $D_{3/2}$, each assigned to
an exterior index $j$. For every $j$ the number and radii of its
disks satisfy
\begin{equation}\label{s10:disks}
 \#\{l\text{ assigned to }j\}
       \le \C W_{\mathrm{log}}^{2P_{\mathrm{in}}} U_{\mathrm{log}},
 \qquad
 r_l\le \exp(-\cst d_j/U_{\mathrm{log}}).
\end{equation}
On $\Omega=D_1\setminus\bigcup_l\overline D(b_l,r_l)$ there is
a monic degree-$k$ polynomial $P(z,w)$ in $w$ with holomorphic
coefficients in $z$. Its roots form an isolated cluster of zeros of
$\det\mathsf M(z,\cdot)$ with their full multiplicities.
The coefficients of $P-P_0$ are bounded by
$\exp(-\cst N^{\delta_{\mathrm{bl}}})$. In particular, whenever
the full zeros are real at a real phase, so are the selected roots.
\end{lemma}

\begin{proof}
If $m_{\mathrm{ext}}=0$, the choice $P=P_0$ requires no disks.
For $m_{\mathrm{ext}}\ge1$ we use the argument principle throughout
to avoid choosing individual roots at a collision. For a function
$g$ holomorphic on the bidisk the power sums are
\begin{equation}\label{s10:moments}
 \sum_{P_0(z,\lambda)=0}g(z,\lambda)^h
 =\frac{1}{2\pi\mathrm{i}}\int_{|w|=2}g(z,w)^h
        \frac{\partial_wP_0(z,w)}{P_0(z,w)}\,\dd w
       \qquad(1\le h\le k).
\end{equation}
Indeed a root of multiplicity $a$ contributes the residue
$a g(z,\lambda)^h$. Taking $g=\det\mathsf M_j$, Newton's identities
give $F_j$ as the $k$th elementary symmetric function of these
values, hence holomorphic. For a determinant $D$ with an isolated
group of zeros, use the oriented boundary $\Gamma$ of a neighborhood
of those zeros. At any fixed phase $z_*$ with no boundary zeros,
\[
 \sup_{w\in\Gamma}|D(z,w)-D(z_*,w)|
 <\tfrac12\min_{w\in\Gamma}|D(z_*,w)|
\]
for nearby $z$ by compactness. Thus the contour can be held fixed.
With $g(z,w)=w$ the integrals recover the monic factor of the enclosed zeros.

\paragraph{First covering and inversion away from collisions.}
If $\mathsf M_j$ has size $k_j$, Hadamard's inequality and \eqref{s10:blocks} give
\[
 |\det\mathsf M_j|\le\|\mathsf M_j\|^{k_j}\le N^{A_{\mathrm{bl}}K_{\mathrm{bl}}},
 \qquad |F_j|\le N^{A_{\mathrm{bl}}K_{\mathrm{bl}}k}
 \le N^{A_{\mathrm{bl}}K_{\mathrm{bl}}^2}\quad\text{on }D_4 .
\]
Hypothesis 1 and $P_{\mathrm{in}}>1$ give
\[
 \max_{|z|\le1}\frac{|F_j(z)|}{N^{A_{\mathrm{bl}}K_{\mathrm{bl}}^2}}
 \ge e^{-W_{\mathrm{log}}^{P_{\mathrm{in}}}-A_{\mathrm{bl}}K_{\mathrm{bl}}^2\log N}
 \ge e^{-2W_{\mathrm{log}}^{P_{\mathrm{in}}}}.
\]
The covering estimate \eqref{eq:puncture-product} applies with
$U=2W_{\mathrm{log}}^{P_{\mathrm{in}}}$ and $r=r_{\mathrm{sam}}$ from \eqref{s10:parameters} because
\[
 \frac{\C_{\mathrm{int}}U\log(4/r_{\mathrm{sam}})}{U_{\mathrm{log}}}
 =\frac{2\C_{\mathrm{int}}(\log4+(B_{\mathrm{cov}}+A_{\mathrm{bl}}+11)\log N)}
 {W_{\mathrm{log}}^3}=O(W_{\mathrm{log}}^{-2})<1 .
\]
For each $j$ take a maximal $r_{\mathrm{sam}}$-separated subset
$Z_j$ of $Z_j^*$ and denote their union, with the indices recorded,
by $Z$. Maximality gives
\[
 \# Z_j\le\C W_{\mathrm{log}}^{P_{\mathrm{in}}},\qquad
 Z_j^*\subset\bigcup_{\zeta\in Z_j}\overline D(\zeta,r_{\mathrm{sam}}).
\]
At every point of
\begin{equation}\label{s10:regular}
   O_{\mathrm{reg}}=\{z\in D_{5/4}:
                \operatorname{dist}(z,Z)>r_{\mathrm{sam}}\}
\end{equation}
we have $|F_j(z)|>e^{-U_{\mathrm{log}}}$ for each exterior index.
We take distance to the empty set to be infinite.

More generally, fix a phase at which $|F_j|>e^{-U_{\mathrm{log}}}$
for $j$ in a set $J$ of exterior indices. At each root $\lambda$ of
$P_0(z,\cdot)$, bounding the other $k-1$ factors in \eqref{s10:products} gives
\begin{equation}\label{s10:exterior}
 |\det\mathsf M_j(z,\lambda)|
 \ge\frac{|F_j(z)|}{N^{A_{\mathrm{bl}}K_{\mathrm{bl}}(k-1)}}
 \ge N^{-A_{\mathrm{bl}}K_{\mathrm{bl}}^2}e^{-U_{\mathrm{log}}}
 \qquad(j\in J).
\end{equation}
The adjugate formula and Cauchy's estimate on unit circles give
\begin{align*}
 \|\mathsf M_j(z,\lambda)^{-1}\|
 &\le\frac{k_j!N^{A_{\mathrm{bl}}(k_j-1)}}{|\det\mathsf M_j(z,\lambda)|}
 \le N^\C e^{U_{\mathrm{log}}}\le e^{2U_{\mathrm{log}}},\\*
 \|\partial_w\mathsf M_j(z,w)\|
 &\le\sup_{|\zeta-w|=1}\|\mathsf M_j(z,\zeta)\|\le N^{A_{\mathrm{bl}}}
 \qquad (|w|\le2).
\end{align*}
For $A_{\mathrm{tube}}\ge5$ and $|w-\lambda|\le4\eta_{\mathrm{tube}}$ as in \eqref{s10:radii},
\begin{align}
 &\|\mathsf M_j(z,\lambda)^{-1}
         (\mathsf M_j(z,w)-\mathsf M_j(z,\lambda))\| \notag\\*
 &\qquad\le e^{2U_{\mathrm{log}}} N^{A_{\mathrm{bl}}}|w-\lambda|
 \le4N^{A_{\mathrm{bl}}}e^{-(A_{\mathrm{tube}}-2)U_{\mathrm{log}}}=o(1). \label{s10:tube}
\end{align}
Thus $\|\mathsf M_j(z,w)^{-1}\|\le2e^{2U_{\mathrm{log}}}$ throughout
the tube. Let $\mathsf D_J=\bigoplus_{j\in J}\mathsf M_j$
and let $b_{ij}$ be the norm of block $(i,j)$ of
$\mathsf M_{JJ}-\mathsf D_J$. In Schur's test, weighted Cauchy--Schwarz gives
\[
 \sum_i\left(\sum_j b_{ij}\|u_j\|\right)^2
 \le\sum_i\left(\sum_j b_{ij}\right)\left(\sum_j b_{ij}\|u_j\|^2\right)
 \le\left(\max_i\sum_j b_{ij}\right)\left(\max_j\sum_i b_{ij}\right)\|u\|^2 .
\]
Thus by \eqref{s10:blocks},
\begin{equation}\label{s10:rows}
 \|\mathsf M_{JJ}-\mathsf D_J\|
 \le\left(\max_i\sum_j b_{ij}\,\max_j\sum_i b_{ij}\right)^{1/2}
 \le N^{A_{\mathrm{bl}}}e^{-\mu_{\mathrm{bl}} N^{\delta_{\mathrm{bl}}}},
\end{equation}
since each sum has at most $N^{A_{\mathrm{bl}}}$ terms. Hence
\begin{align*}
 \|\mathsf D_J^{-1}(\mathsf M_{JJ}-\mathsf D_J)\|
 &\le 2\exp(2U_{\mathrm{log}}+A_{\mathrm{bl}}\log N-\mu_{\mathrm{bl}} N^{\delta_{\mathrm{bl}}})<\tfrac12,\\
 \|\mathsf M_{JJ}^{-1}\|&\le (1-\tfrac12)^{-1}\|\mathsf D_J^{-1}\|
                 \le4e^{2U_{\mathrm{log}}}
\end{align*}
by the Neumann series. Elimination is vacuous for $J=\varnothing$.

\paragraph{Identifying the cluster on the regular region.}
For $z\in O_{\mathrm{reg}}$ as in \eqref{s10:regular}, let $J$ consist of all
exterior indices. By the row and column bounds in \eqref{s10:rows}
the Schur correction satisfies
\begin{equation}\label{s10:schur}
 \|\mathsf M_{0J}\mathsf M_{JJ}^{-1}\mathsf M_{J0}\|
 \le 4N^{2A_{\mathrm{bl}}}
       \exp(2U_{\mathrm{log}}-2\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}).
\end{equation}
Denote this correction by $\mathsf L$ and the size of $\mathsf M_0$ by $k_0$.
Telescoping the columns and using Hadamard's inequality gives
\begin{align*}
 |\det(\mathsf M_0-\mathsf L)-\det\mathsf M_0|
 &\le k_0\|\mathsf L\|(\|\mathsf M_0\|+\|\mathsf L\|)^{k_0-1}\\*
 &\le N^\C e^{2U_{\mathrm{log}}-2\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}}
 \le e^{-\cst_1 N^{\delta_{\mathrm{bl}}}}
\end{align*}
for some $\cst_1>0$. Since
$\det\mathsf M=\det\mathsf M_{JJ}\det(\mathsf M_0-\mathsf L)$ with
$\det\mathsf M_{JJ}\ne0$, zero multiplicities are preserved in the tube.

For any radius $r$ between $\eta_{\mathrm{tube}}/2$ and
$2\eta_{\mathrm{tube}}$ form the union of $r$-disks about the
roots of $P_0$. On the boundary of the union each distance to a
root is at least $r$, hence by \eqref{s10:target}
$|\det\mathsf M_0|\ge N^{-A_{\mathrm{bl}}}r^k$.
Throughout the band of nearest-root distances
$[\eta_{\mathrm{tube}}/2,2\eta_{\mathrm{tube}}]$ the relative error is at most
\[
 N^{A_{\mathrm{bl}}}(2/\eta_{\mathrm{tube}})^k e^{-\cst_1N^{\delta_{\mathrm{bl}}}}
 =\exp\big(-\cst_1N^{\delta_{\mathrm{bl}}}+O(U_{\mathrm{log}}+\log N)\big)=o(1).
\]
Vary $r$ slightly to avoid tangencies and triple intersections of
distinct circles. Rouch\'e's theorem on each connected component,
with all boundary curves oriented relative to the component, gives
as many full zeros as target roots. Repeat the comparison with
$r$ between $e^{-\cst_2N^{\delta_{\mathrm{bl}}}}$ and twice this
quantity, where $0<\cst_2<\cst_1/(2K_{\mathrm{bl}})$. Indeed,
\begin{equation}\label{s10:matching}
 \frac{e^{-\cst_1N^{\delta_{\mathrm{bl}}}}}
      {N^{-A_{\mathrm{bl}}}r^k}
 \le N^{A_{\mathrm{bl}}}
     e^{-(\cst_1-k\cst_2)N^{\delta_{\mathrm{bl}}}}=o(1).
\end{equation}
Since $2e^{-\cst_2N^{\delta_{\mathrm{bl}}}}/\eta_{\mathrm{tube}}
=2e^{-\cst_2N^{\delta_{\mathrm{bl}}}+A_{\mathrm{tube}}U_{\mathrm{log}}}=o(1)$,
all smaller components lie in the first union. Their counts sum to $k$,
exhausting its zeros. Within a component of at most $k$ disks the
matching error is at most $r+(k-1)2r+r=2kr\le4k e^{-\cst_2N^{\delta_{\mathrm{bl}}}}$.

Write $V_r(z)$ for the union of the $r$-disks about the roots of
$P_0(z,\cdot)$. At $z_*\in O_{\mathrm{reg}}$ choose a radius
$r$ between $3\eta_{\mathrm{tube}}/4$ and $5\eta_{\mathrm{tube}}/4$
avoiding tangencies and triple intersections of distinct circles.
Continuity of the unordered roots makes the Hausdorff distance of
the two root sets at $z$ and $z_*$ less than $\eta_{\mathrm{tube}}/4$
for nearby $z$. Since $\eta_{\mathrm{tube}}/2+\eta_{\mathrm{tube}}/4\le r$
and $r+\eta_{\mathrm{tube}}/4<2\eta_{\mathrm{tube}}$,
\begin{equation}\label{s10:contours}
 V_{\eta_{\mathrm{tube}}/2}(z)\subset V_r(z_*)\subset
 \overline{V_r(z_*)}\subset V_{2\eta_{\mathrm{tube}}}(z).
\end{equation}
The fixed boundary of $V_r(z_*)$ therefore selects precisely the full
zeros in $V_{\eta_{\mathrm{tube}}/2}(z)$, by the zero-free band.
The full zeros are counted with their multiplicities. Hence the
power sums computed as in \eqref{s10:moments} on these fixed contours give holomorphic monic factors
which agree on overlaps. For matched roots $\lambda_i,\widetilde\lambda_i$,
telescoping the products on $|w|=2$ gives
\[
 \max_{|w|=2}\left|\prod_{i=1}^k(w-\widetilde\lambda_i)-\prod_{i=1}^k(w-\lambda_i)\right|
 \le k4^{k-1}\max_i|\widetilde\lambda_i-\lambda_i|\le \C e^{-\cst_2N^{\delta_{\mathrm{bl}}}}.
\]
For their difference $D_P$, Cauchy's formula gives
$|[w^j]D_P|\le2^{-j}\max_{|w|=2}|D_P(w)|$.

\paragraph{Grouping the exceptional samples.}
A chain of $m$ overlapping disks of radius $2r_{\mathrm{sam}}$ about
points of $Z$ joins points at distance at most
$2(2r_{\mathrm{sam}})+(m-1)4r_{\mathrm{sam}}=4m r_{\mathrm{sam}}$.
Taking a chain without repetitions, each component of the union has
diameter at most $4r_{\mathrm{sam}}\#Z=o(\rho_{\mathrm{cov}})$ by \eqref{s10:radii}.
For a component meeting $D_1$ choose a sampled center $z_{\mathrm{loc}}$
of modulus at most $1+2r_{\mathrm{sam}}$. The component lies in
$D(z_{\mathrm{loc}},\rho_{\mathrm{cov}})$. Denote by $J_*$ the
indices $j$ for which some point of $Z_j$ lies within
$20\rho_{\mathrm{cov}}$ of $z_{\mathrm{loc}}$.
Hypothesis 2 implies $1\le\#J_*\le K_{\mathrm{bl}}$.
Choose $j_*$ in $J_*$ minimizing $d_j$ and denote its distance by
$d_*$. For fixed $j_*$ each possible $z_{\mathrm{loc}}$ lies within
$20\rho_{\mathrm{cov}}$ of some sample in $Z_{j_*}$. By hypothesis 2
each such neighborhood meets at most $K_{\mathrm{bl}}$ sets $Z_j$.
As distinct components use distinct centers,
\[
 \#\{\text{components assigned to }j_*\}
 \le \# Z_{j_*}\, K_{\mathrm{bl}}\max_j\# Z_j
 \le\C W_{\mathrm{log}}^{2P_{\mathrm{in}}}.
\]

\paragraph{Elimination in the larger phase disk.}
For $z\in D(z_{\mathrm{loc}},10\rho_{\mathrm{cov}})\subset D_{5/4}$
and $j\notin J_*$ with $j\ne0$,
\[
 \operatorname{dist}(z,Z_j)
 \ge\operatorname{dist}(z_{\mathrm{loc}},Z_j)-|z-z_{\mathrm{loc}}|
 \ge10\rho_{\mathrm{cov}}>r_{\mathrm{sam}}.
\]
Hence $|F_j(z)|>e^{-U_{\mathrm{log}}}$ by maximality.
In the original energy tube use \eqref{s10:exterior} and \eqref{s10:tube} to eliminate precisely those indices,
leaving the block matrix
\begin{equation}\label{s10:retained}
              \begin{pmatrix}\mathsf U & \mathsf X\\
                    \mathsf Y & \mathsf V\end{pmatrix}
\end{equation}
on the target and $J_*$, respectively. With $J$ the eliminated indices,
the two diagonal blocks are
\[
 \mathsf U=\mathsf M_0-\mathsf M_{0J}\mathsf M_{JJ}^{-1}\mathsf M_{J0},
 \qquad
 \mathsf V=\mathsf M_{J_*J_*}-\mathsf M_{J_*J}\mathsf M_{JJ}^{-1}
                                  \mathsf M_{JJ_*}.
\]
The two off-diagonal blocks are
\[
 \mathsf X=\mathsf M_{0J_*}-\mathsf M_{0J}\mathsf M_{JJ}^{-1}\mathsf M_{JJ_*},\qquad
 \mathsf Y=\mathsf M_{J_*0}-\mathsf M_{J_*J}\mathsf M_{JJ}^{-1}\mathsf M_{J0}.
\]
Both diagonal corrections obey \eqref{s10:schur} up to a bounded factor since
$\#J_*\le K_{\mathrm{bl}}$. Including the original off-diagonal blocks on $J_*$ gives
\[
 \|\mathsf U-\mathsf M_0\|+\|\mathsf V-\mathsf D_{J_*}\|
 \le N^\C\big(e^{2U_{\mathrm{log}}-2\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}}
                    +e^{-\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}}\big)
 \le e^{-\cst N^{\delta_{\mathrm{bl}}}}.
\]

For the coupling to $J_*$ we use the full path distance. The
Neumann series gives, for each path with $h\ge1$ edges from $0$
to a candidate $j\in J_*$ through eliminated indices, a product of
$h$ off-diagonal factors and $h-1$ diagonal inverses each of norm
at most $2e^{2U_{\mathrm{log}}}$. The case $h=1$ is the original
off-diagonal block. The path length is at least both $d_*$
and $hN^{\delta_{\mathrm{bl}}}$. Reversal preserves length.
There are at most $(1+N^{A_{\mathrm{bl}}})^{h-1}$ paths per pair
of endpoints, so by \eqref{s10:blocks}
\begin{align}
 \|\mathsf X\|+\|\mathsf Y\|
 &\le \C e^{-\mu_{\mathrm{bl}}d_*/2}
 \sum_{h\ge1}\left[2(1+N^{A_{\mathrm{bl}}})e^{2U_{\mathrm{log}}}
       \right]^{h-1}e^{-h\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}/2} \notag\\*
 &\le \C e^{-\mu_{\mathrm{bl}}d_*/2}. \label{s10:coupling}
\end{align}
Indeed, with $x=e^{-\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}/2}$,
the sum equals $x/(1-2(1+N^{A_{\mathrm{bl}}})e^{2U_{\mathrm{log}}}x)\le2x$,
since the logarithm of the ratio is
$-\mu_{\mathrm{bl}}N^{\delta_{\mathrm{bl}}}/2+2U_{\mathrm{log}}+O(\log N)\to-\infty$.

\paragraph{Second covering at the distance of the nearest candidate.}
The determinant error $|\det\mathsf U-\det\mathsf M_0|$ is at most
$e^{-\cst_1 N^{\delta_{\mathrm{bl}}}}$ after decreasing $\cst_1$
and $\cst_2$ if necessary. Rouch\'e's theorem on the contours
at radii comparable to $\eta_{\mathrm{tube}}$ and
$e^{-\cst_2 N^{\delta_{\mathrm{bl}}}}$ as in \eqref{s10:matching}, followed by the fixed-contour
construction based on \eqref{s10:contours}, gives a monic factor $P_{\mathsf U}$ of degree $k$
holomorphic in $D(z_{\mathrm{loc}},10\rho_{\mathrm{cov}})$.
Its roots match the roots of $P_0$ to within
$O(e^{-\cst N^{\delta_{\mathrm{bl}}}})$.
Since $\mathsf V$ is holomorphic in the energy tube, the local
power-sum formulas at these roots, as in \eqref{s10:moments}, give a holomorphic function
\begin{equation}\label{s10:product}
       G(z)=\prod_{P_{\mathsf U}(z,\lambda)=0}\det\mathsf V(z,\lambda).
\end{equation}
Since $\mathsf V$ has at most $K_{\mathrm{bl}}^2$ rows,
$|G|\le\max(1,\sup\|\mathsf V\|)^{kK_{\mathrm{bl}}^2}\le N^{\C}$.
The disk $D(z_{\mathrm{loc}},\rho_{\mathrm{cov}})$ lies in $D_{5/4}$
and the fraction of its area outside $O_{\mathrm{reg}}$ is at most
\[
 \frac{\#Z\cdot\pi r_{\mathrm{sam}}^2}{\pi\rho_{\mathrm{cov}}^2}
 \le\C N^{A_{\mathrm{bl}}}W_{\mathrm{log}}^{P_{\mathrm{in}}}
             N^{-2(A_{\mathrm{bl}}+11)}=o(1).
\]
Thus some $z_0\in D(z_{\mathrm{loc}},\rho_{\mathrm{cov}})\cap O_{\mathrm{reg}}$ exists.
At $z_0$ match the roots $\widetilde\lambda_i$ of $P_{\mathsf U}$
to the roots $\lambda_i$ of $P_0$. By the energy derivative bound,
\begin{align*}
 \|\mathsf V(z_0,\widetilde\lambda_i)-\mathsf D_{J_*}(z_0,\lambda_i)\|
 &\le\|(\mathsf V-\mathsf D_{J_*})(z_0,\widetilde\lambda_i)\|
      +N^{A_{\mathrm{bl}}}|\widetilde\lambda_i-\lambda_i|\\*
 &\le e^{-\cst N^{\delta_{\mathrm{bl}}}} .
\end{align*}
Telescoping first over the $k$ factors and then over their columns gives
\begin{align*}
 \left|G(z_0)-\prod_i\det\mathsf D_{J_*}(z_0,\lambda_i)\right|
 &\le N^\C\max_i|\det\mathsf V(z_0,\widetilde\lambda_i)
                -\det\mathsf D_{J_*}(z_0,\lambda_i)|\\*
 &\le e^{-\cst' N^{\delta_{\mathrm{bl}}}} .
\end{align*}
Consequently, by \eqref{s10:products} and \eqref{s10:regular},
\begin{align}
 |G(z_0)|&\ge \prod_{j\in J_*}|F_j(z_0)|-\C e^{-\cst N^{\delta_{\mathrm{bl}}}} \notag\\*
 &\ge e^{-K_{\mathrm{bl}}U_{\mathrm{log}}}
   (1-\C e^{K_{\mathrm{bl}}U_{\mathrm{log}}-\cst N^{\delta_{\mathrm{bl}}}})
 \ge \tfrac12 e^{-K_{\mathrm{bl}}U_{\mathrm{log}}}. \label{s10:sample}
\end{align}

Rescale $z=z_{\mathrm{loc}}+\rho_{\mathrm{cov}}\zeta$ and divide $G$
by its polynomial bound $N^\C\ge1$. The quotient is bounded by one
on $D_4$ and by \eqref{s10:sample} satisfies at $\zeta_0=(z_0-z_{\mathrm{loc}})/\rho_{\mathrm{cov}}\in D_1$
\[
 N^{-\C}|G(z_0)|\ge e^{-K_{\mathrm{bl}}U_{\mathrm{log}}-\log2-\C\log N}
 \ge e^{-U},\qquad U=(K_{\mathrm{bl}}+2)U_{\mathrm{log}}.
\]
Take $r=\exp[-\kappa_{\mathrm{iso}}d_* /(2\C_{\mathrm{int}} U)]$.
Since $U=o(d_*)$ by \eqref{s10:exclusion}, the exponent in \eqref{eq:puncture-product} satisfies
\[
 \C_{\mathrm{int}}U\log(4/r)
 =\C_{\mathrm{int}}U\log4+\tfrac12\kappa_{\mathrm{iso}}d_*<\kappa_{\mathrm{iso}}d_*.
\]
By the interpolation estimate, a maximal $r$-separated sample
of the points in $D_1$ where
$|G(z_{\mathrm{loc}}+\rho_{\mathrm{cov}}\zeta)|
 \le e^{-\kappa_{\mathrm{iso}}d_*}$ therefore suffices.
In the original coordinate there are at most $\C U_{\mathrm{log}}$ closed
disks centered within $\rho_{\mathrm{cov}}$ of $z_{\mathrm{loc}}$, of radii
\[
 \rho_{\mathrm{cov}} r
 \le\exp\left(-\frac{\kappa_{\mathrm{iso}}}{2\C_{\mathrm{int}}(K_{\mathrm{bl}}+2)}
                     \frac{d_*}{U_{\mathrm{log}}}\right).
\]
Off these disks in $D(z_{\mathrm{loc}},\rho_{\mathrm{cov}})$,
$|G|>e^{-\kappa_{\mathrm{iso}}d_*}$. Assigning the disks to $j_*$
costs at most $\C W_{\mathrm{log}}^{2P_{\mathrm{in}}}\cdot\C U_{\mathrm{log}}$
disks per index by the component count, proving \eqref{s10:disks}.

\paragraph{Isolation of the full zeros and consistency on overlaps.}
Fix $z\in D(z_{\mathrm{loc}},\rho_{\mathrm{cov}})$ outside the disks
of the second covering. At a root $\lambda$ of $P_{\mathsf U}$, bounding
the other factors in \eqref{s10:product} and using the adjugate formula gives
\[
 |\det\mathsf V(z,\lambda)|\ge N^{-\C}e^{-\kappa_{\mathrm{iso}}d_*},\qquad
 \|\mathsf V(z,\lambda)^{-1}\|\le N^\C e^{\kappa_{\mathrm{iso}}d_*}
                          \le e^{2\kappa_{\mathrm{iso}}d_*}.
\]
For a matched root $\lambda_0$ of $P_0$ we have
$|\lambda-\lambda_0|=o(\eta_{\mathrm{tube}})$. If
$|w-\lambda|\le\eta_{\mathrm{tube}}$ and $|\zeta-w|=\eta_{\mathrm{tube}}$, then
\[
 |\zeta-\lambda_0|\le(2+o(1))\eta_{\mathrm{tube}}<4\eta_{\mathrm{tube}},
 \qquad
 \|\partial_w\mathsf V(z,w)\|\le
 \frac{\sup_{|\zeta-w|=\eta_{\mathrm{tube}}}\|\mathsf V(z,\zeta)\|}
 {\eta_{\mathrm{tube}}}\le\frac{N^\C}{\eta_{\mathrm{tube}}}
\]
by Cauchy's estimate inside the tube. Put
$\eta_{\mathrm{iso}}=e^{-3\kappa_{\mathrm{iso}}d_*}$. For
$|w-\lambda|\le2\eta_{\mathrm{iso}}$ we obtain
\begin{align}
 &\|\mathsf V(z,\lambda)^{-1}
       (\mathsf V(z,w)-\mathsf V(z,\lambda))\| \notag\\*
 &\qquad\le e^{2\kappa_{\mathrm{iso}}d_*}
 \frac{N^\C}{\eta_{\mathrm{tube}}}\,2\eta_{\mathrm{iso}}
 \le 2 N^\C e^{-\kappa_{\mathrm{iso}}d_*+A_{\mathrm{tube}} U_{\mathrm{log}}}=o(1), \label{s10:inverse}
\end{align}
since $d_*\ge N^{\delta_{\mathrm{bl}}}$. Hence by the Neumann series applied to \eqref{s10:inverse}
\begin{equation}\label{s10:inverse-bound}
 \|\mathsf V(z,w)^{-1}\|\le2e^{2\kappa_{\mathrm{iso}}d_*}
\end{equation}
throughout $|w-\lambda|\le2\eta_{\mathrm{iso}}$.
On the outer contours with radii between $\eta_{\mathrm{tube}}/2$
and $2\eta_{\mathrm{tube}}$, the determinant and coefficient bounds give
\[
 \left|\frac{\det\mathsf U}{\det\mathsf M_0}-1\right|
 +\left|\frac{P_{\mathsf U}}{P_0}-1\right|
 \le N^{A_{\mathrm{bl}}}(2/\eta_{\mathrm{tube}})^k
       e^{-\cst N^{\delta_{\mathrm{bl}}}}\le e^{-\cst' N^{\delta_{\mathrm{bl}}}}.
\]
Equality of zero multiplicities makes $\det\mathsf U/P_{\mathsf U}$
holomorphic and nonvanishing inside. By the maximum modulus principle
for its reciprocal and \eqref{s10:target}, writing
$\varepsilon=e^{-\cst' N^{\delta_{\mathrm{bl}}}}<1/3$,
\[
 \left|\frac{P_{\mathsf U}}{\det\mathsf U}\right|
 \le\max_{\text{outer contours}}
 \left|\frac{P_{\mathsf U}}{P_0}\frac{P_0}{\det\mathsf M_0}
                    \frac{\det\mathsf M_0}{\det\mathsf U}\right|
 \le \frac{1+\varepsilon}{1-\varepsilon}N^{A_{\mathrm{bl}}}
 \le2N^{A_{\mathrm{bl}}}.
\]

On the boundary of the union of $r$-disks about roots of
$P_{\mathsf U}$ with $\eta_{\mathrm{iso}}/2\le r\le2\eta_{\mathrm{iso}}$,
$|P_{\mathsf U}|\ge r^k$. Hence
\[
 |\det\mathsf U|\ge r^k/(2N^{A_{\mathrm{bl}}}),\qquad
 \|\mathsf U^{-1}\|\le N^\C r^{-k},\qquad
 r^{-k}\le 2^k e^{3k\kappa_{\mathrm{iso}}d_*}.
\]
Thus by \eqref{s10:coupling} and the inverse bound \eqref{s10:inverse-bound}
\begin{align}
 \|\mathsf U^{-1}\mathsf X\mathsf V^{-1}\mathsf Y\|
 &\le N^\C r^{-k}\exp\big((2\kappa_{\mathrm{iso}}-\mu_{\mathrm{bl}})d_*\big) \notag\\*
 &\le N^{\C}\exp\!\big(\big[(3K_{\mathrm{bl}}+2)\kappa_{\mathrm{iso}}
                          -\mu_{\mathrm{bl}}\big]d_*\big)<\tfrac12 . \label{s10:contraction}
\end{align}
Indeed by \eqref{s10:parameters},
$(3K_{\mathrm{bl}}+2)\kappa_{\mathrm{iso}}/\mu_{\mathrm{bl}}
=(3K_{\mathrm{bl}}+2)/(12K_{\mathrm{bl}}+12)<1/4$.
By \eqref{s10:contraction}, on the entire band the determinant of the matrix in \eqref{s10:retained} at coupling $0\le t_{\mathrm{cpl}}\le1$ is
\begin{equation}\label{s10:homotopy}
 \det\begin{pmatrix}
 \mathsf U&t_{\mathrm{cpl}}\mathsf X\\
 t_{\mathrm{cpl}}\mathsf Y&\mathsf V
 \end{pmatrix}
 =\det\mathsf U\,\det\mathsf V\,
 \det(\mathrm{Id}-t_{\mathrm{cpl}}^2\mathsf U^{-1}\mathsf X\mathsf V^{-1}\mathsf Y)
 \ne0 .
\end{equation}
The argument principle preserves the zero count in each component.
At $t_{\mathrm{cpl}}=0$ the block $\mathsf V$ is invertible in the union and the
enclosed zeros coincide with the roots of $P_{\mathsf U}$.
At $t_{\mathrm{cpl}}=1$ the counts from the homotopy \eqref{s10:homotopy} hold for the full matrix since the
eliminated determinant is nonzero. Matching first to $P_{\mathsf U}$
within components and then to $P_0$ costs at most
\[
 4k\eta_{\mathrm{iso}}+\C e^{-\cst N^{\delta_{\mathrm{bl}}}}
 \le4k e^{-3\kappa_{\mathrm{iso}}N^{\delta_{\mathrm{bl}}}}
   +\C e^{-\cst N^{\delta_{\mathrm{bl}}}}
 =o(\eta_{\mathrm{tube}}).
\]
The fixed-contour argument of \eqref{s10:contours}, now with $P_{\mathsf U}$ and
$\eta_{\mathrm{iso}}$, gives a holomorphic monic factor for the
full zeros within distance $\eta_{\mathrm{iso}}/2$ of the roots of
$P_{\mathsf U}$.

Use the local selection only inside the component of the
$2r_{\mathrm{sam}}$-disks for which it was constructed, with all
closed holes deleted. On its overlap with $O_{\mathrm{reg}}$, all
$k$ selected roots are within $\eta_{\mathrm{tube}}/2$ of the
target roots. The regular selection counts exactly $k$ full zeros
there, with multiplicities, so the two monic factors coincide
pointwise. The same product estimate on $|w|=2$ gives coefficient
errors at most $\C e^{-\cst N^{\delta_{\mathrm{bl}}}}$ for the local choice.
The components are disjoint. Every point of $D_1$
outside their union is at distance at least $2r_{\mathrm{sam}}$
from $Z$. Thus by \eqref{s10:regular} the components together with $O_{\mathrm{reg}}$,
after removal of the closed holes, give a single holomorphic
monic factor on $\Omega$.
\end{proof}

\subsection{Propagation across the remaining domain}

\begin{lemma}\label{lem:puncture-transfer}
Let $\Omega$ and $\overline D(b_l,r_l)$ be as in
Lemma~\ref{lem:puncture}. Suppose $f$ is holomorphic on $\Omega$
with $|f|\le1$ and $|f|\le e^{-H_{\mathrm{tr}}}$ on a compact set
$T_{\mathrm{sam}}\subset[-1/2,1/2]\cap\Omega$ of length
$s_{\mathrm{sam}}>0$, where $H_{\mathrm{tr}}\ge0$.
For $0<\eta_{\mathrm{sep}}\le1$ and
$z\in\overline D_{1/2}\cap\Omega$ with $|z-b_l|\ge\eta_{\mathrm{sep}}$
for all $l$, one has
\begin{align}
 |f(z)|&\le
 \exp\left[-H_{\mathrm{tr}}\left(
    \frac{\cst}{\log(4/s_{\mathrm{sam}})}
   -\log(3/\eta_{\mathrm{sep}})\sum_l\frac1{\log(3/r_l)}
                           \right)\right], \notag\\*
 \sum_l\frac1{\log(3/r_l)}
 &\le\C W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}^2
             \sum_{j=1}^{m_{\mathrm{ext}}}\frac1{d_j}. \label{s10:transfer}
\end{align}
The first inequality applies on the complement of the union of
several families of holes by summing over all disks, including
overlapping disks.
\end{lemma}

\begin{proof}
The average of the Green function of the disk against normalized
length on $T_{\mathrm{sam}}$ is
\begin{equation}\label{s10:potential}
  U_{\mathrm{sam}}(z)=\frac1{s_{\mathrm{sam}}}
     \int_{T_{\mathrm{sam}}}\log\left|\frac{1-tz}{z-t}\right|\,\dd t .
\end{equation}
For $0<\epsilon<1/2$, $|z-t|\ge|\Re z-t|$ gives
\begin{align*}
 \int_{T_{\mathrm{sam}}\cap\{|t-z|<\epsilon\}}\log\frac1{|t-z|}\,\dd t
 &\le 2\int_0^\epsilon\log\frac1u\,\dd u\\*
 &=2[u(1-\log u)]_0^\epsilon
 =2\epsilon(1+\log(1/\epsilon)).
\end{align*}
Replacing $|z-t|$ by $\max(|z-t|,\epsilon)$ thus gives continuous
potentials converging uniformly on $\overline D_1$. Off $T_{\mathrm{sam}}$
the integrand is harmonic with locally uniform bounds. For $|z|=1$
the equality $|1-tz|^2-|z-t|^2=(1-t^2)(1-|z|^2)=0$ gives zero
boundary values. For $|z|\le1/2$ and $t\in T_{\mathrm{sam}}\setminus\{z\}$,
\[
 \left|\frac{1-tz}{z-t}\right|^2
 =1+\frac{(1-t^2)(1-|z|^2)}{|z-t|^2}\ge1+\tfrac9{16},
\]
so \eqref{s10:potential} gives $U_{\mathrm{sam}}\ge\tfrac12\log(1+9/16)$.
For the upper bound use $|1-tz|\le2$ and $|z-t|\ge|t-\Re z|$.
The centered interval of length $s_{\mathrm{sam}}$ maximizes all
superlevel lengths simultaneously, since for $h\ge0$,
\[
 |T_{\mathrm{sam}}\cap\{|t-\Re z|<2e^{-h}\}|
 \le \min(s_{\mathrm{sam}},4e^{-h}).
\]
Integrating in $h$ and using
$\min(s_{\mathrm{sam}},4e^{-h})=2\int_0^{s_{\mathrm{sam}}/2}
\mathbf1_{\{u<2e^{-h}\}}\,\dd u$ gives
\begin{align}
 U_{\mathrm{sam}}(z)
 &\le\frac1{s_{\mathrm{sam}}}\int_0^\infty\min(s_{\mathrm{sam}},4e^{-h})\,\dd h
 =\frac2{s_{\mathrm{sam}}}\int_0^{s_{\mathrm{sam}}/2}\log(2/u)\,\dd u \notag\\*
 &=\frac2{s_{\mathrm{sam}}}[u(1+\log(2/u))]_0^{s_{\mathrm{sam}}/2}
 =1+\log(4/s_{\mathrm{sam}})\le\C_1\log(4/s_{\mathrm{sam}}). \label{s10:green}
\end{align}
Consider the harmonic weight on $\Omega\setminus T_{\mathrm{sam}}$
given by
\begin{equation}\label{s10:weight}
  V_{\mathrm{sam}}(z)=
   \frac{U_{\mathrm{sam}}(z)}{\C_1\log(4/s_{\mathrm{sam}})}
    -\sum_l\frac{\log(3/|z-b_l|)}{\log(3/r_l)} .
\end{equation}
Since $|z-b_l|\le1+3/2<3$, the subtracted terms are nonnegative.
At an exposed hole boundary one of them equals one. By \eqref{s10:green},
$V_{\mathrm{sam}}\le0$ on the outer and hole boundaries and
$V_{\mathrm{sam}}\le1$ on $T_{\mathrm{sam}}$. Thus
\[
 \limsup |f|e^{H_{\mathrm{tr}}V_{\mathrm{sam}}}\le
 \begin{cases}
 1\cdot e^0,&\text{on the outer and hole boundaries},\\
 e^{-H_{\mathrm{tr}}}e^{H_{\mathrm{tr}}},&\text{on }T_{\mathrm{sam}} .
 \end{cases}
\]
For a local harmonic conjugate $\widetilde V$ of $V_{\mathrm{sam}}$,
the weighted modulus equals $|f\exp(H_{\mathrm{tr}}(V_{\mathrm{sam}}+
\mathrm i\widetilde V))|$. An interior maximum above one would force
this modulus to be constant on its component by the maximum principle.
Hence $|f|e^{H_{\mathrm{tr}}V_{\mathrm{sam}}}\le1$ throughout.
For $|z|\le1/2$ with $|z-b_l|\ge\eta_{\mathrm{sep}}$,
\eqref{s10:weight} gives
\[
 V_{\mathrm{sam}}(z)\ge
 \frac{\log(1+9/16)}{2\C_1\log(4/s_{\mathrm{sam}})}
 -\log(3/\eta_{\mathrm{sep}})\sum_l\frac1{\log(3/r_l)}.
\]
This proves the first inequality. For the second, by \eqref{s10:disks}
of Lemma~\ref{lem:puncture},
\[
 \sum_{l\ \mathrm{assigned\ to}\ j}\frac1{\log(3/r_l)}
 \le\frac{\C W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}}
              {\log 3+\cst d_j/U_{\mathrm{log}}}
 \le\C W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}^2/d_j .
\]
Summing over $j$ gives the bound.
\end{proof}

% Geometry for the maximum principle.  The second panel magnifies one hole.
\begin{localfigure}
\begin{tikzpicture}[x=2.12cm,y=2.12cm,>=stealth,
                  every node/.style={font=\footnotesize,inner sep=1.6pt}]
 \draw (0,0) circle[radius=1];
 \draw[black!60,dashed] (0,0) circle[radius=.5];
 \draw[black!55] (-1,0)--(1,0);
 \node at (-.97,.60) {$D_1$};
 \node at (.21,.605) {$D_{1/2}$};
 \foreach \xx/\yy/\rad in {-.34/.66/.083,.69/.16/.089,.63/.12/.058,
                            -.18/-.69/.084,.37/-.74/.056,.15/.036/.070}{
  \draw[fill=black!23,line width=.35pt] (\xx,\yy) circle[radius=\rad];
 }
 \draw[line width=1.85pt] (-.47,0)--(-.26,0) (-.2,0)--(-.01,0) (.255,0)--(.415,0);
 \node at (-.25,-.145) {$T_{\mathrm{sam}}$};
 \draw[thin] (-.25,-.09)--(-.32,-.02);
 \node[above] at (.09,.252) {$z$};
 \fill (.09,.252) circle[radius=1.42pt];
 \node at (-.65,-.38) {$\Omega$};
 \begin{scope}[xshift=6.75cm]
 \draw[fill=black!18] (.45,0) circle[radius=.32];
 \fill (.45,0) circle[radius=1.35pt] node[below] {$b_l$};
 \fill (-1.03,0) circle[radius=1.35pt] node[below] {$z$};
 \draw[thin] (.45,0)--(.45,.30) node[midway,right] {$r_l$};
 \draw[thin,black!60] (-1.03,.05)--(-1.03,.61) (.45,.37)--(.45,.61);
 \draw[<->] (-1.03,.55)--node[above] {$|z-b_l|\ge\eta_{\mathrm{sep}}$} (.45,.55);
 \draw[dashed,thin] (-1.03,0)--(.45,0);
 \node at (-.16,-.62) {$\displaystyle
 \frac{\log(3/|z-b_l|)}{\log(3/r_l)}
 \le\frac{\log(3/\eta_{\mathrm{sep}})}{\log(3/r_l)}$};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{Propagation from the real sample (bold) to $z$.
The removed disks may overlap. The enlarged detail shows the
contribution of a single disk to the harmonic weight \eqref{s10:weight}.}
\end{localfigure}

\subsection{Single-valued labels on the crossing disk}

\paragraph{Scale hierarchy guide.}
Use the subsequence, reference phases $Y_I$ and radii $S,S^2$
of Section~\ref{sec:assign}. Fix admissible exponents $b_0,b$ with
$1000b_0<\min(c_0,1)$ and take
\begin{equation}\label{s10:exponents}
   0<a<\min(\delta_{b_0},b_0/4),\qquad 0<\xi<a,\qquad
   0<b<\xi/30 .
\end{equation}
Thus $|n-n'|\le2N^a<10N^{\delta_{b_0}}$ for $n,n'\in[-N^a,N^a]$.
For the $X_i$ we retain $a<\delta_{b_0}/4$ as in \eqref{s7:choice}.
The two separation bounds \eqref{assign:sep} at $b_0$ and $b$
correspond to the scales
\begin{align}
 S^2&=N^{o(1)}\ll N^a \ll N^{\delta_{b_0}}, \notag\\*
 e^{-\cst N^{\delta_b}}&\ll e^{-\cst S^2}\ll e^{-\C S}\ll N^{-b_0}
       \ll N^{-b_0/2}\ll N^{-\xi}\ll N^{-12b}\ll N^{-11b}. \label{s10:scales}
\end{align}
The separation at $b_0$ applies throughout the physical interval.
At exponent $b$ the phase and energy radii $N^{-\xi}$ and $N^{-12b}$
lie inside the Schur domain \eqref{s6:domain}. For every fixed $p>0$,
$S^p/N^{\delta_b}=N^{-\delta_b+o(1)}$.

For a group $I$, choose a real central phase $x_{\mathrm c}$ with
$\|x_{\mathrm c}-Y_I\|_{\T}\le N^{-b_0}$ and a real event phase
$x_{\mathrm{ev}}$ with
$|x_{\mathrm{ev}}-x_{\mathrm c}|\le N^{-\xi}$ in compatible lifts.
Let $J\subset[-N^a,N^a]\cap\Z$ be an interval containing $0$ with
cuts and signs admissible at $x_{\mathrm{ev}}$ at exponent $b$
as in Section~\ref{sec:assign}. All short spaces, indices and
boundary signs are chosen at $x_{\mathrm{ev}}$ and kept fixed.
The central phase determines the coordinate
$x=x_{\mathrm c}+N^{-\xi}z$ used for continuation.

\begin{lemma}\label{lem:puncture-apply}
There are at most $N^{\C_E}$ disks $\overline D(b_l,r_l)$
in the $z$ coordinate such that
\begin{equation}\label{s10:holes}
 \sum_l\frac1{\log(1/r_l)}\le N^{-\cst_E},\qquad
 \min_l|b_l|\ge N^{-\C_E},
\end{equation}
where the minimum over the empty family is $+\infty$.
On $D_4$ outside the closed disks the full matrix $H^t_{x,J}$
has single-valued holomorphic eigenvalues $\Lambda_{Il}(z)$ for
$1\le l\le k_I$ satisfying
\begin{equation}\label{puncture:labels}
      |\Lambda_{Il}(z)-\lambda_{Il}(x)|\le e^{-\cst_E S^2}.
\end{equation}
Each selected eigenvalue is real for real $z$. For some fixed
$\C_{\mathrm{cen}}>0$, the disk $|z|\le N^{-\C_{\mathrm{cen}}}$
avoids all holes. On $|z|\le N^{-\C_{\mathrm{cen}}}$ one has
\begin{equation}\label{s10:speed}
 N^\xi\Lambda_{Il}'(z)-\lambda_{Il}'(x)=o(1)
\end{equation}
uniformly, so
the physical phase derivatives are bounded away from zero on its
real diameter.
\end{lemma}

\begin{proof}
\emph{The target determinant.}
Use the normalized phase $\zeta=z/4$ and the normalized energy
$w$ representing the physical energy $E+N^{-12b}w$.
For $|\zeta|,|w|\le4$ one has by \eqref{s10:exponents}
\begin{align}
 |x-x_{\mathrm{ev}}|&\le |x_{\mathrm c}-x_{\mathrm{ev}}|
       +4N^{-\xi}|\zeta|\le17N^{-\xi}<N^{-11b}, \notag\\*
 |N^{-12b}w|&\le4N^{-12b}<N^{-11b}. \label{s10:bidisk}
\end{align}
Moreover $\|x_{\mathrm{ev}}-Y_I\|_{\T}\le N^{-b_0}+N^{-\xi}
<N^{-12b}$, so the occurrence $(I,0)$ is retained by \eqref{s6:occurrence}.
Take for $\mathsf M$ the Schur matrix of \eqref{assign:factor}
in these normalized coordinates with $(I,0)$ as target.
The determinant of $\mathsf M_0$ has $k_I$ holomorphic roots in $|w|<1/2$
whose physical energies differ from the $\lambda_{Il}(x)$ by at
most $e^{-\cst_E S^2}$. Indeed, as shown after \eqref{s6:root-error}, the comparison for
\eqref{assign:factor} applies to the target occurrence. By
\eqref{assign:chart}, \eqref{s10:scales} and the direct derivative bounds,
\begin{align*}
 |\lambda_{Il}(x)-E|
 &\le\C_E|x-f_{Il}(E)|
 \le\C_E(16N^{-\xi}+N^{-b_0}+\C_E N^{-c_0}),\\*
 N^{12b}\big(|\lambda_{Il}(x)-E|+e^{-\cst_E S^2}\big)
 &\le\C_E(N^{12b-\xi}+N^{12b-b_0}+N^{12b}e^{-\cst_E S^2})=o(1).
\end{align*}
On $|w|=4$ the comparison factors in \eqref{assign:factor} satisfy
\begin{equation}\label{s10:boundary}
 3N^{-12b}\le |E+N^{-12b}w-\lambda_{Il}(x)|\le5N^{-12b}.
\end{equation}
The relative error on this circle is bounded by
\[
 \frac{\C_E e^{-\cst_E S^2}}{N^{-\C_E}(3N^{-12b})^{k_I}}
 \le\exp\big(-\cst_E S^2+O_E(\log N)\big)=o(1).
\]
Rouch\'e's theorem gives exactly $k_I$ roots in $D_4$.
Let $P_0$ be the monic polynomial of the normalized roots.
On $|w|=4$ we have $(7/2)^{k_I}\le|P_0|\le(9/2)^{k_I}$.
The quotient $a_{\mathrm{tar}}=\det\mathsf M_0/P_0$ and its reciprocal
extend across the roots for fixed $\zeta$. On the circle,
\eqref{s10:boundary} and the relative error bound yield
\[
 \frac{N^{-\C_E}}2\left(\frac{3N^{-12b}}{9/2}\right)^{k_I}
 \le|a_{\mathrm{tar}}|
 \le 2N^{\C_E}\left(\frac{5N^{-12b}}{7/2}\right)^{k_I}.
\]
Applying the maximum modulus principle to both functions gives
\eqref{s10:target} of Lemma~\ref{lem:puncture}. Joint holomorphy follows from
\[
 a_{\mathrm{tar}}(\zeta,w)
 =\frac1{2\pi\mathrm i}\oint_{|u|=4}
   \frac{\det\mathsf M_0(\zeta,u)}{P_0(\zeta,u)(u-w)}\,\dd u,\qquad |w|<4 .
\]

\smallskip\noindent
\emph{Distances and the choice of covering exponent.}
Each exterior occurrence $(I',n)$ has $n\ne0$ by \eqref{assign:sep}.
For a path $0=n_0,\ldots,n_h=n$,
$\sum_{i=1}^h|n_i-n_{i-1}|\ge|\sum_i(n_i-n_{i-1})|=|n|=d_{(I',n)}$.
Taking $\delta_{\mathrm{bl}}=\delta_b$ and $\mu_{\mathrm{bl}}>0$
sufficiently small gives the exponential bounds \eqref{s10:blocks} required in Lemma~\ref{lem:puncture} by the
Schur reduction following \eqref{s6:paths}. On each side of zero order
the centers by increasing modulus, starting with $n_0=0$. Then
$|n_j|=\sum_{i=1}^j|n_i-n_{i-1}|\ge jN^{\delta_b}$, giving
\begin{equation}\label{s10:distances}
 \sum_{(I',n)\ne(I,0)}\frac1{|n|}
       \le 2N^{-\delta_b}\sum_{j=1}^{\lceil N^a\rceil}\frac1j
       \le\C_E N^{-\delta_b}\log N .
\end{equation}
Here $\sum_{j=1}^{m}j^{-1}\le1+\int_1^m t^{-1}\,\dd t=1+\log m$.
The polynomial norm, size and distance bounds hold for a common
fixed $A_{\mathrm{bl}}$.

At $\zeta=0$, \eqref{assign:sep} with exponent $b_0$ gives
\begin{equation}\label{s10:offset}
 \|x_{\mathrm c}+n\alpha-Y_{I'}\|_{\T}
       \ge N^{-b_0/2}-N^{-b_0}\ge N^{-b_0/2}/2.
\end{equation}
Since $(I',n)$ was retained at $x_{\mathrm{ev}}$ by \eqref{s6:occurrence}, the same
distance is at most $N^{-7b}+N^{-\xi}$. Thus the exterior level
$E_p^{\mathrm{ext}}=\lambda_{I'p}(x_{\mathrm c}+n\alpha)$ satisfies
$|E_p^{\mathrm{ext}}-E|=O_E(N^{-7b})$. By \eqref{s10:offset}, \eqref{assign:chart} and the
bound on $f_{I'p}'$ along the segment from $E$ to $E_p^{\mathrm{ext}}$,
\begin{equation}\label{s10:level}
 \C_E |E_p^{\mathrm{ext}}-E|\ge|f_{I'p}(E_p^{\mathrm{ext}})-f_{I'p}(E)|
 \ge N^{-b_0/2}/2-\C_E N^{-c_0}\ge N^{-b_0/2}/3 .
\end{equation}
At the center $x=x_{\mathrm c}$ the normalized target roots satisfy the sharper bound
\[
 N^{-12b}|w_l|\le e^{-\cst_E S^2}+|\lambda_{Il}(x_{\mathrm c})-E|
 \le e^{-\cst_E S^2}+\C_E(N^{-b_0}+N^{-c_0})\le\C_E N^{-b_0}.
\]
Consequently
\[
 |E+N^{-12b}w_l-E_p^{\mathrm{ext}}|
 \ge |E_p^{\mathrm{ext}}-E|-N^{-12b}|w_l|
 \ge\cst_E N^{-b_0/2}-\C_E N^{-b_0}.
\]
Hence \eqref{assign:factor} and \eqref{s10:level} give, with a smaller $\cst_E$,
\begin{equation}\label{s10:determinant}
 |\det\mathsf M_{(I',n)}(0,w_l)|
 \ge N^{-\C_E}(\cst_E N^{-b_0/2})^{k_{I'}}-\C_E e^{-\cst_E S^2}
 \ge N^{-\C'_E}.
\end{equation}
Taking the product over $l$ as in \eqref{s10:products} gives
$|F_{(I',n)}(0)|\ge N^{-k_I\C'_E}\ge e^{-W_{\mathrm{log}}^2}$,
verifying hypothesis 1 of Lemma~\ref{lem:puncture} with $P_{\mathrm{in}}=2$.
For any exterior index $j=(I',n)$ and $|\zeta|\le3/2$,
Cauchy's estimate on $|u-\zeta|=1$ yields
$|F_j'(\zeta)|\le\max_{|u|\le5/2}|F_j(u)|\le N^{\C_E}$.
Thus by \eqref{s10:determinant}, for $\zeta\in Z_j^*$,
\[
 N^{\C_E}|\zeta|
 \ge\left|\zeta\int_0^1 F_j'(t\zeta)\,\dd t\right|
 =|F_j(\zeta)-F_j(0)|
 \ge N^{-\C_E}-e^{-U_{\mathrm{log}}}\ge\tfrac12 N^{-\C_E}.
\]
Thus $|\zeta|\ge N^{-\C_{\mathrm{sep}}}$ for a fixed $\C_{\mathrm{sep}}>0$.
Choose $B_{\mathrm{cov}}>\max(\C_{\mathrm{sep}}+2,a\tau+2)$, so that
$|\zeta|-10\rho_{\mathrm{cov}}\ge N^{-\C_{\mathrm{sep}}}/2$.

\smallskip\noindent
\emph{A uniform bound on the number of candidates.}
If $\zeta\in Z_{(I',n)}^*$ and $|\zeta-\zeta_1|\le100\rho_{\mathrm{cov}}$
for $|\zeta_1|\le3/2$, then by \eqref{s10:products} and \eqref{s10:parameters}
some normalized target root $w_l$ satisfies
\[
 |\det\mathsf M_{(I',n)}(\zeta,w_l)|
 \le |F_{(I',n)}(\zeta)|^{1/k_I}\le e^{-W_{\mathrm{log}}^5/k_I}.
\]
By \eqref{s10:bidisk} and \eqref{assign:factor}, at $x=x_{\mathrm c}+4N^{-\xi}\zeta$,
\[
 \min_p|E+N^{-12b}w_l-\lambda_{I'p}(x+n\alpha)|^{k_{I'}}
 \le N^{\C_E}\big(e^{-W_{\mathrm{log}}^5/k_I}+\C_E e^{-\cst_E S^2}\big).
\]
Let $D_{\min}$ denote the minimum distance on the left before
raising to the power $k_{I'}$. Since $S\ge(\log N)^6$ and the
degrees are bounded,
\[
 \log D_{\min}
 \le \frac{\C_E\log N+\log 2-W_{\mathrm{log}}^5/k_I}{k_{I'}}
 \le -\cst_E W_{\mathrm{log}}^5
\]
when $D_{\min}>0$. Adding the error in the target root gives for
a minimizing $p$, also when $D_{\min}=0$,
\begin{equation}\label{s10:candidate}
 |\lambda_{Il}(x)-\lambda_{I'p}(x+n\alpha)|
 \le e^{-\cst_E S^2}+e^{-\cst_E W_{\mathrm{log}}^5}
 \le e^{-2(\log N)^3}.
\end{equation}
Let $x_1=x_{\mathrm c}+4N^{-\xi}\zeta_1$. Apply $f_{I'p}$
at the two levels in \eqref{s10:candidate}. Along $[x,x_1]$ the direct and inverse
derivative bounds in \eqref{s6:slopes}, obtained from \eqref{assign:chart}
and \eqref{s6:linearization}, give
$|(f_{I'p}\circ\lambda_{Il})'|
=|f_{I'p}'(\lambda_{Il})\lambda_{Il}'|\le\C_E$.
Since $f_{I'p}(\lambda_{I'p}(x+n\alpha))=x+n\alpha$ modulo one,
\begin{align}
 \inf_{m\in\Z}|f_{I'p}(\lambda_{Il}(x_1))-x_1-n\alpha-m|
 &\le |f_{I'p}(\lambda_{Il}(x))-f_{I'p}(\lambda_{I'p}(x+n\alpha))|
       +(\C_E+1)|x_1-x| \notag\\*
 &\le\C_E\big(e^{-2(\log N)^3}+|x_1-x|\big) \notag\\*
 &\le\C'_E N^{-B_{\mathrm{cov}}}+e^{-(\log N)^3}, \label{s10:shift}
\end{align}
since $|x_1-x|\le400N^{-\xi}\rho_{\mathrm{cov}}$.
If distinct $n,n'$ corresponded to the same triple $(I',p,l)$,
then $0<|n-n'|\le 2N^a$ and \eqref{eq:dc} together with \eqref{s10:shift} would give
\[
 \gamma(2N^a)^{-\tau}
 \le \|(n-n')\alpha\|_{\T}
  \le 2\C'_E N^{-B_{\mathrm{cov}}}+2e^{-(\log N)^3}=o(N^{-a\tau}),
\]
a contradiction since $B_{\mathrm{cov}}>a\tau+2$.
The number of triples is at most $k_I\sum_{I'} k_{I'}=O_E(1)$.
Taking $K_{\mathrm{bl}}$ large enough to bound both the number
of triples and the block dimensions verifies hypothesis 2.

\smallskip\noindent
\emph{Labels of the full matrix.}
Lemma~\ref{lem:puncture} gives a monic factor of the Schur determinant.
By the Schur determinant identity as in \eqref{schur:exact}, the zeros of the selected factor
are normalized physical eigenvalues with their full multiplicities.
In $\zeta$ coordinates each center of a deleted disk lies within
$\rho_{\mathrm{cov}}$ of the sampled point chosen for its component.
In particular its modulus is at most
$1+2r_{\mathrm{sam}}+\rho_{\mathrm{cov}}<3/2$.
Returning to $z$ multiplies radii and centers by four. In particular
\[
 |b_l|\ge4(N^{-\C_{\mathrm{sep}}}-\rho_{\mathrm{cov}})
 \ge2N^{-\C_{\mathrm{sep}}}.
\]
The radius and count bounds in \eqref{s10:disks} of Lemma~\ref{lem:puncture}
give at most $\C_E(2N^a+1) W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}\le N^{\C'_E}$
disks, since each nonzero integer position supports at most one group.
Combining the two bounds with \eqref{s10:distances} gives
\begin{align}
 \sum_l\frac1{\log(1/r_l)}
 &\le\C_E W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}
            \sum_{(I',n)\ne(I,0)}\frac{U_{\mathrm{log}}}{|n|} \notag\\*
 &\le\C_E W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}^2
                    N^{-\delta_b}\log N\le N^{-\delta_b/2}. \label{s10:cost}
\end{align}
Indeed, for an original radius $r_l/4$,
\[
 \log(1/r_l)=\log(4/r_l)-\log4
 \ge\tfrac12\log(4/r_l)\ge\frac{\cst |n|}{2U_{\mathrm{log}}}
 \ge\frac{\cst N^{\delta_b}}{2U_{\mathrm{log}}}
\]
for a disk assigned to $(I',n)$ and $W_{\mathrm{log}}^{2P_{\mathrm{in}}}U_{\mathrm{log}}^2\log N
=O(W_{\mathrm{log}}^{15})=N^{o(1)}$.

Write $P$ for the monic factor. Its coefficients differ from
those of $P_0$ by $O_E(e^{-\cst_E N^{\delta_b}})$.
Let $w_l(\zeta)$ be the normalized target root corresponding to
$\lambda_{Il}$. By the separation within a group in
\eqref{s6:level-gap} and the error in physical energy, for $l\ne l'$
\begin{equation}\label{s10:spacing}
 |w_l-w_{l'}|
 \ge N^{12b}\big(e^{-\C_E S}-2e^{-\cst_E S^2}\big)
 \ge e^{-\C'_E S}=:\Delta_{\mathrm{tar}} .
\end{equation}
Take $r_{\mathrm{lab}}=e^{-\cst'_E N^{\delta_b}}$ with
$0<\cst'_E<\cst_E/2$, where $\cst_E$ is the coefficient error rate.
Since $r_{\mathrm{lab}}/\Delta_{\mathrm{tar}}
=\exp(-\cst'_E N^{\delta_b}+\C'_E S)=o(1)$, the circles
$|w-w_l|=r_{\mathrm{lab}}$ are disjoint and lie in $|w|\le1$.
On these circles $|P-P_0|\le k_I\max_j|[w^j](P-P_0)|$.
By \eqref{s10:spacing},
\begin{align*}
 \frac{|P-P_0|}{r_{\mathrm{lab}}(\Delta_{\mathrm{tar}}/2)^{k_I-1}}
 &\le\C_E\exp\big(-(\cst_E-\cst'_E)N^{\delta_b}+O_E(S)\big)=o(1),\\
 |P_0|&\ge r_{\mathrm{lab}}(\Delta_{\mathrm{tar}}/2)^{k_I-1}.
\end{align*}
By Rouch\'e's theorem each disk contains exactly one root of $P$, counted with multiplicity. This root is also simple for the full determinant.
By the holomorphic implicit function theorem the root continues
locally inside the corresponding moving disk. The local choices
agree on overlaps by uniqueness for $P$. Since each center $w_l$ is
single-valued on the whole phase disk, continuation around a hole
preserves the label. Returning to physical energy gives \eqref{puncture:labels},
\[
 |\Lambda_{Il}(z)-\lambda_{Il}(x)|
 \le N^{-12b}r_{\mathrm{lab}}+e^{-\cst_E S^2}\le e^{-\cst_E S^2/2},
\]
with a reduced rate since $S^2=o(N^{\delta_b})$.
Self-adjointness gives reality wherever the labels are defined on the real diameter.
For $\C_{\mathrm{cen}}>\C_{\mathrm{sep}}+2$ and $|z|\le2N^{-\C_{\mathrm{cen}}}$,
\[
 |z-b_l|\ge2N^{-\C_{\mathrm{sep}}}-2N^{-\C_{\mathrm{cen}}}
 \ge N^{-\C_{\mathrm{sep}}}>r_l .
\]
Thus for $|z|\le N^{-\C_{\mathrm{cen}}}$ the circle
$|\zeta-z|=N^{-\C_{\mathrm{cen}}}$ avoids the holes with its interior.
Cauchy's estimate and $\partial_z x=N^{-\xi}$ give
\[
 |N^\xi\Lambda_{Il}'(z)-\lambda_{Il}'(x)|
 =N^\xi|\partial_z(\Lambda_{Il}(z)-\lambda_{Il}(x))|
 \le N^{\xi+\C_{\mathrm{cen}}}e^{-\cst_E S^2/2}=o(1).
\]
By \eqref{assign:chart} and \eqref{s6:second},
$|\lambda_{Il}'(x)|\ge |f_{Il}'(E)|^{-1}-N^{o(1)}|x-f_{Il}(E)|\ge\cst_E$.
\end{proof}

\subsection{Continuation in both directions}

Consider two instances of Lemma~\ref{lem:puncture-apply} with
the same $N,\xi$ and respective central phases
$x_{\mathrm c}^{(1)},x_{\mathrm c}^{(2)}$. Their physical intervals,
boundary signs and event phases may differ.
For a choice of one label from each interval denote the selected
branches by $\Lambda_1,\Lambda_2$. The common coordinate $z$ places
the two physical phases at $x_{\mathrm c}^{(j)}+N^{-\xi}z$,
$j=1,2$. Let $g=\Lambda_1-\Lambda_2$ on the common domain and
choose $M_{\mathrm{tr}}\ge1$ uniformly bounding $|g|$, possible by
\eqref{puncture:labels} and the bounded direct curves.
If the event phases have the same displacement from their respective
central phases, the two events occur at the same point
$N^\xi(x_{\mathrm{ev}}^{(j)}-x_{\mathrm c}^{(j)})\in[-1,1]$.

\paragraph{Scale hierarchy guide.}
By \eqref{s10:holes} of Lemma~\ref{lem:puncture-apply} the deletion and sampling lengths in the common $z$ coordinate satisfy
\begin{equation}\label{s10:lengths}
 r_l\le e^{-N^{\cst_E}}\ll e^{-S^{\ell_{\mathrm{hole}}}}
          \ll e^{-S^{p_{\mathrm{sam}}}}
 \qquad
 \big(\ell_{\mathrm{hole}}>\max(p_{\mathrm{sam}},1/5),\;
                   p_{\mathrm{sam}}>0\big).
\end{equation}
For the stated ordering,
\[
 \frac{S^{p_{\mathrm{sam}}}+\log N}{S^{\ell_{\mathrm{hole}}}}
 \le S^{p_{\mathrm{sam}}-\ell_{\mathrm{hole}}}
     +(\log N)^{1-6\ell_{\mathrm{hole}}}=o(1).
\]
For the pointwise comparison alone, every fixed
$\ell_{\mathrm{hole}}>0$ gives
$r_l e^{S^{\ell_{\mathrm{hole}}}}\le\exp(-N^{\cst_E}+N^{o(1)})=o(1)$.
For $0<\epsilon\le a$ the central radii satisfy
\begin{equation}\label{s10:central}
 e^{-\cst N^{2a}}\ll e^{-N^\epsilon}\ll
 N^{-42a-\xi-\C_{\mathrm{cen}}}\ll N^{-\xi-\C_{\mathrm{cen}}}.
\end{equation}
Here $N^{-42a}$ is the order of $\rhol$ for cutoff indices comparable to $N^a$.
Indeed $N^\epsilon/N^{2a}\le N^{-a}$ and
$(42a+\xi+\C_{\mathrm{cen}})\log N/N^\epsilon=o(1)$.

\begin{lemma}[Propagation from a real set]\label{lem:real-set}
For fixed $p_{\mathrm{sam}},\ell_{\mathrm{hole}}>0$, suppose
$|g|\le M_{\mathrm{tr}} e^{-H_{\mathrm{tr}}}$,
$H_{\mathrm{tr}}\ge0$, on a compact real subset of $[-2,2]$
in the common domain with length
$s_{\mathrm{sam}}\ge e^{-S^{p_{\mathrm{sam}}}}$.
For $|z|\le2$ at distance at least $e^{-S^{\ell_{\mathrm{hole}}}}$
from every hole center of both families we claim
\begin{equation}\label{puncture:two-way}
 |g(z)|\le M_{\mathrm{tr}}
    \exp\left(-\frac{\cst_E H_{\mathrm{tr}}}{\log(16/s_{\mathrm{sam}})}
        \right).
\end{equation}
\end{lemma}

\begin{proof}
The radius bounds from \eqref{s10:holes} in Lemma~\ref{lem:puncture-apply} ensure that
such points avoid all closed holes since
$S^{\ell_{\mathrm{hole}}}=N^{o(1)}$.
Upon returning to $\zeta=z/4$, the centers $b_l/4$ of the disks
constructed above lie in $D_{3/2}$. Apply \eqref{s10:transfer} of Lemma~\ref{lem:puncture-transfer}
to $g(4\zeta)/M_{\mathrm{tr}}$ with sampling length $s_{\mathrm{sam}}/4$
and separation $\eta_{\mathrm{sep}}=e^{-S^{\ell_{\mathrm{hole}}}}/4$.
By \eqref{s10:cost} summed over both families, the loss in the coefficient of
$H_{\mathrm{tr}}$ satisfies
\begin{align}
 \big(\log12+S^{\ell_{\mathrm{hole}}}\big)
          \sum_l\frac1{\log(12/r_l)}
 &\le\C_E (1+S^{\ell_{\mathrm{hole}}})N^{-\cst_E} \notag\\*
 &=o\big(1/\log(16/s_{\mathrm{sam}})\big) \label{s10:penalty}
\end{align}
since $(1+S^{\ell_{\mathrm{hole}}})\log(16/s_{\mathrm{sam}})
\le(1+S^{\ell_{\mathrm{hole}}})(\log 16+S^{p_{\mathrm{sam}}})=N^{o(1)}$.
Summing over a fixed finite number of families preserves \eqref{s10:penalty},
leaving at least $\cst/(2\log(16/s_{\mathrm{sam}}))$ in the exponent
coefficient. In particular
\eqref{puncture:two-way} applies at $z=0$ with
$\ell_{\mathrm{hole}}=2$ by the inverse polynomial lower bound on
the distance of the centers from zero in \eqref{s10:holes}.
\end{proof}

For $\ell_{\mathrm{hole}}>\max(p_{\mathrm{sam}},1/5)$ as in \eqref{s10:lengths},
let $I$ be a real interval of length at least $e^{-S^{p_{\mathrm{sam}}}}$.
Removing the open neighborhoods of the two families of centers
costs a relative length bounded by
\begin{equation}\label{s10:loss}
 \frac{\big|I\cap\bigcup_l D(b_l,e^{-S^{\ell_{\mathrm{hole}}}})\big|}{|I|}
 \le\frac{2\#\{l\}\,e^{-S^{\ell_{\mathrm{hole}}}}}{|I|}
 \le2N^{\C_E}\exp(S^{p_{\mathrm{sam}}}-S^{\ell_{\mathrm{hole}}})=o(1)
\end{equation}
since $S^{p_{\mathrm{sam}}}+\log N=o(S^{\ell_{\mathrm{hole}}})$.
For a physical phase interval $I_x$ the change $z=N^\xi(x-x_{\mathrm c})$
multiplies lengths by $N^\xi$. Each disk therefore removes at most
$2N^{-\xi}e^{-S^{\ell_{\mathrm{hole}}}}$ from $I_x$, giving the same
relative bound when $|I_x|\ge e^{-S^{p_{\mathrm{sam}}}}$.
For a measurable sample choose a compact subset of length
$s'\ge s_{\mathrm{sam}}/2$ by inner regularity. Since
$s'\ge e^{-S^{p_{\mathrm{sam}}+1}}$ for large $N$ and
$\log(16/s')\le\log(16/s_{\mathrm{sam}})+\log2
\le\tfrac32\log(16/s_{\mathrm{sam}})$,
only the constant in \eqref{puncture:two-way} changes.

\begin{lemma}[Propagation from two central levels]\label{lem:central-levels}
Suppose the central phases satisfy
$x_{\mathrm c}^{(2)}-x_{\mathrm c}^{(1)}=s\alpha\pmod1$
for an integer $s$ with $|s|\le N^{\C_s}$ and fixed $\C_s>0$.
Assume for some fixed $0<\epsilon\le a$ that
\begin{equation}\label{s10:initial}
       |\Lambda_1(0)-E|+|\Lambda_2(0)-E|\le e^{-N^\epsilon}.
\end{equation}
Then for any fixed $\ell_{\mathrm{hole}}>0$ and all sufficiently
large $N$ one has
\begin{equation}\label{puncture:prop}
 |\Lambda_1(z)-\Lambda_2(z)|
     \le \exp(-\cst_E N^\epsilon/\log N)
\end{equation}
on $|z|\le2$ at distance at least $e^{-S^{\ell_{\mathrm{hole}}}}$
from all centers of both families.
\end{lemma}

\begin{proof}
We use the actual central levels, since for the comparison bound
in \eqref{puncture:labels} of Lemma~\ref{lem:puncture-apply},
$e^{-\cst_E S^2}/e^{-N^\epsilon}=\exp(N^\epsilon-\cst_E S^2)\to\infty$.

Take the common cutoff $\Ldeg=\lceil4N^a\rceil$ in
Lemma~\ref{lem:germs} for the truncation \eqref{s5:cutoff}, so both lengths are at most $\Ldeg$.
The real central interval $|z|\le N^{-\C_{\mathrm{cen}}}$
can be chosen common to the two families by increasing
$\C_{\mathrm{cen}}$ if necessary.
On the common interval Jacobi simplicity gives a fixed rank to
each $\Lambda_j$. By Weyl's eigenvalue inequality and \eqref{s5:tail},
the error at that rank after truncation, divided by $e^{-N^\epsilon}$, is at most
\[
 e^{N^\epsilon}\|v-v^{[\Ldeg]}\|_\infty
 \le\C_v e^{N^\epsilon-\cst_{\mathrm{tail}}\Ldeg^2}
 \le\C_v e^{N^\epsilon-16\cst_{\mathrm{tail}}N^{2a}}=o(1).
\]
The physical phase derivative of the actual level has fixed sign
and modulus bounded below by $\cst_E>0$ there by \eqref{s10:speed} of Lemma~\ref{lem:puncture-apply} and \eqref{assign:chart}.
Denote the central error bound $e^{-N^\epsilon}$ in \eqref{s10:initial} by
$\eta_{\mathrm{tr}}$ and the derivative sign by $\sigma_j$.
Let $\mu_j(x)=\Lambda_j(N^\xi(x-x_{\mathrm c}^{(j)}))$ and
$\widetilde\mu_j$ be its truncated counterpart at the same rank.
For $h_0=3\eta_{\mathrm{tr}}/\cst_E$, integration gives
\begin{align}
 \pm\sigma_j\big(\widetilde\mu_j(x_{\mathrm c}^{(j)}\pm h_0)-E\big)
 &\ge-|\mu_j(x_{\mathrm c}^{(j)})-E|
 +\int_0^{h_0}\sigma_j\mu_j'(x_{\mathrm c}^{(j)}\pm t)\,\dd t
 -\|v-v^{[\Ldeg]}\|_\infty \notag\\*
 &\ge-\eta_{\mathrm{tr}}+3\eta_{\mathrm{tr}}-o(\eta_{\mathrm{tr}})>0. \label{s10:signs}
\end{align}
Both displacements fit inside the central interval since
$\eta_{\mathrm{tr}}=o(N^{-\xi-\C_{\mathrm{cen}}})$ by \eqref{s10:central}.
By \eqref{s10:signs} the intermediate value theorem supplies real roots $y_j$ of the
two truncated level equations with
$|y_j-x_{\mathrm c}^{(j)}|\le\C_E e^{-N^\epsilon}$.

Let $u_j(w)$ be the inverse phase curves of the truncated matrices
with $u_j(E)=y_j$ in physical coordinates.
If the two intervals have left endpoints $a_1+1,a_2+1$,
translating them to the convention of Lemma~\ref{lem:germs}
adds $a_j\alpha$ to the phases by \eqref{s5:origins}. In particular
\[
 (u_2+a_2\alpha)-(u_1+a_1\alpha)-(s+a_2-a_1)\alpha
 =u_2-u_1-s\alpha,\qquad |a_2-a_1|\le2N^a .
\]
Choose $m\in\Z$ so that $x_{\mathrm c}^{(2)}-x_{\mathrm c}^{(1)}=s\alpha+m$. Then
\[
 |u_2(E)-u_1(E)-s\alpha-m|
 \le |y_2-x_{\mathrm c}^{(2)}|+|y_1-x_{\mathrm c}^{(1)}|
 \le\C_E e^{-N^\epsilon}.
\]
Returning to the original coordinates, we obtain from \eqref{germs:large} of Lemma~\ref{lem:germs},
for $|w-E|\le\rhol$,
\begin{align}
 |u_2(w)-u_1(w)-s\alpha-m|
   &\le\C_E (1+|s|+2N^a)^2 e^{-N^\epsilon} \notag\\*
   &\le \exp\big(-N^\epsilon+O_{E,\C_s}(\log N)\big)\le e^{-N^\epsilon/2}. \label{s10:lift}
\end{align}
In particular, by \eqref{s5:radius}, $\rhol=\cst_{\mathrm{hol}}(E)(2+2\Ldeg)^{-42}
\asymp_E N^{-42a}$. Restrict real $w$ to
\begin{equation}\label{s10:restriction}
       |w-E|\le \tfrac14 \rhol N^{-\xi-\C_{\mathrm{cen}}}.
\end{equation}
The derivative bound $|u_j'|\le\rhol^{-1}$ of Lemma~\ref{lem:germs} gives
\begin{equation}\label{s10:stay}
 |u_j(w)-x_{\mathrm c}^{(j)}|
 \le \rhol^{-1}|w-E|+\C_E e^{-N^\epsilon}
 \le \tfrac12 N^{-\xi-\C_{\mathrm{cen}}}.
\end{equation}
Thus both phases remain in the central intervals and Jacobi simplicity
preserves the truncated ranks. By $|u_1'|\ge\cst_v$ in \eqref{s5:reciprocal},
the derivative of $u_1$ has fixed sign. For $w$ in \eqref{s10:restriction},
the points $z=N^\xi(u_1(w)-x_{\mathrm c}^{(1)})$ fill an interval of length
\[
 s_{\mathrm{sam}}
 =N^\xi\int_{|w-E|\le\rhol N^{-\xi-\C_{\mathrm{cen}}}/4}|u_1'(w)|\,\dd w
 \ge N^\xi\cst_v\cdot\tfrac12\rhol N^{-\xi-\C_{\mathrm{cen}}}
 =\tfrac12\cst_v\rhol N^{-\C_{\mathrm{cen}}}.
\]
For $x_j=x_{\mathrm c}^{(j)}+N^{-\xi}z$, $x_1=u_1(w)$ and by \eqref{s10:lift},
\[
 |x_2-u_2(w)|=|u_1(w)+s\alpha+m-u_2(w)|\le e^{-N^\epsilon/2}.
\]
Since $\widetilde\mu_1(x_1)=w=\widetilde\mu_2(u_2(w))$ at the
fixed ranks in \eqref{s10:stay}, Weyl's inequality and \eqref{s5:tail} give
\begin{align}
 |g(z)|&\le\sum_{j=1}^2|\mu_j(x_j)-\widetilde\mu_j(x_j)|
         +|\widetilde\mu_2(u_2(w))-\widetilde\mu_2(x_2)| \notag\\*
 &\le2\|v-v^{[\Ldeg]}\|_\infty+
       \sup_{\Ldeg}\|\big(v^{[\Ldeg]}\big)'\|_\infty e^{-N^\epsilon/2} \notag\\*
 &\le\C_E e^{-N^\epsilon/2}\le e^{-N^\epsilon/3}. \label{s10:difference}
\end{align}
Since $\log(16/s_{\mathrm{sam}})\le(42a+\C_{\mathrm{cen}})\log N+O_E(1)=o(S)$,
take $p_{\mathrm{sam}}=1$. Lemma~\ref{lem:real-set} in the form
\eqref{puncture:two-way} applied to \eqref{s10:difference} with $H_{\mathrm{tr}}=N^\epsilon/3$ gives
\[
 |g(z)|\le M_{\mathrm{tr}}\exp(-\cst_E N^\epsilon/\log N)
       \le \exp(-\cst_E N^\epsilon/(2\log N)),
\]
which proves \eqref{puncture:prop}.
\end{proof}

\subsection{Agreement of prescribed ranks on the negative side}
Return to a test at $E_k$ as in \eqref{s9:crossing} and an occurrence $(l,d)\in P_{\mathrm{main}}$.
To treat both directions of the graph, let $\sigma=+1$ for an
edge $e:l\to l'$ and $\sigma=-1$ for an edge $e:l'\to l$.
Denote the corresponding translated index by $\mu=(e,\sigma)$
and the signed displacement by $s_\sigma=\sigma n_e$. In both
cases $y_\mu=y+s_\sigma\alpha$ and
\begin{equation}\label{s10:edge}
     \|X_{l'}-X_l-s_\sigma\alpha\|_\T\le e^{-N^\beta}
\end{equation}
by \eqref{bridge:edge}. The occurrence $(l',d)$ is incident in
$J_\mu$ by the simultaneous selection following \eqref{s9:partner}.

Translate the origin of each of $J_0,J_\mu$ to $d$. In the two
intervals take respectively the following central and event phases,
using compatible lifts.
\begin{align}
 (x_{\mathrm c}^{(1)},x_{\mathrm c}^{(2)})
     &=(X_l,X_l+s_\sigma\alpha), \notag\\*
 (x_{\mathrm{ev}}^{(1)},x_{\mathrm{ev}}^{(2)})
     &=(y+d\alpha,y+(s_\sigma+d)\alpha). \label{s10:phases}
\end{align}
By \eqref{s10:edge}, \eqref{assign:chart} and \eqref{anchors:comparison}
of Lemma~\ref{lem:anchors}, writing $i_1=l$ and $i_2=l'$,
\begin{align*}
 \|x_{\mathrm c}^{(j)}-Y_{I(i_j)}\|_\T
 &\le\|x_{\mathrm c}^{(j)}-X_{i_j}\|_\T+|X_{i_j}-f_{i_j}(E)|+
                   |f_{i_j}(E)-Y_{I(i_j)}|\\*
 &\le e^{-N^\beta}+e^{-\cst_E S^2}+\C_E N^{-c_0}\le2N^{-13b_0}.
\end{align*}
By incidence in \eqref{cross:gap} and \eqref{s9:location} the common displacement satisfies
\begin{align*}
 |x_{\mathrm{ev}}^{(j)}-x_{\mathrm c}^{(j)}|
 &=|y+d\alpha-X_l|\\*
 &\le |y+d\alpha-f_l(E_k)|+|f_l(E_k)-f_l(E)|+|f_l(E)-X_l|\\*
 &\le\C_E(\rwin^4+|E_k-E|)+e^{-\cst_E S^2}=o(N^{-\xi})
\end{align*}
in compatible lifts.
Both event phases are within $N^{-12b}$ of their group phases by \eqref{s9:candidate}.
The shift $|d|<\Tgap<q^A$ is $o(N^{a/2})$ by \eqref{s9:hit},
\eqref{s8:lengths} and \eqref{eq:test-scales}. Both intervals have length at most $2N^a$.
After recentering, the negative and positive endpoints $a_-,a_+$ satisfy
\[
 N^a/10<N^a/3-|d|-\C_E S^2\le\pm a_\pm
 \le N^a/3+|d|+\C_E S^2<N^a .
\]
The cuts and signs remain admissible
by translation covariance \eqref{s1:covariance}. Thus by \eqref{s6:recentering} Lemmas~\ref{lem:anchors} and
\ref{lem:puncture-apply} apply to the same physical matrices.

At $z=0$ write $x_j=x_{\mathrm c}^{(j)}$.
By the central phase bounds, \eqref{assign:chart} and
\eqref{puncture:labels},
\begin{align}
 |\lambda_{i_j}(x_j)-E|
 &\le\C_E|x_j-f_{i_j}(E)|\le\C'_E N^{-13b_0}, \notag\\*
 |\Lambda_j(0)-E|
 &\le\C'_E N^{-13b_0}+e^{-\cst_E S^2}<N^{-12b_0}. \label{s10:window}
\end{align}
By Lemma~\ref{lem:anchors} the $k_{I(i_j)}$ central levels exhaust
the spectrum in this window. If $\Lambda_j(0)$ had label $i_*\ne i_j$
in the list, the separation \eqref{s6:level-gap} and the bound \eqref{s6:branch} would give, as in \eqref{s6:matching},
\begin{align}
 e^{-\C_E S}&\le |\lambda_{i_*}(x_j)-\lambda_{i_j}(x_j)| \notag\\*
 &\le |\lambda_{i_*}(x_j)-\Lambda_j(0)|
      +|\Lambda_j(0)-\lambda_{i_j}(x_j)|\le 2e^{-\cst_E S^2}, \label{s10:identification}
\end{align}
which is impossible for large $S$. Hence the two descriptions
select exactly the same physical eigenvalue.
We may thus apply \eqref{anchors:both} of Lemma~\ref{lem:anchors} directly at $x_j$.
As $x_1=X_l$ and $\|x_2-X_{l'}\|_{\T}\le e^{-N^\beta}$ by \eqref{s10:phases} and \eqref{s10:edge}, we obtain
\begin{equation}\label{s10:accuracy}
 |\Lambda_1(0)-E|+|\Lambda_2(0)-E|
 \le \C_E e^{-N^\beta}+2 e^{-\cst_E N^a}\le e^{-N^{\beta/2}} .
\end{equation}
Here $N^{\beta/2}=o(N^\beta)$ and $N^\beta=o(N^a)$ since
$0<\beta<p/2=a/40$ by the choice in \eqref{s7:choice} and the restriction on the exponent in \eqref{bridge:edge}. The common coordinate on the negative side is
$z=N^\xi(y+d\alpha+h-X_l)$, with
$|z|\le N^\xi(o(N^{-\xi})+\rwin)=o(1)<2$ for $h\in I_-$ as in \eqref{s9:sides}.
Delete the neighborhoods of radius $e^{-S^2}$ of all hole centers
in the $z$ coordinate. The total length removed in physical phase,
divided by $\rwin$, is bounded as in \eqref{s10:loss} by
\begin{equation}\label{s10:removed}
 \frac{2N^{\C_E-\xi}e^{-S^2}}{\rwin}
 \le 2\exp\big((\C_E-\xi)\log N-S^2+S^{7/5}\big)=o(1),
\end{equation}
since $\Hwin\le S^{7/5}$ and $\log N=o(S)$, as in \eqref{s9:error}.
Call the remaining set $A_-\subset I_-$.

Since \eqref{s10:accuracy} gives \eqref{s10:initial}, apply Lemma~\ref{lem:central-levels} in the form \eqref{puncture:prop} with $\epsilon=\beta/2$ and
$\ell_{\mathrm{hole}}=2$, using $|s_\sigma|\le 2N$ by \eqref{s7:edge-loss}.
As $\cst_E N^{\beta/6}/\log N\to\infty$, we have on $A_-$
\begin{equation}\label{s10:agreement}
 |\Lambda_1(z)-\Lambda_2(z)|
 \le \exp(-\cst_E N^{\beta/2}/\log N)\le e^{-N^{\beta/3}} .
\end{equation}
On the same set, equation
\eqref{puncture:labels} of Lemma~\ref{lem:puncture-apply} puts each branch in the selected energy
window, since by \eqref{cross:gap}
\begin{equation}\label{s10:incident}
 \frac{|\Lambda_j(z)-E_k|}{\rwin^{1/2}}
 \le e^{-\cst_E S^2+\Hwin/2}+\rwin^{7/2}+\C_E\rwin^{1/2}=o(1).
\end{equation}
The long roots exhaust the spectrum in $|w-E_k|<\rwin^{1/2}$.
By the component count in \eqref{s9:count}, each such root is
$O_E(e^{-\cst_E S^2})$ from an incident comparison level.
Two possible labels for $\Lambda_j(z)$ would therefore have separation
$O_E(e^{-\cst_E S^2})=o(\rwin N^{-o(1)})$, contrary to
\eqref{s9:velocity} and \eqref{s9:relative}. The two branches thus agree
pointwise with the long roots at $(l,d)$ and $(l',d)$.
Since $\Tgap^{\Dgap}<q^A<N^{3\beta/10}$ by \eqref{s8:margin} and \eqref{eq:test-scales},
\[
 \frac{N^{\beta/3}}{\Tgap^{\Dgap}}>N^{\beta/30}\to\infty .
\]
Using \eqref{cross:precision} for both cuts together with
\eqref{s10:agreement} and \eqref{s10:removed} gives for a reduced $\cst_E>0$
\begin{align}
 |w_{0,l,d}^{\mathrm{sh}}(h)-w_{\mu,l',d}^{\mathrm{sh}}(h)|
 &\le |w_{0,l,d}^{\mathrm{sh}}(h)-\Lambda_1(z)|
       +|\Lambda_1(z)-\Lambda_2(z)| \notag\\*
 &\quad+|\Lambda_2(z)-w_{\mu,l',d}^{\mathrm{sh}}(h)| \notag\\*
 &\le 2e^{-2\cst_E\Tgap^{\Dgap}}+e^{-N^{\beta/3}}
  \le e^{-\cst_E\Tgap^{\Dgap}}\quad(h\in A_-), \notag\\*
 |A_-|&\ge\rwin/2-o(\rwin)\ge\rwin/3 . \label{eq:incoming}
\end{align}
Each root has a fixed rank in its short list on the entire
negative side. Between the two sides it is the real rank that
can still be specified even when the comparison levels meet.

\section{Propagation of a prescribed pair of real ranks}\label{sec:ordered}

In this section, we propagate the matching pair of real ranks from
Section~\ref{sec:continuation} across the collision via symmetric-polynomial
interpolation (Lemmas~\ref{lem:ordered-scalar} and \ref{lem:ordered}) and
return the physical roots to the central energy, ruling out distant local
maxima. In the final subsection, we combine this exclusion with a rank-one
transfer matrix approximation, a count of exceptional steps and Wronskian
constancy to prove Theorem~\ref{thm:main}.

\paragraph{Scale hierarchy guide.}
For two families of at most $K$ roots each, let $e^{-\Rord}$ bound
the spacing within each family from below and $e^{-\Dord}$ the
initial discrepancy between families from above. For fixed $0<a_K<1$
and sufficiently large $\C_K$ the regime is
\begin{align}
 1&\le\Rord\ll_K \Gamma_K\le\cdots\le\Gamma_1\le\Gamma_0=\Dord, \notag\\*
 \Gamma_m&=(a_K/\Rord)^m\Dord,\qquad \Dord\ge\C_K\Rord^{K+1}. \label{s11:loss}
\end{align}
Each step costs a factor $\Rord/a_K$. Choosing
$\C_K>(1+\log 3)a_K^{-K}$ gives
$\Gamma_K\ge a_K^K\C_K\Rord>\Rord+\log 3$.
For a local radius $r_{\mathrm{ord}}$ and a subdivision of $[-1,1]$
into cells of length $h_{\mathrm{ord}}$, we require
\begin{equation}\label{s11:cells}
 4h_{\mathrm{ord}}<r_{\mathrm{ord}}<e^{-\Rord}/4,\qquad
 \log(2/h_{\mathrm{ord}})=O_K(\Rord).
\end{equation}
Two cells with common endpoint $t$ lie in
$D(t,4h_{\mathrm{ord}})\subset D(t,r_{\mathrm{ord}})$.
In the physical application the spacing exponent in \eqref{cross:spacing} is of order
$\Tgap$ and the initial accuracy exponent in \eqref{eq:incoming} is of order
$\Tgap^{\Dgap}$. Since $\Tgap\ge q^2\ge N^{4\xi}$ by \eqref{s8:lengths} and \eqref{eq:test-scales},
$S^{6/5}\le\Hwin\le S^{7/5}=N^{o(1)}$ by \eqref{s9:scales} and $\Dgap>4K+20$, we have
\begin{equation}\label{s11:scales}
 S^2\ll N^\xi\ll \Tgap^2/\Hwin\ll \Tgap^2\ll \Tgap^{\Dgap-K}.
\end{equation}
Indeed $\Tgap^2/(\Hwin N^\xi)\ge N^{7\xi-o(1)}$ and
$\Tgap^{\Dgap-K}/\Tgap^2=\Tgap^{\Dgap-K-2}\to\infty$.

\subsection{Interpolation and the local ordering}
\begin{lemma}\label{lem:ordered-scalar}
Suppose $f$ is holomorphic on $|z|<4$ with $|f|\le M_0$,
$M_0\ge1$. If $|f|\le e^{-H_{\mathrm{in}}}$ on a measurable
subset of $[-1,1]$ of length $\sigma_0>0$, where
$H_{\mathrm{in}}\ge0$, then
\begin{equation}\label{s11:scalar}
 \max_{|z|\le1}|f(z)|\le \C M_0
        \exp\left(-\frac{\cst H_{\mathrm{in}}}{1+\log(2/\sigma_0)}\right)
\end{equation}
with absolute positive constants.
\end{lemma}

\begin{proof}
For each integer $n\ge0$ choose $n+1$ points in the set with
mutual distances at least $\sigma_0/(2(n+1))$. After at most
$n$ choices the excluded intervals have total length at most
$n\cdot2\sigma_0/(2(n+1))<\sigma_0$. For the ordered nodes $t_0<\cdots<t_n$,
$|t_j-t_i|\ge |j-i|\sigma_0/(2(n+1))$ by summing successive gaps. Hence
\[
 \prod_{i\ne j}|t_j-t_i|
 \ge\left(\frac{\sigma_0}{2(n+1)}\right)^n\prod_{i\ne j}|j-i|
 =\left(\frac{\sigma_0}{2(n+1)}\right)^n j!(n-j)!.
\]
On $|z|\le1$ each numerator is bounded by $2^n$. Hence for
$n\ge1$ the Lagrange basis polynomials $\mathcal{L}_j$ satisfy
\begin{align}
 \sum_{j=0}^n |\mathcal{L}_j(z)|
 &\le \left(\frac{4(n+1)}{\sigma_0}\right)^n
       \sum_{j=0}^n\frac1{j!(n-j)!} \notag\\*
 &=\frac1{n!}\left(\frac{8(n+1)}{\sigma_0}\right)^n
 \le \left(\frac{16e}{\sigma_0}\right)^n \label{s11:basis}
\end{align}
by the binomial theorem and $n!\ge(n/e)^n$, as in \eqref{s4:interpolation}.
For $n=0$ the sole basis polynomial is $1$.
In the Cauchy remainder on $|\zeta|=7/2$ (compare \eqref{s10:interpolation}),
\[
 \frac{|z-t_j|}{|\zeta-t_j|}\le\frac{1+1}{7/2-1}=\frac45,
 \qquad\frac{7/2}{|\zeta-z|}\le\frac75 .
\]
Thus \eqref{s11:basis} gives
\[
 |f(z)|\le(16e/\sigma_0)^n e^{-H_{\mathrm{in}}}
                  +\tfrac75 M_0(4/5)^{n+1}.
\]
Taking $n=\lfloor H_{\mathrm{in}}/(2\log(16e/\sigma_0))\rfloor$
gives $n\log(16e/\sigma_0)-H_{\mathrm{in}}\le-H_{\mathrm{in}}/2$.
For the remainder,
\[
 (n+1)\log(5/4)\ge
 \frac{H_{\mathrm{in}}\log(5/4)}{2(\log(8e)+\log(2/\sigma_0))}
 \ge\frac{\cst H_{\mathrm{in}}}{1+\log(2/\sigma_0)} .
\]
The assertion follows since $M_0\ge1$.
\end{proof}

Let $P(z,w),Q(z,w)$ be monic in $w$ of positive degrees $d_P,d_Q$
at most $K$, with holomorphic coefficients in $|z|<4$.
Assume all their roots have modulus at most one there. On
$I=[-1,1]$ suppose the roots are real and separated within each
polynomial by at least $e^{-\Rord}$, $\Rord\ge1$. Denote the
increasing lists by $p_i(t)$ and $\widetilde p_j(t)$ for $t\in I$.
A pair refers to one index from each list.

For either polynomial, denoted here by $P$ with degree $d$, write
at each fixed $z$
\[
 P(z,w)=\prod_{i=1}^d(w-\lambda_i(z))=\sum_{j=0}^d a_j(z)w^{d-j}.
\]
No ordering of the roots off the real axis is needed. We have $a_0=1$ and, for $1\le j\le d$,
\begin{align*}
 |a_j(z)|
 &=\left|(-1)^j\sum_{1\le i_1<\cdots<i_j\le d}
               \prod_{\ell=1}^j\lambda_{i_\ell}(z)\right|\\*
 &\le\sum_{1\le i_1<\cdots<i_j\le d}
               \prod_{\ell=1}^j|\lambda_{i_\ell}(z)|\le\binom dj .
\end{align*}
For $|z|\le2$ the unit circle about $z$ lies in $|\zeta|\le3$.
Cauchy's formula for the holomorphic coefficients gives
\[
 |a_j'(z)|=\left|\frac1{2\pi\mathrm i}
     \oint_{|\zeta-z|=1}\frac{a_j(\zeta)}{(\zeta-z)^2}\,\dd\zeta\right|
 \le\sup_{|\zeta-z|=1}|a_j(\zeta)|\le\binom dj .
\]
Fix $t\in I$. On $|w-\lambda_i(t)|=e^{-\Rord}/4$ we have $|w|\le2$ and
\begin{align*}
 |w-\lambda_l(t)|&\ge|\lambda_l(t)-\lambda_i(t)|-e^{-\Rord}/4
 \ge 3e^{-\Rord}/4\qquad(l\ne i),\\*
 |P(t,w)|&\ge(e^{-\Rord}/4)(3e^{-\Rord}/4)^{d-1}\ge(e^{-\Rord}/4)^K.
\end{align*}
For $|z-t|<r_{\mathrm{ord}}=e^{-b_{\mathrm{ord}}\Rord}$,
$b_{\mathrm{ord}}>K(1+\log12)$ fixed in terms of $K$, the segment
from $t$ to $z$ lies in $D_2$. Consequently
\begin{align*}
 |P(z,w)-P(t,w)|
 &\le\sum_{j=1}^d |w|^{d-j}
       \left|\int_t^z a_j'(\zeta)\,\dd\zeta\right|\\*
 &\le r_{\mathrm{ord}}\sum_{j=1}^d\binom dj 2^{d-j}
 = r_{\mathrm{ord}}(3^d-2^d)\le 3^K e^{-b_{\mathrm{ord}}\Rord},\\*
 \frac{|P(z,w)-P(t,w)|}{|P(t,w)|}
 &\le\exp\big(K\log12-(b_{\mathrm{ord}}-K)\Rord\big)<1 .
\end{align*}
Rouch\'e's theorem gives one simple root inside the circle. At that
root $\partial_wP\ne0$, so the implicit function theorem gives a
local holomorphic branch. Uniqueness inside the fixed circle identifies
the branches on overlaps. On $I\cap(t-r_{\mathrm{ord}},t+r_{\mathrm{ord}})$
the root retains its real rank by separation.

Divide $I$ into $n_{\mathrm{cell}}=\lceil200/r_{\mathrm{ord}}\rceil$
equal cells. Since $200/r_{\mathrm{ord}}\le n_{\mathrm{cell}}\le201/r_{\mathrm{ord}}$,
\[
 \frac{r_{\mathrm{ord}}}{200}\le h_{\mathrm{ord}}=\frac{2}{n_{\mathrm{cell}}}
 \le\frac{r_{\mathrm{ord}}}{100},\qquad
 \log(2/h_{\mathrm{ord}})\le\log201+b_{\mathrm{ord}}\Rord .
\]
For one cell let $t$ be its midpoint and $s=h_{\mathrm{ord}}/2$.
For two adjacent cells take their common endpoint and $s=h_{\mathrm{ord}}$.
In either case $z=t+s\zeta$ maps $[-1,1]$ onto the chosen interval
and $|\zeta|<4$ into $D(t,4h_{\mathrm{ord}})\subset D(t,r_{\mathrm{ord}})$
as in \eqref{s11:cells}.
Lemma~\ref{lem:ordered-scalar} applies to a prescribed difference
with $M_0=2$.
An estimate $e^{-H_{\mathrm{in}}}$ on a fraction $\sigma_0$ of
one cell extends to that cell and either neighbor with exponent
at least
\begin{equation}\label{s11:local}
          \frac{\cst_K H_{\mathrm{in}}}{1+\log(2/\sigma_0)}
\end{equation}
whenever the quotient exceeds a fixed constant depending on $K$.
Indeed the rescaled sample has length $\sigma_0h_{\mathrm{ord}}/s$,
equal to $2\sigma_0$ or $\sigma_0$. For $X=H_{\mathrm{in}}/(1+\log(2/\sigma_0))$,
$2\C e^{-\cst X}=\exp(\log(2\C)-\cst X)\le e^{-\cst X/2}$ once
$\cst X\ge2\log(2\C)$.

\subsection{Increasing the number of matches}
\begin{lemma}\label{lem:ordered}
Under the preceding hypotheses fix a pair $(i_0,j_0)$.
Suppose a measurable $A_{\mathrm{ord}}\subset I$ satisfies
\begin{equation}\label{s11:sample}
 |A_{\mathrm{ord}}|\ge e^{-\Rord},\qquad
 |p_{i_0}(t)-\widetilde p_{j_0}(t)|\le e^{-\Dord}
                           \quad(t\in A_{\mathrm{ord}}).
\end{equation}
For a constant $\C_K$ depending only on $K$, if
$\Dord\ge \C_K\Rord^{K+1}$, then
\begin{equation}\label{s11:ranks}
 \max_{t\in I}|p_{i_0}(t)-\widetilde p_{j_0}(t)|
      \le \exp\left(-\frac{\Dord}{\C_K\Rord^K}\right).
\end{equation}
If instead the estimate is given on a fraction $\sigma_0>0$
of one specified cell, the hypothesis on the exponent and the
conclusion hold with $\Dord$ replaced by
$\Dord/(1+\log(2/\sigma_0))$ after increasing $\C_K$.
\end{lemma}

\begin{proof}
Let $B$ be the set of all $d_Pd_Q$ pairs. For each
$1\le m\le \min(d_P,d_Q)$ consider
\begin{equation}\label{s11:symmetric}
 F_{m-1}=\sum_{\substack{U\subset B\\ |U|=m-1}}
         \prod_{(i,j)\in B\setminus U}(p_i-\widetilde p_j)^2 .
\end{equation}
Permuting either list permutes $B$ and its subsets of size $m-1$.
Thus $F_{m-1}$ is separately symmetric, hence a polynomial in the
coefficients by the fundamental theorem of symmetric polynomials.
This gives a single-valued holomorphic function on the whole disk.
Since $|p_i-\widetilde p_j|\le2$ pointwise,
\[
 |F_{m-1}|\le\binom{|B|}{m-1}4^{|B|-m+1}
 \le2^{K^2}4^{K^2}.
\]
Only the real diameter requires an ordering.

If at a point of $I$ the set $B_0$ of pairs within $e^{-H_{\mathrm{in}}}$
has size at least $m$, then $|B_0\setminus U|\ge m-(m-1)=1$ in
every term of \eqref{s11:symmetric}. Thus
\[
 0\le F_{m-1}\le\binom{|B|}{m-1}4^{|B|-m}e^{-2H_{\mathrm{in}}}
 \le 8^{K^2}e^{-2H_{\mathrm{in}}}.
\]
Conversely suppose $F_{m-1}\le e^{-H_{\mathrm{in}}}$. Arrange the
absolute differences as $d^{\mathrm{ord}}_1\le\cdots\le d^{\mathrm{ord}}_{|B|}$,
breaking ties arbitrarily. Deleting the first $m-1$ differences
and using nonnegativity of every summand on $I$ gives
\begin{equation}\label{s11:order}
 (d_m^{\mathrm{ord}})^{2(|B|-m+1)}
 \le\prod_{j=m}^{|B|}(d_j^{\mathrm{ord}})^2
 \le F_{m-1}\le e^{-H_{\mathrm{in}}}.
\end{equation}
Thus $d_m^{\mathrm{ord}}\le e^{-H_{\mathrm{in}}/(2K^2)}$.
The two implications allow the identities of the pairs to vary
during interpolation on the entire disk.

\emph{Initialization.}
For $m=1$, \eqref{s11:sample} gives $F_0\le 8^{K^2}e^{-2\Dord}$ on $A_{\mathrm{ord}}$.
Apply \eqref{s11:scalar} of Lemma~\ref{lem:ordered-scalar} to $8^{-K^2}F_0$.
Since $1+\log(2/|A_{\mathrm{ord}}|)\le1+\log2+\Rord\le3\Rord$,
\eqref{s11:order} gives on $I$
\begin{align*}
 (d_1^{\mathrm{ord}})^{2|B|}\le F_0
 &\le \C\,8^{K^2}e^{-2\cst\Dord/(3\Rord)}
 \le e^{-\cst\Dord/(3\Rord)},\\*
 d_1^{\mathrm{ord}}&\le e^{-\cst\Dord/(6K^2\Rord)}
\end{align*}
once $\cst\Dord/(3\Rord)\ge\log(\C\,8^{K^2})$. In some cell the
fraction $\sigma_0$ occupied by $A_{\mathrm{ord}}$ satisfies
\[
 \sigma_0=\max_{I'\ \mathrm{cell}}\frac{|I'\cap A_{\mathrm{ord}}|}{h_{\mathrm{ord}}}
 \ge\frac{\sum_{I'}|I'\cap A_{\mathrm{ord}}|}{\sum_{I'}h_{\mathrm{ord}}}
 =|A_{\mathrm{ord}}|/2\ge e^{-\Rord}/2 .
\]
Since $1+\log(2/\sigma_0)\le1+\log4+\Rord\le4\Rord$,
\eqref{s11:local} gives the same bound for the prescribed difference
throughout that cell, after decreasing $\cst_K$.

\emph{The step at multiplicity $m$.}
For $m>1$ the input to the step is one cell with $m$ fixed
pairs within $e^{-\Gamma_{m-1}}$ on the entire cell. There
$F_{m-1}\le 8^{K^2}e^{-2\Gamma_{m-1}}$. Since
$1+\log(2/h_{\mathrm{ord}})\le 1+\log400+b_{\mathrm{ord}}\Rord
=O_K(\Rord)$, interpolation of $8^{-K^2}F_{m-1}$ by \eqref{s11:scalar} of Lemma~\ref{lem:ordered-scalar} gives
\begin{equation}\label{s11:global}
 \max_I F_{m-1}\le \C\,8^{K^2} e^{-\cst_K\Gamma_{m-1}/\Rord}.
\end{equation}
By \eqref{s11:order}, for large enough $\C_K$,
\[
 (d_m^{\mathrm{ord}})^{2(|B|-m+1)}
 \le \exp\!\left(\log(\C\,8^{K^2})-\frac{\cst_K\Gamma_{m-1}}{\Rord}\right)
 \le \exp\!\left(-\frac{\cst_K\Gamma_{m-1}}{2\Rord}\right).
\]
Consequently
\[
 d_m^{\mathrm{ord}}\le
 \exp\left(-\frac{\cst_K\Gamma_{m-1}}{4(|B|-m+1)\Rord}\right)
 \le \exp\left(-\frac{\cst_K\Gamma_{m-1}}{4K^2\Rord}\right).
\]
Decreasing $\cst_K$, at least $m$ pairs at every point thus have
exponent $\cst_K\Gamma_{m-1}/\Rord$, including $m=1$ by initialization.

In a cell $I'$ let $A_U$ be the closed set where all pairs in
$U\subset B$, $|U|=m$, satisfy this estimate. Then
\[
 h_{\mathrm{ord}}=\left|\bigcup_U A_U\right|
 \le\sum_U |A_U|\le 2^{K^2}\max_U|A_U|.
\]
For a maximizing $U$, $\sigma_0=|A_U|/h_{\mathrm{ord}}\ge2^{-K^2}$.
By \eqref{s11:local} each of its $m$ differences extends to the cell
with exponent at least
\[
 \frac{\cst_K^{\,2}\Gamma_{m-1}}
 {\Rord(1+\log(2/\sigma_0))}
 \ge\frac{\cst_K^{\,2}}{1+(K^2+1)\log2}\frac{\Gamma_{m-1}}{\Rord},
\]
taking a common lower constant in the two estimates.
Choose $a'_K\in(0,1)$ below both the initialization constant for the
prescribed pair and the minimum of the last prefactors over $1\le m\le K$.
Mark every pair satisfying
\begin{equation}\label{s11:marks}
      |p_i-\widetilde p_j|\le
          \exp(-a'_K\Gamma_{m-1}/\Rord)
\end{equation}
throughout the cell. Each cell has at least $m$ marks. By the
initialization the prescribed pair is marked in the initial cell
at $m=1$. It remains marked there since the marking exponent in \eqref{s11:marks}
decreases by the factor $a_K/\Rord$ at each step.

\emph{Passage to the next step and termination.}
If a cell has more than $m$ marks, keep $m+1$ of them.
For distinct mark sets $U_1,U_2$ on adjacent cells, interchange
them if necessary so that $U_1\setminus U_2\ne\varnothing$. Then
$|U_1\cup U_2|=|U_2|+|U_1\setminus U_2|\ge m+1$.
Extend the first cell's marks to its neighbor by \eqref{s11:local}
with fraction one. On the second
cell the exponent for the extended pairs is at least
$\cst_K a'_K\Gamma_{m-1}/((1+\log 2)\Rord)$.
Thus, choosing $0<a_K\le a'_K\min(1,\cst_K/(1+\log 2))$, we obtain
in either case $m+1$ fixed pairs on one cell with exponent at least
\[
 \min\!\left(1,\frac{\cst_K}{1+\log2}\right)
       \frac{a'_K\Gamma_{m-1}}{\Rord}
 \ge \frac{a_K\Gamma_{m-1}}{\Rord}=\Gamma_m.
\]
Each increase requires at most one passage between adjacent cells.
All interpolation thresholds are met by fixing $\C_K$ last, since \eqref{s11:loss} gives
\[
 \frac{\Gamma_{m-1}}{\Rord}=\frac{\Gamma_m}{a_K}
 \ge\Gamma_K\ge a_K^K\C_K\Rord\qquad(1\le m\le K).
\]

Pairs $(i,j)$ and $(i,j')$ at accuracy $e^{-\Gamma_m}$ would give
\[
 e^{-\Rord}\le|\widetilde p_j-\widetilde p_{j'}|
 \le |\widetilde p_j-p_i|+|p_i-\widetilde p_{j'}|
 \le2e^{-\Gamma_m}<\tfrac23 e^{-\Rord}\qquad(j\ne j').
\]
For two pairs $(i,j),(i',j)$ with $i\ne i'$ the same inequality
would read $e^{-\Rord}\le |p_i-p_{i'}|\le 2e^{-\Gamma_m}$.
Thus any collection of pairs at this accuracy uses distinct indices in each list.
An increase is therefore impossible at $m=\min(d_P,d_Q)$. At or
before that step every cell has exactly $m$ marks and adjacent mark
sets coincide. The prescribed pair is then marked throughout $I$ with
exponent at least
\[
 a'_K\Gamma_{m-1}/\Rord\ge\Gamma_m\ge\Gamma_K
 =a_K^K\Dord/\Rord^K\ge\Dord/(\C_K\Rord^K)
\]
on increasing $\C_K$. For the alternative hypothesis, local
interpolation on the specified cell by \eqref{s11:local} gives
$\Gamma_0=\cst_K\Dord/(1+\log(2/\sigma_0))$. Interpolate $F_0$
from that cell by Lemma~\ref{lem:ordered-scalar} as in \eqref{s11:global}
using $1+\log(2/h_{\mathrm{ord}})=O_K(\Rord)$ from \eqref{s11:cells}. The resulting
pointwise estimate starts the argument at $m=1$ with the
prescribed pair already marked on the specified cell. The final exponent is
\[
 \left(\frac{a_K}{\Rord}\right)^K\Gamma_0
 =\frac{a_K^K\cst_K\Dord}{\Rord^K(1+\log(2/\sigma_0))},
\]
which gives the claim on increasing $\C_K$.
\end{proof}

\subsection{The positive side of the crossing}
Use the two short intervals of \eqref{eq:incoming}. For each
selected monic polynomial use the variables $t=h/\rwin$ and $u=w-E_k$.
The counting contour in \eqref{s9:moments} was valid up to $5\rwin$.
For $|t|<4$ we have $|h|=\rwin|t|<4\rwin<5\rwin$, so the coefficients
are holomorphic and every shifted root satisfies
$|u|<\rwin^{1/2}<1$. Each component contains the corresponding
occurrence, so both degrees lie between $1$ and $K$. By
\eqref{cross:spacing} we may take
$\Rord=\C_E\Tgap$ with $\C_E$ large. For \eqref{eq:incoming},
\[
 \frac{|A_-|}{\rwin}\ge\tfrac13>e^{-\Rord},\qquad
 \Dord=\cst_E\Tgap^{\Dgap}.
\]
Since $\Tgap\ge q^2$ and $\Dgap>4K+20$,
\[
 \frac{\Dord}{\C_K\Rord^{K+1}}
 =\frac{\cst_E}{\C_K\C_E^{K+1}}\Tgap^{\Dgap-K-1}\to\infty,\qquad
 \Tgap^{\Dgap-K-2}\ge q^{2(\Dgap-K-2)}\to\infty .
\]
Thus for large $N$
\begin{equation}\label{s11:powers}
 \Dord\ge\C_K\Rord^{K+1},\qquad
 \frac{\Dord}{\C_K\Rord^K}
 =\frac{\cst_E}{\C_K\C_E^K}\Tgap^{\Dgap-K}\ge 2\Tgap^2 .
\end{equation}
Lemma~\ref{lem:ordered} applies to the two prescribed negative-side
ranks, even if other pairs agree at the same time. By \eqref{s11:ranks} and \eqref{s11:powers} the two roots
at those ranks are within $e^{-2\Tgap^2}$ on the interval $I_+$ of \eqref{s9:sides}.

Let $(m,d_1)$ and $(m',d_2)$ be the occurrences at those ranks
on $I_+$ in the main and translated short intervals. In the main
list, $m$ is paired with $l$ under reversal of the velocity order by \eqref{s9:velocity} and \eqref{s9:relative}.
Indeed, if $l$ has rank $r_{\mathrm{main}}$ on $I_-$ in a list
of length $d_{\mathrm{main}}$, then $m$ has rank $r_{\mathrm{main}}$
on $I_+$ and $d_{\mathrm{main}}+1-r_{\mathrm{main}}$ on $I_-$.
The translated list has its own length and prescribed rank.
By \eqref{cross:precision}, the cost of the two cuts divided by
$e^{-2\Tgap^2}$ is at most
$2\exp[-\Tgap^2(\cst_E\Tgap^{\Dgap-2}-2)]=o(1)$.
The corresponding long roots therefore satisfy
\begin{equation}\label{eq:right}
 |w_{0,m,d_1}^{\mathrm{lg}}(h)-w_{\mu,m',d_2}^{\mathrm{lg}}(h)|
 \le e^{-2\Tgap^2}+2e^{-\cst_E\Tgap^{\Dgap}}
 \le e^{-\Tgap^2}\qquad(h\in I_+).
\end{equation}
It remains to determine the edge at $m$, since rank alone
does not provide a translation at the original energy $E$.

\subsection{Returning the two physical roots to the central energy}
The new displacement is $s'=s_\sigma+d_2-d_1$.
By the component counts in \eqref{s9:count}, each comparison level
on $I_+$ is within $e^{-\cst_E S^2}$ of its long root. Thus by \eqref{eq:right},
\begin{equation}\label{s11:levels}
 |\ell_{\mu,m',d_2}(h)-\ell_{0,m,d_1}(h)|
 \le 2e^{-\cst_E S^2}+e^{-\Tgap^2}
 \le e^{-\cst_E S^2/2}\qquad(h\in I_+)
\end{equation}
since $S^2=o(\Tgap^2)$ by \eqref{s11:scales}.
Since $\lambda_m'$ has fixed sign and is bounded away from zero,
the real interval $I_w=\ell_{0,m,d_1}(I_+)$ satisfies
\[
 |I_w|=\int_{\rwin/2}^{\rwin}
 |\lambda_m'(y+d_1\alpha+h)|\,\dd h\ge\cst_E\rwin/2 .
\]
For $w=\ell_{0,m,d_1}(h)$ and
$w'=\ell_{\mu,m',d_2}(h)$ the inverse charts applied to \eqref{s9:level} give
\begin{align}
 f_{m'}(w')-f_m(w)&\equiv
 (y+s_\sigma\alpha+d_2\alpha+h)-(y+d_1\alpha+h) \notag\\*
 &\equiv(s_\sigma+d_2-d_1)\alpha\pmod1 . \label{s11:phase}
\end{align}
Both levels lie within $O_E(\rwin)$ of $E_k$ in the domain of
$f_{m'}$. Using \eqref{s11:levels} and the integer $r$ in \eqref{s11:phase},
we have for $w\in I_w$, with a reduced rate,
\begin{align}
 g(w)&=f_{m'}(w)-f_m(w)-s'\alpha-r=\int_{w'}^w f_{m'}'(t)\,\dd t, \notag\\*
 |g(w)|&\le\C_E|w-w'|\le e^{-\cst_E S^2}. \label{s11:difference}
\end{align}
Since this bound is less than $1/2$, the integer is unique and
constant by continuity on $I_w$.

By the incidence condition in \eqref{cross:gap} and the bound in \eqref{s9:location},
\begin{equation}\label{s11:range}
 \max(|w-E|,|w'-E|)
 \le |E_k-E|+\rwin^4+\C_E\rwin=o(N^{-\xi}).
\end{equation}
Thus the convex hull of $I_w$ and $E$ has diameter $o(N^{-\xi})$.
Both reference indices are $O_E(S^2)$, so by \eqref{s5:radius} the radius $\rhol$ in
\eqref{germs:u} of Lemma~\ref{lem:germs} is at least $\cst_E(1+S^2)^{-42}=N^{-o(1)}$,
independently of $s'$. On the convex hull determined by \eqref{s11:range}, the real derivative $g'$
either vanishes identically or keeps its sign with
$0.9|g'(E)|\le|g'(w)|\le1.1|g'(E)|$. By \eqref{s11:difference} on
$I_w=[w_-,w_+]$ and $|I_w|\ge\cst_E e^{-\Hwin}$,
\begin{align}
 0.9|g'(E)|\,|I_w|&\le\int_{w_-}^{w_+}|g'(t)|\,\dd t
     =|g(w_+)-g(w_-)|\le2e^{-\cst_E S^2}, \notag\\*
 |g(E)|&\le e^{-\cst_E S^2}
            +1.1|g'(E)|\operatorname{dist}(E,I_w) \notag\\*
       &\le e^{-\cst_E S^2}\left(1+\frac{3\operatorname{dist}(E,I_w)}{|I_w|}\right)
        \le\C_E e^{-\cst_E S^2+\Hwin}\le e^{-\cst'_E S^2}. \label{s11:center}
\end{align}
Here $1.1\cdot2/0.9<3$ and $\Hwin/S^2\le S^{-3/5}$ by \eqref{s9:scales}.
The bound determines the phase centers. The edge threshold requires
an estimate on the physical levels.

Recenter $J_0,J_\mu$ at $d_1,d_2$ respectively, using the following analogue of the phases in \eqref{s10:phases}
\begin{align}
 (x_{\mathrm c}^{(1)},x_{\mathrm c}^{(2)})
    &=(X_m,X_m+s'\alpha), \notag\\*
 (x_{\mathrm{ev}}^{(1)},x_{\mathrm{ev}}^{(2)})
    &=(y+d_1\alpha,y+(s_\sigma+d_2)\alpha). \label{s11:phases}
\end{align}
By \eqref{anchors:comparison} of Lemma~\ref{lem:anchors} and the bound on $g(E)$ in \eqref{s11:center},
\[
 \|X_{m'}-X_m-s'\alpha\|_\T
 \le |X_{m'}-f_{m'}(E)|+|g(E)|+|f_m(E)-X_m|
 \le e^{-\cst_E S^2}
\]
after reducing the rate. The centers are within $2N^{-13b_0}$ of their
respective group phases by \eqref{assign:chart}. In compatible
lifts the two event offsets agree by the choice of $s'$. Incidence in \eqref{cross:gap} together with \eqref{s9:location} gives
\begin{align}
 x_{\mathrm{ev}}^{(2)}-x_{\mathrm c}^{(2)}
 &= y+(s_\sigma+d_2)\alpha-(X_m+s'\alpha) \notag\\*
 &=x_{\mathrm{ev}}^{(1)}-x_{\mathrm c}^{(1)}
   =y+d_1\alpha-X_m, \notag\\*
 |y+d_1\alpha-X_m|
 &\le\C_E\bigl(\rwin^4+|E_k-E|+e^{-\cst_E S^2}\bigr)
 =o(N^{-\xi}). \label{s11:offsets}
\end{align}
In particular each event phase is within $N^{-12b}$ of its group phase since
$12b<\xi$ by \eqref{s10:exponents}. The positions have modulus below
$2\Tgap<N^{a/2}$ by \eqref{s9:position} and \eqref{eq:test-scales} and distance at least $N^a/10$ from the ends as in \eqref{s6:recentering}.
The recentered intervals lie in $[-N^a,N^a]$ and translation
preserves the admissibility of the cuts and signs. Thus the same
physical matrices satisfy the hypotheses of
both Lemmas~\ref{lem:anchors} and~\ref{lem:puncture-apply}.

Take $z=N^\xi(y+d_1\alpha+h-X_m)$. On $I_+$ remove the open
neighborhoods of radius $e^{-S^2}$ of the new hole centers in $z$.
By \eqref{s10:removed} the loss in $h$ is at most
$2N^{\C_E-\xi}e^{-S^2}=o(\rwin)$. Since $|z|\le
N^\xi(o(N^{-\xi})+\rwin)=o(1)$ by \eqref{s11:offsets}, the compact
sample lies in $[-2,2]$. The Jacobian $\dd z/\dd h=N^\xi$ gives
\[
 s_{\mathrm{sam}}\ge N^\xi(\rwin/2-2N^{\C_E-\xi}e^{-S^2})
 \ge N^\xi\rwin/4\ge\rwin/4 .
\]
By \eqref{puncture:labels} of Lemma~\ref{lem:puncture-apply} and \eqref{cross:gap} the two newly selected branches
$\Lambda_1,\Lambda_2$ satisfy on this sample, as in \eqref{s10:incident},
\[
 |\Lambda_j(z)-E_k|\le e^{-\cst_E S^2}+\rwin^4+\C_E\rwin
 <\rwin^{1/2}\qquad(j=1,2).
\]
Thus each branch lies inside the counting contour for its long
interval. Since the incident levels on $I_+$ are separated by
$\rwin N^{-o(1)}\gg e^{-\cst_E S^2}$ by \eqref{s9:relative}, the component counts in \eqref{s9:count}
identify the branches with the respective long roots of
\eqref{eq:right}. Hence $|\Lambda_1-\Lambda_2|\le e^{-\Tgap^2}$
on the sample.

Since $-\log s_{\mathrm{sam}}\le\Hwin+\log4\le S^{7/5}+\log4
\le S^{3/2}$, we have $s_{\mathrm{sam}}\ge e^{-S^{3/2}}$.
Also zero is at distance
at least $N^{-\C_E}>e^{-S^2}$ from every new hole center by Lemma~\ref{lem:puncture-apply} (see \eqref{s10:holes}).
Apply Lemma~\ref{lem:real-set} in the form \eqref{puncture:two-way} at zero with
$p_{\mathrm{sam}}=3/2$, $\ell_{\mathrm{hole}}=2$ and
$H_{\mathrm{tr}}=\Tgap^2$. Since
$\log(16/s_{\mathrm{sam}})\le\Hwin+\log 64\le2\Hwin$, we obtain,
with $2\cst_E$ denoting the rate in the lemma,
\begin{equation}\label{s11:transfer}
 |\Lambda_1(0)-\Lambda_2(0)|
 \le M_{\mathrm{tr}}\exp\left(-\frac{2\cst_E\Tgap^2}{\Hwin+\log64}\right)
 \le\C_E\exp(-\cst_E\Tgap^2/\Hwin).
\end{equation}
For $j=1,2$ let $u^{(j)}=x_{\mathrm c}^{(j)}$ from \eqref{s11:phases} and take
$(i_1,i_2)=(m,m')$, $(J^{(1)},J^{(2)})=(J_0,J_\mu)$.
As in \eqref{s10:window}, use \eqref{puncture:labels} of Lemma~\ref{lem:puncture-apply}, \eqref{assign:chart} and the bound on $|\lambda_{i_j}'|$ in \eqref{s6:slopes} to obtain
\begin{align*}
 |\Lambda_j(0)-E|
 &\le e^{-\cst_E S^2}+\C_E|u^{(j)}-f_{i_j}(E)|\\
 &\le e^{-\cst_E S^2}+\C_E(N^{-13b_0}+N^{-c_0})<N^{-12b_0}.
\end{align*}
Lemma~\ref{lem:anchors} lists all the eigenvalues in this window,
so $\Lambda_j(0)=\lambda_{i_*}^{J^{(j)}}(u^{(j)})$ for some $i_*$
in the group of $i_j$. If $i_*\ne i_j$, the central separation \eqref{s6:level-gap} and \eqref{s6:branch} give, as in \eqref{s10:identification},
\begin{align*}
 e^{-\C_E S}&\le|\lambda_{i_*}(u^{(j)})-\lambda_{i_j}(u^{(j)})|\\
 &\le|\lambda_{i_*}(u^{(j)})-\Lambda_j(0)|+
     |\Lambda_j(0)-\lambda_{i_j}(u^{(j)})|
 \le 2e^{-\cst_E S^2},
\end{align*}
which is impossible. Thus $\Lambda_j(0)=\lambda_{i_j}^{J^{(j)}}(u^{(j)})$.
By \eqref{anchors:both} of Lemma~\ref{lem:anchors} at $u^{(1)}=X_m$,
$|\Lambda_1(0)-E|\le e^{-\cst_E N^a}$.
Combining \eqref{s11:transfer} with the lower bound of \eqref{anchors:both} at $u^{(2)}=X_m+s'\alpha$
therefore gives
\begin{align}
 \|X_{m'}-X_m-s'\alpha\|_\T
 &\le\C_E\big(|\Lambda_2(0)-E|+e^{-\cst_E N^a}\big) \notag\\*
 &\le\C_E\bigl(2e^{-\cst_E N^a}+|\Lambda_2(0)-\Lambda_1(0)|\bigr) \notag\\*
 &\le\C_E\bigl(e^{-\cst_E N^a}+e^{-\cst_E\Tgap^2/\Hwin}\bigr)
 \le e^{-N^\xi}. \label{s11:displacement}
\end{align}
Indeed $\Tgap^2\ge N^{8\xi}$, $\Hwin=N^{o(1)}$ and $a>\xi$ give
\begin{align*}
 \frac{\min(N^a,\Tgap^2/\Hwin)}{N^\xi}
 &\ge \min\big(N^{a-\xi},N^{7\xi-o(1)}\big)\longrightarrow\infty,\\*
 2\C_E e^{N^\xi-\cst_E\min(N^a,\Tgap^2/\Hwin)}&=o(1).
\end{align*}

By \eqref{s8:lengths}, \eqref{eq:test-scales} and $3\beta/10<\kappa$,
\[
 |d_2-d_1|\le4\Tgap<q^A\le N^{3\beta/10}=o(N^\kappa).
\]
For $\sigma=+1$ the displacement in \eqref{s11:displacement} is
$s'=n+t_e+d_2-d_1$. By \eqref{s7:edge-loss} and \eqref{s8:xi},
\[
 \frac{|t_e\pm(d_2-d_1)|}{N^\kappa}
 \le\frac{|t_e|}{N^\kappa}+N^{3\beta/10-\kappa}=o(1),
 \qquad 0<\xi<\beta.
\]
Stability of \eqref{bridge:edge} in \eqref{s7:stability} yields $m\to m'$.
For $\sigma=-1$ reverse the labels in \eqref{s11:displacement}. Then
\[
 -s'=n+t_e+d_1-d_2,\qquad
 \|X_m-X_{m'}-(-s')\alpha\|_\T=\|X_{m'}-X_m-s'\alpha\|_\T\le e^{-N^\xi},
\]
so stability gives $m'\to m$.
Thus every source is paired to a source and every target to a
target. All comparisons at the test used the same main short
interval and the same two orders. In particular, if $l$ is both
a source and a target, both comparisons give the same partner $m$
in the main list. The two rank correspondences together with \eqref{s9:hit} therefore establish
the crossing rule for every test.
Lemma~\ref{lem:colours} now excludes
all edges, contradicting \eqref{bridge:initial}. Thus neither a
failure of exponential decay nor an unbounded sequence of
\hyperlink{rate:peak}{local maxima} is possible. In particular,
for each $E\in G_{\mathrm{spec}}$, every phase $x$ and every nonzero
polynomially bounded solution $u$, there exists $J_u\ge1$ such that
we have the \hypertarget{rate:escape}{strict inequality}
\[
 |u_i|<\max_{|l|\le\lfloor |i|^{1/4}\rfloor}|u_{i+l}|
                   \qquad (|i|\ge J_u).
\]
Indeed $l=0$ is allowed and equality would be a local maximum even
in the presence of ties. No uniformity in $J_u$ is needed.

\subsection{Spectral conclusion}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Fix $E\in G_{\mathrm{spec}}$ and choose one member $K_{\mathrm{vel}}$
of the cover in \eqref{s2:uniform} containing $E$. Abbreviate
$L=L(E)>0$, $\sigma_{\mathrm{av}}=1/(4(1+\tau))$ and
$\delta_{\mathrm{rate}}=\sigma_{\mathrm{av}}/4$. We first quantify the
convergence of $L_m(E)$ by adding a site at each end of a transfer
interval. Let $\Phi_m=mL_m(E)$ for $m\ge1$.

At phase $x$ let
\[
 T=M_m(x,E),\qquad A_+=A(x+m\alpha,E),\qquad A_-=A(x-\alpha,E).
\]
Continuity and $\det A=1$ give
$1\le K_{\mathrm{tr}}:=\sup_{y\in\T}\max\{\|A(y,E)\|,\|A(y,E)^{-1}\|\}<\infty$.
The singular values of $T$ are $t=\|T\|\ge1$ and $t^{-1}$ since
their product is $|\det T|=1$. The singular value decomposition
gives orthonormal bases $(a_1,a_2)$ and $(b_1,b_2)$ such that
\[
 T/t=P+R,\qquad P=a_1b_1^*,\qquad R=t^{-2}a_2b_2^*,\qquad
 \|R\|_{\mathrm{HS}}^2=t^{-4}\|a_2\|^2\|b_2\|^2=t^{-4}.
\]
For $X\in\{\mathrm{Id},A_+\}$ and $Y\in\{\mathrm{Id},A_-\}$,
multiplication by the inverses gives, for $Z=P,T/t$,
\[
 1\le\|Z\|_{\mathrm{HS}}
 \le\|X^{-1}\|\,\|XZY\|_{\mathrm{HS}}\,\|Y^{-1}\|
 \le K_{\mathrm{tr}}^2\|XZY\|_{\mathrm{HS}} .
\]
Let $p_{XY}=\|X(T/t)Y\|_{\mathrm{HS}}$ and $q_{XY}=\|XPY\|_{\mathrm{HS}}$.
The reverse triangle inequality and the mean value theorem give
\begin{align*}
 |p_{XY}-q_{XY}|&\le\|XRY\|_{\mathrm{HS}}
        \le\|X\|\,\|R\|_{\mathrm{HS}}\,\|Y\|
        \le K_{\mathrm{tr}}^2t^{-2},\\*
 |\log p_{XY}-\log q_{XY}|&\le
 \frac{|p_{XY}-q_{XY}|}{\min(p_{XY},q_{XY})}\le K_{\mathrm{tr}}^4t^{-2}.
\end{align*}
The rank-one term separates the two endpoints, since
\[
 q_{XY}^2=\sum_{r,s}|(Xa_1)_r|^2|(Y^*b_1)_s|^2
     =\|Xa_1\|^2\|Y^*b_1\|^2 .
\]
Consequently
\[
 \log\|XTY\|_{\mathrm{HS}}
 =\log t+\log\|Xa_1\|+\log\|Y^*b_1\|+r(X,Y),
 \qquad |r(X,Y)|\le K_{\mathrm{tr}}^4t^{-2}.
\]
In the mixed difference each of the first three terms cancels. Thus
\begin{align*}
 \left|\log\frac{\|A_+TA_-\|_{\mathrm{HS}}\,\|T\|_{\mathrm{HS}}}
                    {\|A_+T\|_{\mathrm{HS}}\,\|TA_-\|_{\mathrm{HS}}}\right|
 &=|r(A_+,A_-)+r(\mathrm{Id},\mathrm{Id})
       -r(A_+,\mathrm{Id})-r(\mathrm{Id},A_-)|\\*
 &\le 4K_{\mathrm{tr}}^4t^{-2}.
\end{align*}
By \eqref{s1:transfer} the products are
\begin{align*}
 A_+TA_-&=M_{m+2}(x-\alpha,E), & T&=M_m(x,E),\\*
 A_+T&=M_{m+1}(x,E), & TA_-&=M_{m+1}(x-\alpha,E).
\end{align*}
Translation invariance therefore gives
\[
 \int_\T\log\frac{\|A_+TA_-\|_{\mathrm{HS}}\,\|T\|_{\mathrm{HS}}}
                  {\|A_+T\|_{\mathrm{HS}}\,\|TA_-\|_{\mathrm{HS}}}\,\dd x
 =\Phi_{m+2}+\Phi_m-2\Phi_{m+1}.
\]
Only the transfer norms are integrated, so no choice of singular
vectors depending measurably on $x$ is required.

Off $\mathcal B_m(E)$ the \hyperlink{rate:arcs}{lower transfer bound}
following \eqref{s2:mean} and $L_m(E)\ge L$ give
\begin{align*}
 \log t&\ge\log\|T\|_{\mathrm{HS}}-\tfrac12\log 2\\*
 &\ge m\big(L-\C_E m^{-\sigma_{\mathrm{av}}}-(\log 2)/(2m)\big)\ge mL/2
\end{align*}
for all large $m$, since $\|T\|_{\mathrm{HS}}^2=t^2+t^{-2}\le2t^2$.
On $\mathcal B_m(E)$ we use $t^{-2}\le1$. Writing
$\Delta\Phi_m=\Phi_{m+1}-\Phi_m$, we obtain
\begin{align*}
 |\Delta^2\Phi_m|
 &\le 4K_{\mathrm{tr}}^4\int_\T t^{-2}\,\dd x
 \le4K_{\mathrm{tr}}^4\big(e^{-mL}+|\mathcal B_m(E)|\big)\\*
 &\le\C_E\big(e^{-mL}+e^{(3/2)\log m-m^{\sigma_{\mathrm{av}}}}\big)
 \le\C_E e^{-\cst_E m^{\sigma_{\mathrm{av}}}}.
\end{align*}
Indeed $mL/m^{\sigma_{\mathrm{av}}}=Lm^{1-\sigma_{\mathrm{av}}}\to\infty$ and
$(3/2)\log m=o(m^{\sigma_{\mathrm{av}}})$. Enlarging $\C_E$ includes $m\ge1$.

For large $k$, $\cst_E k^{\sigma_{\mathrm{av}}}/2\ge4\log(k+1)$ gives
$(k+1)e^{-\cst_E k^{\sigma_{\mathrm{av}}}/2}\le(k+1)^{-3}$.
Hence $\Delta\Phi_m=\Delta\Phi_1+\sum_{k=1}^{m-1}\Delta^2\Phi_k$
converges, say to $\lambda$. Its Ces\`aro means identify the limit,
\[
 \lambda=\lim_{m\to\infty}
 \left(\frac{\Phi_1}{m}+\frac1m\sum_{r=1}^{m-1}\Delta\Phi_r\right)
 =\lim_{m\to\infty}L_m(E)=L .
\]
Since $\Delta\Phi_r-L=-\sum_{k\ge r}\Delta^2\Phi_k$, summing again gives
\begin{align*}
 \sum_{r\ge m}|\Delta\Phi_r-L|
 &\le\sum_{r\ge m}\sum_{k\ge r}|\Delta^2\Phi_k|
 =\sum_{k\ge m}(k-m+1)|\Delta^2\Phi_k|\\*
 &\le\C_E e^{-\cst_E m^{\sigma_{\mathrm{av}}}/2}\sum_{k\ge1}(k+1)e^{-\cst_E k^{\sigma_{\mathrm{av}}}/2}.
\end{align*}
Thus $b_E=\Phi_1-L+\sum_{r\ge1}(\Delta\Phi_r-L)$ is finite and
\[
 |\Phi_m-mL-b_E|
 =\left|\sum_{r\ge m}(\Delta\Phi_r-L)\right|
 \le\C_E e^{-\cst_E m^{\sigma_{\mathrm{av}}}/2}.
\]

\hypertarget{rate:upper}{Combining} this estimate with the \hyperlink{rate:arcs}{upper transfer bound}
gives, uniformly in $y$ for $s\ge s_0(E)$,
\begin{align*}
 \log\|M_s(y,E)\|_{\mathrm{HS}}
 &\le sL_s(E)+\C_E s^{1-\sigma_{\mathrm{av}}}\\*
 &\le sL+|b_E|+\C_E e^{-\cst_E s^{\sigma_{\mathrm{av}}}/2}+\C_E s^{1-\sigma_{\mathrm{av}}}
 \le sL+\C_E s^{1-\sigma_{\mathrm{av}}}.
\end{align*}
For $1\le s<s_0(E)$ the bound
\[
 \log\|M_s(y,E)\|_{\mathrm{HS}}\le\tfrac12\log2+s\log K_{\mathrm{tr}}
 \le \big(\tfrac12\log2+s_0(E)^{\sigma_{\mathrm{av}}}\log K_{\mathrm{tr}}\big)s^{1-\sigma_{\mathrm{av}}}
\]
extends the uniform estimate to every $s\ge1$ after enlarging $\C_E$.

We use the lengths of the two cofactors to retain the rate per
unit distance. Fix a phase $x$ and a large integer $m$. For each
site $i$ take
\[
 h_i=i+1-\lfloor m/2\rfloor,\qquad k_i=h_i+m-1,\qquad
 I_{\mathrm{exc}}=\{i\in\Z:x+h_i\alpha\in\mathcal B_m(E)\}.
\]
Since $h_{i+1}=h_i+1$, the \hyperlink{rate:visits}{orbit count}
with $A_0=5$ gives
\[
 \#(I_{\mathrm{exc}}\cap I)\le\C_E m^{3/2}
 \quad\text{for every integer interval }I\text{ with }|I|\le m^5 .
\]
The set $I_{\mathrm{exc}}$ depends on $E,x,m$ alone. To retain $L$ in
the exponent we use the transfer norm before the fixed loss in
\eqref{vp:cut}. For $i\notin I_{\mathrm{exc}}$ choose a largest entry in modulus
of $M_m(x+h_i\alpha,E)$. By \eqref{s2:dirichlet} it gives an interval
$J=[a,b]=[h_i+\nu_-,k_i-\nu_+]$, $\nu_\pm\in\{0,1\}$, with
\[
 |D_{a,b}|\ge\tfrac12\|M_m(x+h_i\alpha,E)\|_{\mathrm{HS}}
        \ge\tfrac12\exp\big(mL-\C_E m^{1-\sigma_{\mathrm{av}}}\big).
\]
Here the last inequality uses the lower estimate outside
$\mathcal B_m(E)$. Let $z_-=a-1$, $z_+=b+1$ and $d_\pm=|z_\pm-i|$.
For $m\ge12$ we have
\begin{align*}
 d_-&=\lfloor m/2\rfloor-\nu_-,&
 d_+&=\lceil m/2\rceil+1-\nu_+,\\*
 m/3&\le \lfloor m/2\rfloor-1\le d_\pm,&
 d_\pm&\le\lceil m/2\rceil+1\le m .
\end{align*}
In particular $i\in J$. For $G=(E-H_{x,J}^{(0,0)})^{-1}$ and an
exact solution, \eqref{s2:green-action} and \eqref{s2:green} give
\begin{align*}
 |u_i|&=|G_{i,a}u_{z_-}+G_{i,b}u_{z_+}|
       \le c_-|u_{z_-}|+c_+|u_{z_+}|,\\*
 c_-&=|G_{i,a}|=\frac{|D_{i+1,b}|}{|D_{a,b}|},\qquad
 c_+=|G_{i,b}|=\frac{|D_{a,i-1}|}{|D_{a,b}|}.
\end{align*}
The numerator lengths $s_\pm$ satisfy
\begin{align*}
 s_-&=b-i=d_+-1=|J|-(i-a+1)=|J|-d_-,\\*
 s_+&=i-a=d_--1=|J|-(b-i+1)=|J|-d_+ .
\end{align*}
Thus $m/3-1\le s_\pm\le m$ and $s_\pm-m=-d_\pm-(m-|J|)$.
Applying the \hyperlink{rate:upper}{uniform transfer estimate} to
the first entry in \eqref{s2:dirichlet} for each numerator yields
\begin{align*}
 c_\pm
 &\le 2\exp\!\left((s_\pm-m)L+\C_E(s_\pm^{1-\sigma_{\mathrm{av}}}+m^{1-\sigma_{\mathrm{av}}})\right)\\*
 &\le 2\exp\!\left(-Ld_\pm-(m-|J|)L+2\C_E m^{1-\sigma_{\mathrm{av}}}\right)\\*
 &\le 2\exp\!\left(-Ld_\pm+2\C_E m^{1-\sigma_{\mathrm{av}}}\right).
\end{align*}
If $u_i\ne0$, choose a sign with $c_\pm|u_{z_\pm}|\ge |u_i|/2$.
Then $c_\pm>0$. With $z=z_\pm$ and $d=d_\pm$,
\begin{align*}
 \log\frac{|u_z|}{|u_i|}
 &\ge-\log(2c_\pm)\ge Ld-2\C_E m^{1-\sigma_{\mathrm{av}}}-\log4,\\*
 \frac{2\C_E m^{1-\sigma_{\mathrm{av}}}+\log4}{d}
 &\le6\C_E m^{-\sigma_{\mathrm{av}}}+\frac{3\log4}{m}\le(6\C_E+3\log4)m^{-\sigma_{\mathrm{av}}}.
\end{align*}
With $\C'_E=6\C_E+3\log4$ we have obtained at each nonexceptional
site with $u_i\ne0$ a step satisfying
\[
 m/3\le |z-i|\le m,\qquad
 |u_z|\ge e^{L_{\mathrm{step}}|z-i|}|u_i|,\qquad
 L_{\mathrm{step}}=L-\C'_E m^{-\sigma_{\mathrm{av}}}.
\]

Now let $u$ be any nonzero polynomially bounded solution at $(x,E)$.
For $u_j\ne0$ and $N=|j|$ large take
\[
 m=\lfloor N^{1/4}\rfloor,\qquad
 D_N=\{i\in\Z:\lceil\sqrt N\rceil\le |i|\le 2N\}.
\]
Here $m$ is the transfer length and $m^{3/2}$ bounds the number
of exceptional sites up to a constant. The inner boundary and the
total allowance for exceptional steps have the respective orders
$N^{1/2}$ and $m^{3/2}N^{1/4}$. In the notation of \eqref{s2:orders},
\[
 1\prec m\prec m^{3/2}\prec N^{1/2}\prec m^{3/2}N^{1/4}
 \prec N^{1-\delta_{\mathrm{rate}}}\prec N,
 \qquad \tfrac58<1-\delta_{\mathrm{rate}}<1 .
\]
Indeed $N^{1/4}/2\le m\le N^{1/4}$ for $N\ge16$ and
$0<\delta_{\mathrm{rate}}\le1/32$. Increasing $N$ for the fixed solution, we have
\[
 \frac{4N+1}{m^5}\le 32(4+N^{-1})N^{-1/4}\longrightarrow0,\qquad
 \lceil\sqrt N\rceil\ge J_u,\qquad
 \C'_E m^{-\sigma_{\mathrm{av}}}\le 2^{\sigma_{\mathrm{av}}}\C'_E N^{-\delta_{\mathrm{rate}}}\le L/2 .
\]
In particular one exceptional set suffices on the entire interval
$[-2N,2N]$.

Start at $i_0=j$. While $i_r\in D_N$, take $i_{r+1}=z$ as above
if $i_r\notin I_{\mathrm{exc}}$. Otherwise take a maximizing site in
the \hyperlink{rate:escape}{strict inequality} at $i_r$. Writing
$d_r=|i_{r+1}-i_r|$, we have
\[
 \begin{array}{lll}
  i_r\notin I_{\mathrm{exc}}:
   &m/3\le d_r\le m,&
       |u_{i_{r+1}}|\ge e^{L_{\mathrm{step}} d_r}|u_{i_r}|>|u_{i_r}|,\\
  i_r\in I_{\mathrm{exc}}:
   &1\le d_r\le(2N)^{1/4},&
       |u_{i_{r+1}}|>|u_{i_r}|.
 \end{array}
\]
Here $L_{\mathrm{step}}\ge L/2>0$. The moduli are positive and strictly
increasing, so no site is visited twice. There is therefore a first
exit $i_{r_*}\notin D_N$ with $1\le r_*\le\#D_N$.

Every step has length at most $(2N)^{1/4}$. Moreover, either
$|i_{r_*}|<\lceil\sqrt N\rceil$ or $|i_{r_*}|>2N$, whence
\[
 |i_{r_*}|\le 2N+(2N)^{1/4}\le3N,\qquad
 |i_{r_*}-j|\ge\big||i_{r_*}|-N\big|\ge N-\lceil\sqrt N\rceil .
\]
Let $\mathcal J=\{0\le r<r_*:i_r\in I_{\mathrm{exc}}\}$. Counting
starting sites includes the last step even if it is exceptional.
Since $4N+1\le m^5$, injectivity of $r\mapsto i_r$ gives
\begin{align*}
 \sum_{r\in\mathcal J}d_r
 &\le (2N)^{1/4}\#(I_{\mathrm{exc}}\cap[-2N,2N])\\*
 &\le\C_E(2N)^{1/4}m^{3/2}
 \le 2^{1/4}\C_E N^{1/4+3/8}=2^{1/4}\C_E N^{5/8},\\*
 \sum_{\substack{0\le r<r_*\\ r\notin\mathcal J}}d_r
 &\ge\left|\sum_{r=0}^{r_*-1}(i_{r+1}-i_r)\right|
          -\sum_{r\in\mathcal J}d_r
 \ge N-\lceil\sqrt N\rceil-\C_E N^{5/8}.
\end{align*}
No monotonicity of the positions is needed. The logarithmic
gains at indices in $\mathcal J$ are positive. Dropping them and
using $|u_{i_{r_*}}|\le\C_u(1+3N)^{d_u}$ gives
\begin{align*}
 \log|u_j|
 &=\log|u_{i_{r_*}}|-\sum_{r=0}^{r_*-1}\log\frac{|u_{i_{r+1}}|}{|u_{i_r}|}\\*
 &\le\log\C_u+d_u\log(1+3N)
    -L_{\mathrm{step}}\big(N-\lceil\sqrt N\rceil-\C_E N^{5/8}\big)\\*
 &\le -NL+\C'_E Nm^{-\sigma_{\mathrm{av}}}
    +L\big(\lceil\sqrt N\rceil+\C_E N^{5/8}\big)+O_u(\log(2+N))\\*
 &\le -NL+\C_u N^{1-\delta_{\mathrm{rate}}}.
\end{align*}
In the last two lines we used $0<L_{\mathrm{step}}\le L$ and
\begin{align*}
 Nm^{-\sigma_{\mathrm{av}}}
 &\le2^{\sigma_{\mathrm{av}}} N^{1-\sigma_{\mathrm{av}}/4}
 =2^{\sigma_{\mathrm{av}}} N^{1-\delta_{\mathrm{rate}}},\\*
 \frac{\lceil\sqrt N\rceil+N^{5/8}+\log(2+N)}{N^{1-\delta_{\mathrm{rate}}}}
 &=O(N^{-3/8+\delta_{\mathrm{rate}}})\longrightarrow0 .
\end{align*}
After exponentiation the bound includes zero components.
Enlarging $\C_u$ for the finitely many remaining sites gives
$|u_k|\le\exp(-L|k|+\C_u(1+|k|)^{1-\delta_{\mathrm{rate}}})$ for all $k\in\Z$.
For $k=j,j+1$ we have $N-1\le|k|\le N+1$, so
\begin{align*}
 \log\|\mathbf U_j(u)\|
 &\le \tfrac12\log\!\left(2\max_{k=j,j+1}|u_k|^2\right)\\*
 &\le\tfrac12\log2-L(N-1)+\C_u(N+2)^{1-\delta_{\mathrm{rate}}}\\*
 &\le -NL+\C'_u(1+N)^{1-\delta_{\mathrm{rate}}}.
\end{align*}

For the reverse bound iterate \eqref{s1:transfer} from site $1$ to
$j$ if $j>0$ and from $j+1$ to $0$ if $j<0$. Each product contains
exactly $N$ factors,
\begin{align*}
 \mathbf U_j(u)&=M_N(x+\alpha,E)\mathbf U_0(u) &&(j>0),\\*
 \mathbf U_0(u)&=M_N(x+(j+1)\alpha,E)\mathbf U_j(u) &&(j<0).
\end{align*}
For a determinant-one matrix of size two with singular values
$t,t^{-1}$ with $t\ge1$, its inverse has operator norm $(t^{-1})^{-1}=t$.
Thus the \hyperlink{rate:upper}{uniform transfer estimate} applies
to $M_N(x+\alpha,E)^{-1}$ when $j>0$ and directly to
$M_N(x+(j+1)\alpha,E)$ when $j<0$, yielding
\begin{align*}
 \|\mathbf U_0(u)\|
 &\le\sup_{y\in\T}\|M_N(y,E)\|_{\mathrm{HS}}\,\|\mathbf U_j(u)\|,\\*
 \log\|\mathbf U_j(u)\|
 &\ge\log\|\mathbf U_0(u)\|-NL-\C_E N^{1-\sigma_{\mathrm{av}}}
 \ge -NL-\C_u(1+N)^{1-\delta_{\mathrm{rate}}}.
\end{align*}
Here $\|\mathbf U_0(u)\|>0$ and $\sigma_{\mathrm{av}}=4\delta_{\mathrm{rate}}>\delta_{\mathrm{rate}}$.
Increasing $\C_u$ to include $j=0$ proves the first bound in
\eqref{s1:decay} for polynomially bounded solutions.

Given $\varepsilon>0$, take
$T_\varepsilon=\max\{1,(2\C_u/\varepsilon)^{1/\delta_{\mathrm{rate}}}\}$. Since
$(1+N)^{1-\delta_{\mathrm{rate}}}\le 2N^{1-\delta_{\mathrm{rate}}}$ for $N\ge1$,
\[
 \C_u(1+N)^{1-\delta_{\mathrm{rate}}}-\varepsilon N
 \le\begin{cases}
       (2\C_u N^{-\delta_{\mathrm{rate}}}-\varepsilon)N\le0,&N\ge T_\varepsilon,\\
       \C_u(1+T_\varepsilon)^{1-\delta_{\mathrm{rate}}},&N<T_\varepsilon .
     \end{cases}
\]
Exponentiating gives the second bound in \eqref{s1:decay},
\[
 |u_j|\le\|\mathbf U_j(u)\|
 \le \underbrace{\exp\!\big(\C_u(1+T_\varepsilon)^{1-\delta_{\mathrm{rate}}}\big)}_{=:\,\C_{u,\varepsilon}}
     e^{-(L-\varepsilon)|j|}.
\]
For $0<\varepsilon<L(E)$ this gives the positive decay rate
$\cst_u=L(E)-\varepsilon$ without any further exclusion of energies or phases.

The Borel energy set $G_{\mathrm{spec}}$ obtained from Theorem~\ref{thm:vp},
Lemma~\ref{lem:germs} and Section~\ref{sec:assign} was fixed before the phase and solution,
with $\nu(\Pos\setminus G_{\mathrm{spec}})=0$. The subsequences used in the
contradiction were chosen at an individual $E\in G_{\mathrm{spec}}$ and removed
no further energies. For the trace measure $\mu_x$ of the cyclic
pair in the proof of \eqref{vp:trace}, every continuous $f$ on the
common compact spectral interval satisfies
\[
 \left|\int f\,\dd\mu_x-\int f\,\dd\mu_y\right|
 \le\sum_{j=0}^1|\langle\delta_j,(f(H_x)-f(H_y))\delta_j\rangle|
 \le2\|f(H_x)-f(H_y)\|\longrightarrow0\qquad(y\to x).
\]
For open $O\subsetneq\R$,
$\min(1,n\,\operatorname{dist}(w,O^c))\uparrow\mathbf1_O(w)$.
Thus $x\mapsto\mu_x(O)$ is measurable and the monotone class theorem
extends measurability to all Borel sets. For
$B=\Pos\setminus G_{\mathrm{spec}}$, \eqref{s1:covariance} and
\eqref{s1:dos} give, as in \eqref{s2:average},
\begin{align}
 \int_\T\mu_x(B)\,\dd x
 &=\sum_{r=0}^1\int_\T\langle\delta_0,\mathbf1_B(H_{x+r\alpha})\delta_0\rangle\,\dd x \notag\\*
 &=2\int_\T\langle\delta_0,\mathbf1_B(H_y)\delta_0\rangle\,\dd y=2\nu(B)=0 . \label{s11:average}
\end{align}
Since $|\{x:\mu_x(B)>1/n\}|\le n\int_\T\mu_x(B)\,\dd x=0$ for every
$n\ge1$, $X_{v,\alpha}=\{x:\mu_x(B)=0\}$ has full measure.
Fix $x\in X_{v,\alpha}$. For the polynomial rows
$p_j$ in \eqref{s2:recurrence} and the two columns $\mathbf b_{x,1}(w),\mathbf b_{x,2}(w)$ of $W_x(w)$ in the
spectral representation \eqref{s2:spectral} of the cyclic pair,
\begin{equation}\label{s11:integral}
 \int_\R\sum_{r=1}^2|p_j(w)\mathbf b_{x,r}(w)|^2\,\dd\mu_x(w)
 =\int_\R p_j W_xW_x^*p_j^*\,\dd\mu_x
 =\|\delta_j\|^2.
\end{equation}
Weighted summation of \eqref{s11:integral} and Tonelli's theorem give
\begin{align}
 \int_\R\sum_{j\in\Z}
        \frac{\sum_{r=1}^2|p_j(w)\mathbf b_{x,r}(w)|^2}{(1+|j|)^2}\,\dd\mu_x(w)
 &=\sum_{j\in\Z}\frac{\|\delta_j\|^2}{(1+|j|)^2} \notag\\*
 &=1+2\sum_{j\ge1}(1+j)^{-2}\le1+2\int_1^\infty t^{-2}\,\dd t=3 . \label{s11:tonelli}
\end{align}
By \eqref{s11:tonelli}, for $\mu_x$-almost every $w$ and all $j,r$,
\[
 \frac{|p_j(w)\mathbf b_{x,r}(w)|^2}{(1+|j|)^2}
 \le\sum_{k\in\Z}\sum_{s=1}^2
       \frac{|p_k(w)\mathbf b_{x,s}(w)|^2}{(1+|k|)^2}
 =:\C(w)^2<\infty .
\]
Thus $|p_j(w)\mathbf b_{x,r}(w)|\le\C(w)(1+|j|)$ for both solutions.
Since $p_0=(1,0)$, $p_1=(0,1)$ and $\mu_x=\operatorname{Tr}M_x$,
\[
 \sum_{j=0}^1\sum_{r=1}^2|p_j(w)\mathbf b_{x,r}(w)|^2
 =\operatorname{Tr}(W_xW_x^*)=\frac{\dd\operatorname{Tr}M_x}{\dd\mu_x}(w)=1
 \quad\text{for }\mu_x\text{-almost every }w.
\]
By \eqref{s11:average}, $\mu_x$-almost every $w\in\Pos$ lies in
$G_{\mathrm{spec}}$. At such a $w$ choose a nonzero column solution
$u_j=p_j(w)\mathbf b_{x,r}(w)$. The estimate \eqref{s1:decay} just proved
for polynomially bounded solutions applies with $\varepsilon=L(w)/2>0$, giving
\[
 0<\|u\|_2^2
 \le\C_{u,\varepsilon}^2\left(1+2\sum_{j\ge1}e^{-L(w)j}\right)
 =\C_{u,\varepsilon}^2\left(1+\frac{2e^{-L(w)}}{1-e^{-L(w)}}\right)<\infty,
\]
so $w$ is an eigenvalue.

Unit eigenvectors at distinct eigenvalues have distance $\sqrt2$ by
orthogonality. The open balls of radius $1/2$ about one such vector
per eigenvalue are disjoint and each meets a fixed countable dense set
in $\ell^2(\Z)$. Hence the set $\mathcal E_x$ of eigenvalues in $\Pos$
is countable. For $\Pi_{\mathrm{rem}}=\mathbf1_{\Pos\setminus\mathcal E_x}(H_x)$,
\begin{equation}\label{s11:remainder}
 \|\Pi_{\mathrm{rem}}\delta_0\|^2+\|\Pi_{\mathrm{rem}}\delta_1\|^2
 =\mu_x(\Pos\setminus\mathcal E_x)=0.
\end{equation}
Since $\Pi_{\mathrm{rem}}$ commutes with $H_x$,
\[
 \Pi_{\mathrm{rem}}\delta_j
 =\sum_{r=0}^1p_{j,r+1}(H_x)\Pi_{\mathrm{rem}}\delta_r=0
 \qquad(j\in\Z).
\]
Thus $\Pi_{\mathrm{rem}}=0$ by density. If $\mu_x(\{w\})=0$, the same
polynomial identity applied to $\mathbf1_{\{w\}}(H_x)$ would annihilate every
$\delta_j$. Hence for $w\in\mathcal E_x$,
\[
 0<\mu_x(\{w\})=\sum_{r=0}^1\|\mathbf1_{\{w\}}(H_x)\delta_r\|^2,
 \qquad \mu_x(B)=0\ \Longrightarrow\ w\in G_{\mathrm{spec}}.
\]
For every corresponding nonzero eigenfunction,
$\sup_j|u_j|\le\|u\|_2$ gives polynomial boundedness with $d_u=0$.
Both estimates in \eqref{s1:decay} therefore hold on the same phase
set $X_{v,\alpha}$.

Finally, let $u,\widetilde u$ be two nonzero square-summable solutions
at the same energy $w$. Substitution of the recurrence from \eqref{s1:operator} in their
Wronskian gives
\begin{align}
 W_j&=u_j\widetilde u_{j+1}-u_{j+1}\widetilde u_j \notag\\*
 &=u_j\big((w-v(x+j\alpha))\widetilde u_j-\widetilde u_{j-1}\big)
   -\big((w-v(x+j\alpha))u_j-u_{j-1}\big)\widetilde u_j \notag\\*
 &=u_{j-1}\widetilde u_j-u_j\widetilde u_{j-1}=W_{j-1}. \label{s11:wronskian}
\end{align}
Since $u_j,\widetilde u_j\to0$, we have
$|W_j|\le |u_j|\,|\widetilde u_{j+1}|+|u_{j+1}|\,|\widetilde u_j|\to0$
as $j\to+\infty$. By \eqref{s11:wronskian}, $W_j=0$ for all $j$.
No adjacent pair for $u$ vanishes, since the recurrence in both
directions would give $u=0$. Choose $c$ so that
$(\widetilde u_0,\widetilde u_1)=c(u_0,u_1)$. The solution
$\widetilde u-cu$ has zero initial data and therefore vanishes identically.
In particular, for $w\in\mathcal E_x$ the spectral projection has rank one,
\[
 \mathbf1_{\{w\}}(H_x)=\frac{uu^*}{\|u\|_2^2},\qquad
 \mu_x(\{w\})=\frac{|u_0|^2+|u_1|^2}{\|u\|_2^2}>0 .
\]
By strong countable additivity and \eqref{s11:remainder}, for $v_*\in\ell^2(\Z)$,
\[
 \mathbf1_{\Pos}(H_x)v_*
 =\Pi_{\mathrm{rem}}v_*+\sum_{w\in\mathcal E_x}\mathbf1_{\{w\}}(H_x)v_*
 =\sum_{w\in\mathcal E_x}\mathbf1_{\{w\}}(H_x)v_* .
\]
Choosing a unit vector in each of these mutually orthogonal
one-dimensional ranges gives the asserted orthonormal basis.
If $\Sigma\subset\Pos$, then
$\mathbf1_{\Pos}(H_x)=\mathbf1_{\Sigma}(H_x)=\mathrm{Id}$.
\end{proof}

\section*{Competing interests}

The authors declare that they have no conflict of interest.

\section*{Data availability}

The manuscript has no associated data.


\begin{thebibliography}{LWYZ26}
	
	\bibitem[Avi15]{Avi15}
	A.~Avila, \emph{Global theory of one-frequency {Schr{\"o}dinger} operators},
	Acta Math. \textbf{215} (2015), no.~1, 1--54.
	
	\bibitem[AYZ17]{AYZ17}
	A.~Avila, J.~You, and Q.~Zhou, \emph{Sharp phase transitions for the almost
		{Mathieu} operator}, Duke Math. J. \textbf{166} (2017), no.~14, 2697--2718.
	
	\bibitem[BG00]{BG}
	J.~Bourgain and M.~Goldstein, \emph{On nonperturbative localization with
		quasi-periodic potential}, Ann. of Math. (2) \textbf{152} (2000), no.~3,
	835--879.
	
	\bibitem[BGS02]{BGS02}
	J.~Bourgain, M.~Goldstein, and W.~Schlag, \emph{{Anderson} localization for
		{Schr{\"o}dinger} operators on {$\mathbb{Z}^2$} with quasi-periodic
		potential}, Acta Math. \textbf{188} (2002), no.~1, 41--86.
	
	\bibitem[Bou07]{Bou07}
	J.~Bourgain, \emph{{Anderson} localization for quasi-periodic lattice
		{Schr{\"o}dinger} operators on {$\mathbb{Z}^d$}, {$d$} arbitrary}, Geom.
	Funct. Anal. \textbf{17} (2007), no.~3, 682--706.
	
	\bibitem[CSZ26]{CSZ}
	H.~Cao, Y.~Shi, and Z.~Zhang, \emph{{Anderson} localization and {H{\"o}lder}
		continuity of the integrated density of states for analytic quasiperiodic
		{Schr{\"o}dinger} operators},
	{arXiv:2603.07180}, 2026.
	
	\bibitem[Eli97]{Eli97}
	L.~H. Eliasson, \emph{Discrete one-dimensional quasi-periodic {Schr{\"o}dinger}
		operators with pure point spectrum}, Acta Math. \textbf{179} (1997), no.~2,
	153--196.
	
	\bibitem[FSW90]{FSW90}
	J.~Fr{\"o}hlich, T.~Spencer, and P.~Wittwer, \emph{Localization for a class of
		one-dimensional quasi-periodic {Schr{\"o}dinger} operators}, Comm. Math.
	Phys. \textbf{132} (1990), no.~1, 5--25.
	
	\bibitem[GJ24]{GJ24}
	L.~Ge and S.~Jitomirskaya, \emph{Intrinsic symplectic structure and sharp
		arithmetic universality},
	{arXiv:2407.08866}, 2024, Version 3,
	2026.
	

	
	\bibitem[HS26]{HS26}
	R.~Han and W.~Schlag, \emph{{Avila}'s acceleration via zeros of determinants
		and applications to {Schr{\"o}dinger} cocycles}, Comm. Pure Appl. Math.
	\textbf{79} (2026), no.~3, 729--761.
	
	\bibitem[Jit94]{Jit94}
	S.~Jitomirskaya, \emph{{Anderson} localization for the almost {Mathieu}
		equation: a nonperturbative proof}, Comm. Math. Phys. \textbf{165} (1994),
	no.~1, 49--57.
	
	\bibitem[Jit99]{Jit99}
	\bysame, \emph{Metal-insulator transition for the almost {Mathieu} operator},
	Ann. of Math. (2) \textbf{150} (1999), no.~3, 1159--1175.
	
	\bibitem[Jit23]{Jit23}
	\bysame, \emph{One-dimensional quasiperiodic operators: global theory, duality,
		and sharp analysis of small denominators}, {ICM}---{International Congress of
		Mathematicians}, {Vol. 2. Plenary lectures} (Berlin), EMS Press, 2023,
	pp.~1090--1120.
	
	\bibitem[JL18]{JL18}
	S.~Jitomirskaya and W.~Liu, \emph{Universal hierarchical structure of
		quasiperiodic eigenfunctions}, Ann. of Math. (2) \textbf{187} (2018), no.~3,
	721--776.
	
	\bibitem[JLS20]{JLS20}
	S.~Jitomirskaya, W.~Liu, and Y.~Shi, \emph{{Anderson} localization for
		multi-frequency quasi-periodic operators on {$\mathbb{Z}^d$}}, Geom. Funct.
	Anal. \textbf{30} (2020), no.~2, 457--481.
	
	\bibitem[LWYZ26]{LWYZ26}
	X.~Li, Z.~Wang, J.~You, and Q.~Zhou, \emph{Transfer operators, canonical center
		dynamics, and spectral applications for long-range operators},
	{arXiv:2606.29154}, 2026.
	
	\bibitem[Sin87]{Sin87}
	Ya.~G. Sinai, \emph{{Anderson} localization for one-dimensional difference
		{Schr{\"o}dinger} operator with quasiperiodic potential}, J. Statist. Phys.
	\textbf{46} (1987), no.~5-6, 861--909.

\end{thebibliography}
\end{document}